%% file: ks-crystals.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage[authoryear,round]{natbib}
\setcitestyle{aysep={}}
\usepackage{caption}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate,1]{label=(\arabic*),leftmargin=2.2em}
\setlist[itemize]{leftmargin=1.6em}
\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheoremstyle{again}{}{}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{again}
\newtheorem*{theoremagain}{Theorem \againnumber}
\newenvironment{maintheorem}[1]{\newcommand{\againnumber}{\ref{#1}}\begin{theoremagain}}{\end{theoremagain}}
\newcommand{\step}[1]{\medskip\noindent\emph{#1}\enspace}
\input{macros}
\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}
\newtheorem*{spincorollary}{Corollary to Theorem \ref{thm:positive}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\hypersetup{pdftitle={Every Ideal Crystal Has a Kohn-Sham Potential},pdfauthor={Victor Amin}}
\title{Every Ideal Crystal Has a Kohn--Sham Potential}
\author{Victor Amin\thanks{Correspondence: \href{mailto:victor.amin@ncis.org}{victor.amin@ncis.org}}}
\date{}
\begin{document}
\maketitle
\counterwithout{equation}{section}
\renewcommand{\theHequation}{main.\arabic{equation}}
\input{main-1}
\input{main-2}
\appendix
\counterwithin{equation}{section}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\input{appendix-a}
\input{appendix-b}
\input{appendix-c}
\input{appendix-d}
\input{appendix-e}
\input{appendix-f}
\input{appendix-g}
\input{appendix-h}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}

%% file: macros.tex
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Hil}{\mathcal H}                 
\newcommand{\BZ}{\mathcal B}                  
\newcommand{\dual}{\Lambda^{*}}               
\newcommand{\state}[1]{\langle #1\rangle}     
\newcommand{\bigstate}[1]{\bigl\langle #1\bigr\rangle}
\newcommand{\Bigstate}[1]{\Bigl\langle #1\Bigr\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}     
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bignorm}[1]{\bigl\lVert #1\bigr\rVert}
\newcommand{\Bignorm}[1]{\Bigl\lVert #1\Bigr\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\bigabs}[1]{\bigl\lvert #1\bigr\rvert}
\newcommand{\Bigabs}[1]{\Bigl\lvert #1\Bigr\rvert}
\newcommand{\one}{\mathbf 1}

\newcommand{\HS}{\mathrm{HS}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\av}{av}

\renewcommand{\Re}{\Rea}
\def\Xint#1{\mathchoice
  {\XXint\displaystyle\textstyle{#1}}%
  {\XXint\textstyle\scriptstyle{#1}}%
  {\XXint\scriptstyle\scriptscriptstyle{#1}}%
  {\XXint\scriptscriptstyle\scriptscriptstyle{#1}}\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}
  \vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\newcommand{\avint}{\Xint-}

%% file: main-1.tex
\begin{abstract}
\noindent Kohn--Sham theory replaces the interacting electrons of a solid with noninteracting electrons that have the same density. The replacement is exact only if some potential gives them this density, and whether one exists has remained open. We prove that every ideal crystal has such a potential. The crystal is neutral, with point nuclei fixed on a three-dimensional lattice and electrons that repel one another with the full Coulomb interaction. A density of the crystal is a limit of the densities of larger and larger periodic pieces. Such limits exist, and each of them, in the ground state and at every positive temperature, is exactly the density of noninteracting electrons in a periodic potential, whether the crystal is a metal or an insulator. Among periodic potentials in the Kato class, this potential is unique up to a constant. The exact exchange--correlation potential therefore exists for every crystal, and its cube is integrable, so it has no $1/r$ term at a nucleus.

The proof rests on a general theorem: every periodic density with square-integrable second derivatives and no zeros has a Kohn--Sham potential. For a crystal, the first property follows from comparing energies when one electron moves a short distance, while the second has two origins: thermal motion at positive temperature and, in the ground state, the nuclei. With one electron near a zero, the density of the others would vanish at every other nucleus, and that costs too much energy. The whole proof is checked in Lean.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Kohn--Sham theory replaces the interacting electrons of a solid with electrons that do not interact. The replacement is exact only if there is a potential in which the second set of electrons has the density of the first, and almost every calculation of the electronic structure of a solid assumes that there is such a potential. Kohn and Sham noted in 1965 that ``it is possible, formally, to replace the many-electron problem by an exactly equivalent set of self-consistent one-electron equations'' \citep{KohnSham1965}. In 1983, however, Kohn left the question of representability open: ``obviously the physical density $n(r)$ need not necessarily be VR-$N$'' \citep{Kohn1983}. That is, the density need not be that of any nondegenerate ground state of noninteracting electrons. Even if we allow partly filled orbitals at the Fermi level, it has not been known whether the density of a solid has a Kohn--Sham potential. The general question ``does not seem to have been studied in detail'' \citep*{LewinLiebSeiringer2023}.

We prove that every ideal crystal has a Kohn--Sham potential. The crystal is neutral, with point nuclei fixed on a three-dimensional lattice and electrons that repel one another with the full Coulomb interaction. Because the crystal has infinitely many electrons, its density needs a definition. We take larger and larger periodic pieces of the crystal, with their electrons in the ground state or in thermal equilibrium, and average the density of each piece over its cells. Any limit of these averages is a density of the crystal. We prove that such limits exist; whether there is only one remains an open question, but the theorems hold for any limit.

In the ground state, and at every positive temperature, each of these densities is exactly the density of noninteracting electrons in a periodic potential, whether the crystal is a metal or an insulator (Figure~\ref{fig:theorems}). Among periodic potentials in the Kato class, this potential is unique up to a constant. Near each nucleus it is the bare attraction $-Z/r$ plus a remainder whose cube is integrable. This remainder has no $1/r$ term, and it is all that the electrons change.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1-theorems}
\caption{\emph{What the theorems say (schematic).} (a) Periodic pieces of the crystal with $l^3$ cells, drawn in two dimensions. Filled circles are nuclei, and open circles are electrons that repel one another. (b) A limit of the densities of these pieces, averaged over their cells, along the line through two nuclei. It has a cusp at each nucleus and a positive minimum. (c) A periodic potential in which electrons that do not interact have the same density, with its bands, which are filled up to the Fermi level in the ground state. The crystal drawn here is a metal. The theorems hold for insulators as well.}
\label{fig:theorems}
\end{figure}

The proof asks two things of the density: that it have two derivatives, and that it be strictly positive. The first is proved by moving one electron a short distance and comparing energies. The second hinges on thermal motion at positive temperature, and on the nuclei in the ground state: with one electron near a zero, the density of the others would vanish at all the other nuclei, and that costs too much energy.

The question matters because the exchange--correlation potential is defined through the Kohn--Sham potential: if a solid had no Kohn--Sham potential, it would have no exact exchange--correlation potential either. In that case, a numerical inversion, which searches for the potential of a given density \citep{ShiWasserman2021,BakkestuenEtAl2026}, could approach the density without ever reaching it, and no Kohn--Sham calculation could reproduce the density exactly, however good its exchange--correlation functional. The theorems also constrain the exact exchange--correlation potential: it has no $1/r$ term at a nucleus, whereas many approximations that use the gradient of the density have one (Section~\ref{sec:xc}).

Which densities come from a potential is an old question. \citet[footnote~12]{HohenbergKohn1964} believed that for interacting electrons all densities do, ``except some pathological distributions''. \citet{Levy1982} and \citet{Lieb1983}, however, found reasonable densities that are not the density of any single ground state, and Lieb asked which densities are. Allowing mixtures of degenerate ground states admits more densities, but still not all of them: \citet{EnglischEnglisch1983} found positive densities of one particle on a line, with finite kinetic energy, that belong to no potential in the ordinary sense. Positivity alone is therefore not enough.

The question has been answered in simpler settings. On a lattice of separate points the kinetic energy is bounded, and there \citet*{ChayesChayesRuskai1985} proved that every positive density within the Pauli bound has a potential. They end by saying that for continuous systems ``one encounters domain problems of this type head-on'': in continuous space the kinetic energy has no upper bound, and its sum with an unbounded potential may not be well defined. In one dimension, with distributions such as a delta function admitted as potentials, the question is settled for wide classes of densities and interactions \citep{SutterEtAl2024,SutterEtAl2026,CarvalhoCorso2025,CarvalhoCorso2026a}. In three dimensions the densities that have a potential are dense among all densities \citep[Theorem 3.14]{Lieb1983}, and any density can be matched in its averages over small regions \citep{Lammert2006,Garrigue2022}. For one electron, or two in one orbital, the potential is given by a formula (Section~\ref{sec:one-electron}). For any finite number of electrons on a three-dimensional torus, with or without the Coulomb repulsion, \citet{Hu2026} proves in Lean that every positive density with two derivatives in $L^p$ has a potential in $L^p$, for $2<p<3$, and that interacting electrons at positive temperature have such a density. A crystal requires more: an inverse theorem for infinitely many electrons in Bloch orbitals, bounds that do not grow with the size of the system, and, in the ground state, a proof that the density has no zeros. For a crystal we know of no earlier result.

There is also reason for doubt. \citet{OpenAI2026} describes a molecule with three electrons and the true Coulomb repulsion whose ground-state density has no Kohn--Sham potential in $L^{3/2}+L^\infty$, even if mixtures are allowed. The cause is the way the density decays far from the nuclei, and \citet{Haycraft2026} gives a Kohn--Sham Hamiltonian for the same density outside that class. In a different direction, \citet{CancesEtAl2026} construct two electrons of the same spin, with an interaction that is not repulsive, whose ground-state density vanishes on a line, and show that it too has no such potential. Because a crystal repeats from cell to cell, it has no region far from the nuclei, and the first cause is absent. The second, however, remains a real possibility: nothing obvious prevents the ground-state density of a crystal from having a zero.

Parts of the proof have antecedents. For one electron, \citet{Kohn1983} wrote the potential as a formula in the density, and for many electrons at positive temperature a similar formula goes back to work on quantum hydrodynamics \citep*{DegondMehatsRinghofer2005b,DuboscqPinaud2021a}. For atoms and molecules, the second derivatives of the density are known to grow no faster than $1/r$ near a nucleus \citep{FournaisSorensen2021}. For the ground state, \citet*{LauritsenLewinOldenburg2026} describe the strict positivity of Coulomb densities in three dimensions as expected and unproved.

Our argument begins with the simplest case and adds one difficulty at a time (Figure~\ref{fig:map}). Section~\ref{sec:crystal} states the main results, Theorem~\ref{thm:positive} for positive temperature and Theorem~\ref{thm:ground} for the ground state. Section~\ref{sec:one-electron} treats one electron, for which the potential is a formula, and shows how the formula breaks down. Section~\ref{sec:inverse} turns to many electrons without interaction and shows that a density with two derivatives and no zeros always has a potential, which reduces the whole problem to these two requirements. Section~\ref{sec:two-derivatives} shows that the density of the interacting crystal has two derivatives. Zeros are excluded at positive temperature by thermal motion (Section~\ref{sec:floor}), and in the ground state, which has no thermal motion, by the nuclei elsewhere in the crystal (Section~\ref{sec:groundfloor}). Section~\ref{sec:potential} puts the parts together, and Section~\ref{sec:lean} describes the check of the whole proof in Lean and the use of AI models to generate it.

\begin{figure}[t]
\centering
\includegraphics[width=.96\textwidth]{figures/fig2-map}
\caption{\emph{Map of the proof.} The estimates on the crystal (left) supply the two requirements of a theorem about noninteracting electrons (center), which gives the potential. The cusp condition~\eqref{eq:cusp} then compares this potential with the attraction of the nuclei.}
\label{fig:map}
\end{figure}

The main text states each result and explains why it is true, while the appendices give the full proofs. The paper can also be read in two parts: Sections~\ref{sec:crystal} to~\ref{sec:inverse}, with Appendix~\ref{app:inverse}, stand alone for a reader who wants the inverse problem, and Sections~\ref{sec:two-derivatives} to~\ref{sec:groundfloor}, with Appendices~\ref{app:pieces} to~\ref{app:contact}, for a reader who wants the estimates on the crystal.

\section{The crystal and the two theorems}\label{sec:crystal}

\subsection{The crystal and its density}

An ideal crystal is given by its lattice and by the nuclei in one cell. Consider a lattice $\Lambda$ in three-dimensional space with primitive cell $Q$. Each cell holds finitely many point nuclei, fixed at distinct sites $R_a$, with positive charges $Z_a$. The charges in one cell add up to an integer $q$, and there are $q$ electrons per cell, so the crystal is neutral. We use atomic units.

A piece of size $l$ is a torus $Q_l$ of $l^3$ cells with $N=ql^3$ electrons with spin. Its Hamiltonian is
\begin{equation}\label{eq:hamiltonian}
H_l=\sum_{i=1}^{N}\Bigl(-\tfrac12\Delta_i-V(x_i)\Bigr)+\sum_{i<j}G_l(x_i-x_j),\qquad V(x)=\sum_aZ_a\,G_1(x-R_a) .
\end{equation}
Here $G_l$ is the periodic Coulomb potential of a unit charge on the torus, with a uniform background that makes the torus neutral. That is, $-\Delta G_l=4\pi(\delta_0-1/\abs{Q_l})$, and the average of $G_l$ is zero. The function $V$, the potential of the nuclei, is the same for every $l$, because the copies of a nucleus in the $l^3$ cells together have the potential $G_1$ of a single cell. Near a nucleus $V(x)$ is $Z_a/\abs{x-R_a}$ plus a bounded term. The interaction of the nuclei with one another is a constant, and we leave it out.

We average the density of a piece over its $l^3$ cells, which gives a density $\rho_l$ on one cell, with $q$ electrons. A \emph{density limit} is any limit of these densities along a sequence of sizes $l\to\infty$, with every piece in its Gibbs state at a fixed temperature, or with every piece in a ground state. The densities converge in their averages: the integral of $\rho_l$ against every continuous periodic function converges. If the ground state of a piece is degenerate, any mixture of its ground states may be used, and we may take it invariant under the translations of the lattice, because averaging it over them does not change $\rho_l$. The energy per cell of a crystal is known to have a limit \citep*{Fefferman1985,HainzlLewinSolovej2009b}.

In the ground state the spins are left free. In thermal equilibrium, by contrast, the numbers of up and down electrons in each piece may be either free or fixed, and Theorem~\ref{thm:positive} holds for every such choice.

\subsection{What it means for a potential to represent a density}\label{sec:represent}

Noninteracting electrons in a periodic potential $v$ occupy the Bloch orbitals $\varphi_j(k,x)$. Each of them solves $-\frac12\Delta\varphi+v\varphi=\varepsilon\varphi$, is $\exp(ik\cdot x)$ times a periodic function, and is normalized over the cell. With both spins counted in the occupations $f_j(k)$, the density of the electrons is
\begin{equation}\label{eq:density}
n(x)=\frac{1}{\abs{\BZ}}\int_{\BZ}\sum_j f_j(k)\,\abs{\varphi_j(k,x)}^2\,dk .
\end{equation}
The integral is over the Brillouin zone. At inverse temperature $\beta$ and chemical potential $\mu$ the occupation is the Fermi--Dirac occupation, $f=2/(1+\exp\beta(\varepsilon-\mu))$. In the ground state it is $2$ below the Fermi level, $0$ above it, and anything from $0$ to $2$ at it. When \eqref{eq:density} holds for a density $n$, we say that $v$ \emph{represents} $n$.

The theorems use classes of potentials, which limit how fast a potential may grow near a point. Because the attraction of a nucleus grows like $1/r$, we ask for each class whether it contains the potential $1/r$. The classes are listed from the largest to the smallest; on the cell, each contains the next.
\begin{itemize}
\item \emph{Kato class} \citep{Simon1982}: the integral of $\abs{v(y)}/\abs{x-y}$ over the ball $\abs{x-y}<\delta$ tends to zero with $\delta$, uniformly in $x$. For every potential in this class the Bloch energies are well defined and bounded below. The potential $1/r$ is well inside it.
\item $L^2$: the integral of $\abs v^2$ over the cell is finite. The potential $1/r$ is inside it, because the integral of $1/r^2$ converges at the nucleus.
\item \emph{Weak $L^3$}: the volume of the region where $\abs v$ exceeds $t$ is at most a constant times $1/t^3$. The potential $1/r$ is just inside it, because for $1/r$ this region is a ball of radius $1/t$.
\item $L^3$: the integral of $\abs v^3$ over the cell is finite. The potential $1/r$ is just outside it, because the integral of $1/r^3$ diverges at the nucleus, while that of any lower power converges.
\end{itemize}

Potentials are real functions. We do not distinguish functions that agree almost everywhere.

\subsection{The two theorems}

\begin{mainresult}[positive temperature]\label{thm:positive}
For every crystal and every $\beta>0$ a density limit exists. Every such limit $n$ is continuous, has a positive minimum, has $q$ electrons per cell, and has second derivatives in $L^2$. A periodic potential $v$ in weak $L^3$ represents $n$ at inverse temperature $\beta$ and chemical potential $0$, and $v+V$ is in $L^3$. If a Kato potential $w$ represents $n$ at inverse temperature $\beta$ and chemical potential $\mu$, then $w=v+\mu$. No potential in $L^3$ represents $n$, at any chemical potential.
\end{mainresult}

\begin{mainresult}[ground state]\label{thm:ground}
For every crystal a density limit exists. Every such limit $n$ has the four properties listed in Theorem~\ref{thm:positive}. A periodic potential $v$ in weak $L^3$ represents $n$ in the ground state with $q$ electrons per cell, and $v+V$ is in $L^3$. Every ground-state representation of $n$ has $q$ electrons per cell, and every Kato potential that represents $n$ equals $v$ up to a constant. No potential in $L^3$ represents $n$, at any Fermi level and any filling.
\end{mainresult}

Physically, Theorems~\ref{thm:positive} and~\ref{thm:ground} state that the Kohn--Sham potential of a crystal consists of the attraction of its bare nuclei plus a remainder in $L^3$---the sum of the Hartree potential and the exchange--correlation potential (Section~\ref{sec:xc}). The final sentence of each theorem rules out any potential that is itself in $L^3$, which confirms that the attraction of the bare nuclei cannot be screened away. (Setting the chemical potential to zero in Theorem~\ref{thm:positive} is merely a choice of gauge: shifting $v$ by a constant shifts the chemical potential by the same amount.)

Although the two theorems reach the same conclusions at positive temperature and in the ground state, their proofs diverge sharply on one point: why the density never vanishes. At positive temperature we can also say more, because each spin has a potential of its own.

\begin{spincorollary}[each spin]
At positive temperature, every limit of the density of one spin, unless it is zero, has the properties of $n$ in Theorem~\ref{thm:positive}, with its own number of electrons per cell. A periodic potential of its own represents it, with the properties of $v$ in Theorem~\ref{thm:positive}.
\end{spincorollary}

Here an orbital holds one electron of the given spin, so its occupation is $1/(1+\exp\beta(\varepsilon-\mu))$. If the numbers of up and down electrons are fixed, the two spins may have different potentials. Every density limit is the sum of a limit for spin up and a limit for spin down.

\section{One electron: the potential is a formula}\label{sec:one-electron}

For one electron, the density gives the potential by a formula, provided that the density has neither a zero nor a crease. Consider one electron in its ground state in a potential $v$. Because the orbital has no zeros, it equals $\sqrt n$ up to a phase, and we can simply solve Schrödinger's equation for the potential. The result is \emph{the one-electron density-to-potential formula}, or \emph{the one-electron formula} for short \citep[eq.~1]{Kohn1983}:
\begin{equation}\label{eq:one-electron}
v-e=\frac{\Delta\sqrt n}{2\sqrt n}=\frac{\Delta n}{4n}-\frac{\abs{\nabla n}^2}{8n^2} .
\end{equation}
Here $e$ is the energy of the orbital. Two electrons of opposite spin in one orbital obey the same formula, and in this way the Kohn--Sham potential of the helium atom is computed from its density \citep{UmrigarGonze1994}.

We check the formula on hydrogen. With a nucleus of charge $Z$ the density falls as $\exp(-2Zr)$, and the formula returns $v-e=Z^2/2-Z/r$. The attraction $-Z/r$ comes entirely from the cusp of the density at $r=0$. In this sense the cusp of the density is the nucleus (Figure~\ref{fig:one-electron}a).

Because the formula divides by the density, it fails at a zero. Where $n$ vanishes like $\abs x^2$, it gives a barrier that grows like $1/\abs x^2$, as the centrifugal barrier of a $p$ state does (Figure~\ref{fig:one-electron}b), and this barrier is outside the Kato class. \citet{EnglischEnglisch1983} noted that a density with a zero is not that of a one-electron ground state.

The formula also takes two derivatives, so it fails at a crease as well. If $\sqrt n=a+b\abs{x_1}$ near a plane, with $a$ and $b$ positive, the formula gives a delta function of strength $b/a$ on the plane, which is not a potential in the ordinary sense (Figure~\ref{fig:one-electron}c). The density is positive there, but it lacks two derivatives. At a sharper crease, $a+b\abs{x_1}^s$ with $\frac12<s<1$, it gives an attraction so strong that every orbital that does not vanish on the plane has the energy $-\infty$ \citep[in one dimension]{EnglischEnglisch1983}.

\begin{figure}[t]
\centering
\includegraphics[width=.96\textwidth]{figures/fig3-one-electron}
\caption{\emph{What a density can do to its potential, for one electron.} Top row, the orbital $\sqrt n$ along a line; bottom row, the potential that the one-electron formula~\eqref{eq:one-electron} returns, in atomic units. The cubes show where the orbital has its cusp, zero, or crease: at a point in (a) and (b), and on a plane in (c). (a)~$\sqrt n=\exp(-r)$: the cusp gives the nucleus. (b)~$\sqrt n=r\exp(-r)$: the zero gives a barrier that grows like $1/r^2$. (c)~$\sqrt n=(0.45+\abs{x_1})\exp(-\abs{x_1})$: the crease across a plane gives a delta function, drawn as an arrow, of strength $0.55/0.45\approx1.2$.}
\label{fig:one-electron}
\end{figure}

Neither failure occurs if $n$ has a positive minimum and $\Delta n$ is in $L^2$. In that case $\nabla n$ is in $L^6$ and $\abs{\nabla n}^2$ is in $L^3$, so the formula gives a potential $v$ in $L^2$, with $v-\Delta n/(4n)$ in $L^3$. For one electron, then, a density that meets these two requirements has a potential.

As soon as a second orbital is occupied, however, the orbitals can no longer be read from the density alone, and there is no such formula. Surprisingly, the same two requirements are still enough: the next section shows that every periodic density that has two derivatives and vanishes nowhere has a potential.

\section{Two derivatives and no zeros are enough}\label{sec:inverse}

For electrons without interaction, however many there are, a density with two derivatives and no zeros always has a potential.

\begin{mainresult}\label{thm:inverse}
Let $n$ be a continuous periodic function with a positive minimum and $\Delta n$ in $L^2$. For each positive temperature, and for the ground state, there is a potential $v$ in $L^2$ in which noninteracting electrons have the density $n$, and $v-\Delta n/(4n)$ is in $L^3$. In each case $v$ is the only Kato potential that represents $n$, up to a constant. The first statement has a converse at every positive temperature and every chemical potential: the density of noninteracting electrons in any potential in $L^2$ is continuous, has a positive minimum, and has $\Delta n$ in $L^2$.
\end{mainresult}

At positive temperature, then, a density has a potential in $L^2$ exactly when it has a positive minimum and two derivatives in $L^2$. No interaction, no nuclei, and no limit appear in this theorem, so it applies to any periodic system. The chemical potential can be any number, because we can add a constant to $v$, and the number of electrons per cell, the integral of $n$, need not be an integer. The theorem of \citet{Hu2026} is its counterpart for a finite number of electrons on a torus, whereas in a crystal the electrons are infinitely many and occupy Bloch orbitals.

This section explains each step of the proof, and Appendix~\ref{app:inverse} gives the proof in full.

\subsection{One identity replaces the one-electron formula}\label{sec:identity}

Every occupied orbital solves an equation with the same potential. We multiply each equation by the complex conjugate of its orbital and by its occupation, add them up, and take the real part. The potential then multiplies the density, and we get \emph{the many-electron identity}:
\begin{equation}\label{eq:many-electron}
\tfrac14\Delta n=v\,n+\tau-e,\qquad\text{so}\qquad v=\frac{\Delta n}{4n}+\frac{e-\tau}{n} .
\end{equation}
Here $\tau$ is the kinetic energy density of the occupied orbitals, the sum of $\frac12f\abs{\nabla\varphi}^2$, and $e$ is the density of their orbital energies, the sum of $f\varepsilon\abs\varphi^2$. As in \eqref{eq:density}, the sums include an average over the Brillouin zone. The identity is known in density-functional theory \citep*{RyabinkinKohutStaroverov2015}. If $v$ is in $L^2$, the orbitals have two derivatives in $L^2$, so by Sobolev's inequality they are bounded and their gradients are in $L^6$. Consequently, $e$ is bounded, $\tau$ is in $L^3$, and so is the second term of $v$, which proves that $v-\Delta n/(4n)$ is in $L^3$. The first term need only be in $L^2$.

The converse in Theorem~\ref{thm:inverse} follows from the same identity. Solved for the Laplacian it reads $\Delta n=4(vn+\tau-e)$, so $\Delta n$ is in $L^2$ for every potential in $L^2$. At positive temperature $n$ is also continuous and positive, because the orbitals are continuous, do not all vanish at any point, and all have some occupation.

A second form of the identity shows what the other electrons add. Let $u(x)$ be the vector with the components $\sqrt{f_j(k)/n(x)}\,\varphi_j(k,x)$, one for each occupied Bloch orbital. We measure its length as in \eqref{eq:density}, with a sum over the bands $j$ and an average over $k$, so the length is one at every point $x$. In terms of $u$ the identity becomes
\begin{equation}\label{eq:unit-vector}
v=\frac{\Delta\sqrt n}{2\sqrt n}+\bar e-\tfrac12\abs{\nabla u}^2,\qquad \abs u=1 .
\end{equation}
The first term is the one-electron formula, and the second, $\bar e=e/n$, is the mean energy of the orbitals occupied at $x$. The third measures how fast the mixture of orbitals turns from one point to the next. For one electron $u$ is constant, and \eqref{eq:unit-vector} reduces to \eqref{eq:one-electron}. In density-functional theory the last two terms, with the opposite sign and up to a constant, are the Pauli potential \citep{March1986}. \citet{LevyOuYang1988} wrote it in this form for the ground state, and \citet*{KocakKraislerSchild2023} gave its geometric meaning.

Despite their appearance, \eqref{eq:many-electron} and \eqref{eq:unit-vector} are not formulas for $v$: the functions $e$, $\tau$, and $u$ belong to the orbitals, and the orbitals depend on $v$. Finding $v$ is therefore a fixed-point problem.

\subsection{At positive temperature the potential is a fixed point}\label{sec:fixed-point}

Fix $\beta>0$, and set the chemical potential to $0$. We put a trial potential $v$ into the right side of \eqref{eq:many-electron}, with the given density $n$ in the first term, and the identity returns a new potential. To this we add a correction that vanishes when $v$ has the density $n$:
\begin{equation}\label{eq:map}
\mathcal C(v)=\frac{\tfrac14\Delta n+e_v-\tau_v+\tfrac14(n_v-n)}{n_v}=v+\frac{(1-\Delta)(n_v-n)}{4n_v} .
\end{equation}
The fields $e_v$, $\tau_v$, and $n_v$ are those of noninteracting electrons in $v$, and $n_v$ is positive by the converse just proved. The second form, which follows from the first by the identity \eqref{eq:many-electron} for $v$, shows that a potential that returns itself has the density $n$, because $1-\Delta$ gives zero only for the zero function.

A fixed point exists for two reasons. First, the map is compact: if trial potentials converge only weakly, in their averages, the fields $e_v$, $\tau_v$, and $n_v$ still converge strongly. Second, every potential that represents $n$ obeys the same bound, which depends only on the minimum, the maximum, and the second derivatives of $n$, besides the lattice and $\beta$. By a theorem of \citet{LeraySchauder1934}, a compact map has a fixed point if it can be deformed into the zero map while all fixed points stay bounded. We deform the map in two stages. First we move $n$ along a straight line to the constant density $n_0$ of free electrons, and the bound holds for every density on the line. Then we shrink the map to zero, and in this stage the only fixed point is $v=0$. To see this, note that a fixed point $v$ is now a positive multiple of $(1-\Delta)(n_v-n_0)/n_v$. Multiplying by $n_v-n_0$ and integrating by parts shows that the integral of $v(n_v-n_0)$ is positive unless $n_v=n_0$, because $n_0$ is constant. But raising the potential lowers the density, on average (Section~\ref{sec:unique}), so this integral cannot be positive. Therefore $n_v=n_0$, and $v=0$.

The bound is the heart of the proof, and it has three steps.

\emph{The energy.} The noninteracting electrons in $v$ minimize their free energy, so we compare them with a trial state built from $n$ itself. Because the two states have the same density, the potential energies cancel, and what is left bounds the kinetic energy. The kinetic energy in turn limits how many orbitals are occupied, and since the occupations fall exponentially with the energy, every moment of the positive orbital energies is bounded too. Finally, trial states with half and with three halves of the density bound the lowest orbital energy.

\emph{The vector $u$.} In \eqref{eq:unit-vector} the first term is given by $n$, and the mean energy $\bar e$ is now under control. Only $a=\abs{\nabla u}$ remains, and two facts bound it. The first is that no function has an energy below the lowest orbital energy; we apply this to the function $a$ and insert \eqref{eq:unit-vector} for $v$. The second is that $u$ has length one. Differentiating $\abs u^2=1$ twice shows that the second derivatives of $u$ have a part along $u$ whose square is at least $a^4/3$, while the part across $u$ controls $\abs{\nabla a}^2$. Integrating by parts over the cell shows that the squares of all the second derivatives of $u$ together have the same integral as $\abs{\Delta u}^2$, and by the equation for $u$, $\Delta u$ is $-a^2u$ up to lower terms. Together, the two facts read
\begin{align*}
\int a^4&\le\int\abs{\nabla a}^2+C\Bigl(\int a^4\Bigr)^{1/2},\\
\int\abs{\nabla a}^2+\tfrac13\int a^4&\le\int\abs{\Delta u}^2\le\int a^4+C+C\Bigl(\int a^4\Bigr)^{1/2}.
\end{align*}
Adding them cancels the integral of $\abs{\nabla a}^2$ and one integral of $a^4$ from both sides. What is left is one third of the integral of $a^4$, which is at most a constant plus a multiple of its own square root. The integral of $\abs{\nabla u}^4$ over the cell is therefore bounded.

\emph{The potential.} Each term of \eqref{eq:unit-vector} is now bounded in $L^2$, and so is $v$. The same two inequalities bound $\nabla a$ in $L^2$, so $a$ is bounded in $L^6$ by Sobolev's inequality, and $v-\Delta n/(4n)$ is bounded in $L^3$.

\subsection{Cooling at fixed density gives the ground state}\label{sec:cooling}

In the ground state most orbitals are empty, and the fixed-point argument does not apply as it stands. We therefore reach the ground state through a limit. Let $v_\beta$ be the potential of Section~\ref{sec:fixed-point} that represents $n$ at inverse temperature $\beta$, and let $\beta\to\infty$ while $n$ stays fixed (Figure~\ref{fig:cooling}). \citet{Hu2026} takes the same limit for a finite number of electrons on a torus.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4-cooling}
\caption{\emph{Cooling noninteracting electrons while their density is held fixed.} A computed example in one dimension, with three electrons per cell, on $96$ grid points and with $40$ values of $k$. (a) The density. (b) The potential that represents it at four temperatures, with the chemical potential held at $0$. The curves for the two lowest temperatures are nearly the same. (c) The occupation of each orbital as a function of its energy. On cooling it approaches $2$ below the Fermi level and $0$ above it. Three electrons per cell fill one and a half bands, so there is no band gap at the Fermi level. Lengths are in units of the cell length $a$, and energies in units of $\hbar^2/ma^2$. A temperature is given as an energy, Boltzmann's constant times $T$.}
\label{fig:cooling}
\end{figure}

The three steps of the bound hold uniformly for $\beta\ge1$: the trial states do not depend on the temperature, and the bound on the positive orbital energies only improves as the temperature falls. Consequently, the potentials $v_\beta$ stay bounded in $L^2$, and $v_\beta-\Delta n/(4n)$ stays bounded in $L^3$. We can then choose temperatures along which the potentials converge weakly to a potential $v$ and the one-electron density matrices converge too. All of these matrices have the density $n$, and so does their limit.

It remains to see that the limit is a ground state. At inverse temperature $\beta$ an orbital of energy $\varepsilon$ has the occupation $2/(1+\exp\beta\varepsilon)$, which tends to $2$ below the Fermi level $\varepsilon=0$, the chemical potential that we fixed, and to $0$ above it. Because the Bloch Hamiltonians converge with their potentials, in the limit every orbital of $v$ below the Fermi level is full and every orbital above it is empty. No band gap is needed: at the Fermi level the occupations may take any value from $0$ to $2$.

Only the noninteracting electrons are cooled. The crystal's own density is never followed to zero temperature.

\subsection{Two potentials with the same density differ by a constant}\label{sec:unique}

Raising the potential lowers the density, on average. To make this precise at positive temperature, let $v$ and $w$ be Kato potentials, with their chemical potentials absorbed into them. Let $\varphi$ and $\varepsilon$ run over the orbitals and energies for $v$, and $\psi$ and $\varepsilon'$ over those for $w$, at the same $k$. Adding up the products $(\varepsilon-\varepsilon')(f(\varepsilon')-f(\varepsilon))$, each weighted by the squared overlap of $\varphi$ and $\psi$, and using the two orbital equations, we get the identity
\begin{equation}\label{eq:overlap}
\frac{1}{\abs{\BZ}}\int_{\BZ}\sum_{\varphi,\psi}\abs{\ip\varphi\psi}^2\,(\varepsilon-\varepsilon')\bigl(f(\varepsilon')-f(\varepsilon)\bigr)\,dk=\int_Q(v-w)(n_w-n_v)\,dx .
\end{equation}
No term on the left is negative, because the Fermi--Dirac function $f$ decreases. When the two densities are equal, the right side is zero, and so is every term on the left. Since $f$ is strictly decreasing, $\varphi$ and $\psi$ overlap only when $\varepsilon=\varepsilon'$. The two Bloch Hamiltonians then have the same orbitals with the same energies, and $v=w$. The only freedom is the constant absorbed at the start.

\citet{Mermin1965} was the first to prove that the density fixes the potential at positive temperature; in this case, the argument uses no entropy. \citet{Eschrig2010}, \citet{Garrigue2019}, and, on lattices, \citet*{ChayesChayesRuskai1985} have results of the same kind.

In the ground state, however, the two potentials share only their occupied states. If $v$ and $w$ represent the same density, each set of occupied states also minimizes the energy in the other potential, because swapping the two potentials changes the two energies by the integral of $(w-v)n$, with opposite signs. One set of occupied states therefore serves both potentials, and its one-electron density matrix $\gamma(x,y)$ commutes with both Hamiltonians. It then commutes with their difference $w-v$, which means that $\bigl((w(x)-v(x))-(w(y)-v(y))\bigr)\,\gamma(x,y)=0$. One of the two potentials may be taken to be the potential in $L^2$ of Section~\ref{sec:cooling}, whose orbitals are continuous, so $\gamma$ is continuous. Since $\gamma(x,x)=n(x)$ is positive on the diagonal, $\gamma(x,y)$ is not zero for nearby points, and $w-v$ is constant near every point. The cell is connected, so it is one constant. At a zero of the density, this argument fails.

For finitely many electrons without interaction, in form-bounded potentials, the potential is unique exactly when the density is positive outside a set of capacity zero, and every ground-state density is \citep{CarvalhoCorso2026c}. For interacting electrons, see also \citet{Garrigue2018} and \citet{Lammert2018}.

The theorem closes the inverse problem. What is left concerns the interacting crystal alone: its density must be shown to have two derivatives (Section~\ref{sec:two-derivatives}) and no zeros (Sections~\ref{sec:floor} and~\ref{sec:groundfloor}).

%% file: main-2.tex
\section{The density of a crystal has two derivatives}\label{sec:two-derivatives}

The density of the interacting crystal has two derivatives, in the ground state and at every positive temperature, and the bounds on them do not depend on the size of the piece.

\begin{mainresult}\label{thm:derivatives}
Every density limit $n$ of a crystal, at positive temperature or in the ground state, is continuous, has $\Delta n$ in $L^2$, and satisfies \emph{the integrated cusp condition}:
\begin{equation}\label{eq:cusp}
\Delta n+4Vn\in L^3 .
\end{equation}
\end{mainresult}

Near a nucleus the density bends as the charge of the nucleus dictates, and the two terms of \eqref{eq:cusp} nearly cancel. The condition is an integrated form of Kato's cusp condition, which fixes the slope of the density at a nucleus, averaged over directions \citep{Kato1957,Steiner1963}. With that slope, the average of $\Delta n$ equals $-4Vn$ to leading order there. For atoms and molecules more is known: near each nucleus $\Delta n+4Vn$ is bounded \citep*{HoffmannOstenhofSorensen2001,FournaisEtAl2007}. A crystal, however, needs a bound that does not depend on the number of electrons, and \eqref{eq:cusp} is such a bound.

Although an atom is not a crystal, helium gives a concrete picture of \eqref{eq:cusp} (Figure~\ref{fig:helium}). Its density has a cusp at the nucleus, where $\Delta n/(4n)$ falls to $-\infty$ and $V$ rises to $+\infty$, each like $2/r$, yet their sum stays finite. The Kohn--Sham potential of helium, which the one-electron formula gives, has the same property: $v+V$ stays finite at the nucleus.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5-helium}
\caption{\emph{Helium near its nucleus.} Computed from a Hylleraas wavefunction with 125 terms and energy $-2.903724$ hartree; atomic units. (a) The density, and the slope that Kato's condition assigns to it at the nucleus. (b) $\Delta n/(4n)$ and the attraction $V$ of the nucleus diverge, and their sum does not. (c) The Kohn--Sham potential $v$, from the one-electron formula, with its zero at infinity. It diverges like $-V$, and $v+V$ stays finite.}
\label{fig:helium}
\end{figure}

The proof works on a finite piece, and every bound in it is independent of the size $l$. Gibbs states and ground states are treated together; for ground states the entropy terms drop out. The density of each spin is treated together with the total density, because the electron that we follow may have either spin or a given one. Appendix~\ref{app:pieces} gives the proof in full, and Appendix~\ref{app:ground} gives the changes for ground states.

\subsection{Electrons do not crowd}\label{sec:crowding}

The number $N_B$ of electrons in a ball $B$ of fixed radius satisfies the following bound, uniformly in the position of the ball:
\begin{equation}\label{eq:crowding}
\bigstate{e^{\,cN_B^{5/4}}}\le C .
\end{equation}
Suppose a ball of radius $r$ holds $K$ electrons with an appreciable probability. We compare the state with one in which these electrons are spread over a somewhat larger ball. The spreading saves a repulsion of order $K^2/r$, at the cost of a kinetic energy of at most a constant times $K^2/r^2$. For large enough $r$ the saving wins, which contradicts the minimum of the energy (at positive temperature, of the free energy) unless the probability was small. The electrons just outside the ball could spoil the comparison, so we treat them by the same argument on a larger ball with $2K$ electrons, and so on. What matters about the exponent $5/4$ is that it is larger than $1$, which we need in Section~\ref{sec:left-behind}. In the rest of this section it is enough that every power of $N_B$ has a bounded average.

\subsection{With one electron held at \texorpdfstring{$x$}{x}, the state has two derivatives in \texorpdfstring{$x$}{x}}\label{sec:held-state}

Consider the wavefunction of the whole piece as a function of the position $x$ of one electron, whose value $F(x)$ is a state of all the others. More exactly, $F(x)$ is a list of such states, with one entry for each electron that can be held, each copy of $x$ in the $l^3$ cells, each spin, and each state of the mixture. The entries are weighted so that the density is the squared norm, $\rho(x)=\norm{F(x)}^2$. The estimate that everything else rests on is
\begin{equation}\label{eq:two-derivatives}
\int_Q\norm{D^2F(x)}^2\,dx\le C .
\end{equation}
Large second derivatives correspond to a large momentum of the held electron. To bound them, we compare the state with one in which the electron is taken out of a plane wave of large momentum and put into a smooth orbital a short distance $h$ away. The move recovers the kinetic energy of the electron at the price of two competing costs: the change in its Coulomb energy, which shrinks with $h$, and the kinetic energy of confining it to a region of size $h$, which grows as $h$ shrinks. The best $h$ depends on the number $K$ of electrons nearby: the more electrons there are, the shorter the move. The change in the Coulomb energy contains the energy of the electric field nearby, which we can bound on average, but not together with powers of $K$. We therefore let $h$ fall as the power of $K$ for which the field energy enters without a factor of $K$, while the bound \eqref{eq:crowding} controls the powers of $K$ in all the other terms. What is left on the right side is a first derivative of $F$, which an integration by parts bounds by the square root of the left side. So the left side is bounded.

It follows at once that $\rho$ is bounded, that $\nabla\rho$ is in $L^6$, and that $\Delta\rho$ is in $L^2$, uniformly in~$l$.

\subsection{The forces balance}

The energy of a stationary state does not change, to first order, when space is deformed, that is, when every electron is moved along a smooth periodic vector field. Since the field is arbitrary, we get an exact equation, \emph{the force balance}:
\begin{equation}\label{eq:force-balance}
\tfrac14\nabla\Delta\rho=\dv S-\rho\,\nabla V+P .
\end{equation}
Here $S$ is the kinetic stress, the matrix of products of first derivatives of $F$, and $P$ is the gradient of the repulsion of the other electrons, averaged over their positions. Equations of this kind are known as the differential virial theorem or the local force balance \citep{HolasMarch1995,TchenkoueEtAl2019}.

The nuclear force $\rho\nabla V$ can grow like $1/r^2$ at a nucleus, and then it just fails to be in $L^{3/2}$. We write it as $\nabla(V\rho)-V\nabla\rho$ and move the first term to the left:
\begin{equation}\label{eq:force-balance-left}
\tfrac14\nabla\bigl(\Delta\rho+4V\rho\bigr)=\dv S+V\nabla\rho+P .
\end{equation}
Each term on the right is bounded in $L^{3/2}$: $\dv S$ because it is a second derivative of $F$, which \eqref{eq:two-derivatives} controls, times a first derivative, and $V\nabla\rho$ because it is a function in $L^2$ times one in $L^6$. For $P$ we split the Coulomb force into a part from nearby electrons, controlled by \eqref{eq:crowding} and \eqref{eq:two-derivatives}, and a part from distant electrons, controlled by the energy of their electric field. By Sobolev's inequality in three dimensions, a function whose gradient is in $L^{3/2}$ is itself in $L^3$, up to its mean. The mean of $\Delta\rho+4V\rho$ is that of $4V\rho$, which is bounded because $\rho$ is bounded and $V$ is integrable. Consequently, $\Delta\rho+4V\rho$ is bounded in $L^3$, uniformly in~$l$.

\subsection{The bounds survive the limit}

The densities $\rho_l$ are bounded with two derivatives in $L^2$, so along a sequence of sizes they converge uniformly to a continuous $n$. In particular, density limits exist. The bounds on $\Delta\rho_l$ in $L^2$ and on $\Delta\rho_l+4V\rho_l$ in $L^3$ pass to the limit, which proves Theorem~\ref{thm:derivatives}.

The first requirement, two derivatives, is thus met in the ground state and at every positive temperature. Nothing in this section, however, stops the density from vanishing, and the next two sections take up that question.

\section{At positive temperature, thermal motion prevents zeros}\label{sec:floor}

In thermal equilibrium an electron is near every point some of the time, so the density vanishes nowhere.

\begin{mainresult}\label{thm:floor}
For every crystal and every $\beta>0$ there is $m>0$ such that every density limit satisfies $n\ge m$ at every point.
\end{mainresult}

The physical reason is simple. In thermal equilibrium, any configuration that can be reached at a finite cost in energy occurs some of the time: if moving an electron to a point $x$ raises the energy by $E$, the Boltzmann factor suppresses the resulting state by only $\exp(-\beta E)$. This sets a floor on how small the density near $x$ can be. The proof makes this argument quantitative, and Appendix~\ref{app:floor} gives it in full.

We take an electron out of an occupied orbital and put it into a small ball of radius $r$ around $x$. Some smooth orbital in the cell has an occupation of at least a fixed number, because the kinetic energy per electron is bounded and so most electrons have moderate momenta. We compare two ways of putting the electron back: concentrated in the small ball, or spread over a region of fixed size. The concentrated orbital is normalized like a smeared delta function, with its integral equal to one rather than the integral of its square, so its overlap with the spread-out orbital does not shrink with the ball. If there were no electrons near $x$, the two resulting states would have an overlap of at least a fixed $p_0>0$. The electrons already near $x$ reduce this overlap by at most a constant times the square root of their density. (Configurations with many electrons near $x$ are given less weight, so that rare crowds do not spoil the comparison.)

We then sort the moves by the energy that they add. The weight of a move from one state to another is the probability of the first state times the squared amplitude of the move. For the moves that raise the energy by at most $R$ we use thermal equilibrium: the reverse move takes an electron from the small ball, so its weight is at most the average density there, and the two weights differ by at most a factor $\exp(\beta R)$. By the Cauchy--Schwarz inequality, these moves contribute to the overlap at most a constant times the square root of their weight. The moves that raise the energy by more than $R$, on the other hand, contribute at most a constant divided by $R^{1/4}$. Because a spread-out electron adds little energy, its overlap with states of high energy is small on average, and a bound on two derivatives makes it small at every point, however small the ball is. Together these estimates give \emph{the insertion bound} for all large pieces, with constants $A$ and $C$ that do not depend on $l$, $r$, or $x$:
\begin{equation}\label{eq:insertion}
p_0\le A\,e^{\beta R/2}\Bigl(\int\eta_r(x-y)\,\rho(y)\,dy\Bigr)^{1/2}+C\,R^{-1/4} .
\end{equation}
The integral is the average of the density over the small ball. We choose $R$ so large that the last term is at most $p_0/2$, and what is left of \eqref{eq:insertion} is a lower bound on this average. Letting the pieces grow, and then the ball shrink, we obtain
\begin{equation}\label{eq:floor}
n(x)\ \ge\ m=\Bigl(\frac{p_0}{2A\,e^{\beta R/2}}\Bigr)^2 .
\end{equation}

The same argument with electrons of one spin bounds the density of that spin from below, if that spin keeps a share of the electrons as the pieces grow.

At positive temperature, then, both requirements are met, and Theorem~\ref{thm:positive} follows (Section~\ref{sec:potential}). In the ground state, however, the argument fails, because the floor $m$ falls to zero with the temperature. The ground state needs another reason for the density to be positive.

\section{In the ground state, the other nuclei prevent zeros}\label{sec:groundfloor}

In the ground state there is no thermal motion, and what keeps the density positive is the nuclei elsewhere in the crystal.

\begin{mainresult}\label{thm:groundfloor}
For every point $x$ of the cell there are $b>0$ and $L_0$ such that $\rho_l(x)\ge b$ for every ground state, pure or mixed, of every piece of size $l\ge L_0$.
\end{mainresult}

For one electron, the density of the ground state has no zeros because the lowest orbital has none. For many electrons, whose wavefunction must change sign, that argument breaks down. We instead argue by contradiction, in three pictures (Figure~\ref{fig:contradiction}). If the density vanishes at a point $c$, the zero leaves behind a state $z$ of all the other electrons, and this state has no electrons at any other nucleus. Yet a state of such low energy must have electrons at the nuclei.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig6-contradiction}
\caption{\emph{The contradiction in three pictures.} Top row, a plane of the crystal, with the nuclei (black), the density of the other electrons (blue), and the point $c$ (open circle). Bottom row, the main idea of each step. All panels are schematic. (a) One electron (blue dot) is brought up to a zero at $c$. The state $F$ of the others vanishes like a power $m$ of the distance. (b) The state $z$ that is left has no electrons at any other nucleus $R$. If it had any there, then the cusp would give a term $t\abs t^5$, which changes sign at $R$. The rest of the solution, a multiple of $t^6$, does not, so the two could not cancel. (c) Avoiding the nuclei costs energy. On average, small rotations of the electrons, inside balls that lie between the dashed circles and contain many nuclei, weaken the attraction only close to a nucleus (shaded), where $z$ has no electrons. Everywhere else they strengthen it by the same amount, as equation~\eqref{eq:rotation} shows.}
\label{fig:contradiction}
\end{figure}

\subsection{Suppose the density vanishes at a point \texorpdfstring{$c$}{c}}

If the theorem fails at $c$, there are larger and larger pieces whose density at $c$ tends to zero. By Section~\ref{sec:two-derivatives} the densities converge, along a sequence of sizes, to a continuous $n$ with $n(c)=0$. The point $c$ may or may not be a nucleus.

The density alone is not enough to reach a contradiction, so we keep the whole wavefunction. As in Section~\ref{sec:held-state}, $F(c+x)$ is the state of the other electrons when one electron is held at $c+x$. Because the density at $c$ tends to zero, $F(c+x)$ becomes small as $x\to0$. What does $F$ look like as it vanishes?

\subsection{A zero leaves something behind}\label{sec:left-behind}

The other electrons can come near the held one, where the repulsion is not smooth, so we use a cutoff that keeps them at a small fixed distance from $c$. We then sort $F$ by its degree in the angles of $x$. The part of degree $k$ is, to leading order, $\abs x^k$ times a sum of spherical harmonics, whose coefficients are states of all the other electrons. The lowest degree whose coefficients do not all tend to zero as the pieces grow gives the leading term at the zero:
\begin{equation}\label{eq:leading-term}
F(c+x)\approx\abs x^m\sum_aY_{m,a}(x/\abs x)\,z_a,\qquad m\ge1 .
\end{equation}
Here $m$ is that degree, and the $Y$ are its spherical harmonics. The parts of lower degree, which \eqref{eq:leading-term} leaves out, tend to zero as the pieces grow. The degree $m$ is at least one, because $F$ itself tends to zero at $c$. That there is such a degree has to be proved: we claim that some coefficient $z$ stays bounded away from zero along a sequence of sizes. The claim has two parts.

The first part is that the coefficients exist. Divided by $\abs x^k$, the part of degree $k$ has a limit as $x\to0$, and the limit is bounded independently of the size of the piece. The proof is an induction on the number of derivatives. A part with more angular nodes is kept away from $c$ by the centrifugal barrier, and it therefore has more derivatives.

The second part is that $F$ does not vanish too fast. If $F$ vanished faster than every power of $\abs x$, every coefficient would be zero. To exclude this, we measure the rate at which $F$ vanishes by its \emph{frequency}:
\begin{equation}\label{eq:frequency}
\mathcal N(r)=\frac r2\,\frac{d}{dr}\log\frac{M(r)}{r^3},\qquad M(r)=\int e^{-\abs x^2/2r^2}\,\norm{F(c+x)}^2\,dx .
\end{equation}
For a homogeneous polynomial $F$ of degree $d$, the frequency is $d$ at every $r$. The function was introduced by \citet{Almgren1979} and is a tool of the theory of unique continuation \citep{GarofaloLin1986,Poon1996}. The equation for $F$ and the bounds of Section~\ref{sec:two-derivatives} keep the frequency at $c$ below one fixed number, for every small $r$ and every large piece, provided that $n$ does not vanish in a whole ball around $c$. It does not, because by the same bound at other points a ball in which $n$ vanishes cannot lie next to one in which it does not. That leaves finitely many degrees to test, and at some small fixed radius one of them holds a definite share of $F$. To follow that part to the center, we divide it by $\abs x^k$, where $k$ is its degree, and pair it at smaller radii with itself at the fixed radius. The pairing hardly changes as the radius shrinks, so the coefficient of that degree does not tend to zero.

\subsection{The state left behind has no electrons at any other nucleus}\label{sec:avoid}

Let $\rho_z$ be the density of the electrons in the state $z$, and let $R\ne c$ be a nucleus. The state $z$ is regular enough near $R$ for $\rho_z(R)$ to have a definite value, and we claim that this value tends to zero as the pieces grow.

To see an electron at $R$ we hold a second electron, at $R+y$. Here too a cutoff keeps the remaining electrons away, at a small distance from $R$. With this cutoff the coefficient $z$ becomes a function $z(y)$, and $\rho_z(R)$ becomes $\norm{z(0)}^2$. Suppose it does not tend to zero. The attraction of the nucleus at $R$ gives $z(y)$ a cusp, as it does for any wavefunction: near $R$, $z(y)$ is $(1-Z_R\abs y)\,z(0)$ plus a term that vanishes at $R$ and has no cusp there. The two held electrons also repel each other. Expanded in $x$, their repulsion has a term of first order, which connects the coefficient of degree $m$ to the equation for the part of $F$ of degree $m-1$ and carries the cusp along.

We divide the part of degree $m-1$ by $\abs x^{m-1}$, take its scalar product with a fixed state of the remaining electrons, and let the pieces grow. The limit is an ordinary function of $x$ and $y$, and by the choice of $m$ it vanishes where $x=0$. The cusp does not allow this, as a count of powers shows. The cusp itself gives one factor $\abs y$. The force between the two held electrons gives a second, because it is not the same at $R+y$ as at $R$: it changes in proportion to $y$, whatever the direction of $y$. The repulsion is of first order in $x$ and the part of degree $m$ is of order $\abs x^m$, so dividing their product by $\abs x^{m-1}$ leaves a factor $\abs x^2$. The cusp therefore enters the equation through a term of degree four in $x$ and $y$ together. Although this term vanishes where $x=0$, its contribution to the solution does not. The equation contains the second derivatives in $x$ and in $y$, so solving it raises the degree to six and turns powers of $\abs x$ into powers of $\abs y$.

The cusp $\abs y$ is even in $y$ and the change of the force is odd, so this term is odd in $y$, and its contribution to the solution is odd too. Let $t$ be the position along a line through $R$, with $R$ at $t=0$. Where $x=0$, the contribution of the cusp along this line is a multiple of $t\abs t^5$, and for some lines the multiple is not zero. At order six, the rest of the solution is a polynomial, so along such a line it is a multiple of $t^6$, which is even. The two must cancel, because the whole solution vanishes where $x=0$. They cannot, because the first changes sign at $R$ and the second does not (Figure~\ref{fig:contradiction}b). With the cutoff in place, then, the density at $R$ tends to zero.

Removing the cutoff changes the density by at most a constant times a power of the cutoff distance, whatever the size of the piece, and this distance can be as small as we like. So $\rho_z(R)$ itself tends to zero.

\subsection{But the state left behind must have electrons at the nuclei}\label{sec:contact}

With one electron held at $c$, the state $z$ already has almost the lowest possible energy. The equation for $F$ at $x=0$ shows that its energy, with the repulsion of the held electron counted, exceeds the ground-state energy of the piece by at most a fixed amount, however large the piece is, while no state with the same hole around $c$ lies below the ground-state energy by more than a fixed amount. Consequently, no rearrangement that preserves the hole can lower the energy by much. Yet if $\rho_z$ were small at the nuclei, the following rearrangement would lower it by as much as we like.

Let $z$ be normalized, and consider a large distance $D$ and the electrons at distances of order $D$ from $c$. We first use a smooth cutoff to leave out the configurations in which the electric field in this region is very strong. Their probability is at most one half, and the cutoff costs only a bounded kinetic energy, because no single electron changes the energy of the field by much. What remains, normalized again, therefore has at most twice the density of $z$, and its energy too exceeds that of the ground state by at most a fixed amount. We then rotate the electrons inside balls that are small compared with $D$, each by a small angle that falls to zero at the edge of its ball, and we average over the centers and the axes of the balls. Such a map preserves volumes, so it only rearranges the density, and it leaves the hole around $c$ unchanged. On average, each electron is moved in a uniformly random direction, by a small distance $s$ that is random too. Let $U$ be the attraction of the nuclei less the repulsion of the electron held at $c$, so that a larger $U$ means a lower energy. For every $s$, the average of $U$ over the directions $\omega$ satisfies
\begin{equation}\label{eq:rotation}
\state{U(x+s\omega)}_\omega-U(x)=\frac{2\pi s^2}{3}\,\lambda-\sum_RZ_R\Bigl(\frac1{\abs{x-R}}-\frac1s\Bigr)_+ .
\end{equation}
Here $\lambda$ is the mean density of the nuclear charge (less one electron's share of the background, which is negligible in a large piece). The first term is a gain in attraction, the same at every point. It comes from the background: between the nuclei the attraction curves upward. The second is a loss, which only the electrons within $s$ of a nucleus suffer. The formula is Newton's theorem (Figure~\ref{fig:contradiction}c).

Multiplying by the density of the electrons and integrating gives a gain of $2\pi s^2\lambda/3$ for each electron in the region, and the number of these electrons is proportional to $D^3$, because the electrons neutralize the nuclei on large scales. The density is at most twice that of $z$, so the loss is at most $2\pi s^2/3$ times the sum of $2Z_R\,\rho_z(R)$ over the nuclei, plus an error that is a small fraction of the gain if $s$ is small. The factor $2\pi s^2/3$ is the same in both. It must be, because a rearrangement does not change a uniform density, so for a uniform density the gain and the loss cancel.

Two smaller errors remain, and they compete. The rotations change the kinetic energy and the repulsion, but less so in larger balls, which are strained less when their electrons move by a fixed distance. The region needs a smooth edge at distance $D$, however, and the edge is felt more in larger balls. With balls of radius $D^{4/5}$ both errors are of order $D^{14/5}$, which is less than $D^3$. Since the total cannot be a large gain, the loss must balance the gain, and for every large $D$, and for every piece that is large enough, we get
\begin{equation}\label{eq:contact-sum}
\sum_{R\in\bar B(c,3D)}Z_R\,\rho_z(R)\;\ge\;c_*D^3 .
\end{equation}
The constant $c_*>0$ does not depend on $D$ or on the size of the piece.

\subsection{The two statements contradict each other}

Fix one large $D$. The sum in \eqref{eq:contact-sum} has finitely many terms, and as the pieces grow, each of them tends to zero by Section~\ref{sec:avoid}. (The term at $c$ itself, if $c$ is a nucleus, is zero because of the cutoff.) Yet together they stay above $c_*D^3$ by Section~\ref{sec:contact}. So the density does not vanish at $c$, which proves Theorem~\ref{thm:groundfloor}. Table~\ref{tab:steps} lists the steps and where each is proved in full.

Although the number $b$ in Theorem~\ref{thm:groundfloor} may depend on the point $x$, a density limit is continuous, and by the theorem it is positive at every point of the cell, so it has a positive minimum. The second requirement is therefore met in the ground state, as it is at every positive temperature.

\begin{table}[t]
\caption{\emph{The four steps of Section~\ref{sec:groundfloor}, what each uses, and where its full proof is.}}
\label{tab:steps}
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.38\textwidth}>{\raggedright\arraybackslash}p{.37\textwidth}l@{}}
\toprule
Step & Main idea & Full proof\\
\midrule
The coefficient $z$ exists and is regular (\ref{sec:left-behind}) & the more angular nodes, the more derivatives & Appendix~\ref{app:regularity}\\
Some $z$ survives (\ref{sec:left-behind}) & the density cannot vanish faster than a fixed power & Appendix~\ref{app:zero}\\
$z$ has no electrons at the other nuclei (\ref{sec:avoid}) & an odd term cannot equal an even polynomial & Appendix~\ref{app:avoid}\\
$z$ has electrons at some nuclei (\ref{sec:contact}) & electrostatics under small rotations & Appendix~\ref{app:contact}\\
\bottomrule
\end{tabular}
\end{table}

\section{Both requirements are met, so the potential exists}\label{sec:potential}

The density of a crystal meets the two requirements of Theorem~\ref{thm:inverse}, and the theorem gives its Kohn--Sham potential. Let $n$ be a density limit of a crystal. By Theorem~\ref{thm:derivatives} it is continuous with $\Delta n$ in $L^2$, and by Theorem~\ref{thm:floor} at positive temperature, or Theorem~\ref{thm:groundfloor} in the ground state, it has a positive minimum. These are the hypotheses of Theorem~\ref{thm:inverse}. Therefore a potential $v$ represents $n$, at the temperature of the crystal or in the ground state, and it is the only Kato potential that does, up to a constant. What remains is to compare $v$ with the attraction of the nuclei. We write
\begin{equation}\label{eq:cubic}
v+V=\Bigl(v-\frac{\Delta n}{4n}\Bigr)+\frac{\Delta n+4Vn}{4n}\in L^3 .
\end{equation}
The two terms are in $L^3$ for independent reasons: the first by Theorem~\ref{thm:inverse}, which concerns only the noninteracting electrons, and the second by the integrated cusp condition \eqref{eq:cusp}, which concerns only the interacting crystal, together with the positive minimum of $n$. Because $V$ is in weak $L^3$, $v$ is too.

No potential in $L^3$ represents $n$. If one did, it would differ from $v$ only by a constant, because every potential in $L^3$ is in the Kato class, and by \eqref{eq:cubic} $V$ itself would then be in $L^3$. That is false at a nucleus, because $V$ grows like $1/r$ there. This completes the proof of Theorems~\ref{thm:positive} and~\ref{thm:ground}. The corollary follows in the same way from the bounds on the density of one spin. Equation \eqref{eq:cubic} has two consequences, one for exchange and correlation and one for the charges of the nuclei.

\subsection{The exact exchange--correlation potential exists,\texorpdfstring{\\}{ }and its cube is integrable}\label{sec:xc}

The Kohn--Sham potential is usually split into the attraction of the nuclei, the repulsion of the average density, and the rest. The repulsion of the average density is the Hartree potential $G_1*n$, where $G_1$ is the periodic Coulomb potential of \eqref{eq:hamiltonian}. The rest is, by definition, the exact exchange--correlation potential of the crystal, $v_{\rm xc}$. That is, $v=-V+G_1*n+v_{\rm xc}$, and by \eqref{eq:cubic}
\begin{equation}\label{eq:xc}
v_{\rm xc}=v+V-G_1*n\ \in L^3 .
\end{equation}
The Hartree potential is bounded and continuous, because $G_1$ is integrable and $n$ is continuous. The exchange--correlation potential therefore exists, its cube is integrable, and among such functions it is unique up to a constant. In particular, it has no $1/r$ term at a nucleus. Many approximations that use the gradient of the density do have such a term \citep*{UmrigarGonze1994,FilippiGonzeUmrigar1996,Qian2007}, which leaves them infinitely far from the exact potential in the norm of $L^3$.

\subsection{The largest values of the potential come from the nuclei alone}

For large $t$, the region where $\abs v$ exceeds $t$ has the volume it would have if only the nuclei were there:
\begin{equation}\label{eq:tail}
\lim_{t\to\infty}t^3\,\bigabs{\{x\in Q:\abs{v(x)}>t\}}=\frac{4\pi}{3}\sum_aZ_a^3 .
\end{equation}
Around one nucleus of charge $Z$, the region where $Z/r$ exceeds $t$ is a ball of radius $Z/t$, whose volume is $(4\pi/3)Z^3/t^3$. Neither the bounded part of $V$ nor the remainder $v+V$ changes the limit: the bounded part is negligible for large $t$, and for any function in $L^3$ the volume of the region where its size exceeds $t$, times $t^3$, tends to zero. The electrons can screen a nucleus at a distance, but they leave no trace in this limit.

\section{The proof is checked in Lean}\label{sec:lean}

Theorems~\ref{thm:positive} and~\ref{thm:ground} are proved in the proof assistant Lean \citep{DeMouraUllrich2021} from the lattice, the nuclei, and (for Theorem~\ref{thm:positive}) $\beta>0$. The proof uses only the three standard axioms of Lean's mathematical library, Mathlib \citep{Mathlib2020}: propositional extensionality, choice, and the soundness of quotients. It is in the repository \href{https://github.com/exact-orbitals/ks-crystals}{exact-orbitals/ks-crystals} and is archived at Zenodo \citep{KSCrystals2026}.

A reader who trusts Lean and these three axioms needs to check only that the definitions and statements in Lean say what this paper says. The definitions are those of Section~\ref{sec:crystal}: the Hamiltonian of a piece, its Gibbs states and ground states, a density limit, the Bloch orbitals and their occupations, and the classes of potentials. One file, \lean{Challenge.lean}, holds these definitions and the main theorems, without the proofs. The proof itself is checked by the computer.

Every result stated in this paper has a counterpart: Theorems~\ref{thm:positive} to~\ref{thm:groundfloor}, the corollary, the two consequences in Section~\ref{sec:potential}, and the inclusions between the classes of potentials in Section~\ref{sec:represent}. The one-electron examples of Section~\ref{sec:one-electron} are illustrations, worked out on the page. Figures~\ref{fig:cooling} and~\ref{fig:helium} are numerical illustrations, and the scripts that compute them are in the same repository. Table~\ref{tab:lean} maps the statements in this paper to their Lean counterparts.

Density-functional theory has also been formalized in Lean for electrons on a lattice of separate points \citep*{MarquesDAmicoPittalis2026} and for finitely many electrons in continuous space \citep{Hu2026}. The proof here is for an infinite crystal.

\begin{table}[t]
\caption{\emph{Each result and its name in Lean.}}
\label{tab:lean}
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Name in Lean (namespace \texttt{ThermalCrystals})\\
\midrule
Theorem~\ref{thm:positive} & \lean{Interacting.positive_temperature_representation}\\
Corollary to Theorem~\ref{thm:positive} & \lean{Interacting.spin_density_representation},\\[-3pt]
 & \lean{Interacting.IsGibbsLimit.exists_spin_limits}\\
Theorem~\ref{thm:ground} & \lean{Ground.ground_state_representation}\\
Theorem~\ref{thm:inverse} & \lean{one_body_inverse}\\
Theorem~\ref{thm:inverse}, converse & \lean{one_body_density_regularity}\\
Theorem~\ref{thm:derivatives} & \lean{density_limit_regularity}\\
Theorem~\ref{thm:floor} & \lean{Interacting.uniform_density_floor}\\
Theorem~\ref{thm:groundfloor} & \lean{Ground.ground_density_floor}\\
Equation~\eqref{eq:xc}, exchange and correlation & \lean{crystal_potential} (first part),\\[-3pt]
 & \lean{Interacting.hartree_continuous}\\
Equation~\eqref{eq:tail}, charges of the nuclei & \lean{crystal_potential} (second part)\\
Classes of potentials (Section~\ref{sec:represent}) & \lean{potential_classes}\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Use of AI}\label{sec:ai}
The written proof and its Lean formalization were generated entirely by AI models, using a multi-agent discovery system developed by the author. The main models, in approximate order of contribution, were Astra 6.3/6.2 and Sol 6.2/6.1 (OpenAI), and Claude Opus 5.6/5.5 and Fable 5.2 (Anthropic). Gemini 4 Neon (Google) contributed the central idea of the proof for the ground state. Gemini 4 Carbon (Google), Claude Sonnet 5.6/5.5 (Anthropic), and Kimi K3.1 Pro (Moonshot AI) contributed smaller parts of the Lean formalization. The author set the goal and the standard of proof, directed the work, and decided which results the paper claims. The prose was drafted almost entirely by AI, under the author's close editing and supervision; AI models also produced the figures and searched the literature to assess novelty and attribution.

While Lean has checked the formal proof, it cannot tell whether the formal statements say what this paper says, nor does it check the text, the figures, or the references. AI models compared the statements with the paper, and the author has checked them independently. The author takes full responsibility for the statements in the paper and the quality of the formalization, including any errors or omissions.

\section{Conclusions}\label{sec:conclusions}

Kohn--Sham theory is often said to be exact in principle. For the density of an ideal crystal, this is a theorem. The Kohn--Sham equations can be used for any such crystal, however strongly its electrons are correlated, without asking whether the potential that they presuppose exists. If an otherwise exact calculation gives the wrong density, its approximate exchange--correlation potential is at fault, because the exact one exists.

The theorems also place a hard constraint on what the electrons can do. However strongly they are correlated, they cannot change the attraction $-Z/r$ of a nucleus in the Kohn--Sham potential, nor can they create another like it elsewhere in the cell. Approximate functionals should respect this, but many that use the gradient of the density do not: they add a $1/r$ term at the nuclei, which leaves their potentials infinitely far from the exact one in the norm of $L^3$ (Section~\ref{sec:xc}).

The theorem about noninteracting electrons (Theorem~\ref{thm:inverse}) applies beyond the crystal, because it involves neither the nuclei nor the interaction. In any periodic model of a solid, for example one with a screened repulsion or with smooth potentials in place of the nuclei, a Kohn--Sham potential exists if the density has two derivatives and no zeros. The proof uses the fact that the occupied orbitals together form a vector of length one at every point. The resulting bound on the potential holds uniformly down to zero temperature, which is why we can reach the ground state by cooling the noninteracting electrons at fixed density, with or without a band gap. The bound also names two dangers for a numerical inversion: low densities, and errors in the second derivatives.

A crystal, with its infinitely many electrons, seems harder than a molecule, but in one respect it is easier. The density of a molecule decays far from the nuclei, and the way it decays can by itself rule out a potential in $L^{3/2}+L^\infty$ \citep{OpenAI2026}. The density of a crystal, by contrast, repeats from cell to cell and does not decay. What remains to be excluded is a zero inside the cell, and in the ground state it is precisely the rest of the crystal that excludes it. With one electron near a zero, there can be no electrons at any other nucleus, because the repulsion would carry the cusp at that nucleus back to the zero, as an odd term that nothing can cancel. But a state without electrons at the nuclei has too much energy. Because the argument needs the rest of the crystal (Section~\ref{sec:contact}), it does not rule out a zero in the density of a molecule.

Theorems~\ref{thm:derivatives} and~\ref{thm:groundfloor} stand apart from Kohn--Sham theory. The density of a crystal has two derivatives, with bounds that do not depend on the size of the piece, and in the ground state it has no zeros, as had been expected for electrons with Coulomb repulsion \citep*{LauritsenLewinOldenburg2026}. Both theorems rest on one idea, which may be of use in other problems: we hold one electron at a point and treat the wavefunction as a function of that point alone, whose values are states of all the other electrons. Because such a function has only three variables, however many electrons there are, the tools for one particle can be applied to it, even the frequency function of unique continuation, and the bounds that we obtain do not grow with the number of electrons.

Two questions about the density of a crystal remain open. Is the density limit unique? In a simpler model, reduced Hartree--Fock theory, it is \citep*{CattoLeBrisLions2001}, and we expect the same here, except where two phases of the electrons coexist or the electrons break a symmetry of the nuclei. And does each spin density have its own potential in the ground state, as it does at positive temperature (the corollary to Theorem~\ref{thm:positive})? Again, we expect that it does.

An exact density does not make the noninteracting electrons a picture of the real ones. Their orbital energies, their band gap, and their spin polarization need not be those of the crystal. An insulator with an odd number of electrons per cell shows how large the difference can be. The potential of Theorem~\ref{thm:ground} is the same for both spins and has the period of the lattice, so each of its bands holds two electrons per cell. The noninteracting electrons therefore have no band gap, although the crystal has one. Their density is nevertheless exactly the density of the crystal.

\subsection*{Appendices: the full proofs}

Each appendix begins with its main statement and an outline of its proof.

\begin{center}\small
\begin{tabular}{@{}cp{.62\textwidth}lr@{}}
\toprule
Appendix & Contents & For Section & Page\\
\midrule
\ref{app:inverse} & The inverse problem without interaction & \ref{sec:inverse} & \pageref{app:inverse}\\
\ref{app:pieces} & Finite pieces: energy, counts, second derivatives, and forces & \ref{sec:two-derivatives} & \pageref{app:pieces}\\
\ref{app:ground} & The same estimates for ground states & \ref{sec:two-derivatives} & \pageref{app:ground}\\
\ref{app:floor} & At positive temperature the density vanishes nowhere & \ref{sec:floor} & \pageref{app:floor}\\
\ref{app:regularity} & The state with one or two electrons held near a point & \ref{sec:left-behind}, \ref{sec:avoid} & \pageref{app:regularity}\\
\ref{app:zero} & A zero leaves something behind & \ref{sec:left-behind} & \pageref{app:zero}\\
\ref{app:avoid} & The state left behind avoids the other nuclei & \ref{sec:avoid} & \pageref{app:avoid}\\
\ref{app:contact} & The state left behind must have electrons at the nuclei & \ref{sec:contact} & \pageref{app:contact}\\
\bottomrule
\end{tabular}
\end{center}

%% file: appendix-a.tex
\section{The inverse problem without interaction}
\label{app:inverse}

This appendix proves Theorem~\ref{thm:inverse}. It uses nothing about crystals, nuclei, or interactions.

\begin{maintheorem}{thm:inverse}
Let $n$ be a continuous periodic function with a positive minimum and $\Delta n$ in $L^2$. For each positive temperature, and for the ground state, there is a potential $v$ in $L^2$ in which noninteracting electrons have the density $n$, and $v-\Delta n/(4n)$ is in $L^3$. In each case $v$ is the only Kato potential that represents $n$, up to a constant. The first statement has a converse at every positive temperature and every chemical potential: the density of noninteracting electrons in any potential in $L^2$ is continuous, has a positive minimum, and has $\Delta n$ in $L^2$.
\end{maintheorem}

\subsection*{Outline of the proof}

Section~\ref{sec:A-forward} goes from the potential to the density. It derives the many-electron identity~\eqref{eq:many-electron} and with it the converse. Section~\ref{sec:A-unique} proves uniqueness at positive temperature. Section~\ref{sec:A-bound} is the heart of the proof: all potentials that represent $n$, at all temperatures below a fixed one, obey the same bound in $L^2$. With this bound the Leray--Schauder theorem gives the potential at positive temperature (Section~\ref{sec:A-fixed-point}). We write the potential as a fixed point and deform the map to zero in two stages: first we move $n$ to the constant density of free electrons, and then we scale the map to zero. In the second stage zero is the only fixed point, by the same monotonicity that proves uniqueness. Because the bound does not deteriorate as the temperature falls, the potentials have a limit, and the limit represents $n$ in the ground state (Section~\ref{sec:A-cooling}). Section~\ref{sec:A-gauge} proves uniqueness in the ground state.

\subsection{From the potential to the density}
\label{sec:A-forward}

For a real potential $v$ and $k$ in the Brillouin zone $\BZ$, let $D_k=\nabla+ik$, and let
\[
h_v(k)=-\tfrac12D_k^2+v
\]
be the Bloch Hamiltonian on the periodic functions in $L^2(Q)$. Its eigenvalues are $\varepsilon_1(k)\le\varepsilon_2(k)\le\cdots$, and the $\varphi_j(k)$ are orthonormal eigenfunctions, the periodic parts of the Bloch orbitals. We write $\avint_{\BZ}dk$ for the average over the zone.

\step{The Bloch Hamiltonians.} We collect what we need from perturbation theory. Let $v\in L^2(Q)$ be real with $\norm v_2\le b$. The constants in this paragraph depend only on the lattice and on $b$. In three dimensions $\norm f_\infty\le\delta\norm f_{H^2}+C_\delta\norm f_2$ and $\norm f_4^2\le\delta\norm f_{H^1}^2+C_\delta\norm f_2^2$ for every $\delta>0$. So $v$ is a small perturbation of the kinetic energy, both as an operator and as a form:
\[
\norm{vf}_2\le b\norm f_\infty\le\delta\norm f_{H^2}+C\norm f_2,\qquad\int\abs v\abs f^2\le b\norm f_4^2\le\delta\norm f_{H^1}^2+C\norm f_2^2 .
\]
By the Kato--Rellich theorem $h_v(k)$ is self-adjoint on $H^2(Q)$, its form domain is $H^1(Q)$, and its resolvent is compact. The form bound gives $h_v(k)\ge\frac12h_0(k)-C$, and with Weyl's law on the torus the min--max principle bounds the eigenvalues from below. The equation $h_v(k)\varphi=\varepsilon\varphi$ and the first bound control the eigenfunctions:
\begin{equation}\label{eq:A-growth}
\varepsilon_j(k)\ge c\,j^{2/3}-C,\qquad\norm{\varphi_j(k)}_{H^2}\le C\bigl(1+\abs{\varepsilon_j(k)}\bigr) .
\end{equation}
The forms of $h_v(k)$ and $h_v(k')$ differ by at most $C\abs{k-k'}\norm f_{H^1}\norm g_{H^1}$, so the resolvent is continuous in $k$ in the operator norm. The eigenvalues are therefore continuous, and the eigenfunctions can be chosen measurable in $k$. By Sobolev's inequality the eigenfunctions are continuous in $x$, with gradients in $L^6$.

\step{The three densities.} Fix $\beta>0$. A chemical potential can be absorbed into the potential, and throughout this appendix it is zero. The occupation of an orbital with energy $\varepsilon$ is then $f(\varepsilon)=2/(1+e^{\beta\varepsilon})$. The density, the density of the orbital energies, and the kinetic energy density of the electrons in $v$ are
\begin{equation}\label{eq:A-fields}
n_v=\avint_{\BZ}\sum_jf(\varepsilon_j)\abs{\varphi_j}^2dk,\qquad e_v=\avint_{\BZ}\sum_jf(\varepsilon_j)\,\varepsilon_j\abs{\varphi_j}^2dk,\qquad\tau_v=\tfrac12\avint_{\BZ}\sum_jf(\varepsilon_j)\abs{D_k\varphi_j}^2dk .
\end{equation}

\begin{lemma}\label{lem:identity}\label{lem:fields}
Let $v\in L^2(Q)$ be real. Then $n_v$ and $e_v$ are bounded and continuous, $\tau_v$ is in $L^3$, and
\begin{equation}\label{eq:A-identity}
\tfrac14\Delta n_v=v\,n_v+\tau_v-e_v .
\end{equation}
The density $n_v$ has a positive minimum, $\Delta n_v$ is in $L^2$, and $v-\Delta n_v/(4n_v)$ is in $L^3$.
\end{lemma}

\begin{proof}
By \eqref{eq:A-growth} the occupations fall like $\exp(-c\beta j^{2/3})$, while $\norm{\varphi_j}_\infty$ and $\norm{D_k\varphi_j}_6$ grow at most like a power of $j$. Hence the three series converge, uniformly in $k$, in the norms of $C^0$, $C^0$, and $L^3$. For one orbital, $D_k^2\varphi=2(v-\varepsilon)\varphi$ gives
\[
\tfrac14\Delta\abs\varphi^2=\tfrac12\Re\bigl(\bar\varphi D_k^2\varphi\bigr)+\tfrac12\abs{D_k\varphi}^2=(v-\varepsilon)\abs\varphi^2+\tfrac12\abs{D_k\varphi}^2 ,
\]
and we multiply by the occupation and add up. This is \eqref{eq:A-identity}. At each $k$ the eigenfunctions span a dense subspace of $H^2$, hence of the continuous functions, so they do not all vanish at any point. Every occupation is positive. So the continuous function $n_v$ is positive, and it has a positive minimum. The last two statements follow if we solve \eqref{eq:A-identity} for $\Delta n_v$ and for $v$.
\end{proof}

This proves the converse in Theorem~\ref{thm:inverse}. It also shows that $v-\Delta n/(4n)$ is in $L^3$ whenever a potential $v$ in $L^2$ represents $n$ at a positive temperature.

\subsection{Uniqueness at positive temperature}
\label{sec:A-unique}

The competitors in Theorem~\ref{thm:inverse} are the potentials in the Kato class. Every potential in $L^2$ is in this class, by the Cauchy--Schwarz inequality.

\begin{lemma}\label{lem:kato}
Let $w$ be a Kato potential. For every $\delta>0$ there is $C_\delta$ with
\[
\int_Q\abs w\abs f^2\le\delta\norm{\nabla f}_2^2+C_\delta\norm f_2^2\qquad\text{for all }f\in H^1(Q).
\]
\end{lemma}

\begin{proof}
The kernel of $(-\Delta+a^2)^{-1}$ on the torus is at most $C/\abs{x-y}$ near the diagonal and tends to zero uniformly away from it as $a\to\infty$. The definition of the Kato class therefore gives $\delta_a=\norm{(-\Delta+a^2)^{-1}\abs w}_\infty\to0$. By Schur's test $\int\abs w\abs f^2\le\delta_a(\norm{\nabla f}_2^2+a^2\norm f_2^2)$, first for bounded truncations of $\abs w$ and then for $w$ itself.
\end{proof}

Thus $h_w(k)$ is defined through its quadratic form, with form domain $H^1(Q)$. As for potentials in $L^2$, it is bounded below, its resolvent is compact and continuous in $k$, and $\varepsilon_j(k)\ge cj^{2/3}-C$ uniformly in $k$.

\begin{lemma}\label{lem:monotone}
Let $v$ and $w$ be Kato potentials whose densities $n_v$ and $n_w$ at inverse temperature $\beta$ are bounded. Then
\[
\int_Q(v-w)(n_v-n_w)\,dx\le0 ,
\]
with equality only if $v=w$.
\end{lemma}

\begin{proof}
We prove the identity \eqref{eq:overlap}. Fix $k$, let $\varphi_i$ be the eigenfunctions of $h_v(k)$ with energies $\varepsilon_i$, and $\psi_j$ those of $h_w(k)$ with energies $\varepsilon'_j$. Let $m_{ij}=\abs{\ip{\varphi_i}{\psi_j}}^2$. Both forms have the domain $H^1$, so the spectral theorem gives
\[
\sum_im_{ij}(\varepsilon_i-\varepsilon'_j)=\int_Q(v-w)\abs{\psi_j}^2dx,\qquad\sum_jm_{ij}(\varepsilon_i-\varepsilon'_j)=\int_Q(v-w)\abs{\varphi_i}^2dx .
\]
The left side of the first equation is the energy of $\psi_j$ in $v$ less its energy in $w$, and the kinetic energies cancel. We multiply the first equation by $f(\varepsilon'_j)$ and sum over $j$, multiply the second by $f(\varepsilon_i)$ and sum over $i$, and subtract. The sums converge absolutely, because the form bounds give $\sum_im_{ij}\abs{\varepsilon_i}\le C(1+\abs{\varepsilon'_j})$ and the occupations decrease exponentially. The densities are bounded, so we may average over the zone, and we get
\[
\avint_{\BZ}\sum_{i,j}m_{ij}(\varepsilon_i-\varepsilon'_j)\bigl(f(\varepsilon'_j)-f(\varepsilon_i)\bigr)\,dk=\int_Q(v-w)(n_w-n_v)\,dx .
\]
No term on the left is negative, because $f$ decreases. If the right side is zero, then for almost every $k$ all terms vanish. Since $f$ is strictly decreasing, $\varphi_i$ and $\psi_j$ are orthogonal unless $\varepsilon_i=\varepsilon'_j$. So $h_v(k)=h_w(k)$. Then the two quadratic forms agree on $H^1$, and $v=w$.
\end{proof}

If two Kato potentials represent the same bounded density at the same temperature, with their chemical potentials absorbed, then the integral in the lemma is zero, and they are equal. This is the uniqueness in Theorem~\ref{thm:inverse} at positive temperature.

\subsection{All potentials that represent a density obey one bound}
\label{sec:A-bound}

\begin{proposition}\label{prop:bound}
Let $\beta_1>0$, $0<m\le M$, and $K>0$. There is a constant $C$ with the following property. If a real $v\in L^2(Q)$ represents a continuous density $n$ at some inverse temperature $\beta\ge\beta_1$, and $m\le n\le M$ and $\norm{\Delta n}_2\le K$, then
\[
\norm v_2+\Bignorm{v-\frac{\Delta n}{4n}}_3\le C .
\]
\end{proposition}

In this proof $C$ depends only on the lattice, $\beta_1$, $m$, $M$, and $K$. The hypotheses bound $\nabla n$ in $L^6$, by Sobolev's inequality, and in $L^2$. We first bound the orbital energies and then the vector $u$ of Section~\ref{sec:inverse}.

\step{The kinetic energy.} Let $\gamma(k)=f(h_v(k))$ be the operator of the occupations and $T=\avint_{\BZ}\Tr(-\frac12D_k^2\gamma)\,dk$ the kinetic energy. The electrons minimize the free energy: among all families of operators $0\le\eta(k)\le2$, the family $\gamma$ minimizes
\[
\mathcal F(\eta)=\avint_{\BZ}\Tr\bigl(h_v(k)\eta(k)\bigr)dk-\beta^{-1}S(\eta),\qquad S(\eta)=-\avint_{\BZ}\Tr\Bigl(\eta\log\frac\eta2+(2-\eta)\log\Bigl(1-\frac\eta2\Bigr)\Bigr)dk\ge0 .
\]
The same principle for free electrons with half the kinetic energy shows that the entropy cannot win: $\beta^{-1}S(\gamma)\le\frac12T+C$ for $\beta\ge\beta_1$. Hence $\mathcal F(\gamma)\ge\frac12T+\int vn-C$.

We compare $\gamma$ with trial states that have the density $tn$, for $0<t\le\frac32$. Let $P$ be the projection onto $J$ plane waves of smallest momentum, where $J\ge\frac34\abs QM$ is fixed, and for every $k$ let
\[
\eta_t=\frac{\abs Q}J\sqrt{tn}\,P\sqrt{tn} .
\]
Then $0\le\eta_t\le2$. The density is $tn$, because the density of $P$ is the constant $J/\abs Q$. The kinetic energy is at most $C$, because $\int\abs{\nabla\sqrt n}^2\le\int\abs{\nabla n}^2/(4m)\le C$. So $\mathcal F(\gamma)\le\mathcal F(\eta_t)\le C+t\int vn$, and therefore
\[
\tfrac12T+(1-t)\int_Qvn\le C .
\]
For $t=1$ the potential drops out, and $T\le C$. Taking $t=\frac12$ and $t=\frac32$, we get $\abs{\int vn}\le C$, and hence $\mathcal F(\gamma)\ge-C$.

\step{The lowest orbital energy.} Let $\varepsilon_0$ be the lowest eigenvalue of $h_v(0)$. Testing $h_v(0)$ with $\sqrt n$, we get $\varepsilon_0\int n\le\frac12\int\abs{\nabla\sqrt n}^2+\int vn\le C$. For a lower bound, let $g$ be a real normalized eigenfunction for $\varepsilon_0$, and occupy it with two electrons at every $k$. This state has no entropy, and since $g$ is real its energy is at most $2\varepsilon_0+C$. Hence $-C\le\mathcal F(\gamma)\le2\varepsilon_0+C$. Together $\abs{\varepsilon_0}\le C$. By the diamagnetic inequality $\abs{D_k\varphi}\ge\abs{\nabla\abs\varphi}$, no orbital energy at any $k$ lies below $\varepsilon_0$.

\step{The other orbital energies.} We claim that for $p=1,2,3$
\begin{equation}\label{eq:A-moments}
\avint_{\BZ}\sum_jf(\varepsilon_j)\abs{\varepsilon_j}^p\,dk\le C .
\end{equation}
Fix $k$, let $f_j=f(\varepsilon_j(k))$, which decreases in $j$, and let $T(k)=\Tr(-\frac12D_k^2\gamma(k))$. Then $\gamma(k)$ is at least $f_j$ times the projection onto the first $j$ orbitals. The kinetic energy of any $j$ orthonormal functions is at least $cj^{5/3}-Cj$. So $f_j(cj^{5/3}-Cj)\le T(k)$, and with $f_j\le2$ we get $f_j\le C(1+T(k))j^{-5/3}$. It follows that
\[
\avint_{\BZ}\sum_jf_j^{3/4}\,dk\le C\avint_{\BZ}(1+T(k))\,dk\,\sum_jj^{-5/4}\le C .
\]
Since $\varepsilon_j\ge-C$ and $f_j\le2e^{-\beta\varepsilon_j}$ with $\beta\ge\beta_1$, we have $f_j\abs{\varepsilon_j}^p\le Cf_j^{3/4}$, which proves the claim.

\step{The equation for $u$.} Let $g=\sqrt n$. For each $x$ let $u(x)$ be the family of numbers
\[
u_{k,j}(x)=\frac{\sqrt{f(\varepsilon_j(k))}}{g(x)}\,\varphi_j(k,x),
\]
a vector in the Hilbert space of square-summable families over $j$ and $k$, with the average over $k$. We use the real inner product $(a,b)=\Re\ip ab$. Let $D$ act on the component $k$ as $D_k$, let $E$ multiply the component $(k,j)$ by $\varepsilon_j(k)$, and let
\[
a=\abs{Du}=\Bigl(\sum_i\abs{D_iu}^2\Bigr)^{1/2},\qquad\bar e=(u,Eu)=\frac{e_v}n .
\]
By \eqref{eq:A-growth} and \eqref{eq:A-moments}, $gu$ has two derivatives in $L^2$, and so has $u$, because $g$ and $1/g$ do. We use this only to justify the calculation, since the bound in \eqref{eq:A-growth} depends on $v$.

By definition $u$ has length one at every $x$. Differentiating $\abs u^2=1$ once and twice, we get
\begin{equation}\label{eq:A-unit}
(u,D_iu)=0,\qquad(u,D_iD_ju)=-(D_iu,D_ju) .
\end{equation}
The orbital equations say that $D^2(gu)=2(v-E)gu$. We expand the left side and divide by $g$:
\[
D^2u=2(v-E)u-\frac{\Delta g}gu-2\nabla\log g\cdot Du .
\]
The part along $u$ is \eqref{eq:unit-vector}, and the rest is what remains:
\begin{equation}\label{eq:A-u}
2v=\frac{\Delta g}g+2\bar e-a^2,\qquad D^2u=-a^2u+R,\qquad R=2(\bar e-E)u-2\nabla\log g\cdot Du .
\end{equation}
Here $R$ is orthogonal to $u$ at every $x$. Let $X=(\int a^4)^{1/2}$. By \eqref{eq:A-moments} with $p=2$, the functions $\abs{Eu}$ and $\bar e$ are bounded in $L^2$. Since $\nabla\log g$ is bounded in $L^6$, Hölder's inequality gives
\begin{equation}\label{eq:A-R}
\int\abs R^2\le C(1+\norm a_3^2)\le C(1+X) .
\end{equation}

\step{Two inequalities for $a$.} First, no function has an energy below $\varepsilon_0$. We apply this to the real periodic function $a$ and insert $v$ from \eqref{eq:A-u}. Since $\Delta g/g$ and $\bar e$ are bounded in $L^2$,
\begin{equation}\label{eq:A-first}
\int a^4\le\int\abs{\nabla a}^2+\int\Bigl(\frac{\Delta g}g+2\bar e-2\varepsilon_0\Bigr)a^2\le\int\abs{\nabla a}^2+CX .
\end{equation}
Second, the length of $u$ is fixed, and this makes its second derivatives large where its first derivatives are. By \eqref{eq:A-unit} the part of $D_iD_ju$ along $u$ is $-(D_iu,D_ju)$. This is a symmetric $3\times3$ matrix with trace $a^2$, so the sum of the squares of its entries is at least $a^4/3$. The $3$ is the dimension of space. The part across $u$ controls the gradient of $a$: we have $a\,\partial_ia=\sum_j(D_ju,D_iD_ju)$, and $D_ju$ is orthogonal to $u$. Hence at almost every $x$
\begin{equation}\label{eq:A-second}
\abs{\nabla a}^2+\tfrac13a^4\le\sum_{i,j}\abs{D_iD_ju}^2 .
\end{equation}
Expanding the components of $u$ in Fourier series, we see that the integral of the right side is the integral of $\abs{D^2u}^2$. By \eqref{eq:A-u} and \eqref{eq:A-R} it is $\int a^4+\int\abs R^2\le X^2+C(1+X)$. We add this to \eqref{eq:A-first}. The integral of $\abs{\nabla a}^2$ and one integral of $a^4$ cancel, and
\[
\tfrac13X^2\le C(1+X) .
\]
So $X\le C$. Then \eqref{eq:A-second} bounds $\nabla a$ in $L^2$, and $a$ is bounded in $L^6$.

\step{The potential.} By \eqref{eq:A-u} and $g=\sqrt n$,
\[
v-\frac{\Delta n}{4n}=\bar e-\tfrac12a^2-\frac{\abs{\nabla n}^2}{8n^2} .
\]
By \eqref{eq:A-moments} with $p=3$ and Jensen's inequality, $\bar e$ is bounded in $L^3$, and so are the other two terms. Finally $\Delta n/(4n)$ is bounded in $L^2$, and so is $v$. \qed

\subsection{The potential at positive temperature}
\label{sec:A-fixed-point}

We first show that weak convergence of potentials is enough for the convergence of everything else.

\begin{lemma}\label{lem:compact}
Let $v_i\to v$ weakly in $L^2(Q)$. Then for every $k$ the resolvents of $h_{v_i}(k)$ converge to that of $h_v(k)$ in the operator norm. At every fixed $\beta>0$, $n_{v_i}\to n_v$ and $e_{v_i}\to e_v$ uniformly, and $\tau_{v_i}\to\tau_v$ in $L^2$.
\end{lemma}

\begin{proof}
The functions $\abs f^2$ with $\norm f_{H^1}\le1$ form a precompact set in $L^2$, by Rellich's theorem. Therefore $\int v_i\abs f^2\to\int v\abs f^2$ uniformly in these $f$. The quadratic forms therefore converge uniformly with respect to the norm of $H^1$, and the resolvents converge in norm.

Fix $k$. The eigenvalues $\varepsilon_j$ of $h_{v_i}(k)$ converge to those of $h_v(k)$. By \eqref{eq:A-growth} the eigenfunctions with a given number $j$ are bounded in $H^2$. So there is one subsequence along which they converge for every $j$, in $H^s$ for every $s<2$, in particular uniformly, and their gradients converge in $L^4$. The limits are orthonormal eigenfunctions of $h_v(k)$, and they are complete, because no eigenvalue is missing. Hence each term of the sums in \eqref{eq:A-fields} converges to a term of the same sum for $v$. By \eqref{eq:A-growth} the terms are bounded by a summable sequence that does not depend on $i$ or $k$, so the three sums at $k$ converge along the subsequence. Their limits are the sums for $v$, whatever the subsequence, so at every $k$ the whole sequence converges. The sums are bounded uniformly in $k$. By dominated convergence their averages over the zone converge too.
\end{proof}

\begin{proposition}\label{prop:A-positive}
Let $n$ be as in Theorem~\ref{thm:inverse} and $\beta>0$. Then some real $v\in L^2(Q)$ represents $n$ at inverse temperature $\beta$ and chemical potential zero.
\end{proposition}

\begin{proof}
Let $n_0$ be the constant density of free electrons at the inverse temperature $\beta$, and let $n_s=(1-s)n_0+sn$ for $0\le s\le1$. We define
\begin{equation}\label{eq:A-map}
\mathcal C_s(v)=v+\frac{(1-\Delta)(n_v-n_s)}{4n_v}=\frac1{n_v}\Bigl(\tfrac14\Delta n_s+e_v-\tau_v+\tfrac14(n_v-n_s)\Bigr) .
\end{equation}
The two forms agree by the identity \eqref{eq:A-identity}. The first shows that $\mathcal C_s(v)=v$ exactly when $n_v=n_s$, because $1-\Delta$ annihilates no periodic function except zero. The second no longer contains $v$ itself, and it shows that the map is compact. Indeed, if $v_i\to v$ weakly in $L^2$ and $s_i\to s$, then $\mathcal C_{s_i}(v_i)\to\mathcal C_s(v)$ in the norm of $L^2$, by Lemma~\ref{lem:compact} and the positive minimum of $n_v$.

We join $\mathcal C_1$ to the zero map by the maps $\mathcal C_s$, $1\ge s\ge0$, followed by $t\,\mathcal C_0$, $1\ge t\ge0$. By the theorem of \citet[Th\'eor\`eme~I, p.~64]{LeraySchauder1934}, $\mathcal C_1$ has a fixed point if all fixed points of all these maps lie in one ball of $L^2$. A fixed point of $\mathcal C_s$ represents $n_s$. All $n_s$ lie between two positive constants, and $\norm{\Delta n_s}_2\le\norm{\Delta n}_2$, so Proposition~\ref{prop:bound} gives one bound for all $s$. It remains to show that for $t<1$ the only fixed point of $t\,\mathcal C_0$ is zero.

Suppose $v=t\,\mathcal C_0(v)$, that is, $(1-t)v=t(1-\Delta)(n_v-n_0)/(4n_v)$. We multiply by $n_v-n_0$ and integrate. Since $n_0$ is constant, two integrations by parts give
\[
(1-t)\int_Qv\,(n_v-n_0)=\frac t4\int_Q\Bigl(\frac{(n_v-n_0)^2}{n_v}+n_0\abs{\nabla\log n_v}^2\Bigr)\ge0 .
\]
By Lemma~\ref{lem:monotone}, applied to $v$ and the zero potential, the left side is at most zero. So it is zero, and by the same lemma $v=0$.
\end{proof}

\subsection{Cooling at fixed density}
\label{sec:A-cooling}

In the ground state at Fermi level zero the occupations are given by operators $0\le\gamma(k)\le2$, measurable in $k$, that are equal to $2$ on the orbitals of $h_v(k)$ with $\varepsilon<0$ and to $0$ on those with $\varepsilon>0$. On the orbitals with $\varepsilon=0$ they are arbitrary.

\begin{proposition}\label{prop:A-ground}
Let $n$ be as in Theorem~\ref{thm:inverse}. Then some real $v\in L^2(Q)$ represents $n$ in the ground state with Fermi level zero, and $v-\Delta n/(4n)$ is in $L^3$.
\end{proposition}

\begin{proof}
Let $\beta_i\to\infty$. By Proposition~\ref{prop:A-positive} there are potentials $v_i\in L^2(Q)$ that represent $n$ at the inverse temperatures $\beta_i$ and chemical potential zero. By Proposition~\ref{prop:bound} the $v_i$ are bounded in $L^2$ and the $v_i-\Delta n/(4n)$ in $L^3$, so a subsequence converges weakly in both spaces. Let $v$ be the limit.

\step{The density.} Let $\gamma_i(k)=2(1+e^{\beta_ih_{v_i}(k)})^{-1}$ be the operators of the occupations. By \eqref{eq:A-growth}, $\Tr\bigl((1-\Delta)\gamma_i(k)(1-\Delta)\bigr)\le C$ for $\beta_i\ge1$. Since $\gamma_i^2\le2\gamma_i$, the operators $\gamma_i(k)(1-\Delta)$ are bounded in the Hilbert--Schmidt norm, uniformly in $i$ and $k$. We pass to a subsequence along which they converge weakly in the space of square-integrable families of Hilbert--Schmidt operators on $\BZ$. The limit has the form $\gamma(k)(1-\Delta)$ with $0\le\gamma(k)\le2$. For every bounded periodic function $\varphi$
\[
\int_Qn\,\varphi=\avint_{\BZ}\Tr\bigl(\gamma_i(k)(1-\Delta)\cdot(1-\Delta)^{-1}\varphi\bigr)\,dk .
\]
In three dimensions $(1-\Delta)^{-1}$ is a Hilbert--Schmidt operator, so the right side converges to the same expression with $\gamma$. Thus the density of $\gamma$ is $n$.

\step{The occupations.} Let $\chi$ be a continuous function with compact support in $(-\infty,0)$. By Lemma~\ref{lem:compact}, $\chi(h_{v_i}(k))\to\chi(h_v(k))$ in norm for every $k$. The occupation $2/(1+e^{\beta_i\varepsilon})$ tends to $2$ uniformly on the support of $\chi$, so
\[
\bignorm{\gamma_i(k)\,\chi(h_{v_i}(k))-2\chi(h_{v_i}(k))}\to0 .
\]
A weak limit and a norm limit can be multiplied, and in the limit we get $\gamma(k)\chi(h_v(k))=2\chi(h_v(k))$ for almost every $k$. If $\chi$ has its support in $(0,\infty)$, then in the same way $\gamma(k)\chi(h_v(k))=0$. The spectrum of $h_v(k)$ is discrete, so countably many such $\chi$ show that $\gamma(k)$ is $2$ on the orbitals below zero and $0$ on those above.
\end{proof}

No band gap is needed. We only cool noninteracting electrons, and their density stays fixed.

\subsection{Uniqueness in the ground state}
\label{sec:A-gauge}

\begin{theorem}\label{thm:gauge}
Let $n$ be continuous with a positive minimum. If $v\in L^2(Q)$ and a Kato potential $w$ both represent $n$ in the ground state, then $w-v$ is constant.
\end{theorem}

\begin{proof}
Let $\mu$ and $\mu'$ be the Fermi levels for $v$ and $w$, and let $\gamma$ and $\gamma'$ be the operators of the occupations. Both have the density $n$, and so the same number of electrons per cell.

\step{The two potentials share their occupied states.} The occupations of a ground state minimize the energy. That is, for families of operators $0\le\eta(k)\le2$ with finite kinetic energy,
\[
\mathcal E_v(\eta)=\avint_{\BZ}\Tr\bigl((h_v(k)-\mu)\eta(k)\bigr)\,dk=\avint_{\BZ}\sum_j(\varepsilon_j(k)-\mu)\ip{\varphi_j(k)}{\eta(k)\varphi_j(k)}\,dk
\]
is smallest exactly when $\eta(k)$ is $2$ on the orbitals below $\mu$ and $0$ on those above, for almost every $k$. The same holds for $w$ and $\mu'$. Both $\gamma$ and $\gamma'$ have finite kinetic energy: the number of occupied orbitals is bounded uniformly in $k$, because $\varepsilon_j(k)\ge cj^{2/3}-C$ for both potentials, and the form bounds limit the kinetic energy of each orbital. Neither energy can fall when we swap $\gamma$ and $\gamma'$. The kinetic energies and the numbers of electrons cancel in the sum of the two changes, which is
\[
\bigl(\mathcal E_v(\gamma')-\mathcal E_v(\gamma)\bigr)+\bigl(\mathcal E_w(\gamma)-\mathcal E_w(\gamma')\bigr)=\int_Q(v-w)(n-n)=0 .
\]
So both changes are zero, and $\gamma$ is also a ground state for $w$.

\step{The difference commutes with the density matrix.} Fix $k$. The range of $\gamma(k)$ has finite dimension and is spanned by orbitals of $v$, which are bounded and in $H^1$. The operator $\gamma(k)$ maps each eigenspace of $h_v(k)$ to itself: it is $2$ on those below $\mu$ and $0$ on those above, and therefore it also preserves the one at $\mu$. Therefore for all $f$ and $g$ in $H^1(Q)$ the quadratic form of $h_v(k)$ takes the same value at $(\gamma(k)f,g)$ and at $(f,\gamma(k)g)$. The same is true for $h_w(k)$, because $\gamma(k)$ is a ground-state occupation for $w$ too. When we subtract, the kinetic energies cancel, and with $W=w-v$
\[
\int_QW\,\overline{\gamma(k)f}\,g\,dx=\int_QW\,\bar f\,\gamma(k)g\,dx .
\]
The kernel $\gamma(k;x,y)$ is bounded, so this says that
\[
\bigl(W(x)-W(y)\bigr)\,\gamma(k;x,y)=0\qquad\text{for almost every }x,y .
\]

\step{The difference is constant.} By \eqref{eq:A-growth} the occupied orbitals of $v$ are bounded in $H^2$, uniformly in $k$, and their number is bounded. Hence the average $\gamma(x,y)=\avint_{\BZ}\gamma(k;x,y)\,dk$ is continuous. On the diagonal it is the density, $\gamma(x,x)=n(x)>0$. Every point therefore has a neighborhood in which $\gamma(x,y)\ne0$ for all $x$ and $y$, and there $W$ is constant. Since the cell $Q$ is connected as a torus, $W$ is one constant.
\end{proof}

This completes the proof of Theorem~\ref{thm:inverse}.

%% file: appendix-b.tex
\section{Finite pieces: energy, counts, second derivatives, and forces}
\label{app:pieces}

This appendix proves the bounds of Section~\ref{sec:two-derivatives} for a piece of the crystal in its Gibbs state, and with them Theorem~\ref{thm:derivatives} at positive temperature. We follow the electrons whose spin lies in $\Sigma$, which is either both spins or one of them, and $\rho$ is their density. They interact with all the other electrons, and the state is always the state of the whole piece.

\begin{proposition}\label{prop:limit}
Let $\beta>0$. Density limits exist. Every density limit $n$ of the electrons with spin in $\Sigma$ is a continuous function with $\Delta n\in L^2$ and $\Delta n+4Vn\in L^3$.
\end{proposition}

For both spins this is Theorem~\ref{thm:derivatives} at positive temperature. Existence follows from compactness. The rest follows from bounds on finite pieces that do not depend on their size: there are $C$ and $l_0$ such that for $l\ge l_0$ and every Gibbs state
\begin{equation}\label{eq:B-bounds}
\sup_Q\rho+\norm{\Delta\rho}_{L^2(Q)}+\norm{\Delta\rho+4V\rho}_{L^3(Q)}\le C .
\end{equation}

\subsection*{Outline of the proof}

The energy of a piece grows in proportion to its volume. By translation symmetry the kinetic energy and the energy of the electric field in a region of fixed size are therefore bounded (Section~\ref{sec:B-energy}). The proof of \eqref{eq:B-bounds} then has three parts.

First, electrons do not crowd (Section~\ref{sec:B-counts}). When many electrons sit in one ball, spreading them over a larger ball saves more repulsion than it costs in kinetic energy. Because the Gibbs state minimizes the free energy, crowded configurations are therefore rare.

Second, the state has two derivatives in the position of each electron (Section~\ref{sec:B-hessian}). Large second derivatives correspond to large momenta. Moving an electron of momentum $\kappa$ to a smooth orbital a short distance away recovers the kinetic energy $\frac12\abs\kappa^2$ and changes the rest of the energy by an amount that we can bound. In thermal equilibrium, states that can release so much energy are rare, and large momenta are therefore rare too.

Third, the forces on the electrons balance (Section~\ref{sec:B-forces}). The balance expresses $\nabla(\Delta\rho+4V\rho)$ by the kinetic stress, by $V\nabla\rho$, and by the repulsion of the other electrons. The first two parts bound each of these in $L^{3/2}$, and Sobolev's inequality gives \eqref{eq:B-bounds}.

\subsection{The setting}\label{sec:B-setting}

\step{The piece.} The cell is $Q=\R^3/\Lambda$ and the piece is $Q_l=\R^3/l\Lambda$. For a point $x$ of $Q_l$ we write $\abs x$ for the length of the shortest vector that represents it, and $B(y,r)$ for the ball of the points $x$ with $\abs{x-y}<r$. Let $\varepsilon_Q$ be half the length of the shortest nonzero vector of $\Lambda$. A ball of radius less than $l\varepsilon_Q$ in $\R^3$ projects injectively to $Q_l$, so for large $l$ every ball of fixed radius is a Euclidean ball.

\step{The Coulomb potential.} The conditions $-\Delta G_l=4\pi(\delta_0-\abs{Q_l}^{-1})$ and $\int_{Q_l}G_l=0$ determine every Fourier coefficient of $G_l$. Hence $G_l$ is unique, and $G_l(x)=l^{-1}G_1(x/l)$. The function $G_1(x)-1/\abs x$ has a constant Laplacian on the ball $\abs x\le\varepsilon_Q$ and is smooth there, and $G_1$ is smooth elsewhere. With the scaling we get, for $j\ge1$ and uniformly in $l$,
\begin{equation}\label{eq:kernel}
\begin{gathered}
-\frac Cl\le G_l(x)\le\frac1{\abs x}+\frac Cl ,\qquad
\abs{\nabla^jG_l(x)}\le\frac{C_j}{\abs x^{j+1}} ,\\
\Bigabs{\nabla^j\Bigl(G_l(x)-\frac1{\abs x}\Bigr)}\le\frac{C_j}{l^{j+1}}\quad\text{for }\abs x\le l\varepsilon_Q .
\end{gathered}
\end{equation}
Uniqueness also gives $\sum_{\gamma\in\Lambda/l\Lambda}G_l(x-\gamma)=G_1(x)$. So the nuclei of the piece together have the potential $V(x)=\sum_RZ_R\,G_l(x-R)$, where $R$ runs over the nuclei in $Q_l$, and $V$ does not depend on $l$.

\begin{lemma}\label{lem:nuclear}
The potential $V$ is smooth away from the nuclei, and near a nucleus $R$ the function $V(x)-Z_R/\abs{x-R}$ is smooth. On the cell, $V$ is in $L^2$ and in weak $L^3$, but not in $L^3$.
\end{lemma}

\begin{proof}
The first sentence holds because it holds for $G_1$. The second needs to be checked only for $1/\abs x$ near the origin. There $\abs x^{-2}$ is integrable and $\abs x^{-3}$ is not, and the region where $1/\abs x>t$ is a ball of volume $\frac{4\pi}3t^{-3}$.
\end{proof}

\step{The Hamiltonian.} In Appendix~\ref{app:ground} and in Appendices~\ref{app:regularity} to~\ref{app:contact} we also hold one or two electrons at fixed points and study the energy of the others. All these operators have the form
\begin{equation}\label{eq:general-hamiltonian}
H=-\tfrac12\sum_{i=1}^{N'}\Delta_i+\sum_{i<j}G_l(x_i-x_j)-\sum_{i=1}^{N'}\sum_\alpha q_\alpha\,G_l(x_i-c_\alpha)+\text{const} .
\end{equation}
This is the energy of $N'$ electrons on $Q_l$ with finitely many fixed charges $q_\alpha$ at points $c_\alpha$. A nucleus has $q_\alpha=Z_R$ and a held electron has $q_\alpha=-1$. For $N'=N$ and the nuclei as the fixed charges, $H$ is $H_l$. The operator acts on the antisymmetric functions of $N'$ electrons with spin, either on all of them or on those with fixed numbers of up and down electrons.

\begin{lemma}\label{lem:selfadjoint}
The operator $H$ is self-adjoint on the $H^2$ functions of its space and bounded below, with compact resolvent. Its normalized eigenfunctions satisfy $\norm\Psi_{H^2}\le C_l(1+\abs E)$, where $E$ is the energy of $\Psi$, and $\Tr e^{-\beta H}$ is finite for every $\beta>0$. Here $C_l$ may depend on $l$, $N'$, and the fixed charges.
\end{lemma}

\begin{proof}
For $g\in L^2(Q_l)$ and every $\delta>0$ we have $\norm{gf}_2\le\norm g_2\norm f_\infty\le\delta\norm f_{H^2}+C_\delta\norm f_2$, since $H^2$ is compactly embedded in the continuous functions. We apply this to each Coulomb term as a function of the position of one electron, with the others fixed. Thus the Coulomb energy is bounded relative to the kinetic energy $T=-\frac12\sum_i\Delta_i$ with relative bound zero. The Kato--Rellich theorem gives the first claim, the equivalence of the graph norm with the $H^2$ norm, and $H\ge\frac12T-C_l$. The bound on the eigenfunctions follows, and $\Tr e^{-\beta H}\le e^{\beta C_l}\Tr e^{-\beta T/2}<\infty$, because the eigenvalues of $T$ on the torus are explicit. So the resolvent is compact.
\end{proof}

\step{The state.} Let $\Gamma=e^{-\beta H_l}/\Tr e^{-\beta H_l}$ be the Gibbs state, on the full space or with fixed numbers of up and down electrons. These numbers may depend on $l$. We write $\Gamma=\sum_tw_t\lvert\Psi_t\rangle\langle\Psi_t\rvert$ with orthonormal eigenfunctions $\Psi_t$ of energies $E_t$. By Lemma~\ref{lem:selfadjoint}, applied at $\beta$ and at $\beta/2$,
\begin{equation}\label{eq:B-finite}
\sum_tw_t\norm{\Psi_t}_{H^2}^2<\infty\qquad\text{for each }l .
\end{equation}
We write $X$ for the list of the positions $x_i$ and the spins $s_i$ of all electrons, and $\int dX$ includes the sum over spins. The state $\Gamma$ gives $X$ the probability density $\sum_tw_t\abs{\Psi_t(X)}^2$. Probabilities $\Pr$ and expectations $\state{f(X)}$ refer to it, and for quadratic expressions in the gradients we write in the same way
\[
\Bigstate{\sum_if(X)\abs{\nabla_i}^2}=\sum_tw_t\int\sum_if(X)\,\abs{\nabla_i\Psi_t(X)}^2\,dX .
\]
The Hamiltonian commutes with the translation of all electrons by a vector of $\Lambda$, and so does $\Gamma$. An expectation that belongs to a region, such as the kinetic energy of the electrons in it, is therefore the same for all translates of the region. Hence a bound $Cl^3$ for the whole piece gives a bound $C$ for every region of fixed size. This is how all bounds below become independent of $l$.

\step{One electron held.} Let $F(x)$ be the family of the functions
\[
F(x)_{t,i,\gamma,s}=\sqrt{w_t/l^3}\;\Psi_t\big|_{x_i=x+\gamma,\ s_i=s},\qquad 1\le i\le N,\quad\gamma\in\Lambda/l\Lambda,\quad s\in\Sigma ,
\]
of the other $N-1$ electrons, and let $\Hil$ be the Hilbert space of square-summable families of such functions. This is the state of the other electrons with one electron held at $x$. The density of the piece, averaged over its cells, is
\[
\rho(x)=\norm{F(x)}^2,\qquad\int_Q\rho\,dx=\frac{N_\Sigma}{l^3}\le q ,
\]
where $N_\Sigma$ is the expected number of electrons with spin in $\Sigma$. If $x$ moves by a vector of $\Lambda$, then the components of $F(x)$ are permuted. So $\norm F$, $\norm{\nabla F}^2=\sum_j\norm{\partial_jF}^2$, and $\norm{D^2F}^2=\sum_{j,k}\norm{\partial_j\partial_kF}^2$ are functions on $Q$, and so are the entries $S_{jk}=\Re\ip{\partial_jF}{\partial_kF}$ of the kinetic stress. Sobolev's inequalities hold for functions with values in a Hilbert space, with the same constants.

\subsection{The energy in a fixed region is bounded}\label{sec:B-energy}

\step{Smeared charges.} The field energy of a point charge is infinite, so we replace the charges by small balls of charge. We fix a radius $0<\varepsilon\le\varepsilon_Q/8$ and a smooth, radial probability density $\sigma_\varepsilon$ supported in the ball $\abs x\le\varepsilon$. The smeared charges of a configuration have the potential $\phi$ and the field $E_\varepsilon$,
\[
\phi=G_l*\sigma_\varepsilon*\Bigl(\sum_RZ_R\,\delta_R-\sum_i\delta_{x_i}\Bigr),\qquad E_\varepsilon=-\nabla\phi ,
\]
and two smeared unit charges have the interaction $G_l^\varepsilon=G_l*\sigma_\varepsilon*\sigma_\varepsilon$. More generally, let $\xi$ be a radial probability density supported in the ball of radius $r<l\varepsilon_Q$, and let
\[
g_\xi=\frac1{\abs\cdot}-\xi*\frac1{\abs\cdot}\ \text{ on }\R^3,\qquad m_\xi=\frac1{\abs{Q_l}}\int_{\R^3}g_\xi .
\]
By Newton's theorem $0\le g_\xi(x)\le1/\abs x$, and $g_\xi(x)=0$ for $\abs x\ge r$. Thus $g_\xi$ is also a function on $Q_l$, and $0\le m_\xi\le Cr^2l^{-3}$. Away from the origin,
\begin{equation}\label{eq:smear}
G_l-G_l*\xi=g_\xi-m_\xi ,
\end{equation}
because both sides have the Laplacian $-4\pi(\delta_0-\xi)$ and mean zero. For $\xi=\sigma_\varepsilon*\sigma_\varepsilon$ this says that smearing changes the interaction only within the distance $2\varepsilon$, up to a constant of order $l^{-3}$.

\begin{lemma}\label{lem:extensive}
There is a constant $C$ such that for every $l$ and every Gibbs state
\begin{equation}\label{eq:B-extensive}
\Bigstate{\sum_i\abs{\nabla_i}^2}+\Bigstate{\int_{Q_l}\abs{E_\varepsilon}^2}\le Cl^3 .
\end{equation}
For every $d>0$ there is $C_d$ such that for every set $O\subset Q_l$ of diameter at most $d$
\begin{equation}\label{eq:B-local}
\Bigstate{\sum_{x_i\in O}\abs{\nabla_i}^2}+\Bigstate{\int_O\abs{E_\varepsilon}^2}\le C_d .
\end{equation}
In particular $\int_Q\norm{\nabla F}^2dx\le C$.
\end{lemma}

\begin{proof}
The free energy of a state $\gamma$ is $\mathcal F(\gamma)=\Tr(H_l\gamma)-\beta^{-1}\mathcal S(\gamma)$, with the entropy $\mathcal S(\gamma)=-\Tr\gamma\log\gamma$. By the Gibbs variational principle $\Gamma$ minimizes it,
\begin{equation}\label{eq:B-gibbs}
\mathcal F(\Gamma)\le\mathcal F(\gamma)
\end{equation}
for every density matrix $\gamma$ of finite kinetic energy on the same space. We bound $\mathcal F(\Gamma)$ from above by a trial state and from below by the two terms of \eqref{eq:B-extensive}.

\step{Upper bound.} We fill plane waves on $Q_l$ with distinct momenta for each spin. The momenta form the lattice $l^{-1}\dual$. So for some $\kappa_0$, and for every $l$, there are at least $ql^3$ momenta with $\abs\kappa\le\kappa_0$, and the kinetic energy is at most $Cl^3$. The density is constant, and $G_l$ and $V$ have mean zero, so the direct repulsion and the attraction of the nuclei vanish. Because $G_l\ge-C/l$, the exchange energy, which is $-\frac12\iint G_l(x-y)\abs{\gamma_1(x,y)}^2$ with the one-particle density matrix $\gamma_1$, is at most $CN/l$. The entropy is zero. Hence $\mathcal F(\Gamma)\le Cl^3$.

\step{Lower bound on the energy.} We split $G_l$ into $G_l^\varepsilon$ and the rest, with \eqref{eq:smear}. For two electrons the rest is at least $-m_\xi$, and all pairs together give at least $-CN^2l^{-3}\ge-Cl^3$. For an electron and a nucleus $R$ it is at least $-Z_R/\abs{x_i-R}$ where $\abs{x_i-R}\le2\varepsilon$, and at least zero elsewhere. A bounded number of the balls of radius $3\varepsilon$ about the nuclei contain a given point. Consequently, Hardy's inequality, applied after a cutoff to each of these balls, shows that all electrons and nuclei together give at least $-\frac18T-CN$. The smeared charges have the energy
\[
\frac1{8\pi}\int_{Q_l}\abs{E_\varepsilon}^2-\frac N2G_l^\varepsilon(0)-\frac12\sum_{R,R'}Z_RZ_{R'}G_l^\varepsilon(R-R') .
\]
The two subtracted terms are the self-energy of the electrons and the energy of the smeared nuclei, which $H_l$ does not contain. The first is at most $Cl^3$. The sum over $R'$ in the second is the potential $V*\sigma_\varepsilon*\sigma_\varepsilon$ at $R$, which is bounded, so the second is at most $Cl^3$ too. Altogether
\begin{equation}\label{eq:B-lower}
H_l\ge\tfrac78T+\frac1{8\pi}\int_{Q_l}\abs{E_\varepsilon}^2-Cl^3 .
\end{equation}

\step{The entropy.} The Gibbs variational principle for the kinetic energy alone, at inverse temperature $\beta/8$, gives $\beta^{-1}\mathcal S(\Gamma)\le\frac18\Tr(T\Gamma)+\beta^{-1}\log\Tr e^{-\beta T/8}$. The trace is at most the trace over all numbers of electrons, so
\[
\log\Tr e^{-\beta T/8}\le2\sum_{\kappa\in l^{-1}\dual}\log\bigl(1+e^{-\beta\abs\kappa^2/16}\bigr)\le2\sum_{\kappa\in l^{-1}\dual}e^{-\beta\abs\kappa^2/16}\le Cl^3 .
\]
The first inequality uses the Pauli principle: at each momentum there is at most one electron of each spin.

\step{Conclusion.} The three bounds together give $\frac34\Tr(T\Gamma)+\frac1{8\pi}\state{\int\abs{E_\varepsilon}^2}\le\mathcal F(\Gamma)+Cl^3\le Cl^3$, which is \eqref{eq:B-extensive}. Each of the $l^3$ translates of a cell carries the same share, and a bounded number of them cover $O$. This gives \eqref{eq:B-local}. Finally $\int_Q\norm{\nabla F}^2$ is $l^{-3}$ times the part of $\state{\sum_i\abs{\nabla_i}^2}$ with $s_i\in\Sigma$.
\end{proof}

\subsection{How we compare states}\label{sec:B-compare}

To show that some configurations are rare, we cut them out of the state $\Gamma$ with a function $f(X)$, change the state that is left, and compare free energies. The next lemma bounds the cost of the cut. For a function $f$ of the positions we write $\abs{\nabla f}^2=\sum_i\abs{\nabla_if}^2$, and $f$ is symmetric if it does not change when electrons are exchanged.

\begin{lemma}[Localization]\label{lem:localization}
\begin{enumerate}
\item Let $f$ be a bounded, real, symmetric Lipschitz function of the positions, and let $H$ be an operator~\eqref{eq:general-hamiltonian}. For $u$ in the domain of $H$ and real $E$, in the sense of quadratic forms,
\[
\ip{fu}{(H-E)fu}=\Re\ip{f^2u}{(H-E)u}+\tfrac12\int\abs{\nabla f}^2\abs u^2\,dX .
\]
\item Let in addition $0\le f\le1$, let $p=\state{f^2}>0$, and let $\gamma=f\Gamma f/p$. For every density matrix $\gamma'$ of finite kinetic energy on the space of $\Gamma$,
\begin{equation}\label{eq:B-cut}
p\,\bigl(\mathcal F(\gamma)-\mathcal F(\gamma')\bigr)\le\beta^{-1}p\log\frac1p+\tfrac12\state{\abs{\nabla f}^2} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) is the IMS formula \citep[Theorem~3.2]{CyconEtAl1987}: we expand $\nabla_i(fu)$, and the potential energy cancels. For part (2) we apply it to $u=\Psi_t$ with $E=E_t$ and sum with the weights:
\[
p\Tr(H_l\gamma)=\sum_tw_tE_t\norm{f\Psi_t}^2+\tfrac12\state{\abs{\nabla f}^2} .
\]
For the entropy let $\eta(x)=-x\log x$. In an orthonormal eigenbasis $(e_j)$ of $p\gamma=f\Gamma f$ the eigenvalues are $\sum_tw_t\abs{\ip{\Psi_t}{fe_j}}^2$, and the squared overlaps add up to at most one. The function $\eta$ is concave with $\eta(0)=0$. Jensen's inequality and Parseval's identity therefore give
\[
p\,\mathcal S(\gamma)+\eta(p)=\sum_j\eta\Bigl(\sum_tw_t\abs{\ip{\Psi_t}{fe_j}}^2\Bigr)\ge\sum_t\eta(w_t)\norm{f\Psi_t}^2 .
\]
Here $\eta(w_t)=\beta w_t(E_t-\mathcal F(\Gamma))$. Together, $p\,\mathcal F(\gamma)\le p\,\mathcal F(\Gamma)+\beta^{-1}\eta(p)+\frac12\state{\abs{\nabla f}^2}$, and \eqref{eq:B-gibbs} gives the claim.
\end{proof}

\subsection{Spreading electrons}\label{sec:B-spread}

When a ball is crowded, we compare the Gibbs state with a state in which the electrons of the ball are spread out. In this section we construct the second state. We first replace $j$ electrons at given points by $j$ electrons in small clouds about these points, and then do this for all the electrons in a ball of the crystal.

\step{Clouds about given points.} We fix a real, radial, smooth function $\upsilon$ supported in the unit ball of $\R^3$, with $\int\upsilon^2=1$. Let $x_1,\dots,x_j\in\R^3$ be points with spins, let $a_1,\dots,a_j>0$, and let
\[
\upsilon_i(x)=a_i^{-3/2}\,\upsilon\Bigl(\frac{x-x_i}{a_i}\Bigr),\qquad\varrho=\sum_i\upsilon_i^2,\qquad J=\sum_ia_i^{-6/5} .
\]
We construct a state $\vartheta$ of $j$ electrons with the given numbers of up and down spins in which every electron lies in the union of the balls $B(x_i,a_i)$, and such that
\begin{equation}\label{eq:B-clouds}
\begin{gathered}
\text{the density of }\vartheta\text{ is }\varrho,\qquad\text{its density of ordered pairs is at most }\varrho(x)\varrho(x'),\\
\text{and its kinetic energy is at most }CJ^{5/3},
\end{gathered}
\end{equation}
where $C$ depends only on $\upsilon$. The bound on the kinetic energy contains the Pauli principle, which forces up the energy where many clouds overlap. The state $\vartheta$ will be a measurable function of the points, the spins, and the radii.

We spread each electron over many orbitals. Let $b=\max(1,8\norm\upsilon_\infty^2)$ and $m_i=\lceil bJa_i^{6/5}\rceil$. We choose $m_i$ different vectors $k$ with entries in $\{0,1,2,\dots\}$ smaller than $m_i^{1/3}$, and consider the $2m_i$ functions
\[
m_i^{-1/2}\,\upsilon_i(x)\cos\frac{\pi k\cdot(x-x_i)}{a_i},\qquad m_i^{-1/2}\,\upsilon_i(x)\sin\frac{\pi k\cdot(x-x_i)}{a_i} .
\]
Let $\mathcal P$ be the sum of the operators $\lvert v\rangle\langle v\rvert$ over all these functions $v$ and all $i$. For each $i$ the squares of the functions add up to $\upsilon_i^2$, so the density of $\mathcal P$ is $\varrho$ and $\Tr\mathcal P=j$. We claim that $0\le\mathcal P\le1$. For a real function $w$ and one $i$, the squared overlaps of $w$ with the two functions for $k$ add up to $(2a_i)^3/m_i$ times the squared modulus of a Fourier coefficient of $\upsilon_iw$ on the cube of side $2a_i$ about $x_i$. By Bessel's inequality the contribution of $i$ to $\ip w{\mathcal Pw}$ is at most $8a_i^3\norm{\upsilon_i}_\infty^2\norm w^2/m_i\le b\norm w^2/m_i$. These add up to at most $\norm w^2$, because $\sum_ib/m_i\le J^{-1}\sum_ia_i^{-6/5}=1$.

The squared gradients of the two functions for $k$ add up to $m_i^{-1}(\abs{\nabla\upsilon_i}^2+\pi^2a_i^{-2}\abs k^2\upsilon_i^2)$, and $\abs k^2\le Cm_i^{2/3}$. Since $Ja_i^{6/5}\ge1$, the kinetic energy of $\mathcal P$ is at most
\[
C\sum_ia_i^{-2}m_i^{2/3}\le CJ^{2/3}\sum_ia_i^{-2+4/5}=CJ^{5/3} .
\]

It remains to realize $\mathcal P$ by states of exactly $j$ electrons. We write $\mathcal P=\sum_h\lambda_h\lvert v_h\rangle\langle v_h\rvert$ with finitely many orthonormal functions $v_h$ and $0<\lambda_h\le1$. We choose random numbers $I_h\in\{0,1\}$ with
\[
\sum_hI_h=j,\qquad\mathbb E\,I_h=\lambda_h,\qquad\mathbb E\,I_hI_k\le\lambda_h\lambda_k\quad(h\ne k) .
\]
To find them we start from the numbers $\lambda_h$. As long as two of them lie strictly between $0$ and $1$, we add $s$ to one and subtract $s$ from the other, where $s$ is random with mean zero and takes the two extreme values that keep both in $[0,1]$. This lowers the expected product of the two by $\mathbb E\,s^2$ and leaves all other expected products as they are. Each step makes one more number an integer. The sum stays $j$, so at the end there is no single number left between $0$ and $1$.

For each outcome we take the Slater determinant of the functions $v_h$ with $I_h=1$ and multiply it by the symmetric function of the spins that is constant on the spin configurations with the given numbers of up and down spins, and zero on the others. The mixture of these states is $\vartheta$. Its one-particle density matrix in space is $\mathcal P$. The density of its ordered pairs is
\[
\sum_{h<k}\mathbb E(I_hI_k)\,\abs{v_h(x)v_k(x')-v_k(x)v_h(x')}^2\le\varrho(x)\varrho(x')-\abs{\mathcal P(x,x')}^2 .
\]
All choices can be made measurable: the functions $v_h$ come from a measurable diagonalization of the matrix of inner products of the original functions, and in each step we take the first two numbers that are not integers.

\step{The electrons in a ball.} We now apply this inside the crystal. Suppose that a state $\gamma$ has no electron in a thin strip about the surface of a ball $B$. Then the electrons in $B$ and those outside are two separate systems, and we can spread the electrons in $B$ without touching the others. An electron at the distance $r$ from the center gets a cloud that stays in $B$. By Newton's theorem its interaction with every charge that lies outside its cloud does not change.

The precise statement is as follows. Let $0<\bar a\le\bar t$, and let $l$ be large enough. Let $y\in Q_l$, $0<\theta<t\le\bar t$, and $\bar N\ge1$, and let $\gamma$ be a density matrix of finite kinetic energy on the space of $\Gamma$. Suppose that in the state $\gamma$, with probability one, no electron has a distance between $t-\theta$ and $t+\theta$ from $y$, and at most $\bar N$ electrons are in $B=B(y,t)$. For the electrons in $B$ let
\begin{gather*}
a_i=\min\bigl\{\bar a,\tfrac12(t-\abs{x_i-y})\bigr\},\qquad\xi_i(x)=a_i^{-3}\,\upsilon(x/a_i)^2,\\
J=\sum_ia_i^{-6/5},\qquad\mathcal G=\sum_{i<k}g_{\xi_i*\xi_k}(x_i-x_k),
\end{gather*}
and let $T_{\mathrm{in}}$ be the kinetic energy of the electrons in $B$ in the state $\gamma$. Then there is a density matrix $\gamma'$ of finite kinetic energy on the same space with
\begin{gather}
\Tr(H_l\gamma')\le\Tr(H_l\gamma)-\tfrac12T_{\mathrm{in}}-\state{\mathcal G}_\gamma+C_\upsilon\Bigstate{J^{5/3}+\sum_ia_i^{-1}}_\gamma+C\bar N ,\label{eq:B-replace-energy}\\
\beta^{-1}\bigl(\mathcal S(\gamma)-\mathcal S(\gamma')\bigr)\le\tfrac12T_{\mathrm{in}}+C\bar N .\label{eq:B-replace-entropy}
\end{gather}
Here $\state\cdot_\gamma$ is the expectation in the state $\gamma$, and $C_\upsilon$ depends only on $\upsilon$. The constant $C$ depends on $\bar a$, $\bar t$, $\beta$, and the crystal, and in \eqref{eq:B-replace-energy} not on $\beta$.

The term $\state{\mathcal G}_\gamma$ is the repulsion that we save. The terms with $J^{5/3}$ and $a_i^{-1}$ are the kinetic energy and the self-energy of the clouds, and it matters below that their constant does not depend on the size of the ball.

\step{The new state.} We work on the full antisymmetric space. It is the sum over $j$ of the spaces of functions with exactly $j$ electrons in $B$. Such a function is determined by its values with the first $j$ electrons in $B$ and the others outside. Multiplying these values by $\binom Nj^{1/2}$, we get an isometry onto the tensor product of the antisymmetric functions of $j$ electrons in $B$ and those of $N-j$ electrons outside. No electron is in the strip, so if we cut a function of the range of $\gamma$ at the surface of $B$, then both parts stay in $H^1$. The kinetic and potential energies of $\gamma$ are therefore the sums of those of its diagonal blocks.

Let $\gamma=\sum_s\mu_s\lvert\varphi_s\rangle\langle\varphi_s\rvert$, and let $\omega$ be a list of positions and spins of $j$ electrons in $B$. The operator $\tau_j(\omega)=\binom Nj\sum_s\mu_s\lvert\varphi_s(\omega,\cdot)\rangle\langle\varphi_s(\omega,\cdot)\rvert$ is the state of the outside electrons when those in $B$ form the list $\omega$, multiplied by the probability density of $\omega$. Let $\vartheta_\omega$ be the state $\vartheta$ constructed above for the list $\omega$ and the radii $a_i$. We set
\[
\gamma'=\bigoplus_j\int\vartheta_\omega\otimes\tau_j(\omega)\,d\omega .
\]
By the choice of $a_i$ the orbitals of $\vartheta_\omega$ are supported in $B(y,t-\theta/2)$. The numbers of up and down spins stay the same, so $\gamma'$ is a state on the space of $\Gamma$. Its kinetic energy is finite, because $a_i\ge\min\{\bar a,\theta/2\}$. In the states $\gamma$ and $\gamma'$ the outside electrons have the same density matrices $\tau_j=\int\tau_j(\omega)\,d\omega$, and we write $\tau=\bigoplus_j\tau_j$.

\step{The entropy.} We show that $\mathcal S(\gamma')\ge\mathcal S(\tau)$ and $\mathcal S(\gamma)\le\mathcal S(\tau)+\frac\beta2T_{\mathrm{in}}+C\bar N$. For the first, $\vartheta_\omega\le1$ implies $\gamma'\le D=\bigoplus_j1\otimes\tau_j$. The logarithm is operator monotone, so for $\delta>0$
\[
-\Tr\gamma'\log(\gamma'+\delta)\ge-\Tr\gamma'\log(D+\delta)=-\Tr\tau\log(\tau+\delta) ,
\]
and we let $\delta$ tend to zero. For the second we extend the functions of the $j$ electrons in $B$ by zero to a cube of side $2\bar t$ about $y$, with periodic boundary conditions. They vanish on the strip, so their kinetic energy does not change. Let $T_1$ be the kinetic energy of one electron with spin in the cube, let $T_{(j)}$ be that of $j$ distinguishable ones, and let $\mathcal Z=\Tr e^{-\beta T_1/2}$, which is finite and at least one. The operator $\bigoplus_j\mathcal Z^{-j}e^{-\beta T_{(j)}/2}\otimes\tau_j$ has trace one. Klein's inequality for $\gamma$ and this operator gives
\[
\mathcal S(\gamma)\le\mathcal S(\tau)+\tfrac\beta2T_{\mathrm{in}}+\bar N\log\mathcal Z ,
\]
because at most $\bar N$ electrons are in $B$. This proves \eqref{eq:B-replace-entropy}.

\step{The energy.} The kinetic energy and all interactions of the outside electrons among themselves and with the nuclei are the same in both states. By \eqref{eq:B-clouds} the kinetic energy in $B$ changes by at most $C_\upsilon\state{J^{5/3}}_\gamma-T_{\mathrm{in}}$. To compare the Coulomb energies we fix the old positions of all electrons and average at the end over their distribution in the state $\gamma$. The electrons in $B$ now have the density $\varrho=\sum_i\xi_i(\cdot-x_i)$. The kernel $G_l+C/l$ is nonnegative, so the bound on pairs in \eqref{eq:B-clouds} shows that their mutual repulsion is at most $\frac12\iint G_l(x-x')\varrho(x)\varrho(x')\,dx\,dx'+Cj/l$. We evaluate every term with \eqref{eq:smear}. For two clouds, $g_{\xi*\xi'}=g_\xi+\xi*g_{\xi'}$, so $m_{\xi*\xi'}=m_\xi+m_{\xi'}$.
\begin{itemize}
\item Two electrons $i,k$ in $B$ now have the energy $G_l(x_i-x_k)-g_{\xi_i*\xi_k}(x_i-x_k)+m_{\xi_i}+m_{\xi_k}$.
\item An electron $i$ in $B$ and an electron outside, at $x$, now have the energy $G_l(x-x_i)+m_{\xi_i}$, because $\abs{x-x_i}\ge t-\abs{x_i-y}\ge2a_i$.
\item An electron $i$ in $B$ and a nucleus $R$ now have the energy $-Z_RG_l(x_i-R)+Z_R\,g_{\xi_i}(x_i-R)-Z_Rm_{\xi_i}$.
\item The self-energy $\frac12(G_l*\xi_i*\xi_i)(0)$ of a cloud is at most $C_\upsilon/a_i+C$ by \eqref{eq:kernel}.
\end{itemize}
If $j$ electrons are in $B$, then the constant $m_{\xi_i}$ appears $j-1$ times from the pairs in $B$, $N-j$ times from the pairs with outside electrons, and $-\sum_RZ_R=-N$ times from the nuclei. In total it appears $-1$ times, so these constants do not raise the energy. The neutrality of the piece is needed here, since the constants come from interactions with charges at every distance. The Coulomb energy therefore rises by at most
\[
-\mathcal G+\sum_{i}\sum_RZ_R\,g_{\xi_i}(x_i-R)+\sum_i\Bigl(\frac{C_\upsilon}{a_i}+C\Bigr) .
\]
The double sum is the attraction by the nuclei that we lose. A term is at most $Z_R/\abs{x_i-R}$, and it is zero unless $\abs{x_i-R}<a_i\le\bar a$. Hence only a bounded number of nuclei contribute. By the Cauchy--Schwarz inequality and Hardy's inequality, $\int\abs v^2/\abs{x-R}\,dx\le2\norm v_2\norm{\nabla v}_2$ for $v\in H^1(\R^3)$. We apply this in each electron in $B$ to the old functions, extended by zero. The double sum then has an expectation of at most $\frac12T_{\mathrm{in}}+C\bar N$ in the state $\gamma$. Adding the kinetic energy, we get \eqref{eq:B-replace-energy}.

\subsection{Electrons do not crowd}\label{sec:B-counts}

\begin{proposition}[Counts]\label{prop:counts}
For every $R>0$ there are $c>0$ and $C$ such that for every $l$, every Gibbs state, and every ball $B$ of radius $R$ in $Q_l$
\[
\bigstate{e^{\,cN_B^{5/4}}}\le C .
\]
\end{proposition}

This is the bound~\eqref{eq:crowding}. In particular it bounds all moments:

\begin{corollary}[Moments]\label{cor:moments}
For all $R,p>0$ there is $C$ such that $\state{N_B^p}\le C$ for every $l$, every Gibbs state, and every ball $B$ of radius $R$ in $Q_l$.
\end{corollary}

It is enough to find one radius $r$ and constants $c,C>0$ such that for all $l$, $y\in Q_l$, and $K\ge0$
\begin{equation}\label{eq:B-tail}
\Pr\bigl(N_{B(y,r)}\ge K\bigr)\le Ce^{-cK^{5/4}} .
\end{equation}
Indeed, if we sum over the integers $K$, then $\exp(\frac c2N_{B(y,r)}^{5/4})$ has a bounded expectation. A ball $B$ of radius $R$ is covered by $M$ balls of radius $r$ with counts $N_1,\dots,N_M$, and $N_B^{5/4}\le(\sum_kN_k)^{5/4}\le M^{1/4}\sum_kN_k^{5/4}$. With Hölder's inequality the proposition follows, with $c/(2M^{5/4})$ in place of $c$.

To prove \eqref{eq:B-tail} we fix a center $y$ and write $N_s$ for the number of electrons in $B(y,s)$. Suppose that $B(y,r)$ holds $K$ electrons. Spreading them over a ball whose radius is a fixed large multiple of $r$ saves a repulsion of order $K^2/r$, at the cost of a kinetic energy of at most $CK^2/r^2$. For a large fixed $r$ the saving wins. Two things, however, can spoil this. The electrons close to the surface of the larger ball have no room to spread, so we choose the surface such that few electrons are near it. And if the larger ball holds many more than $K$ electrons, then the kinetic energy is larger. We leave this case aside and return to it at the end.

\step{The two balls.} We choose $W\ge8$ so large that the potential $\abs\cdot^{-1}*\upsilon^2*\upsilon^2$ is everywhere at most $W/8$. Let $a=(2W+5)r$, let $M$ be a number of balls of radius $r$ that cover $B(y,2a)$, and let $A=2M$. By scaling, $M$ depends only on $W$. Let $r\ge1$. Constants written $C$ do not depend on $r$, $C_r$ may depend on $r$, and neither depends on $K$, $l$, $y$, or the state. We take $l$ so large that $B(y,2a)$ is a Euclidean ball. For $K\ge4$ let
\[
\mathcal C=\{N_r\ge K,\ N_{2a}\le AK\},\qquad\mathcal O=\{N_{2a}\ge AK\},\qquad\text{and}\quad\delta=e^{-K^{5/4}/2} .
\]
In the event $\mathcal C$ the small ball is crowded, and in the event $\mathcal O$ the larger ball is overfull. We show that $\mathcal C$ is rare unless $\mathcal O$ is likely.

\step{The cutoff.} We construct a smooth function $f$ of the positions that keeps most of the event $\mathcal C$, that is small if $B(y,2r)$ holds few electrons, and that vanishes if an electron is near the surface of a certain larger ball. Let $\chi$ be a smooth even function with values in $[0,1]$, one on $[-1,1]$, and zero outside $(-2,2)$. For $s=r$ and $s=a$ let $\tilde N_s=\sum_i\chi(\abs{x_i-y}/s)^2$. This is a smooth count with $N_s\le\tilde N_s\le N_{2s}$ and $\abs{\nabla\tilde N_s}^2\le C\tilde N_s/s^2$. Let $b$ be a smooth decreasing function that is one on $(-\infty,1]$ and zero on $[2,\infty)$, and let $h$ be a smooth function with $h(v)=0$ for $v\le0$, $0\le h'\le1$, and $h(v)\ge v-1$. We set
\[
w=\exp\bigl(-K^{1/4}h(K-\tilde N_r)\bigr)\;b\Bigl(\frac{\tilde N_a}{AK}\Bigr) .
\]
On $\mathcal C$ we have $w=1$. Where $N_{2r}\le K/2$ we have $h(K-\tilde N_r)\ge K/2-1\ge K/4$, and so $w^2\le\delta$. Where $w\ne0$, fewer than $2AK$ electrons are in $B(y,a)$.

\step{The surface.} For $(2W+2)r\le t\le(2W+3)r$ let $d_i=\abs{x_i-y}-t$ be the distance of electron $i$ from the surface of $B(y,t)$, with a sign. Let $\psi(v)=(1+v^2)^{-3/5}$, which is integrable, and let
\[
D_t=\sum_i\chi\Bigl(\frac{d_i}r\Bigr)^2\psi\Bigl(\frac{d_i}\theta\Bigr),\qquad\theta=\frac r{32(1+AK)(1+\int\psi)} .
\]
This sum is large if an electron is near the surface. Only electrons in $B(y,a)$ contribute, and none that is close to $y$. In the average over $t$ in the given interval of length $r$, each electron contributes at most $\frac\theta r\int\psi$. So where $w\ne0$ the average of $D_t$ is at most $\frac1{16}$, and $D_t\le\frac14$ on at least three quarters of the interval. By Fubini's theorem we can fix one $t$ such that
\[
f=w\,b(4D_t)\qquad\text{satisfies}\qquad p=\state{f^2}\ge\tfrac34\state{w^2} .
\]
If $\abs{d_i}\le\theta$ for some $i$, then $D_t\ge2^{-3/5}>\frac12$ and $f=0$. Thus where $f\ne0$, no electron is within the distance $\theta$ of the surface of $B(y,t)$. The properties of $w$ give
\begin{equation}\label{eq:B-cutoff}
\tfrac34\Pr(\mathcal C)\le p,\qquad\bigstate{f^2\one_{\{N_{2r}\le K/2\}}}\le\delta .
\end{equation}

\step{Room to spread.} For the electrons in $B(y,t)$ let $a_i=\min\{Wr,\frac12(t-\abs{x_i-y})\}$, as in Section~\ref{sec:B-spread}. Where $f\ne0$,
\begin{equation}\label{eq:B-radii}
\sum_ia_i^{-6/5}\le C\Bigl(\frac Kr\Bigr)^{6/5},\qquad\sum_ia_i^{-1}\le C\frac{K^{7/6}}r .
\end{equation}
Indeed, an electron with $\abs{d_i}\le r$ has $a_i=\frac12\abs{d_i}$. Since $\abs{d_i}>\theta$, we have $(\theta/\abs{d_i})^{6/5}\le2\psi(d_i/\theta)$. Since $D_t\le\frac12$, these electrons contribute at most $C\theta^{-6/5}$ to the first sum. Each of the others has $a_i\ge r/2$, and there are at most $2AK$ of them. This proves the first bound, and Hölder's inequality gives the second, $\sum_ia_i^{-1}\le(2AK)^{1/6}(\sum_ia_i^{-6/5})^{5/6}$.

\step{The gradient.} The cutoff costs a kinetic energy, and we show that
\begin{equation}\label{eq:B-gradient}
\state{\abs{\nabla f}^2}\le C\frac{K^2}{r^2}\,p+C\Pr(\mathcal O) .
\end{equation}
The exponential in $w$ contributes a gradient whose square is at most $K^{1/2}w^2\abs{\nabla\tilde N_r}^2\le CK^{3/2}r^{-2}w^2$. Since $\abs{\psi'}^2\le C\psi$, we have $\abs{\nabla D_t}^2\le C\theta^{-2}D_t$, and $D_t\le\frac12$ where $b(4D_t)\ne0$. Hence this factor contributes at most $C\theta^{-2}w^2\le CK^2r^{-2}w^2$. The factor $b(\tilde N_a/AK)$ varies only where $AK\le\tilde N_a\le2AK$, which is contained in $\mathcal O$, and the square of its gradient is at most $C$. Taking expectations and using $\state{w^2}\le\frac43p$, we get \eqref{eq:B-gradient}.

\step{The free energy saved.} Suppose $p>0$, and let $\gamma=f\Gamma f/p$. We apply Section~\ref{sec:B-spread} to $\gamma$ with $\bar t=(2W+3)r$, $\bar a=Wr$, $\bar N=2AK$, and the $t$ and $\theta$ above. By \eqref{eq:B-radii} the kinetic energy and the self-energy of the clouds are at most $CK^2/r^2+CK^{7/6}/r$. For the repulsion that we save we count only the pairs in $B(y,2r)$. An electron there has $t-2r\ge2Wr$ and hence $a_i=Wr$. Two such electrons have a distance of at most $4r$, while the potential $\abs\cdot^{-1}*\xi_i*\xi_k$ is at most $(W/8)/(Wr)=1/(8r)$ by the choice of $W$. So each pair contributes at least $\frac1{4r}-\frac1{8r}=\frac1{8r}$ to $\mathcal G$. If $N_{2r}>K/2$, then there are at least $K^2/16$ pairs, because $K\ge4$. By \eqref{eq:B-cutoff} this gives $p\state{\mathcal G}_\gamma=\state{f^2\mathcal G}\ge\frac{K^2}{128r}(p-\delta)$. In the difference of the free energies the terms $\frac12T_{\mathrm{in}}$ of \eqref{eq:B-replace-energy} and \eqref{eq:B-replace-entropy} cancel, and so for large $l$
\begin{equation}\label{eq:B-gain}
p\,\bigl(\mathcal F(\gamma)-\mathcal F(\gamma')\bigr)\ge\frac{K^2}{128r}(p-\delta)-p\Bigl(C\frac{K^2}{r^2}+C_rK^{7/6}\Bigr) .
\end{equation}
The lower bound on $l$ depends on $r$ but not on $K$.

\step{Crowding is rare unless the larger ball is overfull.} We compare \eqref{eq:B-gain} with \eqref{eq:B-cut} and \eqref{eq:B-gradient}. We choose $r$ so large that all terms $Cp\,K^2/r^2$ together are at most $p\,K^2/(512r)$, and then $K_0\ge4$ so large that $C_rK^{7/6}\le K^2/(512r)$ for $K\ge K_0$. From now on $r$ is fixed, and with $g=1/(256r)$ we have for $K\ge K_0$ and large $l$
\[
gK^2p\le\beta^{-1}p\log\frac1p+CK^2\delta+C\Pr(\mathcal O) .
\]
If $p=0$, then this holds with $p\log\frac1p=0$. The maximum of $p\log\frac1p-sp$ over $p\ge0$ is $e^{-1-s}$. With $s=\frac12\beta gK^2$, half of the left side absorbs the entropy up to $\beta^{-1}e^{-\beta gK^2/2}$. We divide by $K^2$ and use the first bound in \eqref{eq:B-cutoff}:
\begin{equation}\label{eq:B-crowded}
\Pr(\mathcal C)\le C\Pr(\mathcal O)+Ce^{-cK^{5/4}} .
\end{equation}
With a larger constant $C$ in the last term, \eqref{eq:B-crowded} holds for all $K\ge4$ and all $l$. Indeed, for $K<K_0$ the left side is at most one, and for the finitely many excluded sizes $l$ the number of electrons is bounded, so that $\mathcal C$ is empty for large $K$.

\step{The larger ball.} Let $P(K)$ be the largest probability of $N_{B(y,r)}\ge K$ over all centers $y$, for one piece and one Gibbs state. If $N_{2a}\ge AK=2MK$, then one of the $M$ balls of radius $r$ that cover $B(y,2a)$ holds at least $2K$ electrons. Hence $\Pr(\mathcal O)\le MP(2K)$. The event $N_r\ge K$ is contained in $\mathcal C\cup\mathcal O$, and \eqref{eq:B-crowded} gives
\[
P(K)\le C_1P(2K)+C_1e^{-cK^{5/4}}\qquad(K\ge4) .
\]
Suppose that $P(2K)\le2C_1e^{-c(2K)^{5/4}}$. Since $(2K)^{5/4}$ exceeds $K^{5/4}$ by a fixed factor, there is $K_1$ such that $2C_1e^{-c(2K)^{5/4}}\le e^{-cK^{5/4}}$ for $K\ge K_1$, and then $P(K)\le2C_1e^{-cK^{5/4}}$. For given $K\ge K_1$ we start this argument at $2^jK>N$, where the probability is zero, and go down to $K$. The constants do not depend on where we start. For $K<K_1$ we enlarge the constant once more. This proves \eqref{eq:B-tail}, and with it Proposition~\ref{prop:counts}. \qed

\subsection{Moving one electron a short distance}\label{sec:B-move}

The bound on second derivatives has three ingredients. Two are at hand: the energy of the electric field in a fixed region is bounded on average (Section~\ref{sec:B-energy}), and so is every power of the number of electrons there (Section~\ref{sec:B-counts}). The third is an estimate for the move of one electron over a short distance, and we prove it in this section. We take an electron near a point $y$ out of a plane wave of momentum $\kappa$ and put it into a smooth orbital $d$ at a distance of order $h$. If only the plane wave mattered, then this move would lower the energy by $\frac12\abs\kappa^2$. The lemma collects everything else that changes in one operator $D_d$ and bounds it.

For an orbital $g$ let $a(g)$ and $a^\dagger(g)$ be the operators that remove and add an electron in $g$. They are bounded with norm $\norm g_2$. Let $e_{\kappa,s}$ be the normalized plane wave on $Q_l$ with momentum $\kappa\in l^{-1}\dual$ and spin $s$, and let $\tau_\kappa=\frac12\abs\kappa^2$ be its kinetic energy. We recall that $T$ is the kinetic energy of all electrons and $T_1=-\frac12\Delta$ that of one.

\step{The data.} Let $0<h\le1$, $y\in Q_l$, $B_0=B(y,4h)$, and $U=B(y,4h+2\varepsilon)$. Let $0\le\chi\le1$ be a smooth function supported in $B(y,2h)$ with $\abs{\nabla\chi}\le C_0h^{-1}$ and $\abs{D^2\chi}\le C_0h^{-2}$. Let $K\ge1$ be an integer, and let $0\le\Xi\le1$ be a smooth, symmetric function of the positions that does not change when an electron moves within $B_0$. Where $\Xi\ne0$, let there be at most $K$ electrons in $B_0$. For each spin $s$ we choose $2K$ orthonormal orbitals $d$ of spin $s$ as copies of one smooth function in disjoint balls in $B_0$ of radius $ch K^{-1/3}$. We write $\av_d$ for the average over them. By scaling,
\begin{equation}\label{eq:B-orbitals}
\norm{T_1d}^2\le Ch^{-4}K^{4/3},\qquad\av_d\abs{d(x)}^2\le Ch^{-3}\,\one_{B_0}(x) .
\end{equation}
With $f=\chi e_{\kappa,s}$, the move and its error are
\[
L_d=a^\dagger(d)\,a(f)\,\Xi,\qquad D_d=[H_l,L_d]+\tau_\kappa L_d .
\]
For a configuration $X$ let $n_\chi=\sum_i\chi(x_i)^2$, let $n_{\nabla\chi}$ be the number of electrons in $\supp\nabla\chi$, and let $q_U$ be the number of electrons in $U$ plus the charges of the nuclei in $U$. Let $\Pi_i(x)$ be the sum of $\abs{q_b}/\abs{x-b}$ over all charges $q_b$ in $U$ other than electron $i$ whose position $b$ is within $2\varepsilon$ of $x$.

\begin{lemma}[Moving one electron]\label{lem:shell}
\begin{enumerate}
\item For $u$ in the domain of $H_l$ and large $l$,
\begin{align}
\sum_{\kappa,s}\av_d\norm{D_du}^2\le{}&C\int\Xi^2\Bigl[\Bigl(\frac{K^{4/3}}{h^4}+Kh^2\Bigl(1+\int_U\abs{E_\varepsilon}^2\Bigr)+\frac{Kq_U^2}{h^2}\Bigr)n_\chi+\frac{n_{\nabla\chi}}{h^4}\Bigr]\abs u^2\,dX\notag\\
&+CK\int\Xi^2\sum_i\chi(x_i)^2\,\Pi_i(x_i)^2\,\abs u^2\,dX\notag\\
&+\frac C{h^2}\int\Xi^2\sum_{x_i\in\supp\nabla\chi}\abs{\nabla_iu}^2\,dX+C\int n_\chi\,\bigabs{[T,\Xi]u}^2\,dX .\label{eq:B-cost}
\end{align}
The constant depends only on $C_0$, $\sigma_\varepsilon$, and the crystal.
\item For every momentum $\kappa$ and spin $s$, the Gibbs state satisfies
\begin{equation}\label{eq:B-transfer}
\tau_\kappa^2\sum_tw_t\norm{a(f)\,\Xi\Psi_t}^2\le4\av_d\sum_tw_t\norm{D_d\Psi_t}^2+\frac{4\tau_\kappa}\beta e^{-\beta\tau_\kappa/4}\av_d\sum_tw_t\norm{L_d^*\Psi_t}^2 .
\end{equation}
\end{enumerate}
\end{lemma}

Part (2) is where thermal equilibrium enters. The weight of a state that is reached by lowering the energy by $\tau_\kappa$ exceeds the old weight by the factor $e^{\beta\tau_\kappa}$, so the move can seldom be possible.

\begin{proof}
\emph{Two facts.}\enspace For every function $w$ of the $N$ electrons, Parseval's identity in the position of the removed electron gives
\begin{equation}\label{eq:B-parseval}
\sum_{\kappa,s}\norm{a(\chi e_{\kappa,s})w}^2=\int n_\chi\,\abs w^2\,dX .
\end{equation}
Moreover, most of the new orbitals are free. Let $w=a(f)\,\Xi u$. By the anticommutation relations $\norm{a^\dagger(d)w}^2=\norm w^2-\norm{a(d)w}^2$. In the state $w$ at most $K$ electrons are left in $B_0$. So by Bessel's inequality $\sum_d\norm{a(d)w}^2\le K\norm w^2$, and the average over the $2K$ orbitals satisfies
\begin{equation}\label{eq:B-free}
\av_d\norm{L_du}^2\ge\tfrac12\norm{a(f)\,\Xi u}^2 .
\end{equation}

\step{Part (2).} For real numbers $\nu$ and $\tau\ge0$ we have $\tau^2\le2(\nu+\tau)^2-2\tau(\nu+\frac\tau4)$, because the difference of the two sides is $2(\nu+\frac\tau2)^2$. We use $v\le\beta^{-1}e^{\beta v}$ for $v=-\nu-\frac\tau4$ and get
\[
\tau^2\le2(\nu+\tau)^2+\frac{2\tau}\beta e^{-\beta\tau/4}e^{-\beta\nu} .
\]
Let $\tau=\tau_\kappa$ and $\nu=E_r-E_t$. We multiply by $w_t\abs{\ip{\Psi_r}{L_d\Psi_t}}^2$ and sum over $r$ and $t$. The function $L_d\Psi_t$ is in $H^2$, since $\Xi$ and $d$ are smooth, so $(\nu+\tau)\ip{\Psi_r}{L_d\Psi_t}=\ip{\Psi_r}{D_d\Psi_t}$. In the Gibbs state $w_te^{-\beta\nu}=w_r$. Therefore
\[
\tau_\kappa^2\sum_tw_t\norm{L_d\Psi_t}^2\le2\sum_tw_t\norm{D_d\Psi_t}^2+\frac{2\tau_\kappa}\beta e^{-\beta\tau_\kappa/4}\sum_rw_r\norm{L_d^*\Psi_r}^2 ,
\]
and \eqref{eq:B-free} gives \eqref{eq:B-transfer}.

\step{Part (1), the kinetic energy.} Let $w=\Xi u$, and let $\mathcal U$ be the potential energy in $H_l$. We have
\[
D_du=a^\dagger(T_1d)\,a(f)w-a^\dagger(d)\,a\bigl((T_1-\tau_\kappa)f\bigr)w+a^\dagger(d)\,a(f)\,[T,\Xi]u+[\mathcal U,a^\dagger(d)a(f)]w .
\]
We bound the square of each term. By \eqref{eq:B-orbitals} and \eqref{eq:B-parseval} the first gives the term with $h^{-4}K^{4/3}$, and the third gives the last term in \eqref{eq:B-cost}. In the second we integrate by parts in the position of the removed electron. Because $T_1e_{\kappa,s}=\tau_\kappa e_{\kappa,s}$, the vectors $-a((T_1-\tau_\kappa)f)w$ are the Fourier coefficients in $x_i$ of
\[
T_{1}(\chi w)-\chi T_{1}w=-\tfrac12(\Delta\chi)\,w-\nabla\chi\cdot\nabla_iw ,
\]
where $\chi$ and its derivatives are taken at $x_i$ and $T_1$ acts on $x_i$. On $\supp\nabla\chi$ we have $\nabla_iw=\Xi\nabla_iu$, because $\Xi$ does not change when electron $i$ moves there. Therefore Parseval's identity gives the term with $n_{\nabla\chi}$ and the term with $\abs{\nabla_iu}^2$.

\step{Part (1), the Coulomb energy.} Let $X^{i\to r}$ be the configuration $X$ with electron $i$ moved to $r$, and let $\delta_i(r)=\mathcal U(X^{i\to r})-\mathcal U(X)$. We claim that
\begin{equation}\label{eq:B-coulomb}
\sum_{\kappa,s}\av_d\norm{[\mathcal U,a^\dagger(d)a(f)]w}^2\le\frac{CK}{h^3}\int\abs{w(X)}^2\sum_i\chi(x_i)^2\int_{B_0}\abs{\delta_i(r)}^2\,dr\,dX .
\end{equation}
The value of $[\mathcal U,a^\dagger(d)a(f)]w$ at a configuration $X'$ is a sum over the electrons $i$ of spin $s$, with the terms
\[
d(x_i')\int\overline{f(x)}\,\bigl(\mathcal U(X')-\mathcal U(X'^{\,i\to x})\bigr)\,w(X'^{\,i\to x})\,dx .
\]
A term vanishes unless $x_i'\in B_0$ and $\Xi\ne0$ at $X'^{\,i\to x}$ for some $x\in B_0$. A move within $B_0$ does not change the number of electrons there, so at most $K$ terms are not zero. We use the Cauchy--Schwarz inequality for the sum over $i$ and Parseval's identity in $x$, and we rename the old position $x_i$ and the new one $r$. With \eqref{eq:B-orbitals} this is \eqref{eq:B-coulomb}.

It remains to bound $\delta_i(r)$ for $x_i\in B(y,2h)$ and $r\in B_0$. We split $G_l$ by \eqref{eq:smear} with $\xi=\sigma_\varepsilon*\sigma_\varepsilon$. The constant $m_\xi$ cancels in $\delta_i$. The part with $g_\xi$ comes only from charges within $2\varepsilon$, which lie in $U$, and it is at most $\Pi_i(x_i)+\Pi_i(r)$. The part with $G_l^\varepsilon$ comes from the smeared charges except electron $i$ itself. It is
\[
(\sigma_\varepsilon*\phi)(x_i)-(\sigma_\varepsilon*\phi)(r)+G_l^\varepsilon(0)-G_l^\varepsilon(r-x_i) .
\]
The function $G_l^\varepsilon$ is even with bounded second derivatives, so the last two terms contribute at most $C\abs{r-x_i}^2\le Ch$. The gradient of $\sigma_\varepsilon*\phi$ at a point is at most $\norm{\sigma_\varepsilon}_2$ times the $L^2$ norm of $E_\varepsilon$ on the ball of radius $\varepsilon$ about it. The segment from $x_i$ to $r$ lies in $B_0$ and has a length of at most $6h$. Hence the first two terms contribute at most $Ch(\int_U\abs{E_\varepsilon}^2)^{1/2}$. This is where the short distance helps. Altogether
\[
\abs{\delta_i(r)}^2\le Ch^2\Bigl(1+\int_U\abs{E_\varepsilon}^2\Bigr)+C\,\Pi_i(x_i)^2+C\,\Pi_i(r)^2 .
\]
We integrate over $r\in B_0$ and multiply by $Kh^{-3}$. The first two terms give the terms with $Kh^2$ and with $\Pi_i(x_i)^2$ in \eqref{eq:B-cost}. For the last one, the Cauchy--Schwarz inequality gives $\Pi_i(r)^2\le q_U\sum_b\abs{q_b}\abs{r-b}^{-2}$, and $\int_{B_0}\abs{r-b}^{-2}dr\le16\pi h$ for every $b$. This gives the term with $Kq_U^2h^{-2}$.
\end{proof}

\subsection{The state has two derivatives}\label{sec:B-hessian}

\begin{theorem}[Second derivatives]\label{thm:hessian}
For every integer $m\ge1$ and every $R>0$ there are $C$ and $l_0$ such that for $l\ge l_0$, every Gibbs state, and every ball $B$ of radius $R$ in $Q_l$
\begin{equation}\label{eq:B-hessian}
\sum_tw_t\int(1+N_B)^m\sum_{x_i\in B}\Bigl(\abs{\Psi_t}^2+\abs{\nabla_i\Psi_t}^2+\abs{\Delta_i\Psi_t}^2\Bigr)\,dX\le C .
\end{equation}
\end{theorem}

Every ball is contained in larger ones, and the left side grows with $B$. So the electron $i$ and the electrons that we count may also be taken from different regions of bounded size. Dropping the weight, we get the estimate~\eqref{eq:two-derivatives} of the main text:

\begin{corollary}\label{cor:hessian}
For large $l$ and every Gibbs state, $\int_Q\norm{D^2F(x)}^2\,dx\le C$.
\end{corollary}

\begin{proof}
On the torus $Q_l$ the squares of all second derivatives in $x_i$ have the same integral as $\abs{\Delta_i\Psi_t}^2$, by two integrations by parts. Therefore the integral of $\norm{D^2F}^2$ is at most $l^{-3}\sum_tw_t\sum_i\norm{\Delta_i\Psi_t}^2$. Let $B$ be a ball that contains a cell. Its $l^3$ translates cover $Q_l$, and we apply the theorem to each of them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hessian}]
We write $[f]=\sum_tw_t\int f(\Psi_t,X)\,dX$, where $f$ is an expression in a function $u$ and its derivatives, and $u=\Psi_t$ in the bracket. Let $B=B(y,R)$ and
\[
A(y)=\Bigl[(1+N_B)^m\sum_{x_i\in B}\abs{\Delta_iu}^2\Bigr] .
\]
For each $l$ the supremum $A^*$ of $A(y)$ over $y$ is finite by \eqref{eq:B-finite}, since $N_B\le N$. We choose $b\ge R+10+4\varepsilon$ and set $U=B(y,2b)$. We write $n=N_U$ for the number of electrons in $U$ and
\[
Y(u)=\sum_{x_i\in U}\abs{\nabla_iu}^2 .
\]
The proof has two halves. The first bounds second derivatives by first derivatives:
\begin{equation}\label{eq:B-first}
A(y)\le C+C\bigl[(1+n)^{2m+2}\,Y(u)\bigr] .
\end{equation}
The second bounds the right side by $C(1+\sqrt{A^*})$. Since $A^*$ is finite, the two together bound $A^*$. By Corollary~\ref{cor:moments} every term $[(1+n)^k\abs u^2]$ with a fixed $k$ is bounded, and we use this throughout.

\step{Sorting by the number of electrons.} Let $\chi_b$ be a smooth function with values in $[0,1]$ that is one on $B(y,b)$ and supported in $U$, and let $\tilde N=\sum_i\chi_b(x_i)$. Let $0\le g\le1$ be a smooth function on $[0,\infty)$ that is one on $[1,2]$ and zero outside $[\frac12,4]$. For $j=0,1,2,\dots$ let
\[
K=4\cdot2^j,\qquad\Xi_K=g\bigl(2^{-j}(1+\tilde N)\bigr),\qquad h=K^{-(m+2)/2} .
\]
At every configuration some $\Xi_K$ is one, and at most three are not zero. Where $\Xi_K\ne0$, we have $K/8\le1+\tilde N\le K$. Thus there are at most $K$ electrons in $B(y,b)$ there, and $K\le8(1+n)$. The larger the number of electrons, the shorter is the distance $h$. We shall see that this power of $K$ is the right one.

We cover $B$ by cubes of side $h$ from a grid. For each cube let $\chi$ be a smooth function with values in $[0,1]$ that is one in a neighborhood of the cube, supported within $2h$ of its center $y'$, with $\abs{D^k\chi}\le Ch^{-k}$ for $k=1,2$. A bounded number of the supports contain a given point. For every cube the ball $B(y',4h+3\varepsilon)$ lies in $B(y,b)$, where $\chi_b=1$. So $\Xi_K$ does not change when an electron moves within $B(y',4h)$, and Lemma~\ref{lem:shell} applies with the center $y'$ and with $\Xi=\Xi_K$.

\step{Fourier series.} Let $f=\chi e_{\kappa,s}$. Since $-\frac12\Delta e_{\kappa,s}=\tau_\kappa e_{\kappa,s}$, Parseval's identity in the position of the removed electron gives
\[
\sum_{\kappa,s}\tau_\kappa^2\,\norm{a(f)\,\Xi_Ku}^2=\tfrac14\sum_i\int\bigabs{\Delta_i\bigl(\chi(x_i)\,\Xi_Ku\bigr)}^2\,dX .
\]
If $x_i$ lies in the cube, then $\chi=1$ near $x_i$ and $\Xi_K$ does not depend on $x_i$, so the integrand is $\Xi_K^2\abs{\Delta_iu}^2$. At each configuration we use a $K$ with $\Xi_K=1$, and there $1+N_B\le1+\tilde N\le K$. If we sum over all cubes and all $K$, then
\begin{equation}\label{eq:B-fourier}
A(y)\le4\sum_KK^m\sum_\chi\sum_{\kappa,s}\tau_\kappa^2\sum_tw_t\norm{a(f)\,\Xi_K\Psi_t}^2 .
\end{equation}
Here and below $\sum_\chi$ is the sum over the cubes. Where $\Xi_K\ne0$ we have
\begin{equation}\label{eq:B-overlap}
\sum_\chi n_\chi\le CK,\qquad\sum_\chi n_{\nabla\chi}\le CK .
\end{equation}

\step{Small momenta.} The terms in \eqref{eq:B-fourier} with $\tau_\kappa\le K$ are at most $C\sum_KK^{m+2}[K\,\Xi_K^2\abs u^2]\le C[(1+n)^{m+3}\abs u^2]\le C$, by \eqref{eq:B-parseval} and \eqref{eq:B-overlap}.

\step{Large momenta.} For $\tau_\kappa>K$ we use \eqref{eq:B-transfer}. We consider its last term first. Since $\Xi_K$ commutes with $a^\dagger(d)a(f)$, we have $\norm{L_d^*\Psi_t}\le\norm f_2\norm{\Xi_K\Psi_t}$, and $\sum_\chi\norm f_2^2=\abs{Q_l}^{-1}\sum_\chi\int\chi^2\le C\abs{Q_l}^{-1}$. The factor $K^me^{-\beta\tau_\kappa/8}$ is bounded for $\tau_\kappa>K$. Hence the last term contributes at most
\[
\frac C{\abs{Q_l}}\sum_\kappa\tau_\kappa e^{-\beta\tau_\kappa/8}\ \sum_K\state{\Xi_K^2}\le C ,
\]
because the momenta form the lattice $l^{-1}\dual$ and at most three of the $\Xi_K$ are not zero. What remains is
\[
16\sum_KK^m\sum_\chi\sum_{\kappa,s}\av_d\sum_tw_t\norm{D_d\Psi_t}^2 ,
\]
and we insert \eqref{eq:B-cost} for $u=\Psi_t$. We use \eqref{eq:B-overlap}, $h=K^{-(m+2)/2}$, $K\le8(1+n)$, and $q_U\le C(1+n)$ in turn.
\begin{itemize}
\item \emph{The new orbitals and the cutoffs $\chi$.} The terms with $h^{-4}K^{4/3}n_\chi$ and $h^{-4}n_{\nabla\chi}$ give at most $CK^{m+1}K^{4/3}h^{-4}\abs u^2=CK^{3m+19/3}\abs u^2$, which is a moment of the count. The term with $h^{-2}\abs{\nabla_iu}^2$ gives $K^mh^{-2}=K^{2m+2}$ times $Y(u)$.
\item \emph{The cutoff $\Xi_K$.} We have $[T,\Xi_K]u=-\sum_i(\frac12(\Delta_i\Xi_K)u+\nabla_i\Xi_K\cdot\nabla_iu)$. The derivatives of $\Xi_K$ are bounded and vanish unless $x_i\in U$. Therefore $\abs{[T,\Xi_K]u}^2\le C(n^2\abs u^2+n\,Y(u))$, and with $K^m\sum_\chi n_\chi\le CK^{m+1}$ we get a moment and $(1+n)^{m+2}Y(u)$.
\item \emph{The field.} This term gives $K^m\cdot Kh^2\cdot K=K^{m+2}h^2=1$ times $\Xi_K^2(1+\int_U\abs{E_\varepsilon}^2)\abs u^2$. This is the reason for the choice of $h$: Lemma~\ref{lem:extensive} bounds the field energy, but not its product with a power of the count. The sum over $K$ is at most $C(1+\state{\int_U\abs{E_\varepsilon}^2})\le C$.
\item \emph{Charges near the new position.} The term with $Kq_U^2h^{-2}n_\chi$ gives at most $CK^{m+2}h^{-2}(1+n)^2\abs u^2=CK^{2m+4}(1+n)^2\abs u^2$, a moment of the count.
\item \emph{Charges near the old position.} Let $\zeta$ be a smooth cutoff that is one on the supports of all the functions $\chi$ and supported in $B(y,b)$. The term with $\Pi_i(x_i)^2$ gives at most
\[
C(1+n)^{m+1}\sum_i\zeta(x_i)^2\,\Pi_i(x_i)^2\,\abs u^2 ,
\]
where $\Pi_i$ now contains all charges in $U$. We fix all electrons except $i$, and let $n_i$ be the number of the others in $U$. If $x_i\in U$, then $n=n_i+1$. By the Cauchy--Schwarz inequality $\Pi_i(x_i)^2$ is at most $C(1+n_i)$ times the sum of $\abs{q_b}\abs{x_i-b}^{-2}$, and Hardy's inequality in $x_i$ gives
\[
\int\Pi_i(x_i)^2\,\abs{\zeta(x_i)u}^2\,dx_i\le C(1+n_i)^2\int\bigabs{\nabla_i(\zeta(x_i)u)}^2\,dx_i .
\]
We restore the other electrons and sum over $i$. This gives $(1+n)^{m+3}Y(u)$ and a moment of the count.
\end{itemize}
Every power of $1+n$ in front of $Y(u)$ is at most $2m+2$, since $m\ge1$. This proves \eqref{eq:B-first}.

\step{First derivatives by second derivatives.} Let $\zeta$ now be a smooth function with values in $[0,1]$ that is one on $U$ and supported in $U'=B(y,4b)$, let $n'=N_{U'}$ and $k=2m+2$, and let $b_i=\zeta(x_i)(1+\sum_j\zeta(x_j))^k$. Then $[(1+n)^kY(u)]\le[\sum_ib_i\abs{\nabla_iu}^2]$, and integration by parts gives
\[
\Bigl[\sum_ib_i\abs{\nabla_iu}^2\Bigr]=\Bigl[-\sum_ib_i\Re(\bar u\,\Delta_iu)+\tfrac12\sum_i(\Delta_ib_i)\abs u^2\Bigr] .
\]
The functions $b_i$ and $\Delta_ib_i$ are at most $C(1+n')^k$ and vanish unless $x_i\in U'$. Hence the last term is a moment of the count. In the first term we use the Cauchy--Schwarz inequality and get
\[
\bigl[(1+n)^kY(u)\bigr]\le C+C\bigl[n'(1+n')^{2k}\abs u^2\bigr]^{1/2}\Bigl[\sum_{x_i\in U'}\abs{\Delta_iu}^2\Bigr]^{1/2}\le C\bigl(1+\sqrt{A^*}\bigr) .
\]
In the last step we covered $U'$ by a bounded number of balls of radius $R$. With \eqref{eq:B-first} this gives $A^*\le C(1+\sqrt{A^*})$ for large $l$. So $A^*\le C$, and then $[(1+n)^kY(u)]\le C$. This bounds the terms with second and first derivatives in \eqref{eq:B-hessian}. The remaining term is a moment of the count.
\end{proof}

\subsection{The forces balance}\label{sec:B-forces}

\begin{lemma}\label{lem:density-regular}
For large $l$ and every Gibbs state,
\[
\rho\le C\ \text{ on }Q,\qquad\norm{\Delta\rho}_{L^2(Q)}\le C,\qquad\norm{\dv S}_{L^{3/2}(Q)}\le C .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:extensive} and Corollary~\ref{cor:hessian} the function $F$ is bounded in $H^2$ on a fixed neighborhood of the cell. By Sobolev's inequalities $\norm F\le C$, and $\norm{\nabla F}$ is bounded in $L^6$. The claims follow from Hölder's inequality, since $\rho=\norm F^2$,
\[
\Delta\rho=2\Re\ip F{\Delta F}+2\norm{\nabla F}^2 ,
\]
and $(\dv S)_k=\Re\ip{\Delta F}{\partial_kF}+\sum_j\Re\ip{\partial_jF}{\partial_j\partial_kF}$ is a sum of products of a function in $L^2$ and one in $L^6$.
\end{proof}

It follows that $\nabla\rho$ is bounded in $L^6(Q)$, because $\nabla\rho=2\Re\ip F{\nabla F}$.

In a stationary state the force on the electrons at each point is balanced by the kinetic stress. To state this exactly, let
\begin{equation}\label{eq:B-pair-force}
P(x)=\Bigl\langle F(x),\ \sum_{j\ne i}\nabla G_l(x+\gamma-x_j)\,F(x)\Bigr\rangle ,
\end{equation}
where the sum multiplies the component $F(x)_{t,i,\gamma,s}$. This is the gradient of the repulsion between the held electron and the others, averaged over their positions. The held electron has its spin in $\Sigma$, and the others have either spin.

\begin{lemma}[Force balance]\label{lem:force-balance}
Let the piece be in a mixture $\sum_tw_t\lvert\Psi_t\rangle\langle\Psi_t\rvert$ of eigenfunctions of $H_l$ with $\sum_tw_t\norm{\Psi_t}_{H^2}^2<\infty$. In the sense of distributions on $Q$,
\[
\tfrac14\nabla\Delta\rho=\dv S-\rho\,\nabla V+P .
\]
\end{lemma}

By \eqref{eq:B-finite} the lemma applies to every Gibbs state. This is the force balance~\eqref{eq:force-balance}.

\begin{proof}
Let $\mathcal X$ be a smooth $\Lambda$-periodic vector field. We move one electron along $\mathcal X$ and use that an eigenfunction does not change its energy to first order. Fix $t$, an electron $i$, and a spin $s\in\Sigma$, and let $\psi$ be $\Psi_t$ with $s_i=s$. The Hamiltonian does not act on the spins, so $H_l\psi=E_t\psi$. The operator
\[
\mathcal A=\mathcal X(x_i)\cdot\nabla_i+\tfrac12(\dv\mathcal X)(x_i)
\]
is antisymmetric, so $\ip\psi{\mathcal A\psi}$ is imaginary, and $\Re\ip{H_l\psi}{\mathcal A\psi}=E_t\Re\ip\psi{\mathcal A\psi}=0$. We compute the parts of $H_l$. For $j\ne i$ the derivative $\nabla_j$ commutes with $\mathcal A$, so $\Re\ip{-\frac12\Delta_j\psi}{\mathcal A\psi}=\frac12\Re\ip{\nabla_j\psi}{\mathcal A\nabla_j\psi}=0$. For electron $i$ we integrate by parts:
\[
2\Re\ip{-\tfrac12\Delta_i\psi}{\mathcal A\psi}=\sum_{j,k}\int\partial_j\mathcal X_k\,\Re(\partial_j\bar\psi\,\partial_k\psi)\,dX-\tfrac14\int\Delta(\dv\mathcal X)\,\abs\psi^2\,dX ,
\]
with $\mathcal X$ and all derivatives taken in $x_i$. The terms in which $\mathcal X$ is not differentiated have canceled, because $\frac12\mathcal X\cdot\nabla\abs{\nabla\psi}^2+\frac12(\dv\mathcal X)\abs{\nabla\psi}^2$ is a divergence. This holds for smooth $\psi$, and for $\psi\in H^2$ by approximation. For the potential energy $\mathcal U$,
\[
2\Re\ip{\mathcal U\psi}{\mathcal A\psi}=\int\mathcal U\,\dv_i\bigl(\mathcal X\abs\psi^2\bigr)\,dX=-\int\mathcal X(x_i)\cdot\nabla_i\mathcal U\,\abs\psi^2\,dX .
\]
The last integral converges, because near each pole $\nabla_i\mathcal U$ grows at most like the inverse square of the distance, and Hardy's inequality applies. We have $\nabla_i\mathcal U=-\nabla V(x_i)+\sum_{j\ne i}\nabla G_l(x_i-x_j)$.

The three parts add up to zero. We multiply by $w_t/l^3$, sum over $t$, $i$, and $s\in\Sigma$, and split the integral over $x_i\in Q_l$ into integrals over the cells. The sums converge because $\sum_tw_t\norm{\Psi_t}_{H^2}^2$ is finite. The result is
\[
\int_Q\sum_{j,k}\partial_j\mathcal X_k\,S_{jk}\,dx-\tfrac14\int_Q\Delta(\dv\mathcal X)\,\rho\,dx+\int_Q\mathcal X\cdot(\rho\,\nabla V-P)\,dx=0 ,
\]
which is the claim, tested against $\mathcal X$.
\end{proof}

\begin{lemma}\label{lem:pair-force}
For large $l$ and every Gibbs state, $\norm P_{L^{3/2}(Q)}\le C$.
\end{lemma}

\begin{proof}
We split $G_l=G_l^\varepsilon+g$ as in Section~\ref{sec:B-energy}, and $P=P_{\mathrm{near}}+P_{\mathrm{far}}$ accordingly. By \eqref{eq:smear} the gradient $\nabla g$ vanishes at distances above $2\varepsilon$, and below it is at most $\abs{\nabla g(x)}\le\abs x^{-2}$, by Newton's theorem.

\step{The electrons nearby.} The force between two electrons grows like the inverse square of their distance, and we bound it by derivatives in the position of the second one. We hold two electrons, and consider the family
\[
F_2(x,x')_{t,i,j,\gamma}=\sqrt{w_t/l^3}\;\Psi_t\big|_{x_i=x+\gamma,\ x_j=x'+\gamma}\qquad(i\ne j,\ \gamma\in\Lambda/l\Lambda)
\]
of functions of the other electrons and of all spins, in the Hilbert space of square-summable families. Then
\[
\abs{P_{\mathrm{near}}(x)}\le\int_{\abs{x-x'}\le2\varepsilon}\frac{\norm{F_2(x,x')}^2}{\abs{x-x'}^2}\,dx' .
\]
Let $\zeta$ be a smooth cutoff function of $x-x'$ that is one for $\abs{x-x'}\le2\varepsilon$ and zero for $\abs{x-x'}\ge4\varepsilon$. Let $\chi$ be a smooth function with compact support in $\R^3$ that is one on a bounded cell, which we identify with $Q$. We set $\Omega(x,x')=\chi(x)\,\zeta(x-x')\,F_2(x,x')$. For $x\in Q$ Hardy's inequality in $x'$ and an integration by parts give
\begin{equation}\label{eq:B-near}
\abs{P_{\mathrm{near}}(x)}\le4\int\norm{\nabla_{x'}\Omega(x,x')}^2\,dx'\le4\,\norm{\Omega(x,\cdot)}_{L^2}\,\norm{\Delta_{x'}\Omega(x,\cdot)}_{L^2} .
\end{equation}
We claim that $\Omega$, $\Delta_x\Omega$, and $\Delta_{x'}\Omega$ are bounded in $L^2(\R^3\times\R^3)$. Let $B$ be a ball in $\R^3$ that contains all $x$ and $x'$ in the support of $\Omega$. If $x_i=x+\gamma$ and $x_j=x'+\gamma$ lie in the translate $B+\gamma$, then $x_j$ is one of the electrons counted by $N_{B+\gamma}$. So
\[
\int_{B\times B}\norm{\Delta_xF_2(x,x')}^2\,dx\,dx'\le\frac1{l^3}\sum_\gamma\sum_tw_t\int N_{B+\gamma}\sum_{x_i\in B+\gamma}\abs{\Delta_i\Psi_t}^2\,dX\le C
\]
by Theorem~\ref{thm:hessian} with $m=1$. In the same way $F_2$ and $\nabla_xF_2$ are bounded in $L^2(B\times B)$, and by symmetry so are $\nabla_{x'}F_2$ and $\Delta_{x'}F_2$. The product rule proves the claim.

So $x\mapsto\Omega(x,\cdot)$ is bounded in $H^2(\R^3)$ with values in $L^2$. By Sobolev's inequality the first factor on the right side of \eqref{eq:B-near} is bounded uniformly in $x$, and the second is bounded in $L^2$. Hence $P_{\mathrm{near}}$ is bounded in $L^2(Q)$, and hence in $L^{3/2}(Q)$.

\step{The electrons far away.} The sum $\sum_{j\ne i}\nabla G_l^\varepsilon(x_i-x_j)$ is the average of the field of the other smeared electrons over the smeared electron $i$. We compare it with the field $E_\varepsilon$ of all charges. Electron $i$ exerts no force on itself, because $\nabla G_l^\varepsilon$ is odd, and the field of the smeared nuclei is a fixed bounded function. Hence
\[
\Bigabs{\sum_{j\ne i}\nabla G_l^\varepsilon(x_i-x_j)}\le C+C\Bigl(\int_{B(x_i,\varepsilon)}\abs{E_\varepsilon}^2\Bigr)^{1/2} .
\]
In \eqref{eq:B-pair-force} we integrate this force over a measure of total mass $\rho(x)\le C$. By Hölder's inequality $\abs{P_{\mathrm{far}}(x)}^{3/2}$ is at most $C$ times the integral of the power $\frac32$ of the force. For $\gamma\in\Lambda/l\Lambda$ let $Q_\gamma$ be the corresponding cell of the piece, let $n_\gamma$ be the number of electrons in $Q_\gamma$, and let $\mathcal E_\gamma$ be the integral of $\abs{E_\varepsilon}^2$ over the $\varepsilon$-neighborhood of $Q_\gamma$. We integrate over $x\in Q$ and use Hölder's inequality with the exponents $4$ and $\frac43$:
\[
\int_Q\abs{P_{\mathrm{far}}}^{3/2}dx\le\frac C{l^3}\sum_\gamma\bigstate{n_\gamma\,(1+\mathcal E_\gamma)^{3/4}}\le\frac C{l^3}\sum_\gamma\state{n_\gamma^4}^{1/4}\,\state{1+\mathcal E_\gamma}^{3/4}\le C .
\]
The last step uses Corollary~\ref{cor:moments} and Lemma~\ref{lem:extensive}.
\end{proof}

\begin{proposition}[The integrated cusp condition on a piece]\label{prop:cusp}
For large $l$ and every Gibbs state, $\norm{\Delta\rho+4V\rho}_{L^3(Q)}\le C$.
\end{proposition}

\begin{proof}
Let $f=\Delta\rho+4V\rho$, which is in $L^2(Q)$ by Lemmas~\ref{lem:nuclear} and~\ref{lem:density-regular}. The gradient of $V$ is integrable, because near a nucleus it grows like the inverse square of the distance. Since $\rho$ is bounded, $\nabla\rho\in L^6$, and $V\in L^2$, the product rule gives $\rho\,\nabla V=\nabla(V\rho)-V\nabla\rho$. So Lemma~\ref{lem:force-balance} reads
\[
\tfrac14\nabla f=\dv S+V\nabla\rho+P .
\]
This is \eqref{eq:force-balance-left}. Each term on the right side is bounded in $L^{3/2}(Q)$: the first by Lemma~\ref{lem:density-regular}, the second because $V\in L^2$ and $\nabla\rho$ is bounded in $L^6$, and the third by Lemma~\ref{lem:pair-force}. The Sobolev--Poincaré inequality bounds $f$ in $L^3(Q)$ up to its mean. The mean of $f$ is that of $4V\rho$, because $\int_Q\Delta\rho=0$, and it is bounded, since $\rho$ is.
\end{proof}

\subsection{The limit}\label{sec:B-limit}

\begin{proof}[Proof of Proposition~\ref{prop:limit}]
The measures $\rho\,dx$ are positive with a total mass of at most $q$ on the compact space $Q$. Every sequence of sizes therefore has a subsequence along which they converge in their averages, and density limits exist. Along a further subsequence the densities of spin up and of spin down converge too. So every density limit for both spins is the sum of a limit for spin up and a limit for spin down.

Let $\nu$ be a density limit along the sizes $l_1<l_2<\cdots$, and let $\rho_j$ be the density at size $l_j$. By Lemma~\ref{lem:density-regular} the $\rho_j$ are bounded in $H^2(Q)$ for large $j$, which is compactly embedded in the continuous functions. Hence a subsequence converges uniformly to a continuous function $n$, and $\nu=n\,dx$. Since $\nu$ determines $n$, the whole sequence converges uniformly to $n$. The functions $\Delta\rho_j$ are bounded in $L^2$ and $\Delta\rho_j+4V\rho_j$ in $L^3$, by Proposition~\ref{prop:cusp}. So a subsequence of each converges weakly. In the sense of distributions they converge to $\Delta n$ and $\Delta n+4Vn$, because $V\rho_j$ converges to $Vn$ in $L^2$. These limits are therefore in $L^2$ and in $L^3$.
\end{proof}

%% file: appendix-c.tex
\section{The same estimates for ground states}
\label{app:ground}

This appendix proves Theorem~\ref{thm:derivatives} for ground states. It also bounds the energy of the other electrons from below when one electron is held at a point, which Appendices~\ref{app:regularity} to~\ref{app:contact} use.

Let $E_0$ be the lowest eigenvalue of $H_l$ on the antisymmetric functions of $N$ electrons, with both spins free. A \emph{ground state} of the piece is a mixture $\Gamma=\sum_tw_t\lvert\Psi_t\rangle\langle\Psi_t\rvert$ of orthonormal eigenfunctions of energy $E_0$ that commutes with the translation of all electrons by every vector of $\Lambda$. The last condition is no restriction. Averaging a mixture over these translations changes neither its energy nor its density $\rho$, which is an average over the cells. We use the notation of Appendix~\ref{app:pieces} with the ground state in place of the Gibbs state, and $\Sigma$ contains both spins.

\begin{proposition}\label{prop:ground-limit}
Density limits of ground states exist. Every density limit $n$ of ground states is a continuous function with $\Delta n\in L^2$ and $\Delta n+4Vn\in L^3$.
\end{proposition}

\subsection*{Outline of the proof}

The Gibbs state enters the proofs of Appendix~\ref{app:pieces} through two inequalities, and both become simpler in a ground state. The first compares its free energy with that of another state. Because every state has at least the energy $E_0$, the entropy drops out of it. The second says that moving one electron seldom releases a large energy. In a ground state no move can release energy at all, and the thermal term disappears. The rest of the proofs does not change.

The bound for one held electron comes from the same principle. Putting an electron into an empty shell about the point $z$, we get a state of all $N$ electrons, whose energy is at least $E_0$. By Newton's theorem, an electron inside the shell repels the new electron less than it would repel an electron at $z$, and one outside the shell repels it, on average, equally. On average, then, the potential energy of the electron in the shell is at most its potential energy at $z$. The energy with the electron held at $z$ is therefore at least $E_0$, up to the kinetic energy of the shell.

\subsection{Two inequalities}\label{sec:C-inequalities}

\begin{lemma}\label{lem:ground-exist}
For every $l$ a ground state exists. For each $l$ the eigenfunctions of energy $E_0$ form a finite-dimensional space of $H^2$ functions, and the density $\rho$ of every ground state is continuous.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:selfadjoint} the space $\mathcal E$ of these eigenfunctions is finite-dimensional and contained in $H^2$. The translations by vectors of $\Lambda$ commute with $H_l$ and map $\mathcal E$ to itself, so the normalized projection onto $\mathcal E$ is a ground state. The family $F$ of a ground state is then in $H^2$ in the position of the held electron, and by Sobolev's inequality it is continuous. So $\rho=\norm F^2$ is continuous.
\end{proof}

\begin{lemma}[Localization]\label{lem:ground-localization}
Let $0\le f\le1$ be a symmetric Lipschitz function of the positions, and let $\Gamma$ be a ground state with $p=\state{f^2}>0$. Let $\gamma=f\Gamma f/p$. For every density matrix $\gamma'$ of $N$ electrons with finite kinetic energy,
\[
p\,\bigl(\Tr(H_l\gamma)-\Tr(H_l\gamma')\bigr)\le\tfrac12\state{\abs{\nabla f}^2} .
\]
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:localization}(1) to $u=\Psi_t$ with $E=E_0$ and sum with the weights $w_t$. This gives $p\Tr(H_l\gamma)=pE_0+\frac12\state{\abs{\nabla f}^2}$, and $\Tr(H_l\gamma')\ge E_0$.
\end{proof}

\begin{lemma}[Moving one electron]\label{lem:ground-shell}
In the setting of Lemma~\ref{lem:shell}, every ground state satisfies, for every momentum $\kappa$ and spin $s$,
\begin{equation}\label{eq:C-transfer}
\tau_\kappa^2\sum_tw_t\norm{a(f)\,\Xi\Psi_t}^2\le2\av_d\sum_tw_t\norm{D_d\Psi_t}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Since $H_l\Psi_t=E_0\Psi_t$, we have $D_d\Psi_t=(H_l-E_0+\tau_\kappa)L_d\Psi_t$. The operator $H_l-E_0$ is nonnegative, so $\tau_\kappa\norm{L_d\Psi_t}\le\norm{D_d\Psi_t}$. The claim follows from \eqref{eq:B-free}.
\end{proof}

\subsection{The estimates on finite pieces}\label{sec:C-estimates}

\begin{proposition}\label{prop:ground-estimates}
The following bounds hold for all ground states, with constants that do not depend on the size $l$, on the ground state, or on the position of the balls and sets.
\begin{enumerate}
\item \emph{Counts.} For every $R>0$ there are $c>0$ and $C$ such that $\state{\exp(cN_B^{5/4})}\le C$ for every $l$ and every ball $B$ of radius $R$.
\item \emph{Density.} For large $l$, $\rho\le C$ and $\norm{\Delta\rho}_{L^2(Q)}\le C$.
\item \emph{Integrated cusp condition.} For large $l$, $\norm{\Delta\rho+4V\rho}_{L^3(Q)}\le C$.
\item \emph{Local energies.} For every $d>0$ there is $C_d$ such that for every $l$ and every set $O$ of diameter at most $d$
\[
\Bigstate{\sum_{x_i\in O}\abs{\nabla_i}^2}+\Bigstate{\int_O\abs{E_\varepsilon}^2}\le C_d .
\]
In particular $\int_Q\norm{\nabla F}^2dx\le C$.
\item \emph{Weighted second derivatives.} For every integer $m\ge1$ and every $R>0$ there is $C$ such that for large $l$ and every ball $B$ of radius $R$
\[
\sum_tw_t\int(1+N_B)^m\sum_{x_i\in B}\Bigl(\abs{\Psi_t}^2+\abs{\nabla_i\Psi_t}^2+\abs{\Delta_i\Psi_t}^2\Bigr)\,dX\le C .
\]
In particular $\int_Q\norm{D^2F}^2dx\le C$ for large $l$.
\item \emph{Moments of the counts.} For all $R,p>0$ there is $C$ such that $\state{N_B^p}\le C$ for every $l$ and every ball $B$ of radius $R$.
\end{enumerate}
\end{proposition}

\begin{proof}
We go through Appendix~\ref{app:pieces} in its order and say what changes. Apart from the places that we name, the proofs there use only the Hamiltonian, functions of the configuration, and the invariance of the state under translations by vectors of $\Lambda$.

\step{Local energies (4).} The state of plane waves in the proof of Lemma~\ref{lem:extensive} shows that $E_0\le Cl^3$. The expectation of \eqref{eq:B-lower} in the ground state then gives
\[
\tfrac78\Bigstate{\tfrac12\sum_i\abs{\nabla_i}^2}+\frac1{8\pi}\Bigstate{\int_{Q_l}\abs{E_\varepsilon}^2}\le E_0+Cl^3\le Cl^3 ,
\]
without any bound on an entropy. The translation symmetry turns this into the local bounds.

\step{Counts (1) and (6).} In Section~\ref{sec:B-counts} the Gibbs state enters through \eqref{eq:B-cut} and through the free energies in \eqref{eq:B-gain}. We use Lemma~\ref{lem:ground-localization} in place of \eqref{eq:B-cut}. Of the two bounds for the state with spread electrons we use only \eqref{eq:B-replace-energy}, the one on the energy, and we drop the term $\frac12T_{\mathrm{in}}$, which has the good sign. Hence \eqref{eq:B-gain} holds with the energies in place of the free energies, and the comparison gives
\[
gK^2p\le CK^2\delta+C\Pr(\mathcal O) .
\]
This implies \eqref{eq:B-crowded}, and the rest of the section applies word for word.

\step{Weighted second derivatives (5).} The proof of Theorem~\ref{thm:hessian} uses the Gibbs state through \eqref{eq:B-finite}, Lemma~\ref{lem:extensive}, Corollary~\ref{cor:moments}, and \eqref{eq:B-transfer}. For a ground state the sum in \eqref{eq:B-finite} is finite, because it has finitely many terms, and (4) and (6) replace the lemma and the corollary. Lemma~\ref{lem:ground-shell} replaces \eqref{eq:B-transfer}, and its right side has no thermal term. The bound on the second derivatives of $F$ follows as in Corollary~\ref{cor:hessian}.

\step{Density (2) and integrated cusp condition (3).} Lemma~\ref{lem:force-balance}, the force balance, holds for every mixture of eigenfunctions with finite $\sum_tw_t\norm{\Psi_t}_{H^2}^2$, and so for every ground state. The proofs of Lemmas~\ref{lem:density-regular} and~\ref{lem:pair-force} and of Proposition~\ref{prop:cusp} use the state only through this balance and the bounds in (4), (5), and (6).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ground-limit}]
By Lemma~\ref{lem:ground-exist} every piece has a ground state. The proof of Proposition~\ref{prop:limit} uses only that the densities $\rho$ have mass $q$ on the cell and satisfy (2) and (3) of Proposition~\ref{prop:ground-estimates}. It also shows that the densities of the pieces converge to $n$ uniformly.
\end{proof}

\subsection{One electron held}\label{sec:held}

Appendices~\ref{app:regularity} to~\ref{app:contact} study the state of the other electrons when one electron is held near a point. We fix the notation here.

\step{The state of the other electrons.} Let $\Gamma=\sum_tw_t\lvert\Psi_t\rangle\langle\Psi_t\rvert$ be a ground state on $Q_l$. We write $Y=(y_1,\dots,y_{N-1})$ for the positions of the other electrons, and their spins are understood. Since the $\Psi_t$ are antisymmetric, it is enough to hold the first electron. For $x\in Q_l$ let
\[
F(x)_{t,s}(Y)=\sqrt{w_tN}\;\Psi_t\bigl((x,s),Y\bigr) ,
\]
which is an element of the space $\Hil$ of square-summable families, indexed by $t$ and $s$, of antisymmetric functions of $N-1$ electrons. By the translation symmetry of $\Gamma$ the functions $\norm F^2$, $\norm{\nabla F}^2$, and $\norm{D^2F}^2$ have the period $\Lambda$, and they agree with those of Section~\ref{sec:B-setting}. In particular $\norm{F(x)}^2=\rho(x)$. For every bounded function $\chi$ on $Q_l$ and every bounded symmetric function $f$ of the other electrons, the antisymmetry gives
\begin{equation}\label{eq:held-count}
\int_{Q_l}\chi(x)\,\ip{F(x)}{fF(x)}\,dx=\Bigstate{\sum_i\chi(x_i)\,f(X_{-i})} ,
\end{equation}
where $X_{-i}$ is the configuration of the electrons other than $i$.

\step{Their Hamiltonian.} Let $z\in Q_l$ be a point that is not a nucleus. The potential energy of an electron held at $z$ is
\begin{equation}\label{eq:C-potential}
U(z;Y)=\sum_{i=1}^{N-1}G_l(z-y_i)-V(z) .
\end{equation}
Let $H_z$ be the Hamiltonian of the other electrons that contains this energy,
\begin{equation}\label{eq:C-held}
H_z=-\tfrac12\sum_i\Delta_{y_i}-\sum_iV(y_i)+\sum_{i<j}G_l(y_i-y_j)+U(z;Y) ,
\end{equation}
so that $H_l=-\frac12\Delta_z+H_z$ if the first electron is at $z$. For every point $c$, a nucleus or not, let $H_c$ be the same operator at $c$ without the constant $-V(c)$, which is infinite if $c$ is a nucleus. In the later appendices the center $c$ is fixed, $H_c$ always has this meaning, and $H_{c+x}$ with $x\ne0$ is the operator \eqref{eq:C-held}. All these operators have the form~\eqref{eq:general-hamiltonian}, with an additional fixed charge $-1$, so Lemma~\ref{lem:selfadjoint} applies to them. They act on $\Hil$ in each component, and the domain of their quadratic forms consists of the $v\in\Hil$ with finite kinetic energy, for every $z$.

\step{The equation for $F$.} The functions $\Psi_t$ are in $H^2$, and $H_l\Psi_t=E_0\Psi_t$. Therefore, for almost every $x$ with $c+x\in Q_l$ the function $F(c+x)$ is in the domain of $H_{c+x}$, and
\begin{equation}\label{eq:held}
\Delta F=2(H_{c+x}-E_0)F
\end{equation}
holds in $L^2(Q_l;\Hil)$, with $F$ and its derivatives taken at $c+x$. Pairing both sides with a smooth function of $x$, we get the weak form of the equation.

\subsection{The energy with one electron held}\label{sec:C-held-energy}

When one electron is held at $z$, the energy can lie below $E_0$ for two reasons. A nucleus close to $z$ attracts the held electron strongly, and electrons that are crowded near $z$ leave no room for one more. We bound the energy from below by these two effects. We begin with averages of the potential $U$ of the held electron. Let $c$ be any point, with $Z$ its charge if it is a nucleus and $Z=0$ if it is not. For a radial probability density $\theta$ we use $g_\theta=\abs\cdot^{-1}-\theta*\abs\cdot^{-1}\ge0$ and $m_\theta=\abs{Q_l}^{-1}\int g_\theta$ from Section~\ref{sec:B-energy}.

\begin{lemma}[Averages of the potential]\label{lem:average}
Let $\theta$ be a radial probability density supported in the ball of radius $t$ about the origin. Let $x\in Q_l$ be a point that is not a nucleus, such that $B(x,t)$ is a Euclidean ball that contains no nucleus other than possibly $c$. If no $y_i$ is equal to $x$, then
\begin{equation}\label{eq:C-average}
\int\theta(y)\,U(x+y;Y)\,dy=U(x;Y)-\sum_ig_\theta(x-y_i)+Z\,g_\theta(x-c)-m_\theta .
\end{equation}
The same holds if $\theta$ is the uniform measure on the sphere of radius $t$. Then $g_\theta(y)=(\abs y^{-1}-t^{-1})_+$ and $m_\theta=2\pi t^2/(3\abs{Q_l})$.
\end{lemma}

\begin{proof}
By \eqref{eq:smear}, the average replaces $G_l$ by $G_l-g_\theta+m_\theta$. We use this for each electron and for each nucleus. The function $g_\theta$ vanishes at distances of at least $t$, so only the nucleus $c$ contributes. The constant $m_\theta$ appears $N-1$ times from the electrons and $-\sum_RZ_R=-N$ times from the nuclei.
\end{proof}

If $\theta$ is bounded, then both sides may be differentiated in $x$ at points other than $c$ and the $y_i$.

\begin{lemma}[An electron held away from the nuclei]\label{lem:held-away}
There is a number $D$, the same for all crystals, with the following property. Let $\varrho>0$, and suppose that $B(c,\varrho)$ contains no nucleus other than possibly $c$. For large $l$, for almost every $z$ with $\frac5{24}\varrho\le\abs{z-c}\le\frac{19}{24}\varrho$, and for every $v\in\Hil$ of finite kinetic energy,
\begin{equation}\label{eq:C-held-away}
\ip v{(H_z-E_0)v}\ge-\frac D{\varrho^2}\bigl\langle v,\,(1+N_{B(c,2\varrho)})^2v\bigr\rangle .
\end{equation}
It is enough that $B(c,2\varrho)$ is a Euclidean ball in $Q_l$. Here $N_{B(c,2\varrho)}$ counts the other electrons.
\end{lemma}

\begin{proof}
Let $a=\varrho/10$ and $B=B(z,2a)\subset B(c,2\varrho)$. The ball $B(z,a)$ contains no nucleus. Both sides of \eqref{eq:C-held-away} are sums over the components of $v$, so we may take $v$ to be one antisymmetric function of $N-1$ electrons. All cutoffs below are fixed functions scaled to the radius $a$, so all constants are numbers.

\step{Empty shells.} We insert an electron of spin up. Only the electrons of spin up near $z$ are in its way. Let $\chi$ be a smooth function with values in $[0,1]$ that is one on $B(z,a)$ and supported in $B$, with $\abs{\nabla\chi}^2\le Ca^{-2}\chi$, and let $k(Y)=\sum\chi(y_i)$, where the sum is over the electrons of spin up. For $P=1,2,4,\dots$ we choose smooth functions $D_P$ of $k$ with $\sum_PD_P^2=1$ and $\abs{D_P'}\le C/P$, such that $D_P\ne0$ only where $k\le CP$ and $P\le C(1+k)$. For each $P$ we choose an integer $J$ of order $P$, at least twice as large as the bound $CP$ on $k$, and we take $J$ disjoint shells about $z$, of thickness comparable to $a/J$, at distances between $a/4$ and $3a/4$ from $z$. On the support of $D_P$ at least half of the shells contain no electron of spin up.

For the shell $i$ let $f_i$ be a smooth normalized orbital that is radial about $z$ and supported inside the shell, with kinetic energy at most $C(J/a)^2$. Let $h_i$ be a smooth function with values in $[0,1]$ that is zero in a neighborhood of the support of $f_i$ and one outside the shell, with $\abs{\nabla h_i}^2\le C(J/a)^2(1-h_i^2)$. For example, $h_i$ is the cosine of a smooth function. Let $b_i(Y)$ be the product of $h_i(y_j)$ over the electrons of spin up. Its gradient satisfies
\[
\abs{\nabla b_i}^2\le C\Bigl(\frac Ja\Bigr)^2\sum_j\bigl(1-h_i(y_j)^2\bigr)\prod_{j'\ne j}h_i(y_{j'})^2\le C\Bigl(\frac Ja\Bigr)^2 ,
\]
because the last sum is a part of the expansion of $1=\prod_j\bigl(h_i(y_j)^2+(1-h_i(y_j)^2)\bigr)$. On the support of $D_P$ we have $b_i=1$ for at least half of the shells. So the functions $\omega_i=b_i(\sum_{i'}b_{i'}^2)^{-1/2}$ satisfy
\[
\sum_i\omega_i^2=1,\qquad\sum_i\abs{\nabla\omega_i}^2\le\Bigl(\sum_ib_i^2\Bigr)^{-1}\sum_i\abs{\nabla b_i}^2\le C\Bigl(\frac Ja\Bigr)^2 .
\]
The functions $D_P\omega_i$, for all $P$ and all shells $i$ of each $P$, are symmetric, and their squares add up to one. We have $\sum_P\abs{\nabla D_P}^2\le Ca^{-2}$, since $\abs{D_P'}\le C/P$ and $\abs{\nabla k}^2\le Ca^{-2}k\le Ca^{-2}P$ on the support of $D_P$. On the support of $D_P$ we have $J\le C(1+k)\le C(1+N_B)$. Hence
\begin{equation}\label{eq:C-partition}
\tfrac12\sum_{P,i}\abs{\nabla(D_P\omega_i)}^2=\tfrac12\sum_P\abs{\nabla D_P}^2+\tfrac12\sum_PD_P^2\sum_i\abs{\nabla\omega_i}^2\le Ca^{-2}(1+N_B)^2 .
\end{equation}

\step{Inserting an electron.} We fix $P$ and $i$, and let $w=D_P\omega_iv$. This function vanishes if an electron of spin up is near the support of $f_i$. Let $\Psi=a^\dagger(f_i)w$ be the antisymmetric function of $N$ electrons with one more electron of spin up in the orbital $f_i$. It is a sum of terms in which different electrons are the inserted one, and these terms have disjoint supports with a gap between them. Hence $\norm\Psi=\norm w$, and the inequality $\ip\Psi{(H_l-E_0)\Psi}\ge0$ reads
\[
\norm w^2\,\ip{f_i}{-\tfrac12\Delta f_i}+\int\abs{f_i(x)}^2\,\ip w{(H_x-E_0)w}\,dx\ge0 .
\]
The operator $H_x$ depends on $x$ only through $U(x;Y)$. We apply Lemma~\ref{lem:average} at the point $z$ with $\theta=\abs{f_i(z+\cdot)}^2$. Since $B(z,a)$ contains no nucleus, the average of $U$ is at most $U(z;Y)$. Therefore
\[
\ip w{(H_z-E_0)w}\ge-C\Bigl(\frac Ja\Bigr)^2\norm w^2 .
\]

\step{Conclusion.} We add these inequalities over all $P$ and $i$. By the IMS formula, as in Lemma~\ref{lem:localization}, the sum of the left sides is $\ip v{(H_z-E_0)v}$ plus the expectation of the left side of \eqref{eq:C-partition} in $v$. So $\ip v{(H_z-E_0)v}\ge-Ca^{-2}\ip v{(1+N_B)^2v}$. Since $B\subset B(c,2\varrho)$ and $a=\varrho/10$, this is \eqref{eq:C-held-away}.
\end{proof}

\begin{proposition}[Lower bound with one electron held]\label{prop:held-form}
Let $D$ be the number of Lemma~\ref{lem:held-away}. Let $\varrho>0$, and suppose that $B(c,\varrho)$ contains no nucleus other than possibly $c$. For large $l$, for almost every $z$ with $\abs{z-c}<\varrho/24$, and for every $v\in\Hil$ of finite kinetic energy,
\[
\ip v{(H_z-E_0)v}+\frac Z{\abs{z-c}}\norm v^2+\frac D{\varrho^2}\bigl\langle v,\,(1+N_{B(c,2\varrho)})^2v\bigr\rangle\ge0 .
\]
\end{proposition}

\begin{proof}
Let $\theta$ be a bounded radial probability density supported in $\varrho/4\le\abs y\le3\varrho/4$. The points $z+y$ with $\theta(y)\ne0$ satisfy the condition of Lemma~\ref{lem:held-away}. We average \eqref{eq:C-held-away} at these points with the weight $\theta(y)$. The ball $B(z,3\varrho/4)$ contains no nucleus other than possibly $c$. Lemma~\ref{lem:average} therefore gives
\[
\int\theta(y)\,\ip v{(H_{z+y}-E_0)v}\,dy\le\ip v{(H_z-E_0)v}+Z\,g_\theta(z-c)\,\norm v^2 ,
\]
and $g_\theta(z-c)\le\abs{z-c}^{-1}$.
\end{proof}

%% file: appendix-d.tex
\section{At positive temperature the density vanishes nowhere}
\label{app:floor}

This appendix proves Theorem~\ref{thm:floor}, together with its form for the electrons of one spin. The state is the Gibbs state of a piece, on the full space or with fixed numbers of up and down electrons. We follow the electrons whose spin lies in $\Sigma$, which is either both spins or one of them, and $\rho$ is their density.

\begin{proposition}\label{prop:floor}
Let $\beta>0$ and $q_0>0$. There is $m>0$ such that every density limit $n$ of the electrons with spin in $\Sigma$ satisfies $n\ge m$ at every point if it has more than $q_0$ electrons per cell.
\end{proposition}

For both spins every density limit has $q$ electrons per cell, so with $q_0=q/2$ the proposition is Theorem~\ref{thm:floor}. It follows from the insertion bound~\eqref{eq:insertion} on finite pieces, which we state again. Let $\eta$ be a smooth, nonnegative, radial function with integral one, supported in the unit ball, and let $\eta_r(y)=r^{-3}\eta(y/r)$.

\begin{lemma}[Insertion bound]\label{lem:insertion}
For every $q_0>0$ there are positive constants $p_0$, $A$, $C$, and $r_1$ with the following property. Let $x\in Q$, $0<r<r_1$, and $R\ge1$. If $l$ is large enough, then every Gibbs state with at least $q_0$ electrons per cell with spin in $\Sigma$ satisfies
\begin{equation}\label{eq:D-insertion}
p_0\le Ae^{\beta R/2}\Bigl(\int\eta_r(x-y)\,\rho(y)\,dy\Bigr)^{1/2}+C\,R^{-1/4}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:floor}]
Let $n$ be a density limit along the sizes $l_1<l_2<\cdots$, with more than $q_0$ electrons per cell. We fix $R\ge1$ so large that $CR^{-1/4}\le p_0/2$, a point $x$, and a radius $r<r_1$. The numbers of electrons per cell converge, so the lemma applies to all large pieces of the sequence. It bounds the average of $\rho$ over the small ball from below, and in the limit
\[
\int\eta_r(x-y)\,n(y)\,dy\ \ge\ m=\Bigl(\frac{p_0}{2Ae^{\beta R/2}}\Bigr)^2 .
\]
The number $m$ does not depend on $x$ or $r$, and the density $n$ is continuous by Proposition~\ref{prop:limit}. Letting $r$ tend to zero, we get $n(x)\ge m$, at the nuclei as at every other point.
\end{proof}

\subsection*{Outline of the proof of the lemma}

We move an electron from an occupied orbital $u$ to a new orbital $g$, and compare two choices of $g$: a function $f$ concentrated near $x$, and a function $\omega$ spread over a fixed region. If there were no electrons near $x$, the two moves would lead to states whose overlap is the occupation of $u$, which is at least $p_0$. The electrons near $x$ change this overlap by at most a constant times the square root of their density. It is therefore enough to bound the overlap from above.

We sort the moves by the energy that they add. When a move raises the energy by at most $R$, thermal equilibrium bounds its weight by $e^{\beta R}$ times the weight of the reverse move, and the reverse of the move to $f$ takes an electron from the small ball. The moves that raise the energy by more than $R$ are rare for the spread orbital $\omega$, because the commutator of the move with the Hamiltonian is bounded. This bounds the overlap only in the mean, however, while $f$ may be concentrated at a point. But a function that is small in the mean and whose first two derivatives are controlled is small at every point, which gives the factor $R^{-1/4}$. The bound on the derivatives is an elliptic estimate for the new position of the electron, and it holds at the nuclei too.

\subsection*{Proof of Lemma~\ref{lem:insertion}}

We represent $Q$ by a bounded cell in $\R^3$ and write $B_s$ for the ball of radius $s$ about the origin, which for large $l$ we identify with its image in $Q_l$. By Lemma~\ref{lem:extensive} and the symmetry under lattice translations, the expected number of electrons, their kinetic energy, and the energy of the field $E_\varepsilon$ of the smeared charges in each fixed ball are bounded, uniformly in $l$. The operators $a(g)$ and $a^\dagger(g)$ remove and add an electron in the orbital $g$, and both have norm $\norm{g}_2$.

\step{An occupied orbital.} Let $p(g)=\sum_tw_t\norm{a(g)\Psi_t}^2$ be the occupation of an orbital $g$. We look for a smooth orbital $u$ of one spin in $\Sigma$, with $\norm{u}_2=1$, supported in a fixed ball, with $\norm{\Delta u}_2\le C$ and $p(u)\ge2p_0$, where $p_0>0$ does not depend on $l$. Let $e_{\kappa,s}$ be the normalized plane waves on $Q_l$ with momentum $\kappa$ and spin $s\in\Sigma$. Their occupations add up to the expected number $N_\Sigma$ of electrons with spin in $\Sigma$, and with the weights $\frac12\abs\kappa^2$ to at most the kinetic energy:
\[
\sum_{\kappa,s}p(e_{\kappa,s})=N_\Sigma\ge q_0l^3,\qquad \sum_{\kappa,s}\tfrac12\abs\kappa^2\,p(e_{\kappa,s})\le Cl^3 .
\]
Hence the momenta $\abs\kappa\le\kappa_0$, for a fixed $\kappa_0$, carry at least half of the electrons. We choose a smooth function $b\ge0$ with $\norm b_2=1$, supported in so small a ball about the origin that $\cos(\kappa\cdot y)\ge\frac12$ there for $\abs\kappa\le\kappa_0$. Its Fourier transform is then bounded below on these momenta. Let $b_{z,s}$ be the translate of $b$ to the point $z$, with spin $s$. The average over $z$ decouples the plane waves, and
\[
\sum_s\int_{Q_l}p(b_{z,s})\,dz=\sum_{\kappa,s}\abs{\hat b(\kappa)}^2\,p(e_{\kappa,s})\ge cN_\Sigma .
\]
Since $N_\Sigma/\abs{Q_l}\ge q_0/\abs Q$, some $b_{z,s}$ has an occupation of at least a fixed number, which we call $2p_0$. A lattice translation moves $z$ into $Q$, and we take $u=b_{z,s}$.

\step{The moves.} We take $r_1=1$ and choose $L>4\varepsilon$ so large that $B_L$ contains the support of $u$ and the unit ball about every point of $Q$. Rare configurations with many electrons in this region would spoil the estimates, and we remove them by a smooth cutoff. Let $\chi=\phi^4$, where $\phi$ is smooth with values in $[0,1]$, equal to one on $B_{4L}$, and supported in $B_{5L}$. Let $\theta$ be a smooth decreasing function that is one on $[0,\frac12]$ and zero on $[1,\infty)$. For an integer $K\ge1$ let
\[
\Xi=\theta\Bigl(\frac1K\sum_i\chi(x_i)\Bigr).
\]
Where $\Xi\ne0$, at most $K$ electrons lie in $B_{4L}$, and $\Xi$ does not change when an electron moves within $B_{4L}$. The expected number of electrons in $B_{5L}$ is bounded, so $\state{(1-\Xi)^2}\le C/K$ by Markov's inequality. We can therefore fix $K$ so large that
\[
p_\Xi=\sum_tw_t\norm{a(u)\,\Xi\Psi_t}^2\ge p_0 .
\]

From here on every orbital has the spin of $u$. For $g\in L^2(B_{3L})$, extended by zero, we define the move $M_g=a^\dagger(g)\,a(u)\,\Xi$ and the operator $\mathcal Tg=M_g\Gamma^{1/2}$. The moves keep the numbers of up and down electrons, and $\norm{\mathcal Tg}_{\HS}\le\norm g_2$ in the Hilbert--Schmidt norm. We compare the moves into the two functions
\[
f(y)=\eta_r(x-y)\qquad\text{and}\qquad\omega ,
\]
where $\omega$ is a smooth cutoff with values in $[0,1]$, equal to one on $B_L$ and supported in $B_{2L}$. Neither function is normalized. Write $\bar\rho$ for the average $\int\eta_r(x-y)\rho(y)\,dy$. Since $f$ is a probability density, the Cauchy--Schwarz inequality and the symmetry under translations give
\begin{equation}\label{eq:D-remove}
\sum_tw_t\norm{a(f)\Psi_t}^2\le\Bigstate{\sum_{i:\,s_i\in\Sigma}f(x_i)}=\bar\rho ,
\end{equation}
and the same holds with $\Xi\Psi_t$ in place of $\Psi_t$, because $0\le\Xi\le1$.

\step{The overlap is large.} Let $\xi_t=a(u)\,\Xi\Psi_t$. We have $\ip f\omega=1$, so the anticommutation relations give
\[
\ip{\mathcal Tf}{\mathcal T\omega}_{\HS}=p_\Xi-\sum_tw_t\ip{a(\omega)\xi_t}{a(f)\xi_t} .
\]
Here $\norm{a(f)\xi_t}=\norm{a(u)\,a(f)\,\Xi\Psi_t}\le\norm{a(f)\,\Xi\Psi_t}$. With \eqref{eq:D-remove} and the Cauchy--Schwarz inequality we get
\begin{equation}\label{eq:D-overlap}
\bigabs{\ip{\mathcal Tf}{\mathcal T\omega}_{\HS}-p_\Xi}\le\norm\omega_2\,\bar\rho^{1/2} .
\end{equation}

\step{Small increases of the energy.} In the basis of the eigenfunctions the matrix entries of $\mathcal Tg$ are $w_t^{1/2}\ip{\Psi_s}{M_g\Psi_t}$. Let $P_R$ keep the entries with $E_s-E_t>R$. The weights of the Gibbs state satisfy $w_t=e^{\beta(E_s-E_t)}w_s$. So for the entries that $P_R$ removes,
\[
\norm{(1-P_R)\mathcal Tf}_{\HS}^2=\sum_{E_s-E_t\le R}w_t\abs{\ip{\Psi_s}{M_f\Psi_t}}^2\le e^{\beta R}\sum_sw_s\norm{M_f^*\Psi_s}^2\le e^{\beta R}\bar\rho .
\]
The last step is \eqref{eq:D-remove}, because the reverse move $M_f^*=\Xi\,a^\dagger(u)\,a(f)$ takes an electron from the small ball. Hence
\begin{equation}\label{eq:D-small}
\bigabs{\ip{\mathcal Tf}{(1-P_R)\mathcal T\omega}_{\HS}}\le e^{\beta R/2}\norm\omega_2\,\bar\rho^{1/2} .
\end{equation}

\step{The commutator.} The large increases of the energy are left. Let $\mathcal L$ multiply the entry $(s,t)$ by $E_s-E_t$, so that $\mathcal L\mathcal Tg=[H_l,M_g]\Gamma^{1/2}$. The new electron feels the attraction of the nearby nuclei, and we collect everything that is singular in its position in one operator:
\[
\mathfrak h=-\tfrac12\Delta-\sum_{R'\in B_{4L}}\frac{Z_{R'}}{\abs{y-R'}} ,
\]
where $R'$ runs over the nuclei in $B_{4L}$. We claim that for smooth $g$ with compact support in $B_{3L}$
\begin{equation}\label{eq:D-commutator}
\norm{\mathcal L\mathcal Tg-\mathcal T(\mathfrak hg)}_{\HS}\le C\norm g_2 .
\end{equation}

Let $v$ be the attraction in $\mathfrak h$, so that $\mathfrak h=T_1+v$, and let $\mathcal U$ be the potential energy in $H_l$. The move maps $H^2$ to itself, and
\[
[H_l,M_g]-M_{\mathfrak hg}=-a^\dagger(g)\,a(T_1u)\,\Xi+a^\dagger(g)\,a(u)\,[T,\Xi]+\bigl([\mathcal U,a^\dagger(g)a(u)]-a^\dagger(vg)a(u)\bigr)\Xi .
\]
The first term has norm at most $C\norm g_2$. In the second, $\chi=\phi^4$ gives $\abs{\nabla\chi}^2+\abs{\Delta\chi}^2\le C\chi$, and $\sum_i\chi(x_i)\le K$ on the support of $\Xi$. Hence the derivatives of $\Xi$ are bounded by powers of the number of electrons in $B_{5L}$, and
\[
\abs{[T,\Xi]\Psi}^2\le C\bigl(1+N_{B_{5L}}\bigr)\abs\Psi^2+C\sum_{x_i\in B_{5L}}\abs{\nabla_i\Psi}^2 .
\]
In the Gibbs state the right side has a bounded expectation.

The third term is the change of the Coulomb energy. Let $\delta_i(y)$ be the change of $\mathcal U$ when electron $i$ moves from $x_i$ to $y$. At most $K$ electrons of the new configuration lie in $B_{4L}$, so the Cauchy--Schwarz inequality in the sum over the moved electron and in its old position gives, as in the proof of Lemma~\ref{lem:shell},
\begin{equation}\label{eq:D-coulomb}
\bignorm{\bigl([\mathcal U,a^\dagger(g)a(u)]-a^\dagger(vg)a(u)\bigr)\Xi\Psi}^2\le K\int\abs{g(y)}^2\int\Xi^2\abs\Psi^2\sum_{i:\,x_i\in B_L}\abs{\delta_i(y)-v(y)}^2\,dX\,dy .
\end{equation}
We split the Coulomb potential by \eqref{eq:smear}, with $\xi=\sigma_\varepsilon*\sigma_\varepsilon$, into the potential of the smeared charges and a part of range $2\varepsilon$. Both $x_i$ and $y$ lie in $B_{3L}$, and $L>4\varepsilon$. So the smeared part of $\delta_i$ is a line integral of the field $E_\varepsilon$ inside $B_{4L}$, after one more average, and its square is at most $C(1+\int_{B_{4L}}\abs{E_\varepsilon}^2)$. The part of short range comes from the charges in $B_{4L}$. A unit charge at $b$ contributes at most $1/\abs{y-b}$ at the new position and at most $1/\abs{x_i-b}$ at the old one. At the new position the nuclei cancel $v(y)$ up to a bounded term, which is why we subtracted $v$. Altogether, where $\Xi\ne0$,
\[
\abs{\delta_i(y)-v(y)}^2\le C\Bigl(1+\int_{B_{4L}}\abs{E_\varepsilon}^2+\sum_{R'\in B_{4L}}\frac1{\abs{x_i-R'}^2}+\sum_{j\ne i,\,x_j\in B_{4L}}\Bigl(\frac1{\abs{x_j-y}^2}+\frac1{\abs{x_j-x_i}^2}\Bigr)\Bigr).
\]
We insert this into \eqref{eq:D-coulomb} for $\Psi=\Psi_t$ and sum with the weights $w_t$. Lemma~\ref{lem:extensive} bounds the field. Hardy's inequality bounds the poles, in $x_i$ at the nuclei and in $x_j$ at $y$ and at $x_i$, by the kinetic energy and the number of electrons in $B_{5L}$, uniformly in $y$. Hence the third term is at most $C\norm g_2$ too, and \eqref{eq:D-commutator} is proved.

\step{Large increases of the energy.} For $\omega$ the claim \eqref{eq:D-commutator} says that $\norm{\mathcal L\mathcal T\omega}_{\HS}\le C$, because $\mathfrak h\omega$ is in $L^2$. We consider
\[
Y_R=P_R\mathcal T\omega\qquad\text{and}\qquad u_R=\mathcal T^*Y_R\in L^2(B_{3L}) .
\]
On the entries that $P_R$ keeps, $\mathcal L$ is at least $R$. Therefore $\norm{u_R}_2\le\norm{Y_R}_{\HS}\le C/R$, while $\norm{\mathcal LY_R}_{\HS}\le C$. The function $u_R$ is what we need, because
\[
\ip{\mathcal Tf}{P_R\mathcal T\omega}_{\HS}=\int f(y)\,u_R(y)\,dy .
\]
It is small in the mean, and we show that it has two derivatives. For smooth $g$ with compact support in $B_{3L}$,
\[
\ip{\mathfrak hg}{u_R}=\ip{\mathcal Tg}{\mathcal LY_R}_{\HS}-\ip{\mathcal L\mathcal Tg-\mathcal T(\mathfrak hg)}{Y_R}_{\HS} ,
\]
and by \eqref{eq:D-commutator} the right side is at most $C\norm g_2$. Hence $\mathfrak hu_R$ is a function in $L^2(B_{3L})$ whose norm is bounded. It remains to pass from $\mathfrak h$ to $\Delta$ at the nuclei. Hardy's inequality gives $\norm{v\phi}_2\le C\norm{\nabla\phi}_2$, and by duality $v$ maps $L^2$ to $H^{-1}$. So for a smooth cutoff $\zeta$ that is one on $B_{2L}$ and supported in $B_{3L}$, the function $\Delta(\zeta u_R)$ is bounded in $H^{-1}$, and $\zeta u_R$ is bounded in $H^1$. By Hardy's inequality once more, $v\zeta u_R$ is bounded in $L^2$, and with the smaller cutoff $\omega$ the equation bounds $\omega u_R$ in $H^2(\R^3)$. The Gagliardo--Nirenberg inequality then gives
\[
\norm{\omega u_R}_\infty\le C\norm{\omega u_R}_2^{1/4}\,\norm{\omega u_R}_{H^2}^{3/4}\le CR^{-1/4} .
\]
Since $\omega=1$ on the support of the probability density $f$,
\begin{equation}\label{eq:D-large}
\bigabs{\ip{\mathcal Tf}{P_R\mathcal T\omega}_{\HS}}\le CR^{-1/4} ,
\end{equation}
however small $r$ is.

\step{Conclusion.} We add \eqref{eq:D-small} and \eqref{eq:D-large} and compare with \eqref{eq:D-overlap}. Since $p_\Xi\ge p_0$ and $e^{\beta R/2}\ge1$, this gives \eqref{eq:D-insertion} with $A=2\norm\omega_2$. \qed

%% file: appendix-e.tex
\section{The state with one or two electrons held near a point}
\label{app:regularity}

Let $c$ be a point of the crystal, which may be a nucleus or not. When one electron is held at $c+x$, the other electrons are in the state $F(x)$. This appendix proves that the coefficients $z$ of its leading terms at $x=0$ exist, that they are bounded independently of the size of the piece, and that their energy is almost the lowest that is possible with an electron held at $c$. It also shows how regular $z$ is as a state of the other electrons, in particular near the other nuclei. The proof treats one and two held electrons together, and Appendix~\ref{app:avoid} uses it for two.

\subsection{The coefficients and their properties}

Let $Z$ be the nuclear charge at $c$, with $Z=0$ if $c$ is not a nucleus. We fix a radius $0<r_c\le1$ such that $B(c,4r_c)$ contains no nucleus other than $c$. The piece is in a ground state with the eigenfunctions $\Psi_t$ and the weights $w_t$. We use the notation of Section~\ref{sec:held} and measure positions from $c$: in this appendix $F(x)$ stands for $F(c+x)$. This is the state of the other electrons when one electron is held at $c+x$, a vector in the space $\Hil$ with $\norm{F(x)}^2=\rho(c+x)$. The other electrons are at $Y=(y_1,\dots,y_{N-1})$.

We say that a state has a hole of radius $\delta$ about $c$ if it vanishes whenever one of its electrons is within $\delta$ of $c$. Let $\theta$ be a smooth decreasing function that is one on $[0,1]$ and zero on $[2,\infty)$. The cutoff
\begin{equation}\label{eq:E-cutoff}
b_\delta(Y)=\prod_i\cos\Bigl(\frac\pi2\,\theta\Bigl(\frac{\abs{y_i-c}}\delta\Bigr)\Bigr)
\end{equation}
has values in $[0,1]$. It is zero if one of the electrons is within $\delta$ of $c$, and one if all of them are farther than $2\delta$ from $c$. So $b_\delta F(x)$ has a hole of radius $\delta$.

Let $Y_{k,a}$, $a=1,\dots,2k+1$, be real orthonormal spherical harmonics of degree $k$. For a function $G$ on $\R^3$ we write
\[
[G]_{k,a}(t)=\int_{S^2}Y_{k,a}(\omega)\,G(t\omega)\,d\omega .
\]
We divide the part of $F$ of degree $k$ by $\abs x^k$, remove the cusp with an exponential factor, and regard the result as a radial function in $2k+3$ dimensions:
\begin{equation}\label{eq:E-profile}
U_{k,a}(X)=e^{\kappa_k\abs X}\,\abs X^{-k}\,[F]_{k,a}(\abs X),\qquad X\in\R^{2k+3},\qquad\kappa_k=\frac Z{k+1} .
\end{equation}
In this dimension the centrifugal barrier disappears from the equation for $U_{k,a}$.

\begin{theorem}[The coefficients exist]\label{thm:trace}
Let $\delta>0$ and $k\ge0$. There are $r_1>0$ and $C$ such that, for large $l$, for every ground state and every $a$, there is a radial function $J\in H^{k+4}(\R^{2k+3};\Hil)$ with $\norm J_{H^{k+4}}\le C$ and
\[
J(X)=b_\delta U_{k,a}(X)\qquad\text{for almost every }\abs X<r_1 .
\]
For $\abs w\le k+2$ and almost every $X$ the state $D^wJ(X)$ has a hole of radius $\delta$ about $c$ and lies in the form domain of $H_c$, and $\int\abs{\ip{D^wJ}{(H_c-E_0)D^wJ}}\,dX\le C$. The value $z=z_{k,a}=J(0)$ of the continuous function $J$ has the same two properties, and
\[
\norm z\le C,\qquad\abs{\ip z{(H_c-E_0)z}}\le C .
\]
\end{theorem}

We call $z$ the coefficient of degree $k$ with the cutoff $b_\delta$. When we need several cutoffs, we write $z^\delta$. If $2\delta'\le\delta$, then $b_{\delta'}=1$ wherever $b_\delta\ne0$, and therefore
\begin{equation}\label{eq:E-widths}
z^\delta=b_\delta z^{\delta'}\qquad(2\delta'\le\delta) .
\end{equation}

\begin{corollary}[Leading term]\label{cor:trace}
There are $t_0>0$ and $C$ such that, for large $l$, $\norm{b_\delta U_{k,a}(X)-z}\le C\abs X^{3/2}$ for $\abs X\le t_0$, and for almost every $0<t\le t_0$
\begin{equation}\label{eq:E-leading}
\bignorm{b_\delta[F]_{k,a}(t)-t^ke^{-\kappa_kt}z}\le Ct^{k+3/2} .
\end{equation}
\end{corollary}

This makes \eqref{eq:leading-term} of the main text precise. The next statements concern $z$ as a state of the $N-1$ other electrons. They hold for every fixed $\delta$ and $k$, for large $l$, for every ground state and every $a$.

\begin{theorem}[Energy]\label{thm:residual}
The state $z$ is in the domain of $H_c$, and $\norm{(H_c-E_0)z}\le C$.
\end{theorem}

\begin{proposition}[Counts]\label{prop:trace-counts}
For every radius $r$ and every integer $m\ge0$ there is $C$ such that $\int(1+N_B)^{2m}\abs z^2\le C$ for every ball $B$ of radius $r$, where $N_B$ is the number of electrons of $z$ in $B$.
\end{proposition}

\begin{proposition}[Local kinetic energy]\label{prop:trace-energies}
For every radius $r$ there is $C$ such that for every ball $B$ of radius $r$
\begin{equation}\label{eq:E-kinetic}
\int(1+N_B)\sum_{i:\,y_i\in B}\abs{\nabla_iz}^2\le C .
\end{equation}
\end{proposition}

Finally, $z$ is regular at every nucleus $R\ne c$. We hold one of its electrons at $x$ and write $z(x)=\sqrt{N-1}\,z(x,\cdot)$ for the state of the remaining $N-2$ electrons.

\begin{theorem}[Regularity at the other nuclei]\label{thm:near-nuclei}
Let $2r_0\le\min(r_c,\delta)$, and let $\chi$ be a fixed smooth cutoff that is one on $B(0,r_0)$ and supported in $B(0,2r_0)$. There is $C$ such that for every nucleus $R\ne c$
\begin{equation}\label{eq:E-fractional}
\norm{\chi(\cdot-R)\,z(\cdot)}_{H^{7/4}}\le C,\qquad
\int_{B(R,2r_0)}\Bigl(\bignorm{(1+N')^{1/2}z(x)}^2+\bignorm{(1+N')^{1/2}\nabla z(x)}^2\Bigr)dx\le C ,
\end{equation}
where $N'$ is the number of the remaining electrons in $B(R,2r_0)$. The first function is supported in a ball, and its norm may be taken on $Q_l$ or on $\R^3$.
\end{theorem}

These are the main symbols of the appendix. The constants in its estimates may depend on the crystal, on $\delta$, on $k$, and on $r_c$, but never on the size $l$ of the piece or on the ground state.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$F(x)$ & the state of the other electrons when one is held at $c+x$ & Section~\ref{sec:held}\\
$b_\delta$ & cutoff that keeps the other electrons at distance $\delta$ from $c$ & \eqref{eq:E-cutoff}\\
$J_\sigma$ & the same cutoff about both centers, for two held electrons & Section~\ref{sec:E-setting}\\
$U_{k,a}$ & the part of degree $k$, divided by $\abs x^k$, without its cusp & \eqref{eq:E-profile}\\
$z_{k,a}$ & the value of $b_\delta U_{k,a}$ at the origin & Theorem~\ref{thm:trace}\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Outline of the proof}

The equation \eqref{eq:held} for $F$ gives derivatives in $x$, but three things stand in the way.

The first is the pole $Z/\abs x$ of the nucleus at $c$. The part of $F$ with angular degrees at least $d$ vanishes like $\abs x^d$ at the origin, and by Hardy's inequality the pole then costs nothing in the first $d+2$ derivatives. This is the precise form of the statement that a part with more angular nodes has more derivatives. Beyond that order, each derivative costs one power of $\abs x$. For a single degree $k$ the exponential factor in \eqref{eq:E-profile} removes the pole, and we gain two more derivatives. Hence $U_{k,a}$ has $k+4$ derivatives in $2k+3$ dimensions, which is enough for a value and for continuous second derivatives at the origin.

The second is the potential of the other electrons, which mixes the angular degrees. Although a part of $F$ of low degree $e$ has few derivatives, the terms of the Taylor expansion of the potential up to degree $d-e-1$ cannot raise the degree from $e$ to $d$. The low part therefore acts on the degree $d$ only through a remainder that vanishes like $\abs x^{d-e}$, which is exactly the power of $\abs x$ that the low part lacks.

The third is the number of electrons. The potential is large when many electrons crowd around $c$, and so is the derivative of a cutoff that acts on all of them. We measure the crowding by two weights: the number $\mathfrak S$ of electrons near $c$, and the strength $\mathfrak M$ of their field. Each step of the proof uses one more power of each weight on the right side than on the left, and a cutoff of half the width. The number of steps is fixed, and all moments of the weights are bounded in the ground state. Consequently, the constants do not depend on the size of the piece.

Once $z$ exists, the equation at $x=0$ bounds its energy. For its derivatives in the positions of the other electrons we single out one of these electrons and use that the energy of the rest, with two electrons held, is bounded below.

\subsection{Setting}
\label{sec:E-setting}

\step{Centers and held electrons.} We hold one electron near $c$, or two electrons, one near $c$ and one near a nucleus $R\ne c$ with charge $\zeta=Z_R$. Let $P=\{c\}$ or $P=\{c,R\}$ be the set of these \emph{centers}, and let $Z_o$ be the charge at the center $o$. For two centers we choose $r_c$ so small that the balls $B(o,4r_c)$ are disjoint and contain no nucleus other than their center. The first electron is held at $c+x$ and the second at $R+y$. We write
\[
r=\abs x,\qquad s=\abs y,\qquad\xi=x\ \text{ or }\ \xi=(x,y),\qquad\xi_c=x,\quad\xi_R=y .
\]
If only one electron is held, then $\zeta=0$ and everything that contains $y$ or $R$ is absent. The other electrons are at $y_1,y_2,\dots$, and $y$ without an index is always the displacement of the second held electron. For two held electrons
\[
F(x,y)(t,\tau,\tau',Y)=\sqrt{w_tN(N-1)}\;\Psi_t\bigl((c+x,\tau),(R+y,\tau'),Y\bigr)
\]
is a vector in the space $\Hil_2$ of functions that are antisymmetric in the $N-2$ other electrons, and $\tau,\tau'$ are the spins of the held electrons. As in \eqref{eq:held-count}, for bounded symmetric $f$,
\begin{equation}\label{eq:E-slice-two}
\iint\chi(x,y)\,\ip{F}{fF}\,dx\,dy=\Bigstate{\sum_{i\ne j}\chi(x_i-c,x_j-R)\,f(X_{ij})} ,
\end{equation}
where $X_{ij}$ is the configuration without the two electrons. We write $\Hil_P$ for $\Hil$ or $\Hil_2$. All functions of the other electrons that we multiply with are real and symmetric in them. The symbol $\nabla$ without an index is the gradient in the positions of all the other electrons, so that $\abs{\nabla f}^2=\sum_i\abs{\nabla_if}^2$.

\step{Cutoffs.} For $0<\sigma\le r_c$ let
\[
J_\sigma(Y)=\prod_i\cos\Bigl(\frac\pi2\sum_{o\in P}\theta\Bigl(\frac{\abs{y_i-o}}\sigma\Bigr)\Bigr) .
\]
For one center this is $b_\sigma$. If $J_\sigma\ne0$, then every electron is farther than $\sigma$ from the centers, so $J_{\sigma/2}$ takes its largest value there. Hence
\begin{equation}\label{eq:E-nested}
J_{\sigma/2}=1\ \text{ and }\ \nabla J_{\sigma/2}=0\ \text{ where }J_\sigma\ne0,\qquad\abs{\nabla J_\sigma}^2\le C\sigma^{-2}J_{\sigma/2}^2 .
\end{equation}
The constant does not depend on the number of electrons. To see this, we write the $i$th factor of $J_\sigma$ as $(1-t_i)^{1/2}$. Then $\abs{\nabla J_\sigma}^2\le C\sigma^{-2}\sum_it_i\prod_{j\ne i}(1-t_j)$, and the sum is the probability that exactly one of several independent events with probabilities $t_i$ occurs.

\step{The Hamiltonian of the other electrons.} Let $A(\xi)$ be the Hamiltonian of the other electrons with the held electrons at $c+x$ and $R+y$, minus $E_0$, plus $\sum_{o\in P}Z_o/\abs{\xi_o}$. The last sum removes the attraction of each held electron to its own nucleus. With one electron held,
\begin{equation}\label{eq:E-A}
A(x)=H_{c+x}-E_0+\frac Z{\abs x},\qquad A(0)=H_c-E_0+\nu_c,\qquad\nu_c=\lim_{x\to0}\Bigl(\frac Z{\abs x}-V(c+x)\Bigr).
\end{equation}
The held electrons enter $A(\xi)$ through the potentials
\begin{equation}\label{eq:E-P}
P_o(\xi_o)=\sum_iG_l(o+\xi_o-y_i)-V(o+\xi_o)+\frac{Z_o}{\abs{\xi_o}},\qquad o\in P ,
\end{equation}
and, if there are two of them, through their repulsion $G_l(c+x-R-y)$. The function $Z_o/\abs{\xi_o}-V(o+\xi_o)$ is smooth for $\abs{\xi_o}<4r_c$ and does not depend on $l$. So the number $\nu_c$ is fixed. We shall compare $A(x,y)$ with $A(0,y)$ and with $A(0,0)$. The differences are functions of the positions:
\begin{equation}\label{eq:E-increments}
\begin{aligned}
B(x,y)&=A(x,y)-A(0,y)=P_c(x)-P_c(0)+G_l(c+x-R-y)-G_l(c-R-y),\\
W_y&=A(0,y)-A(0,0)=P_R(y)-P_R(0)+G_l(c-R-y)-G_l(c-R).
\end{aligned}
\end{equation}
With one electron held, $B(x)=P_c(x)-P_c(0)$.

\step{The equation.} The eigenvalue equation $H_l\Psi_t=E_0\Psi_t$, read as an equation in the positions of the held electrons, is
\begin{equation}\label{eq:E-equation}
\sum_{o\in P}\Bigl(-\frac12\Delta_{\xi_o}-\frac{Z_o}{\abs{\xi_o}}\Bigr)F+A(\xi)F=0\qquad(\abs{\xi_o}<4r_c) .
\end{equation}
For one held electron this is \eqref{eq:held}. For fixed $l$ the functions $\Psi_t$ are in $H^2$ (Lemma~\ref{lem:selfadjoint}). Thus $F$ is locally in $H^2$ in all variables together, and by Hardy's inequality the products with the Coulomb poles are locally in $L^2$. This is what justifies the integrations by parts below. Bounds that depend on $l$ are used only in this way, to know that a quantity is finite or to pass to a limit. A constant $C$ never depends on $l$.

\step{Weights.} The first weight counts the electrons near the centers, without a sharp boundary. Let $u_1,u_2,u_3$ be the coordinates of a point $u$ in a basis of $\Lambda$, and let
\[
\varsigma(u)=\prod_{i=1}^3\bigl(1+l^2\sin^2(\pi u_i/l)\bigr)^{-1},\qquad\mathfrak S(Y)=1+\sum_i\sum_{o\in P}\varsigma(y_i-o) .
\]
The function $\varsigma$ is smooth and periodic on $Q_l$, with $0<\varsigma\le1$, $\abs{\nabla\varsigma}\le C\varsigma$, and $\varsigma(u)\ge c\,(1+\abs u)^{-6}$, where $\abs u$ is the distance to the nearest point of $l\Lambda$. The largest values of $\varsigma$ on the cells of $Q_l$ add up to at most $C$. The second weight measures the field that the other electrons and the nuclei make at the centers. Let $\eta$ be a smooth radial probability density supported in $B(0,r_\eta)$, and let
\[
m_o(p)=\nabla(\eta*P_o)(p)\in\R^3,\qquad
\mathfrak M=\Bigl(1+\sum_{o\in P}\int_{\abs p<r_{\mathrm{obs}}}\abs{m_o(p)}^2\,dp\Bigr)^{1/2} .
\]
For fixed $l$ both weights are bounded functions of $Y$ with bounded derivatives.

\step{The list of cutoffs.} The proof uses finitely many cutoffs and weights, which we fix in advance. We choose a width $\sigma\le r_c$, the largest angular degree $d_0$ that we need, and an integer $I_0\ge0$. Let
\[
I=I_0+d_0+5,\qquad I_1=3I+8,\qquad\sigma_i=2^{-i}\sigma,\qquad J_i=J_{\sigma_i}\quad(0\le i\le I_1),
\]
and let $r_{\mathrm{obs}}=\sigma_{I_1}/128$ and $r_\eta\le r_{\mathrm{obs}}/4$. A \emph{weighted cutoff} is a product
\begin{equation}\label{eq:E-weighted}
M=J_i\,\mathfrak M^\mu\,\mathfrak S^\nu,\qquad M'=J_{i+1}\,\mathfrak M^{\mu+1}\,\mathfrak S^{\nu+1} ,
\end{equation}
with integers $0\le i<I_1$ and $\mu,\nu\ge0$. We call $M'$ its \emph{successor} and $\max(i,\mu,\nu)$ its \emph{depth}. By \eqref{eq:E-nested} we have $M\mathfrak M\le M'$ and $M\mathfrak S^{1/2}\le M'$. In the rest of the appendix $C$ depends only on the crystal, the centers, $r_c$, this list, and $\eta$.

\step{Angular degrees.} Let $\Pi_{d,a}G=Y_{d,a}[G]_{d,a}$ be the projection onto one harmonic in the angles of $x$. Let $\Pi_d=\sum_a\Pi_{d,a}$ and $\Pi_{\ge d}=1-\sum_{e<d}\Pi_e$. These projections commute with $\partial_r$, with radial factors, with derivatives in $y$, with operators that act on the values, and with $\Delta_x$. They commute with rotations of $x$, and for a radial weight $w\ge0$ the integral of $w\,\abs{D_x^jG}^2$, with the full tensor of derivatives, does not change under rotations. Hence different degrees are orthogonal for it:
\begin{equation}\label{eq:E-orthogonal}
\int w(\abs x)\,\abs{D_x^jG}^2\,dx=\sum_{d\ge0}\int w(\abs x)\,\abs{D_x^j\Pi_dG}^2\,dx .
\end{equation}
In particular $\Pi_d$ and $\Pi_{\ge d}$ do not increase such norms. Finally, suppose that $G=\Pi_{\ge d}G$ is of class $C^m$ near the origin. A Taylor term of degree $j$ contains only the angular degrees $j,j-2,\dots$. So all Taylor terms of $G$ of degree less than $d$, up to the degree $m$, vanish.

\subsection{The energy of the other electrons}

The first fact is that the energy of the other electrons, with a hole around the held ones, cannot lie far below $E_0$. The reason is that an electron can be put into the hole at a bounded cost. We write $A(\xi)[u]$ for the quadratic form of $A(\xi)$, and $\beta_l=2\pi/(3\abs{Q_l})$.

\begin{lemma}[Filling the hole]\label{lem:fill}
Let $\phi$ be a real, radial, smooth function with $\norm\phi_2=1$, supported in $B(0,\varrho)$. Let $\abs{\xi_o}+\varrho\le\gamma<4r_c$ for $o\in P$, and let $u\in\Hil_P$ have finite kinetic energy and vanish if one of its electrons is within $\gamma$ of a center. Then
\begin{equation}\label{eq:E-fill-lower}
A(\xi)[u]\ge-\frac12\abs P\,\norm{\nabla\phi}^2\,\norm u^2 .
\end{equation}
In particular $H_c-E_0\ge-C$ on the states with a hole of a fixed radius about $c$.
\end{lemma}

\begin{proof}
We put electrons into the orbitals $\phi(\cdot-o-\xi_o)$, $o\in P$, and antisymmetrize. This gives a state $\Phi$ of $N$ electrons, and we claim that $\norm\Phi=\norm u$ and
\begin{equation}\label{eq:E-fill}
\begin{aligned}
\ip\Phi{(H_l-E_0)\Phi}&=A(\xi)[u]+g(\xi)\norm u^2,\\
g(\xi)&=\sum_{o\in P}\Bigl(\frac12\norm{\nabla\phi}^2-\beta_l\int\abs p^2\phi(p)^2\,dp-Z_o\int\frac{\phi(p)^2}{\abs{\xi_o+p}}\,dp\Bigr).
\end{aligned}
\end{equation}
The orbitals and the electrons of $u$ occupy disjoint regions. Therefore the antisymmetrization keeps the norm and produces no exchange terms, and the kinetic energy of $\Phi$ is that of $u$ plus $\frac12\abs P\,\norm{\nabla\phi}^2\norm u^2$. For the potential energy we average over the position of an inserted electron with the radial density $\phi(\cdot-o-\xi_o)^2$. If $p'$ is outside its support, then $\Delta G_l(\cdot-p')=4\pi/\abs{Q_l}$ on the support, and the average of $G_l(\cdot-p')$ is its value at $o+\xi_o$ plus $\beta_l\int\abs p^2\phi^2$. We apply this to the $N-\abs P$ electrons of $u$, to the other inserted electron, and to the nuclei other than $o$. The first two contribute their repulsion from an electron held at $o+\xi_o$, which is part of $A(\xi)$. The nuclei have the total charge $N$, and by the same computation $V-Z_o/\abs{\cdot-o}$ has the average $(V-Z_o/\abs{\cdot-o})(o+\xi_o)+N\beta_l\int\abs p^2\phi^2$. The sum of the background terms is $\bigl((N-\abs P)-N+(\abs P-1)\bigr)\beta_l\int\abs p^2\phi^2$ for each center, which gives \eqref{eq:E-fill}. The lower bound follows because $H_l\ge E_0$ and the last two terms of $g$ are not positive. For $H_c$ we use \eqref{eq:E-A}.
\end{proof}

Let $\mathcal Q_\sigma$ be the space of states in $\Hil_P$ that have finite kinetic energy and vanish if one of their electrons is within $\sigma$ of a center. The form $A(\xi)[w,v]$ is defined for $w\in\mathcal Q_\sigma$ and every $v\in\Hil_P$ with finite kinetic energy, because the poles at the held electrons are outside the support of $w$ when $\xi$ is small. The next proposition says that this form hardly depends on $\xi$, in a sense that does not see the number of electrons. The reason is that a positive harmonic function is comparable to its value at the center of a ball, and so are its derivatives. The energy, as a function of the position of a held electron, is harmonic up to a small correction.

\begin{proposition}[The form of the other electrons]\label{prop:exterior-form}
Let $0<\sigma\le r_c$. There is a number $C_*$ such that, for large $l$, the forms $q_\xi=A(\xi)+C_*$ have the following properties. We write $q_\xi[w]=q_\xi[w,w]$ and $\norm w_{\mathcal Q}^2=q_0[w]$.
\begin{enumerate}
\item If $\abs{\xi_o}\le\sigma/8$ for $o\in P$, then $q_\xi[w]\ge\norm w^2$ for $w\in\mathcal Q_\sigma$. With the norm $\norm\cdot_{\mathcal Q}$ the space $\mathcal Q_\sigma$ is a Hilbert space.
\item If $\abs{\xi_o}\le\sigma/64$ for $o\in P$, then for $w,v\in\mathcal Q_\sigma$ and every multi-index $\gamma$
\[
C^{-1}\norm w_{\mathcal Q}^2\le q_\xi[w]\le C\norm w_{\mathcal Q}^2,\qquad\abs{\partial_\xi^\gamma q_\xi[w,v]}\le C_\gamma\norm w_{\mathcal Q}\norm v_{\mathcal Q} .
\]
\item For $\gamma\ne0$ the form $\partial_\xi^\gamma q_\xi$ is the multiplication by a real function of $\xi$ and $Y$. If $\gamma$ contains derivatives in both $x$ and $y$, then this function does not depend on $Y$.
\item Let $g$ be a bounded Lipschitz function of the other electrons. If $v$ has finite kinetic energy and $gv\in\mathcal Q_\sigma$, then
\begin{equation}\label{eq:E-ims}
\Re q_\xi[g^2v,v]=q_\xi[gv]-\frac12\bignorm{\abs{\nabla g}\,v}^2 .
\end{equation}
If $\abs g\le G_0$ and $\abs{\nabla g}\le G_1$, then $q_\xi[gw]\le4G_0^2\,q_\xi[w]+G_1^2\norm w^2$ for $w\in\mathcal Q_\sigma$.
\item If $w\in\mathcal Q_\sigma$ and $J_{\sigma'}w=w$ for some $\sigma'$, then $A(\xi)[w,J_{\sigma'}v]=A(\xi)[w,v]$ for every $v$ with finite kinetic energy.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} We apply Lemma~\ref{lem:fill} with an orbital $\phi$ supported in $B(0,\sigma/8)$ and $\gamma=\sigma/4$, and take $C_*=\frac12\abs P\,\norm{\nabla\phi}^2+1$. For fixed $l$ the potential is form bounded relative to the kinetic energy with bound zero, and to vanish near the centers is a closed condition. Hence $q_0$ is a closed form, and $\mathcal Q_\sigma$ is complete.

\emph{(2)} Let $w\in\mathcal Q_\sigma$ and consider $q_\xi[w]$ for $\abs{\xi_o}<\sigma/2$. On the support of $w$ the potentials \eqref{eq:E-P} are smooth in $\xi$, so we may differentiate under the integral. In the variable $\xi_o$, the held electron sees $N-1$ other electrons at a positive distance and nuclei of total charge $N$, whose pole at $o$ is removed. Since $\Delta G_l=4\pi/\abs{Q_l}$ away from the pole, the Laplacian of $q_\xi[w]$ in $\xi_o$ is $-4\pi\norm w^2/\abs{Q_l}$. Hence
\[
\Phi(\xi)=q_\xi[w]+\beta_l\abs\xi^2\norm w^2
\]
is harmonic, and by (1) it is positive for $\abs{\xi_o}\le\sigma/8$. Let $b=\sigma/32$. For $\abs\xi\le b$ the ball $B(\xi,b)$ is contained in $B(0,2b)$, and $B(0,b)$ is contained in $B(\xi,2b)$. The mean-value property and the positivity of $\Phi$ therefore give
\[
2^{-3\abs P}\,\Phi(0)\le\Phi(\xi)\le2^{3\abs P}\,\Phi(0) .
\]
Writing $\Phi=\Phi*\vartheta$ with a radial mollifier $\vartheta$ supported in $B(0,b)$ and differentiating $\vartheta$, we also get $\abs{\partial^\gamma\Phi(\xi)}\le C_\gamma\Phi(0)$. The correction $\beta_l\abs\xi^2\norm w^2$ is at most $C q_\xi[w]$ by (1). Since $\abs{\xi_o}\le\sigma/64$ implies $\abs\xi\le b$, this proves (2) for $v=w$, and polarization gives the general case.

\emph{(3)} The derivatives fall on the potentials $P_o$ and on the repulsion $G_l(c+x-R-y)$ of the held electrons. Only the repulsion depends on both $x$ and $y$.

\emph{(4)} For real $g$ we have $\Re\ip{\nabla(g^2v)}{\nabla v}=\norm{\nabla(gv)}^2-\norm{\abs{\nabla g}v}^2$, and the potential commutes with $g$. This is \eqref{eq:E-ims}. For the second claim we may take $G_0=1$. The functions $g_1=g/2$ and $g_2=(1-g^2/4)^{1/2}$ satisfy $g_1^2+g_2^2=1$ and $\abs{\nabla g_1}^2+\abs{\nabla g_2}^2\le\frac12\abs{\nabla g}^2$. We add \eqref{eq:E-ims} for $g_1$ and $g_2$, with $v=w$, and drop $q_\xi[g_2w]\ge0$. This gives $q_\xi[g_1w]\le q_\xi[w]+\frac14G_1^2\norm w^2$.

\emph{(5)} The states $w$ and $\nabla w$ vanish almost everywhere where $J_{\sigma'}\ne1$. Where $J_{\sigma'}=1$ its gradient is zero, because one is its largest value. Thus neither the kinetic nor the potential energy sees $J_{\sigma'}$.
\end{proof}

The proposition remains true with a larger $C_*$, which changes $\norm\cdot_{\mathcal Q}$ to an equivalent norm. From now on we fix a list of cutoffs as in Section~\ref{sec:E-setting}, let $\mathcal Q=\mathcal Q_{\sigma_{I_1}}$ be the space for the smallest width, and use its $C_*$. All spaces $\mathcal Q_{\sigma_i}$ are contained in $\mathcal Q$, and we use the norm of $\mathcal Q$ on them. For one held electron $\norm w_{\mathcal Q}^2=\ip w{(H_c-E_0)w}+(\nu_c+C_*)\norm w^2$, so the states in $\mathcal Q$ are in the form domain of $H_c$.

\subsection{The weights}

We show that each derivative costs at most one step in the list of weighted cutoffs, and that the weights have moments.

\begin{lemma}[Weights]\label{lem:weights}
\begin{enumerate}
\item We have $\abs{\nabla\mathfrak S}^2\le C\mathfrak S$, $\abs{\nabla\mathfrak M}^2\le C\mathfrak S$, and $\abs{\nabla m_o(p)}^2\le C\mathfrak S$ for $\abs p\le r_{\mathrm{obs}}$. Therefore $\abs{\nabla M}\le CM'$ for every weighted cutoff $M$, with a constant that depends on its depth.
\item For $w,v\in\mathcal Q$ and $\abs p\le r_{\mathrm{obs}}$ we have $\abs{\ip w{m_o(p)v}}\le C\norm w_{\mathcal Q}\norm v_{\mathcal Q}$.
\item Let all other electrons be at a distance of at least $\sigma_{I_1}$ from the centers, and let $\abs{\xi_o}\le r_{\mathrm{obs}}/2$. Then for every $\alpha\ne0$
\begin{equation}\label{eq:E-potential-bounds}
\abs{\partial^\alpha P_o(\xi_o)}\le C_\alpha\mathfrak M,\qquad\abs{\nabla\partial^\alpha P_o(\xi_o)}^2\le C_\alpha\mathfrak S .
\end{equation}
Consequently $\abs B\le Cr\mathfrak M$ and $\abs{\partial_x^\alpha\partial_y^\beta B}\le C_{\alpha\beta}\mathfrak M$ for $\alpha\ne0$, and for $\beta\ne0$
\begin{equation}\label{eq:E-increment-bounds}
\abs{\partial_y^\beta B}\le C_\beta r,\qquad\abs{\partial_y^\beta W_y}\le C_\beta\mathfrak M .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} From $\abs{\nabla\varsigma}\le C\varsigma$ and $\varsigma\le1$ we get $\abs{\nabla_i\mathfrak S}^2\le C\sum_o\varsigma(y_i-o)$, and we sum over $i$. The smeared kernel satisfies $\abs{D^2(\eta*G_l)(u)}\le C(1+\abs u)^{-3}$ by \eqref{eq:kernel}. Hence $\abs{\nabla_im_o(p)}^2\le C(1+\abs{y_i-o})^{-6}\le C\varsigma(y_i-o)$, and the sum over $i$ is at most $C\mathfrak S$. By the Cauchy--Schwarz inequality $\abs{\nabla_i\mathfrak M}^2\le\sum_o\int_{\abs p<r_{\mathrm{obs}}}\abs{\nabla_im_o(p)}^2dp$, which gives the bound for $\mathfrak M$. Since $\mathfrak M\ge1$ and $\mathfrak S\ge1$,
\begin{equation}\label{eq:E-weight-rule}
\bigabs{\nabla(\mathfrak M^\mu\mathfrak S^\nu)}\le C\,\mathfrak M^\mu\,\mathfrak S^{\nu+1/2} ,
\end{equation}
and with \eqref{eq:E-nested} this gives $\abs{\nabla M}\le CM'$.

\emph{(2)} Since $\eta$ is radial, $m_c(p)$ is the average of $\nabla P_c$ over a ball of radius $r_\eta$ about $p$ with the density $\eta$. The function $\nabla P_c(x)$ is the derivative of $A(x,0)$ in $x$, less the derivative of $G_l(c+x-R)$ if two electrons are held, which is bounded. Thus the claim follows from (2) and (3) of Proposition~\ref{prop:exterior-form}. The center $R$ is the same with derivatives in $y$.

\emph{(3)} In the ball $\abs p<\sigma_{I_1}$ the function $P_o$ has no poles, and $\Delta P_o=-4\pi\abs P/\abs{Q_l}$. Hence $P_o(p)+\abs P\beta_l\abs p^2$ is harmonic there. An average with the radial density $\eta$ does not change a harmonic or a linear function, so $m_o=\nabla P_o$ for $\abs p<r_{\mathrm{obs}}$. The gradient of the harmonic function is therefore bounded by $C\mathfrak M$ in $L^2(B(0,r_{\mathrm{obs}}))$, and the interior estimates for harmonic functions bound all its derivatives by $C\mathfrak M$ on the ball of half the radius. This is the first bound in \eqref{eq:E-potential-bounds}. For the second, $\nabla_i\partial^\alpha P_o(\xi_o)$ is a derivative of $G_l$ of order $\abs\alpha+1\ge2$ at $o+\xi_o-y_i$. The distance of $y_i$ from $o+\xi_o$ is at least $\sigma_{I_1}/2$ and at least $\frac12\abs{y_i-o}$. Therefore the square of the derivative is at most $C(1+\abs{y_i-o})^{-6}\le C\varsigma(y_i-o)$, and we sum over $i$. The bounds for $B$ and $W_y$ follow from \eqref{eq:E-increments}, in which the terms with the repulsion of the held electrons are smooth and only these depend on both $x$ and $y$. For $\abs B$ and $\abs{\partial_y^\beta B}$ we integrate from $x=0$, where $B$ vanishes.
\end{proof}

The next lemma is the energy estimate for $F$ itself. Let $r_*=\min\bigl(\frac12r_{\mathrm{obs}},(16Z+1)^{-1},(16\zeta+1)^{-1}\bigr)$. We choose cutoffs $\lambda_i=\chi_i(\xi)J_i$, $0\le i\le I_1$, where $\chi_i$ is a product of smooth cutoffs in $x$ and $y$ with values in $[0,1]$, supported in $\abs{\xi_o}<r_*$ and equal to one for $\abs{\xi_o}<\frac12r_*$, such that $\chi_{i+1}=1$ on the support of $\chi_i$. Then $\abs{\nabla_\xi\lambda_i}+\abs{\nabla\lambda_i}\le C\lambda_{i+1}$ by \eqref{eq:E-nested}.

\begin{lemma}[Energy near the centers]\label{lem:E-energy}
For $i<I_1$ and every bounded Lipschitz function $\psi$ of the other electrons
\begin{equation}\label{eq:E-energy}
\int\Bigl(\norm{\nabla_\xi(\lambda_i\psi F)}^2+\norm{\lambda_i\psi F}_{\mathcal Q}^2\Bigr)d\xi\le C\int\Bigl(\norm{\lambda_{i+1}\psi F}^2+\bignorm{\lambda_{i+1}\abs{\nabla\psi}F}^2\Bigr)d\xi .
\end{equation}
\end{lemma}

\begin{proof}
Let $g=\lambda_i\psi$. We pair \eqref{eq:E-equation} with $g^2F$ and integrate by parts in $\xi$ and in the other electrons. By \eqref{eq:E-ims} and the same formula in $\xi$,
\[
0=\int\Bigl(\frac12\norm{\nabla_\xi(gF)}^2-\sum_{o\in P}\frac{Z_o}{\abs{\xi_o}}\norm{gF}^2+q_\xi[gF]-C_*\norm{gF}^2-\frac12\bignorm{(\abs{\nabla_\xi g}^2+\abs{\nabla g}^2)^{1/2}F}^2\Bigr)d\xi .
\]
Since $\abs{\xi_o}\le r_*$, Hardy's inequality bounds the integral of $Z_o\norm{gF}^2/\abs{\xi_o}$ by $4Z_or_*\le\frac14$ times that of $\norm{\nabla_{\xi_o}(gF)}^2$. By Proposition~\ref{prop:exterior-form}(2) we have $q_\xi[gF]\ge c\norm{gF}_{\mathcal Q}^2$. The derivatives of $g$ are at most $C\lambda_{i+1}(\abs\psi+\abs{\nabla\psi})$, and the lemma follows.
\end{proof}

\begin{proposition}[Moments of the weights]\label{prop:E-moments}
For all integers $a,\nu\ge0$ and $i+2a\le I_1$, for large $l$ and every ground state,
\begin{equation}\label{eq:E-moments}
\int\bignorm{\mathfrak M^a\,\mathfrak S^{\nu/2}\,\lambda_iF}^2\,d\xi\le C .
\end{equation}
\end{proposition}

\begin{proof}
\step{The count.} Let $a=0$. By \eqref{eq:held-count} and \eqref{eq:E-slice-two} the integral is at most the expectation of the product of $\mathfrak S^\nu$, formed with all electrons, and of the numbers of electrons in the balls $B(o,1)$. The largest values $\varsigma_j$ of $\varsigma$ on the cells $Q^{(j)}$ of $Q_l$, counted from a center, add up to at most $C$. So by Jensen's inequality $\mathfrak S^\nu\le C\bigl(1+\sum_{j}\varsigma_jN_{Q^{(j)}}^\nu\bigr)$ for $\nu\ge1$, with one such sum for each center. All moments of the number of electrons in a ball of fixed radius are bounded, uniformly in the ball (Proposition~\ref{prop:ground-estimates}). With H\"older's inequality this gives \eqref{eq:E-moments}.

\step{The field at a point.} Fix $o$, a point $\abs p\le r_{\mathrm{obs}}$, and a component $m$ of $m_o(p)$, and let $\langle m\rangle=(1+m^2)^{1/2}$. We claim that for $i+j\le I_1$ and all $\nu$
\begin{equation}\label{eq:E-field-moments}
T_{i,j,\nu}=\int\bignorm{\langle m\rangle^{j/2}\,\mathfrak S^{\nu/2}\lambda_iF}^2\,d\xi\le C .
\end{equation}
Here the field is controlled by the energy: Lemma~\ref{lem:weights}(2) bounds one power of $m$ by the norm of $\mathcal Q$, and Lemma~\ref{lem:E-energy} bounds this norm by weights of lower order. Let $\psi=\langle m\rangle^{j/2}\mathfrak S^{\nu/2}$ and $\psi'=\psi\,m/\langle m\rangle$. By Lemma~\ref{lem:weights}(1), $\abs{\nabla\psi}^2+\abs{\nabla\psi'}^2\le C\langle m\rangle^j\mathfrak S^{\nu+1}$. Therefore
\begin{align*}
\int\Bignorm{\frac{m}{\langle m\rangle^{1/2}}\,\psi\lambda_iF}^2d\xi&=\int\ip{\lambda_i\psi F}{m\,\lambda_i\psi'F}\,d\xi\\
&\le C\Bigl(\int\norm{\lambda_i\psi F}_{\mathcal Q}^2\,d\xi\Bigr)^{1/2}\Bigl(\int\norm{\lambda_i\psi'F}_{\mathcal Q}^2\,d\xi\Bigr)^{1/2}\le C\,T_{i+1,j,\nu+1} .
\end{align*}
Since $\langle m\rangle\le1+m^2/\langle m\rangle$, this gives $T_{i,j+1,\nu}\le C\,T_{i+1,j,\nu+1}$. After $j$ steps we reach $T_{i+j,0,\nu+j}$, which is bounded by the first step.

\step{The field weight.} By H\"older's inequality $\mathfrak M^{2a}\le C\bigl(1+\sum_o\int_{\abs p<r_{\mathrm{obs}}}\abs{m_o(p)}^{2a}\,dp\bigr)$. Integrating \eqref{eq:E-field-moments} with $j=2a$ over $p$, we get \eqref{eq:E-moments}.
\end{proof}

\subsection{The equations for the angular degrees}

We now sort $F$ by its degree in the angles of $x$. When a second electron is held near $R$, we first remove the cusp in $y$. Let
\[
v=e^{\zeta s}F,\qquad\kappa_d=\frac Z{d+1},\qquad w_d=\Pi_{\ge d}v,\qquad h_d=e^{\kappa_dr}\Pi_dv .
\]
For one held electron $v=F$. In dimension $m\ge3$ the product rule gives, for a function $u$ of $p\in\R^m$ and $\mu\in\R$,
\begin{equation}\label{eq:E-gauge}
\Bigl(-\frac12\Delta-\frac{\mu(m-1)}{2\abs p}\Bigr)\bigl(e^{-\mu\abs p}u\bigr)=e^{-\mu\abs p}\Bigl(-\frac12\Delta+\mu\,\partial_{\abs p}-\frac12\mu^2\Bigr)u .
\end{equation}
The second derivatives of the exponential are of order $1/\abs p$, so for $u$ locally in $H^2$ the formula holds across the origin by Hardy's inequality. We use it in \eqref{eq:E-equation} in the variable $y$ with $m=3$ and $\mu=\zeta$, split $A=A(0,y)+B$, and project in $x$. With
\[
\mathcal L=-\frac12\Delta_\xi+A(0,y)-\frac12\zeta^2+\zeta\partial_s
\]
this gives the equation for the part of degree at least $d$,
\begin{equation}\label{eq:E-tail}
\mathcal Lw_d=\frac Zr\,w_d-\Pi_{\ge d}(Bv) .
\end{equation}
For a single degree we use \eqref{eq:E-gauge} in $x$ too, with $\mu=\kappa_d$. Since $\kappa_d-Z=-d\kappa_d$, a multiple of $1/r$ remains and combines with the radial derivative:
\begin{equation}\label{eq:E-mode}
\mathcal Lh_d=\frac12\kappa_d^2h_d-\kappa_d\Bigl(\partial_r-\frac dr\Bigr)h_d+\tilde g_d,\qquad\tilde g_d=-e^{\kappa_dr}\,\Pi_d(Bv) .
\end{equation}
The operator $\partial_r-d/r$ vanishes on the leading term $r^dY_{d,a}$ of $h_d$. This is why the exponential factor helps. For fixed $l$ all terms of the two equations are locally in $L^2$.

The regularity proof stays in these three-dimensional equations. Only at the end do we pass to $n_d=2d+3$ dimensions. For a function $G$ of $x$ and a fixed harmonic $Y_{d,a}$ let
\[
(\mathcal T_dG)(X)=\abs X^{-d}\,[G]_{d,a}(\abs X),\qquad X\in\R^{n_d} .
\]

\begin{lemma}[Radial lift]\label{lem:E-lift}
Let $0<\rho'<\rho$, let $j\ge0$ be an integer, and let $G\in H^j(\abs x<\rho)$ have values in a Hilbert space. Then
\begin{equation}\label{eq:E-lift}
\norm{\mathcal T_dG}_{H^j(\abs X<\rho')}\le C\norm G_{H^j(\abs x<\rho)} ,
\end{equation}
and if $j\ge2$, then $\Delta_X\mathcal T_dG=\mathcal T_d\Delta_xG$ for $\abs X<\rho$.
\end{lemma}

\begin{proof}
After multiplying $G$ by a radial cutoff, we may assume that it is defined on $\R^3$, and by density that it is smooth with compact support. Taylor's formula shows that $t^{-d}[G]_{d,a}(t)$ is a smooth even function of $t$, so $\mathcal T_dG$ is smooth. If $f(t)=t^d\phi(t)$, then
\[
f''+\frac2tf'-\frac{d(d+1)}{t^2}f=t^d\Bigl(\phi''+\frac{2d+2}t\phi'\Bigr) ,
\]
which is the second claim. Polar coordinates give $\ip{\mathcal T_dG}{\mathcal T_dG'}=\abs{S^{2d+2}}\,\ip{\Pi_{d,a}G}{G'}$ in $L^2$, since $t^{-2d}\,t^{2d+2}=t^2$. We take $G'=(1-\Delta)^jG$ and use the second claim. Then $\norm{\mathcal T_dG}_{H^j}^2=\abs{S^{2d+2}}\,\norm{\Pi_{d,a}G}_{H^j}^2$ on the whole spaces, which gives \eqref{eq:E-lift}.
\end{proof}

The lift commutes with derivatives in $y$, with operators on the values, and with radial factors, and it takes $\partial_r-d/r$ to $\partial_{\abs X}$. Let
\begin{equation}\label{eq:E-U}
U_d=\mathcal T_dh_d=e^{\kappa_d\abs X}\,\mathcal T_d(e^{\zeta s}F),\qquad g_d=\mathcal T_d\tilde g_d .
\end{equation}
For one held electron $U_d$ is the function \eqref{eq:E-profile} with $k=d$.

\subsection{Tools}

The functions in this section have values in a Hilbert space.

\begin{lemma}[Hardy inequalities]\label{lem:hardy}
\begin{enumerate}
\item If $f\in H^1(\R^3)$, then $\norm{\abs p^{-1}f}_{L^2}\le2\norm{\partial_{\abs p}f}_{L^2}$. On a ball $D=\{\abs y<\rho\}$ in $\R^3$ we have $\int_D\abs f^2\,\abs y^{-2}\,dy\le C\norm f_{H^1(D)}^2$. For $\abs\mu\le\mu_0$ we also have $\norm{e^{\mu\abs y}f}_{H^2(D)}\le C\norm f_{H^2(D)}$. The constants depend only on $\rho$ and $\mu_0$.
\item Let $0\le m\le d+1$, and let $u\in H^m(\R^3)$ have only angular degrees of at least $d$, so that $u=\Pi_{\ge d}u$. Then
\begin{equation}\label{eq:E-hardy}
\bignorm{\abs x^{j-m}D^ju}_{L^2}\le C_m\norm{D^mu}_{L^2}\qquad(0\le j\le m) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} The first bound is Hardy's inequality. On the ball we extend $f$ to a function in $H^1(\R^3)$. The second derivatives of $e^{\mu\abs y}$ are at most $C(1+\abs y^{-1})$, so the last claim follows from the product rule and the second bound.

\emph{(2)} Let $u$ first be smooth with compact support. Its Taylor terms of degree less than $d$ vanish, in particular those up to the degree $m-2$. Let $f=D^ju$ with $j<m$, and let $a=m-j\ge1$. We integrate the divergence of $x\abs x^{-2a}\abs f^2$ over $\abs x>\tau$, and the Cauchy--Schwarz inequality gives, as $\tau\to0$,
\[
\abs{3-2a}\,\bignorm{\abs x^{-a}f}\le2\,\bignorm{\abs x^{1-a}\nabla f} .
\]
The boundary term tends to zero: it is at most $C\tau^{3-2a}\sup_{\abs x=\tau}\abs f^2$, and if $a\ge2$, then Taylor's formula gives $f=O(\abs x^{a-1})$. The factor $3-2a$ is not zero. Iteration gives \eqref{eq:E-hardy}. For general $u$ we approximate by convolution with a smooth radial function, which keeps the angular degrees, and multiply by a radial cutoff.
\end{proof}

We use \eqref{eq:E-hardy} for functions near the origin, after multiplication by a cutoff. If a function has derivatives in $L^2$ off the origin of $\R^3$, up to some order, which come from a product rule, then these are its weak derivatives across the origin as well. The error of removing a ball of radius $\tau$ is at most $C\tau^{1/2}$ times the norm of the preceding derivative on a shell of radius $\tau$.

\begin{lemma}[Even functions]\label{lem:even}
Let $u\in H^\sigma(\R^m)$ be even.
\begin{enumerate}
\item If $\sigma=\frac m2+\frac32$, then $u$ is continuous, $\sup\norm u\le C\norm u_{H^\sigma}$, and $\norm{u(X)-u(0)}\le C\abs X^{3/2}\norm u_{H^\sigma}$. Moreover $\norm{u(X)-u(0)}=o(\abs X^{3/2})$ as $X\to0$.
\item If $\sigma=\frac m2+\frac52$, then the second derivatives of $u$ are continuous, $\sup\norm{D^2u}\le C\norm u_{H^\sigma}$, and $\nabla u(0)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\hat u$ be the Fourier transform. The continuity and the bounds on $u$ and $D^2u$ follow from the Cauchy--Schwarz inequality, because $(1+\abs p^2)^{-\sigma}$, and in the second case $\abs p^4(1+\abs p^2)^{-\sigma}$, is integrable. The gradient of an even function is odd, so it vanishes at the origin. Since $u$ is even, $u(X)-u(0)$ is the integral of $\hat u(p)(\cos(X\cdot p)-1)$. From $\abs{\cos t-1}\le\min(2,t^2/2)$ and $2\sigma=m+3$ we get
\[
\norm{u(X)-u(0)}^2\le C\norm u_{H^\sigma}^2\Bigl(\abs X^4\int_{\abs p<1/\abs X}\abs p^{4-2\sigma}\,dp+\int_{\abs p>1/\abs X}\abs p^{-2\sigma}\,dp\Bigr)\le C\abs X^3\,\norm u_{H^\sigma}^2 .
\]
For the last claim we split off the part of $\hat u$ in a large ball. This part of $u$ is smooth and even, so it changes by $O(\abs X^2)$, and the rest has a small norm.
\end{proof}

\subsection{Regularity in the position of the held electron}

\step{Norms.} Let $D_\rho$ be the set of $\xi$ with $\abs{\xi_o}<\rho$ for $o\in P$. For a function $f$ on $D_\rho$ with values in $\Hil_P$ let $\norm f_{a,b;\rho}$ be the sum of the norms of $D_x^\alpha D_y^\beta f$ in $L^2(D_\rho;\Hil_P)$ over $\abs\alpha\le a$ and $\abs\beta\le b$, and let $\norm f^{\mathcal Q}_{a,b;\rho}$ be the same with values in $\mathcal Q$. The energy bounds one more derivative or the norm of $\mathcal Q$, and we collect this in
\begin{equation}\label{eq:E-energy-norm}
\mathsf E_{a,b;\rho}[f]=\norm f_{a+1,b;\rho}+\norm f_{a,b+1;\rho}+\norm f^{\mathcal Q}_{a,b;\rho} .
\end{equation}
If one electron is held, then $b=0$ and the second term is absent. If two are held, then we need two derivatives in $y$ as well. We carry them in the values. Let
\begin{equation}\label{eq:E-values}
\begin{aligned}
&\mathcal X=\Hil,&&\mathcal X^+=\mathcal Q&&\text{(one held electron)},\\
&\mathcal X=H^2(\abs y<\rho;\Hil_2),&&\mathcal X^+=H^3(\abs y<\rho;\Hil_2)\cap H^2(\abs y<\rho;\mathcal Q)&&\text{(two held electrons)},
\end{aligned}
\end{equation}
and let $b_*=0$ or $b_*=2$ be the number of derivatives in $y$. Then $\norm f_{a,b_*;\rho}$ is the norm of $f$ in $H^a(\abs x<\rho;\mathcal X)$, and $\mathsf E_{a,b_*;\rho}[f]$ is that in $H^{a+1}(\mathcal X)\cap H^a(\mathcal X^+)$. The radius $\rho$ of the ball in $y$ may decrease finitely many times during the proof, and we do not indicate it in $\mathcal X$.

\begin{theorem}[Regularity]\label{thm:lifted}
Let $M$ be a weighted cutoff of depth at most $I_0$. There are $\rho>0$ and $C$ such that, for large $l$, for every ground state:
\begin{enumerate}
\item For $0\le d\le d_0+1$ and $0\le j\le d_0+3$, with $p_d(j)=(j-d-2)_+$,
\begin{equation}\label{eq:E-weighted-bound}
\bignorm{r^{p_d(j)}D_x^j(M\,\Pi_{\ge d}v)}_{L^2(\abs x<\rho;\mathcal X)}\le C .
\end{equation}
\item For $d\le d_0$ and every harmonic of degree $d$, on $\abs X<\rho$ in $\R^{n_d}$,
\begin{equation}\label{eq:E-lifted-bound}
\norm{MU_d}_{H^{d+4}(\mathcal X)}+\norm{MU_d}_{H^{d+3}(\mathcal X^+)}+\norm{Mg_d}_{H^{d+2}(\mathcal X)}\le C .
\end{equation}
\item For almost every $\abs x<\rho$ we have $\norm{M\,\Pi_{\ge d_0+1}F(x)}_{\mathcal X}\le C\abs x^{d_0+1}$.
\end{enumerate}
\end{theorem}

The exponent $p_d(j)$ is the rule described in the outline: the part of degree at least $d$ has $d+2$ derivatives without a weight, and each further derivative costs one power of $r$. The proof is an induction on the order $j$, for all degrees $d$ at once. Each step raises $j$ by one and replaces $M$ by its successor on the right side.

\step{The energy step.} One step is the usual estimate by difference quotients, for functions with values in $\Hil_P$. Its content is that the constants do not depend on the number of electrons.

\begin{lemma}[Energy step]\label{lem:E-step}
Let $w$ be one of the functions $w_d$ and $h_d$, and write its equation as $\mathcal Lw=G$. Let $M=J_i\mathfrak M^\mu\mathfrak S^\nu$ be a weighted cutoff with $i<I_1-1$, let $\rho_0<\rho_1\le\frac12r_{\mathrm{obs}}$, $a\ge0$, and $0\le b\le b_*$. Then
\begin{align}
\mathsf E_{a+1,b;\rho_0}[Mw]&\le C\bigl(\norm{M'w}_{a+1,b;\rho_1}+\norm{MG}_{a,b;\rho_1}\bigr),\label{eq:E-step}\\
\mathsf E_{0,b;\rho_0}[Mw]&\le C\bigl(\norm{M'w}_{0,b;\rho_1}+\norm{MG}_{0,(b-1)_+;\rho_1}\bigr),\label{eq:E-step-zero}
\end{align}
if the right side is finite. For $j\ge2$ and the shells $S_\tau=\{\tau<r<2\tau\}$ and $S_\tau^*=\{\frac12\tau<r<4\tau\}$, with $4\tau\le\rho_1$,
\begin{equation}\label{eq:E-step-shell}
\norm{D_x^j(Mw)}_{L^2(S_\tau;\mathcal X)}\le C\Bigl(\tau^{-1}\norm{D_x^{j-1}(M'w)}_{L^2(S_\tau^*;\mathcal X)}+\norm{D_x^{j-2}(MG)}_{L^2(S_\tau^*;\mathcal X)}\Bigr),
\end{equation}
where $\mathcal X$ on the right belongs to a larger ball in $y$. The constants do not depend on $\tau$.
\end{lemma}

\begin{proof}
Let $\mathcal D=\mathcal D_x\mathcal D_y$ be a product of difference quotients with small steps, $j'\le a+1$ of them in $x$ and $b'\le b$ in $y$, with $j'=0$ for \eqref{eq:E-step-zero}. Let $\chi$ be a product of cutoffs in $x$ and $y$ that is one on $D_{\rho_0}$ and supported in $D_{\rho_1}$, let $\Phi=\chi M$, and let $u=\mathcal Dw$. We pair the equation with $\mathcal D^*(\Phi^2u)$ and move $\mathcal D$ to the other side. The quotients commute with all terms of $\mathcal L$ except that those in $y$ do not commute with $A(0,y)$ and $\partial_s$. By \eqref{eq:E-ims}, and by the same formula in $\xi$, the real part of the result is
\begin{equation}\label{eq:E-step-identity}
\begin{aligned}
\frac12\norm{\nabla_\xi(\Phi u)}^2+\int q_{(0,y)}[\Phi u]\,d\xi
={}&\frac12\bignorm{(\abs{\nabla_\xi\Phi}^2+\abs{\nabla\Phi}^2)^{1/2}u}^2+\Bigl(C_*+\frac12\zeta^2\Bigr)\norm{\Phi u}^2\\
&+\Re\ip{\Phi^2u}{\mathcal DG}-\zeta\Re\ip{\Phi^2u}{\mathcal D\partial_sw}-\Re\mathcal R .
\end{aligned}
\end{equation}
Here norms and inner products are those of $L^2(D_{\rho_1};\Hil_P)$, and $\mathcal R$ contains the commutators with $A(0,y)$. By Proposition~\ref{prop:exterior-form}(2) the left side is at least $\frac12\norm{\nabla_\xi(\Phi u)}^2+c\int\norm{\Phi u}_{\mathcal Q}^2$. We bound the terms on the right.

\emph{Cutoffs.} By Lemma~\ref{lem:weights}(1) the derivatives of $\Phi$ are at most $CM'$, with one constant for any number of electrons. A difference quotient is bounded in $L^2$ by the derivative on a slightly larger set. Hence the first two terms are at most $C\norm{M'w}_{j',b';\rho_1}^2$.

\emph{Source.} If $j'\ge1$, then we move one quotient in $x$ back to $\Phi^2u$. Hence
\[
\abs{\ip{\Phi^2u}{\mathcal DG}}\le C\,\norm{MG}_{j'-1,b';\rho_1}\bigl(\norm{\nabla_x(\Phi u)}+\norm{M'w}_{j',b';\rho_1}\bigr) .
\]
If $j'=0$ and $b'\ge1$, then we move a quotient in $y$ in the same way, and if $j'=b'=0$, then we use the Cauchy--Schwarz inequality.

\emph{Commutators with the potential.} The operator $A(0,y)$ depends on $y$ only through the function $W_y$ in \eqref{eq:E-increments}. Thus $\mathcal R$ is a sum of at most three terms in which one or two quotients of $\mathcal D_y$ fall on $W_y$. Where $M\ne0$ these quotients of $W_y$ are at most $C\mathfrak M$ by Lemma~\ref{lem:weights}(3), and $M\mathfrak M\le M'$. Hence $\abs{\mathcal R}\le C\norm{\Phi u}\,\norm{M'w}_{j',b'-1;\rho_1}$.

\emph{The derivative $\partial_s$.} Its coefficient $e=y/\abs y$ is not continuous at $y=0$. Let $f=\mathcal D_xw$. If $b'=0$, then the term is at most $\norm{\Phi u}\bigl(\norm{\nabla_y(\Phi u)}+C\norm{M'w}_{j',0;\rho_1}\bigr)$. If $b'=1$, then the quotient may fall on $e$ and produces a factor of at most $2/\abs y$. By Hardy's inequality for $\Phi u$ this contribution is at most
\[
2\Bignorm{\frac{\Phi u}{\abs y}}\,\norm{\Phi\nabla_yf}\le4\,\norm{\nabla_y(\Phi u)}\,\norm{Mw}_{j',1;\rho_1} .
\]
If $b'=2$, then we first move one of the two quotients to $\Phi^2u$. The other one produces at most $C\norm{Mw}_{j',2;\rho_1}$, again by Hardy's inequality. So $e$ is differentiated only once. This is why we stop at two derivatives in $y$.

In each product we absorb a small multiple of $\norm{\nabla_\xi(\Phi u)}^2$ in the left side of \eqref{eq:E-step-identity}. The rest is at most the square of the right side of \eqref{eq:E-step} or \eqref{eq:E-step-zero}. As the steps tend to zero, weak limits in $L^2(\Hil_P)$ and in $L^2(\mathcal Q)$ give the derivatives of $Mw$.

For \eqref{eq:E-step-shell} we use $j-1$ quotients in $x$ with steps less than $\tau/8$ and a cutoff in $x$ that is one on $S_\tau$ and supported in $S_\tau^*$. Its derivative is at most $C/\tau$, and it occurs only in the first term of \eqref{eq:E-step-identity} and in the source, each time with exactly $j-1$ derivatives of $w$. All other terms are as before.
\end{proof}

\step{The first derivatives.} We claim that for weighted cutoffs $M$ of depth at most $I$, on a fixed ball,
\begin{equation}\label{eq:E-base}
\mathsf E_{0,b_*;\rho}[Mv]\le C .
\end{equation}
Let first the depth of $M=J_i\mathfrak M^\mu\mathfrak S^\nu$ be at most $I+2$. We apply Lemma~\ref{lem:E-energy} with $\psi=\mathfrak M^\mu\mathfrak S^\nu$. By \eqref{eq:E-weight-rule} the right side is at most a constant times the integral of $\norm{\mathfrak M^\mu\mathfrak S^{\nu+1/2}\lambda_{i+1}F}^2$. Proposition~\ref{prop:E-moments} bounds it, because $(i+1)+2\mu\le3I+7\le I_1$. Hence $\mathsf E_{0,0;\rho}[Mv]\le C$, since $e^{\zeta s}$ and its gradient are bounded. For one held electron this is \eqref{eq:E-base}. For two we apply \eqref{eq:E-step-zero} to $w_0=v$ with $b=1$ and then with $b=2$. The source is $Zv/r-Bv$. Hardy's inequality in $x$ bounds $M\,D_y^\beta v/r$ by the energy norm of the preceding step, and $M\,D_y^\beta(Bv)$ costs one successor by Lemma~\ref{lem:weights}(3). Each step lowers the admissible depth by one, and we arrive at $I$.

\begin{proof}[Proof of Theorem~\ref{thm:lifted}]
We prove more than \eqref{eq:E-weighted-bound}, namely that it holds for depths up to $I$ if $j\le1$ and up to $I+1-j$ if $j\ge2$. Since $j\le d_0+3$, this includes all depths up to $I_0+3$. For $j\le1$ the claim is \eqref{eq:E-base}, because $\Pi_{\ge d}$ does not increase the norms. Derivatives with a positive weight are first taken off the origin.

\step{The potential of the other electrons.} Suppose that \eqref{eq:E-weighted-bound} holds for $M'$ and all orders up to $j$, for all degrees $d\le d_0+1$. We claim that then
\begin{equation}\label{eq:E-regular-source}
\bignorm{r^{p_d(j)}D_x^j(M\,\Pi_{\ge d}(Bv))}_{L^2(\mathcal X)}\le C .
\end{equation}
We split $v=\Pi_{\ge d}v+\sum_{e<d}\Pi_ev$. In the first part the derivatives of $B$ are at most $C\mathfrak M$ by Lemma~\ref{lem:weights}(3), and $p_d(j)\ge p_d(i)$ for $i\le j$. So the product rule and \eqref{eq:E-orthogonal} give the claim for it. In the part of degree $e<d$ we subtract from $B$ its Taylor polynomial in $x$ of degree $d-e-1$ at $x=0$. The product of this polynomial with $\Pi_ev$ has angular degrees of at most $d-1$, so $\Pi_{\ge d}$ removes it. After $i$ derivatives in $x$ and up to $b_*$ derivatives in $y$, the remainder is at most $C\mathfrak M\,r^{(d-e-i)_+}$, by Taylor's formula and Lemma~\ref{lem:weights}(3). The other $j-i$ derivatives fall on $\Pi_ev$, for which \eqref{eq:E-weighted-bound} allows the weight $r^{p_e(j-i)}$. So the claim follows from
\begin{equation}\label{eq:E-exponents}
p_d(j)+(d-e-i)_+\ge p_e(j-i) .
\end{equation}
This is true because $j-i-e-2=(j-d-2)+(d-e-i)$. For $\Pi_e=\Pi_{\ge e}-\Pi_{\ge e+1}$ we used \eqref{eq:E-weighted-bound} with the degrees $e$ and $e+1$, and $p_{e+1}\le p_e$.

\step{The induction.} Let $j\ge2$, and suppose that \eqref{eq:E-weighted-bound} is known for all lower orders, at the depths stated above. We bound the source of \eqref{eq:E-tail} with $j-2$ derivatives and the weight $r^p$, $p=p_d(j)$. Fewer derivatives are bounded in the same way. The potential $B$ is covered by \eqref{eq:E-regular-source}. For the pole let $i_0=j-1-p=\min(j-1,d+1)$. The product rule bounds $r^pD_x^{j-2}(r^{-1}Mw_d)$ by
\begin{equation}\label{eq:E-pole}
C\sum_{i=0}^{j-2}r^{i-i_0}\,\abs{D_x^i(Mw_d)} .
\end{equation}
For $i\le i_0$ we use Hardy's inequality \eqref{eq:E-hardy} of order $m=i_0\le d+1$, after multiplication by a radial cutoff. This is where the angular degree helps. The derivatives of order $i_0$ are bounded without a weight. For $i>i_0$ we have $i_0=d+1$, and $r^{i-i_0}\le r^{p_d(i)}$ is a weight that the lower orders allow. Thus the source is bounded.

If $p=0$, then we apply \eqref{eq:E-step} with $a=j-2$ and get \eqref{eq:E-weighted-bound} at the order $j$. If $p>0$, then we multiply \eqref{eq:E-step-shell} by $\tau^p$. The first term on the right then carries the factor $\tau^{p-1}=\tau^{p_d(j-1)}$, which is exactly the weight that the order $j-1$ allows. We square and sum over the radii $\tau=2^{-m}\rho$. The larger shells overlap boundedly often, so the two sums are bounded by the order $j-1$ and by the bound for the source.

\step{Two more derivatives for a single degree.} Let $d\le d_0$. We use \eqref{eq:E-weighted-bound} and \eqref{eq:E-regular-source} at the order $j=d+2$, where there is no weight. They bound $M\Pi_dv$ and $M\Pi_d(Bv)$ in $H^{d+2}(\mathcal X)$, for depths up to $I_0+3$. Multiplication by $e^{\kappa_dr}$ preserves these bounds: a derivative of order $i\ge1$ of the exponential is at most $Cr^{1-i}$, and we apply \eqref{eq:E-hardy} of orders up to $d+1$. Hence $Mh_d$ and $M\tilde g_d$ are bounded in $H^{d+2}(\mathcal X)$. The equation \eqref{eq:E-mode} for $h_d$ has no pole. We claim that its first-order term costs one derivative and no power of $r$:
\begin{equation}\label{eq:E-drift}
\Bignorm{\Bigl(\partial_r-\frac dr\Bigr)Mh_d}_{H^a(\mathcal X)}\le C\norm{Mh_d}_{H^{a+1}(\mathcal X)}\qquad(a\le d+2) .
\end{equation}
To see this, let $h=\phi(r)\,p(x)$ with a harmonic polynomial $p$ that is homogeneous of degree $d$. The polynomial $p_i=x_ip-r^2\partial_ip/(2d+1)$ is harmonic and of degree $d+1$, and $\partial_ip$ is harmonic and of degree $d-1$. Hence the part of $\partial_ih=\phi'(x_i/r)p+\phi\,\partial_ip$ of degree larger than $d$ is $(\phi'/r)p_i$. With $x\cdot\nabla p=dp$ this gives
\begin{equation}\label{eq:E-drift-identity}
\Bigl(\partial_r-\frac dr\Bigr)h=\phi'p=\frac{2d+1}{d+1}\sum_{i=1}^3\frac{x_i}r\,\Pi_{\ge d+1}\partial_ih .
\end{equation}
Thus the first-order term contains only derivatives of $h$ in which the angular degree has been raised to $d+1$. A derivative of order $m\le a$ of $(x_i/r)f$ is at most $C\sum_{j\le m}r^{j-m}\abs{D_x^jf}$. For $f=\Pi_{\ge d+1}\partial_i(Mh_d)$ and $m\le d+2$ these terms are bounded by \eqref{eq:E-hardy}, with $d+1$ in place of $d$. This proves \eqref{eq:E-drift}, on a slightly smaller ball.

With \eqref{eq:E-drift} we apply \eqref{eq:E-step} to \eqref{eq:E-mode} twice, with $a=d+1$ and with $a=d+2$. Each application costs one successor. For depths up to $I_0+1$ the result is
\begin{equation}\label{eq:E-mode-bound}
\norm{Mh_d}_{H^{d+4}(\mathcal X)}+\norm{Mh_d}_{H^{d+3}(\mathcal X^+)}+\norm{M\tilde g_d}_{H^{d+2}(\mathcal X)}\le C
\end{equation}
on a ball about the origin of $\R^3$. We apply Lemma~\ref{lem:E-lift}, with values in $\mathcal X$ and in $\mathcal X^+$, and get (2).

\step{High degrees.} Let $d=d_0+1$. By (1) with $j=d+2$, the function $M\Pi_{\ge d}v$ is bounded in $H^{d+2}(\mathcal X)$. By Sobolev's inequality its derivatives of order $d$ are bounded, and its Taylor terms of degree less than $d$ vanish. Therefore its norm in $\mathcal X$ is at most $C\abs x^d$. Multiplication by $e^{-\zeta s}$ is bounded on $\mathcal X$ by Lemma~\ref{lem:hardy}(1), and we get (3).
\end{proof}

\subsection{The value at the center}

By \eqref{eq:E-lifted-bound} the function $MU_d$ has $d+3=\frac{n_d}2+\frac32$ derivatives with values in $\mathcal X^+$ and one more with values in $\mathcal X$. Lemma~\ref{lem:even} therefore applies to it.

\begin{theorem}[Value at the center]\label{thm:lifted-trace}
Let $d\le d_0$, let $M$ be a weighted cutoff of depth at most $I_0$, and let $\rho$ be as in Theorem~\ref{thm:lifted}. Let $u$ be the product of $MU_d$ and a radial cutoff that is one for $\abs X<\frac12\rho$ and supported in $\abs X<\rho$. Then, for large $l$ and every ground state:
\begin{enumerate}
\item The function $u$ is continuous with values in $\mathcal X^+$, and $\norm{u(0)}_{\mathcal X^+}\le C$ and $\norm{u(X)-u(0)}_{\mathcal X^+}\le C\abs X^{3/2}$.
\item The second derivatives of $u$ are continuous with values in $\mathcal X$ and bounded by $C$, and $\nabla u(0)=0$. Near the origin $Mg_d$ is continuous with values in $\mathcal X$ and bounded by $C$.
\end{enumerate}
\end{theorem}

\begin{proof}
The function $u$ is radial, hence even. By \eqref{eq:E-lifted-bound} it is bounded in $H^{d+3}(\R^{n_d};\mathcal X^+)$, and Lemma~\ref{lem:even}(1) gives (1). It is also bounded in $H^{d+4}(\R^{n_d};\mathcal X)$, and Lemma~\ref{lem:even}(2) gives the first part of (2). Finally $Mg_d$ is bounded in $H^{d+2}(\mathcal X)$, and $d+2>\frac{n_d}2$, so it is continuous by Sobolev's inequality. The limits in $\mathcal X$ and $\mathcal X^+$ agree, because $\mathcal X^+$ is contained in $\mathcal X$.
\end{proof}

We can now read the equation for a single degree at $X=0$. We pair it with a fixed state $\Theta$ of the other electrons.

\begin{proposition}[The equation at the center]\label{prop:tested}
Let two electrons be held, let $d\le d_0$, $0\le j\le I_0$, and let $\Theta\in\mathcal Q$ satisfy $J_j\Theta=\Theta$. Let
\[
u_j=(J_jU_d)(0),\qquad f_j=\frac12\Delta_X(J_jU_d)(0)+\frac12\kappa_d^2u_j+(J_jg_d)(0) .
\]
Then for almost every $y$ near $0$
\begin{equation}\label{eq:E-axis}
\Bigl(-\frac12\Delta_y-\frac\zeta s\Bigr)\ip\Theta{e^{-\zeta s}u_j}+A(0,y)[\Theta,e^{-\zeta s}u_j]=\ip\Theta{e^{-\zeta s}f_j} ,
\end{equation}
and $e^{-\zeta s}f_j$ is bounded in $H^2(\abs y<\rho;\Hil_2)$. Without the exponential factors, the equation for $a_\Theta=\ip\Theta{\mathcal T_dF}$ is
\begin{equation}\label{eq:E-ungauged}
\Bigl(-\frac12\Delta_X-\frac12\Delta_y-\frac Z{\abs X}-\frac\zeta s\Bigr)a_\Theta=-A(0,y)[\Theta,J_j\mathcal T_dF]-\ip\Theta{\mathcal T_d(BF)} .
\end{equation}
It holds in the sense of distributions near $(0,0)$ in $\R^{n_d}\times\R^3$, also across $X=0$ and $y=0$.
\end{proposition}

\begin{proof}
We pair \eqref{eq:E-mode} with $\Theta$, take the coefficient of the harmonic $Y_{d,a}$, and divide by $r^d$. By Proposition~\ref{prop:exterior-form}(5) we may insert $J_j$. With Lemma~\ref{lem:E-lift} and the formula \eqref{eq:E-gauge} in $y$, the functions $\tilde u=e^{-\zeta s}J_jU_d$ and $\tilde g=e^{-\zeta s}J_jg_d$ satisfy
\[
\Bigl(-\frac12\Delta_y-\frac\zeta s\Bigr)\ip\Theta{\tilde u}+A(0,y)[\Theta,\tilde u]
=\Bigl\langle\Theta,\,\frac12\Delta_X\tilde u-\kappa_d\,\partial_{\abs X}\tilde u+\frac12\kappa_d^2\tilde u+\tilde g\Bigr\rangle
\]
for almost every $X$, as an identity in $L^2(\abs y<\rho)$. By Theorem~\ref{thm:lifted-trace}, $\tilde u$ is continuous in $X$ with values in $H^2(\Hil_2)$ and in $H^2(\mathcal Q)$, and $\Delta_X\tilde u$ and $\tilde g$ are continuous with values in $H^2(\Hil_2)$. The operator $-\frac12\Delta_y-\zeta/s$ maps $H^2$ to $L^2$ by Hardy's inequality, and the form $A(0,y)[\Theta,\cdot]$ is continuous by Proposition~\ref{prop:exterior-form}(2). Hence both sides are continuous in $X$, and the identity holds for every $X$. Since $\nabla\tilde u(0)=0$ and the second derivatives are bounded, $\partial_{\abs X}\tilde u$ tends to zero as $X\to0$. This proves \eqref{eq:E-axis}. The bound on $e^{-\zeta s}f_j$ follows from Theorem~\ref{thm:lifted-trace}(2) and Lemma~\ref{lem:hardy}(1).

For \eqref{eq:E-ungauged} we remove the exponential in $X$ as well. We use \eqref{eq:E-gauge} with $m=n_d$ and $\mu=\kappa_d$, for which $\frac12\mu(n_d-1)=\kappa_d(d+1)=Z$. The exponential $e^{-\kappa_d\abs X}$ maps functions that are locally in $H^2$ to such functions, by Hardy's inequality in $\R^{n_d}$. So no additional term appears at $X=0$.
\end{proof}

When we replace the form $A(0,y)$ by $q_{(0,y)}=A(0,y)+C_*$, the only change is an additional $C_*$ times the same vector on the right side. With one electron held, the same proof without $y$ gives
\begin{equation}\label{eq:E-axis-one}
A(0)[\Theta,u_j]=\ip\Theta{f_j},\qquad\norm{f_j}\le C .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:trace} and Corollary~\ref{cor:trace}]
Let first $\delta\le r_c$. We hold one electron and use the list of cutoffs with $\sigma=\delta$, $d_0=k$, and $I_0=0$. Then $\mathcal X=\Hil$, $\mathcal X^+=\mathcal Q$, $J_0=b_\delta$, and $U_d$ with $d=k$ is $U_{k,a}$. Let $J$ be the function $u$ of Theorem~\ref{thm:lifted-trace} with $M=J_0$, and let $r_1=\frac12\rho$. By \eqref{eq:E-lifted-bound} it is bounded in $H^{k+4}(\R^{2k+3};\Hil)$ and in $H^{k+3}(\R^{2k+3};\mathcal Q)$. The derivatives of $J$ have a hole of radius $\delta$, because $J$ does. For states in $\mathcal Q$
\[
\abs{\ip w{(H_c-E_0)w}}\le C\norm w_{\mathcal Q}^2 .
\]
This proves the claims about $D^wJ$. By Theorem~\ref{thm:lifted-trace}(1), $J$ is continuous with values in $\mathcal Q$, and $\norm{J(0)}_{\mathcal Q}\le C$. The states with a hole of radius $\delta$ form a closed subspace. So $z=J(0)$ has all the stated properties. The first claim of the corollary is Theorem~\ref{thm:lifted-trace}(1). For $X$ with $\abs X=t$ we have $b_\delta[F]_{k,a}(t)=t^ke^{-\kappa_kt}J(X)$, and this gives \eqref{eq:E-leading}.

If $\delta>r_c$, then we apply the result to the width $\delta'=\frac12r_c$ and multiply $J$ by $b_\delta$. Since $b_\delta b_{\delta'}=b_\delta$, the product is $b_\delta U_{k,a}$ near the origin. Multiplication by $b_\delta$ commutes with the derivatives in $X$ and is bounded on $\Hil$ and on $\mathcal Q$ by Proposition~\ref{prop:exterior-form}(4). So all claims carry over.
\end{proof}

\subsection{From the ground state to the coefficient}

A bound for rare configurations in the ground state carries over to $z$. Let $\mathcal A$ be a set of configurations of $N-1$ electrons, symmetric in the electrons. For $a>0$ let $\mathcal A_a$ be the event that some electron of the piece is in $B(c,a)$ and that the configuration $X'$ of the other electrons satisfies $X'\in\mathcal A$ and $b_\delta(X')\ne0$. We write $\Pr$ for the probability in the ground state. By Corollary~\ref{cor:trace} there are $a_0>0$ and $C$, which do not depend on $\mathcal A$, such that for large $l$ and $0<a\le a_0$
\begin{equation}\label{eq:trace-event}
\norm{\one_{\mathcal A}z}^2\le Ca^3+Ca^{-(2k+3)}\,\Pr(\mathcal A_a) .
\end{equation}

To prove this, we take $a_0\le\min(t_0,\frac12\delta,1)$. For $\abs X=t\le a$ the corollary gives
\[
\norm{\one_{\mathcal A}z}^2\le Ct^3+C\,t^{-2k}\,\bignorm{\one_{\mathcal A}b_\delta[F]_{k,a}(t)}^2 .
\]
We average over the ball $\abs X<a$ in $\R^{2k+3}$. The factor $t^{2k+2}$ of the volume cancels $t^{-2k}$ up to $t^2$, which is the volume element of $\R^3$. By the Cauchy--Schwarz inequality on the sphere, $\norm{[G]_{k,a}(t)}^2\le\int_{S^2}\norm{G(t\omega)}^2d\omega$. Hence the average of the last term is at most
\[
Ca^{-(2k+3)}\int_{\abs x<a}\norm{\one_{\mathcal A}b_\delta F(x)}^2\,dx .
\]
By \eqref{eq:held-count} the integral is at most the expected number of electrons in $B(c,a)$ for which the other electrons satisfy the two conditions. If $b_\delta(X')\ne0$, then no other electron is in $B(c,a)$. Thus there is at most one such electron, and the expected number is $\Pr(\mathcal A_a)$.

\begin{proof}[Proof of Proposition~\ref{prop:trace-counts}]
Let $t\ge1$ and $\mathcal A=\{N_B\ge t\}$. All moments of $N_B$ in the ground state are bounded, uniformly in the ball $B$ of radius $r$ (Proposition~\ref{prop:ground-estimates}). Hence the probability that $N_B\ge t$ is at most $C_pt^{-p}$ for every $p$. We take $a=a_0t^{-m-1}$ in \eqref{eq:trace-event} and $p=(m+1)(2k+6)$, and get
\[
\int_{\{N_B\ge t\}}\abs z^2\le Ct^{-3(m+1)} .
\]
Multiplying by $t^{2m-1}$ and integrating over $t$ proves the proposition.
\end{proof}

\subsection{The energy of the coefficient}

We prove Proposition~\ref{prop:trace-energies} and Theorem~\ref{thm:residual}. By \eqref{eq:E-widths} the coefficients for different cutoffs are related, and we fix $\delta'=\frac18\min(\delta,r_c)$. Let
\[
u=z^{\delta'},\qquad v=z^{2\delta'}=b_{2\delta'}u,\qquad z=z^\delta=b_\delta u=b_\delta v .
\]
We write $L=H_c-E_0$. The equation \eqref{eq:E-axis-one} with $\sigma=\delta'$ and $j=0$ gives a vector $f$ with $\norm f\le C$ and
\begin{equation}\label{eq:E-weak}
L[\Theta,u]=\ip\Theta f\qquad\text{for }\Theta\in\mathcal Q\text{ with }b_{\delta'}\Theta=\Theta .
\end{equation}
The number $\nu_c$ in \eqref{eq:E-A} is included in $f$.

\step{One electron singled out.} We need the kinetic energy of the electrons in one ball, uniformly in the number of electrons elsewhere. To this end we hold one of the electrons of $z$ at a point $y$ and compare the energy of the remaining $N-2$ electrons with $E_0$. In the position $y$ of this electron
\begin{equation}\label{eq:E-single}
L=T_y+K(y)-V(y),\qquad T_y=-\frac12\Delta_y .
\end{equation}
Here $K(y)$ is the Hamiltonian of the remaining electrons with electrons held at $c$ and at $y$, together with the repulsion $G_l(y-c)$ of these two, minus $E_0$. The attraction $V(y)$ is kept separate because it has the wrong sign. Let $B$ be a ball of fixed radius, and let $0<b\le r_c$ be fixed. We claim that there is a larger concentric ball $B_+$ of fixed radius such that, for almost every $y\in B$ with $\abs{y-c}\ge b$,
\begin{equation}\label{eq:E-single-lower}
K(y)\ge-C(1+N'_{B_+})^2
\end{equation}
as forms on the states of the remaining electrons with a hole of radius $b$ about $c$. Here $N'_{B_+}$ is the number of the remaining electrons in $B_+$, and $C$ does not depend on the position of $B$.

We prove \eqref{eq:E-single-lower} by filling the hole at $c$. As in Lemma~\ref{lem:fill} we put an electron into a radial orbital supported in $B(c,\frac12b)$. In the resulting state of $N-1$ electrons the energy $H_y-E_0$ is that of
\[
K(y)-V(y)+\text{a bounded number},
\]
because the inserted electron acts on the electron at $y$ and on the remaining ones as if it were held at $c$, up to the background terms, whose sum is bounded. Proposition~\ref{prop:held-form} bounds $H_y-E_0$ from below on all states of $N-1$ electrons: near a point $p$ whose neighborhood contains no other nucleus, it is at least $-Z_p/\abs{y-p}-C(1+N'')^2$, where $N''$ is the number of electrons in a fixed ball about $p$. Finitely many such neighborhoods and their lattice translates cover the crystal, and in each of them $V(y)-Z_p/\abs{y-p}$ is bounded. The inserted electron raises the count by at most one. This proves \eqref{eq:E-single-lower}.

\step{The kinetic energy in a ball.} Let $B$ be a ball of fixed radius. Let $h$ be a smooth cutoff that is one on $B$ and supported in a slightly larger concentric ball. Let $B_+$ be the ball that belongs to this larger ball in \eqref{eq:E-single-lower} with $b=2\delta'$, taken large enough to contain it. Let $h_+$ be the square of a smooth cutoff that is one on $B_+$ and supported in a concentric ball $B_{++}$ of fixed radius. We put
\[
S_i=1+\sum_{j\ne i}h_+(y_j),\qquad g_i=h(y_i)\,S_i^{1/2}\,b_{2\delta'} .
\]
The weight $S_i$ does not depend on $y_i$. Let $\mathcal N=1+N_{B_{++}}$. The gradient of $S_i$ satisfies $\abs{\nabla S_i}^2\le CS_i$, because $h_+$ is a square, and with \eqref{eq:E-nested} we get
\begin{equation}\label{eq:E-single-weights}
\sum_ig_i^2\le\mathcal N^2,\qquad\sum_i\abs{\nabla g_i}^2\le C\mathcal N^2 .
\end{equation}
The state $\Theta=\sum_ig_i^2u$ is allowed in \eqref{eq:E-weak}. For each $i$ we single out the $i$th electron in \eqref{eq:E-single}. The function $g_iu$ is antisymmetric in the electrons other than the $i$th, and it has a hole of radius $2\delta'$. So by \eqref{eq:E-ims} and \eqref{eq:E-single-lower}
\[
\Re L[g_i^2u,u]\ge\frac12\norm{\nabla_i(g_iu)}^2-\int V(y_i)\abs{g_iu}^2-C\int\mathcal N^2\abs{g_iu}^2-\frac12\int\abs{\nabla g_i}^2\abs u^2 .
\]
By Hardy's inequality the term with $V$ is at most $\frac14\norm{\nabla_i(g_iu)}^2+C\norm{g_iu}^2$. We sum over $i$ and use \eqref{eq:E-weak} and \eqref{eq:E-single-weights}:
\[
\frac14\sum_i\norm{\nabla_i(g_iu)}^2\le\norm f\,\norm{\mathcal N^2u}+C\int\mathcal N^4\abs u^2\le C .
\]
The last step is Proposition~\ref{prop:trace-counts} for $u$. Since $S_i$ does not depend on $y_i$, we have $\nabla_i(g_iu)=S_i^{1/2}\,\nabla_i(h(y_i)v)$, and $1+N_B\le2S_i$ if $y_i\in B$. With one more use of Proposition~\ref{prop:trace-counts}, for the derivative of $h$, we obtain \eqref{eq:E-kinetic} with $v$ in place of $z$. Finally $\nabla_iz=b_\delta\nabla_iv+v\nabla_ib_\delta$, and $\sum_i\abs{\nabla_ib_\delta}^2$ is bounded. This proves Proposition~\ref{prop:trace-energies}. \qed

\step{The residual.} Let $\Theta$ be in the domain of $H_c$. We compare $\ip{L\Theta}z=L[\Theta,b_\delta u]$ with $L[b_\delta\Theta,u]=\ip{b_\delta\Theta}f$. The potential commutes with $b_\delta$, and an integration by parts in the kinetic energy gives
\begin{equation}\label{eq:E-commutator}
\ip{L\Theta}z=\Bigl\langle\Theta,\,b_\delta f-\frac12(\Delta b_\delta)\,v-\sum_i\nabla_ib_\delta\cdot\nabla_iv\Bigr\rangle .
\end{equation}
Here we replaced $u$ by $v=b_{2\delta'}u$, because $b_{2\delta'}=1$ on the supports of $b_\delta$ and of its derivatives. The vector on the right is bounded in $\Hil$. Indeed $\abs{\Delta b_\delta}\le CN_{B(c,2\delta)}$, and by the Cauchy--Schwarz inequality
\[
\Bigabs{\sum_i\nabla_ib_\delta\cdot\nabla_iv}^2\le\sum_i\abs{\nabla_ib_\delta}^2\sum_{i:\,y_i\in B(c,2\delta)}\abs{\nabla_iv}^2\le C\sum_{i:\,y_i\in B(c,2\delta)}\abs{\nabla_iv}^2 .
\]
So Proposition~\ref{prop:trace-counts} and \eqref{eq:E-kinetic} for $v$ bound the two terms. The identity \eqref{eq:E-commutator} holds for all $\Theta$ in the domain of $L$, and $L$ is self-adjoint. Hence $z$ is in its domain, $Lz$ is the vector on the right of \eqref{eq:E-commutator}, and $\norm{Lz}\le C$. This proves Theorem~\ref{thm:residual}. \qed

\subsection{Near the other nuclei}

It remains to prove Theorem~\ref{thm:near-nuclei}. Let $R\ne c$ be a nucleus, $B=B(R,2r_0)$, and $g(y)=\chi(y-R)\,z(y)$. We use the balls $B_+$ and $B_{++}$ and the function $h_+$ that belong to $B$ as in the last section, with $b=\min(r_c,\delta)$. Since $2r_0\le r_c$, all points of $B$ are farther than $b$ from $c$.

\step{The bounds with counts.} An integral over $y\in B$ of a quantity formed with $z(y)$ is an expectation of a sum over the electrons in $B$. For example,
\[
\int_B\bignorm{(1+N')^{1/2}\nabla z(y)}^2\,dy=\int N_B\sum_{i:\,y_i\in B}\abs{\nabla_iz}^2 .
\]
The second bound in \eqref{eq:E-fractional} therefore follows from \eqref{eq:E-kinetic} and Proposition~\ref{prop:trace-counts}.

\step{The equation for one electron.} We show that $g$ has two derivatives in $L^2$ if we divide by a weight. Let $S=1+\sum_jh_+(y_j')$, where the sum is over the remaining $N-2$ electrons, at the positions $y'_j$. It does not depend on $y$. We claim that
\begin{equation}\label{eq:E-near-equation}
\int\bignorm{S^{-1/2}(T_y+K(y))\,g(y)}^2\,dy\le C .
\end{equation}
By \eqref{eq:E-single}, $(T_y+K)g=\chi(\cdot-R)\,(Lz)(y)+Vg+[T_y,\chi(\cdot-R)]\,z(y)$, where $(Lz)(y)$ is formed from $Lz$ as $z(y)$ is from $z$. The last two terms are bounded by Hardy's inequality and \eqref{eq:E-kinetic}. For the first term the weight is essential, because $Lz$ is bounded only as a state and not with a weight for the number of electrons. By antisymmetry
\[
\int\bignorm{S^{-1/2}\chi(y-R)\,(Lz)(y)}^2\,dy=\int\sum_i\frac{\chi(y_i-R)^2}{S_i}\,\abs{Lz}^2\le\norm{Lz}^2 .
\]
In the last step each electron in the support of $\chi(\cdot-R)$ contributes at most the reciprocal of the number of electrons there. With Theorem~\ref{thm:residual} this proves \eqref{eq:E-near-equation}.

\step{Two derivatives.} We separate $T_yg$ from $Kg$ in \eqref{eq:E-near-equation}. We claim that
\begin{equation}\label{eq:E-near-cross}
2\Re\int\ip{S^{-1}T_yg}{Kg}\,dy\ge-C .
\end{equation}
We integrate by parts, first in $y$ and then with \eqref{eq:E-ims} in the remaining electrons, and get
\begin{equation}\label{eq:E-near-parts}
\begin{aligned}
2\Re\int\ip{S^{-1}T_yg}{Kg}\,dy={}&\sum_{a=1}^3\int\Bigl(K(y)[S^{-1/2}\partial_ag]-\frac12\bignorm{\abs{\nabla S^{-1/2}}\,\partial_ag}^2\Bigr)dy\\
&-\frac12\int\ip g{S^{-1}(\Delta_yK)\,g}\,dy .
\end{aligned}
\end{equation}
By \eqref{eq:E-single-lower} and $1+N'_{B_+}\le S$, the first term is at least $-C\int\norm{S^{1/2}\nabla g}^2\,dy$, which is bounded by \eqref{eq:E-kinetic}. The second is bounded because $\abs{\nabla S^{-1/2}}\le C$. In the third, $K$ depends on $y$ only through the repulsion of the electron at $y$ from the electron at $c$ and from the remaining ones. So
\begin{equation}\label{eq:E-near-laplacian}
\Delta_yK(y)=\frac{4\pi(N-1)}{\abs{Q_l}}-4\pi\Bigl(\delta_c+\sum_j\delta_{y'_j}\Bigr)\le C .
\end{equation}
The point charges have the favorable sign, and \eqref{eq:E-near-cross} follows. For fixed $l$ the state $z$ is in $H^2$ by Theorem~\ref{thm:residual}. The traces of $H^2$ functions on the sets $y=y'_j$ are square integrable, and by Hardy's inequality all terms of \eqref{eq:E-near-parts} are continuous in the norm of $H^2$. It is therefore enough to prove the identity for smooth functions.

Expanding the square in \eqref{eq:E-near-equation} and using \eqref{eq:E-near-cross}, we get $\int\norm{S^{-1/2}T_yg}^2\,dy\le C$.

\step{Interpolation.} Let $\hat g(p)$ be the Fourier transform of $g$ in $y$, and let $\langle p\rangle^2=1+\abs p^2$. Young's inequality gives
\[
\langle p\rangle^{7/2}\le\frac78\,\frac{\langle p\rangle^4}S+\frac18\,S^7 .
\]
We multiply by $\abs{\hat g(p)}^2$ and integrate over $p$ and over the remaining electrons. Since $S$ does not depend on $y$, Plancherel's theorem gives
\[
\norm g_{H^{7/4}}^2\le C\int\Bigl(\bignorm{S^{-1/2}T_yg}^2+\norm g^2+\bignorm{S^{7/2}g}^2\Bigr)dy\le C+C\int(1+N_{B_{++}})^8\abs z^2\le C
\]
by Proposition~\ref{prop:trace-counts}. The constants do not depend on $R$, because those in \eqref{eq:E-single-lower} and in the propositions do not. This proves Theorem~\ref{thm:near-nuclei}. \qed

%% file: appendix-f.tex
\section{A zero leaves something behind}
\label{app:zero}

This appendix proves the second claim of Section~\ref{sec:groundfloor}: if the density vanishes at a point $c$, then the state $F$ of the other electrons does not vanish there faster than every power of the distance, and one of its coefficients survives as the pieces grow. Ground states of a piece are mixtures that are invariant under the translations of the lattice, as in Section~\ref{sec:crystal}. The first statement is the starting point of the contradiction, and the second is the main result.

\begin{proposition}[Vanishing sequence]\label{prop:reduction}
If Theorem~\ref{thm:groundfloor} fails at a point $c$, then there are sizes $l_1<l_2<\cdots$ and ground states of the pieces of these sizes whose densities $\rho_j$ converge uniformly to a continuous function $n\ge0$ with $\int_Qn=q$ and $n(c)=0$.
\end{proposition}

\begin{proof}
If the theorem fails at $c$, then for each $j$ there is a ground state of a piece, as large as we like, whose density at $c$ is less than $1/j$. By Proposition~\ref{prop:ground-estimates}(2) these densities are bounded in $H^2(Q)$, which embeds compactly in the continuous functions. A subsequence converges uniformly, and the limit has the stated properties.
\end{proof}

We fix such a sequence, and we call it a vanishing sequence at $c$. The index $j$ marks the quantities of its $j$th piece, and we often leave it out. Let $Z$ be the charge of the nucleus at $c$, with $Z=0$ if there is none, and let $r_c>0$ be such that $B(c,4r_c)$ contains no nucleus other than $c$. For a width $\sigma>0$ let $b_\sigma$ be the cutoff that keeps the other electrons at distance $\sigma$ from $c$, and let $z^\sigma_{d,a}$ be the coefficient of $F$ of degree $d$ and index $a$ with this cutoff. By Corollary~\ref{cor:trace}, for every $\sigma$ and $d$ there are $t_0>0$ and $C$ such that for large $l$ we have $\norm{z^\sigma_{d,a}}\le C$ and, for almost every $0<t\le t_0$,
\begin{equation}\label{eq:F-trace}
\bignorm{b_\sigma f_{d,a}(t)-t^d e^{-\kappa_dt}z^\sigma_{d,a}}\le C\,t^{d+3/2},\qquad f_{d,a}(t)=\int_{S^2}Y_{d,a}(\omega)\,F(c+t\omega)\,d\omega ,
\end{equation}
with $\kappa_d=Z/(d+1)$. The $Y_{d,a}$ are real orthonormal spherical harmonics.

\begin{proposition}[A coefficient survives]\label{prop:surviving}
Consider a vanishing sequence at $c$. After passing to a subsequence there are a degree $m\ge1$, an index $a$, a width $\delta>0$, and a number $\kappa_*>0$ such that the coefficients $z_j=z^\delta_{m,a}$ satisfy
\[
\norm{z_j}\ge\kappa_*\quad\text{for all }j,
\]
while $\norm{z^\sigma_{d,a'}}\to0$ as $j\to\infty$ for every degree $d<m$, every index $a'$, and every width $\sigma>0$.
\end{proposition}

\subsection*{Outline of the proof}

The frequency $\mathcal N(r)$ of \eqref{eq:frequency} is the power with which $F$ vanishes at the scale $r$. We first show that it stays below a fixed number. Differentiating $\mathcal N$ and using the equation for $F$ and the force balance, we get a nonnegative term and the Gaussian average of $2h+x\cdot g$, where $h$ is the energy of the other electrons relative to $E_0$ and $g$ is the force on the held electron. The energy is bounded below, because no state with an electron held near $c$ lies far below $E_0$. The repulsion in $x\cdot g$ has no sign by itself, but it acquires one when we exchange the held electron with the electron that repels it. Two terms are left: the attraction of the nucleus at $c$, which Hardy's inequality controls, and a term that counts the electrons near $c$, which the bound~\eqref{eq:crowding} controls. The derivative of $\mathcal N$ is therefore bounded below, and $\mathcal N$ is bounded, provided that some fraction of an electron stays near $c$ as the pieces grow. It does: we first use the same bound away from the nuclei, where it carries this property from ball to ball.

It follows that $\mathcal N$ is almost increasing in $r$, and that it has a limit $\mathcal N(0)$ as $r\to0$. Looking at $F$ at a small fixed radius, scaled to unit size, we see a function whose Gaussian energy is close to $\mathcal N(0)$. Such a function has a definite part in the polynomials of degree at most $\mathcal N(0)$, and one of finitely many tests detects this part.

Finally, we fix this test, with its degree and its index, at one small radius $s$, and follow it to $c$. Let $u(t)$ be the coefficient that the test finds at the radius $t$, divided by $t^d$. Its derivative is a pairing with $(H_{c+x}-E_0)F$. Since $\mathcal N$ is almost constant at small radii, this pairing is small when it is tested against $u(s)$. Hence $u(t)$ keeps a definite part of $u(s)$ as $t$ decreases to zero, and at zero it is a multiple of the coefficient $z$.

\subsection{The energy of the other electrons}\label{sec:F-energy}

Up to and including Proposition~\ref{prop:F-frequency} the point $c$ is arbitrary, and so is $r_c$, as long as $B(c,4r_c)$ contains no nucleus other than $c$. We measure positions from $c$: in this appendix $F(x)$ and $\rho(x)$ stand for $F(c+x)$ and $\rho(c+x)$, the other electrons are at the positions $y_i$ relative to $c$, and $B_r$ is the ball of radius $r$ about the origin. Let $r_\star=r_c/6$. The piece is always so large that $B(c,8r_c)$ is embedded in it. Constants may depend on $c$ and $r_c$.

When one electron is held at $c+x$, its potential energy \eqref{eq:C-potential} is
\[
U(x)=\sum_iG_l(x-y_i)-V(c+x),
\]
and this is the only part of $H_{c+x}$ that depends on $x$. A \emph{form vector} is a vector of finite kinetic energy in $\Hil$. For a form vector $v$ let
\[
\mathfrak h_x[v]=\ip{v}{(H_{c+x}-E_0)v},\qquad \mathcal K=\bigl(1+N_{B(c,8r_c)}\bigr)^2 ,
\]
where $N$ counts the other electrons. By Lemma~\ref{lem:held-away} and Proposition~\ref{prop:held-form} there is a constant $D$ such that, for large $l$, almost every $x$ in the given range, and every form vector $v$,
\begin{align}
\mathfrak h_x[v]&\ge-D\,\ip{v}{\mathcal Kv} &&\text{for } r_c-r_\star\le\abs x\le3r_c+r_\star, \label{eq:F-away}\\
\mathfrak w_x[v]&=\mathfrak h_x[v]+\frac Z{\abs x}\norm v^2+D\,\ip{v}{\mathcal Kv}\ge0 &&\text{for }0<\abs x<r_\star . \label{eq:F-form}
\end{align}
We evaluate these forms at $v=F(x)$, and write
\begin{gather*}
h(x)=\mathfrak h_x[F(x)],\qquad\nu(x)=\ip{F(x)}{\mathcal KF(x)},\qquad g(x)=\ip{F(x)}{\nabla U(x)F(x)},\\
W(x)=\mathfrak w_x[F(x)]=h(x)+\frac{Z\rho(x)}{\abs x}+D\nu(x) .
\end{gather*}
Hence $W\ge0$ on $B_{r_\star}$. For a fixed piece $F$ has two derivatives in $L^2$, so these are locally integrable functions by Hardy's inequality, and the integrations by parts below are justified.

Two identities relate them to the density. Pairing the equation $\Delta F=2(H_{c+x}-E_0)F$ of \eqref{eq:held} with $F$, we get
\begin{equation}\label{eq:F-energy}
\tfrac14\Delta\rho=\tfrac12\norm{\nabla F}^2+h .
\end{equation}
The vector $g$ is $P-\rho\nabla V$ in the notation of \eqref{eq:force-balance}, so by Lemma~\ref{lem:force-balance} the forces balance:
\begin{equation}\label{eq:F-force}
g=\tfrac14\nabla\Delta\rho-\dv S,\qquad S_{ik}=\Re\ip{\partial_iF}{\partial_kF} .
\end{equation}

We also compare the energy at different positions of the held electron. Let $v$ be a form vector, let $c+x$ not be a nucleus, and let $\abs x+t\le4r_c$. By Lemma~\ref{lem:average} the average of $\mathfrak w_{x'}[v]$ over the sphere $\abs{x'-x}=t$ is
\begin{equation}\label{eq:F-sphere}
\mathfrak w_x[v]-\Bigl\langle v,\sum_i\Bigl(\frac1{\abs{x-y_i}}-\frac1t\Bigr)_+v\Bigr\rangle-\frac{2\pi t^2}{3\abs{Q_l}}\norm v^2 .
\end{equation}
Indeed, the average of $U$ contains the term $Z(1/\abs x-1/t)_+$ from the nucleus at $c$, the average of $Z/\abs{x'}$ contains the opposite term, and $\mathcal K$ does not depend on $x$. So averages over spheres can only decrease the form. The next lemma draws a stronger conclusion from this: if the held electron is confined to a small ball, then the average of the form is small as well.

\begin{lemma}\label{lem:F-averages}
If $0<r\le s\le r_\star/16$ and $0<\abs x<s$, then for every form vector $v$
\[
\int_{B_r}\mathfrak w_{x'}[v]\,dx'\le C\,r^2s\,\mathfrak w_x[v] .
\]
\end{lemma}

\begin{proof}
For $x_0\in B_r$, $x_0\ne0$, let $A(t)$ be $t$ times the average of $\mathfrak w[v]$ over the sphere of radius $t$ about $x_0$. By \eqref{eq:F-sphere} the function $A$ is concave, because $t(1/a-1/t)_+=(t/a-1)_+$ and $t^3$ are convex. By \eqref{eq:F-form} it is nonnegative for $t\le8s$. A nonnegative concave function on $[0,8s]$ satisfies $A(t)\le2A(t')$ for $t\le2s\le t'\le4s$. The integral of $\mathfrak w[v]$ over a ball about $x_0$ is the integral of $4\pi tA(t)$, so
\[
\int_{B(x_0,2r)}\mathfrak w_{x'}[v]\,dx'\le8\pi r^2\sup_{t\le2r}A(t)\le\frac{2r^2}{3s^2}\int_{B(x_0,4s)}\mathfrak w_{x'}[v]\,dx' .
\]
The ball on the left contains $B_r$, and the ball on the right lies in $B(x,6s)$. By \eqref{eq:F-sphere} the integral over $B(x,6s)$ is at most its volume times $\mathfrak w_x[v]$.
\end{proof}

\begin{lemma}\label{lem:F-pairing}
Let $0<r\le s\le r_\star/16$, and let $\varphi$ and $\psi$ be smooth functions supported in $B_r$ and $B_s$. Then
\begin{multline*}
\Bigabs{\Bigl\langle\int\psi F,\int\varphi\,(H_{c+x}-E_0)F\Bigr\rangle}\le C\norm\varphi_\infty\norm\psi_\infty\Bigl[\,rs^2\Bigl(\int_{B_s}W\int_{B_r}W\Bigr)^{1/2}\\
+\Bigl(s^3r^3\int_{B_s}\nu\int_{B_r}\nu\Bigr)^{1/2}+Z\Bigl(s^3r^3\int_{B_s}\rho\int_{B_r}\frac\rho{\abs x^2}\Bigr)^{1/2}\Bigr] .
\end{multline*}
\end{lemma}

\begin{proof}
The operator $H_{c+x}-E_0$ is the operator of the form $\mathfrak w_x$ less $D\mathcal K$ and less $Z/\abs x$. The form $\mathfrak w_x$ is nonnegative for $\abs x<r_\star$, so the Cauchy--Schwarz inequality for this form bounds its contribution by
\[
\int_{B_s}\int_{B_r}\mathfrak w_x[F(x')]^{1/2}\,W(x)^{1/2}\,dx\,dx'\le\Bigl(\int_{B_s}\int_{B_r}\mathfrak w_x[F(x')]\,dx\,dx'\Bigr)^{1/2}\Bigl(\abs{B_s}\int_{B_r}W\Bigr)^{1/2} .
\]
By Lemma~\ref{lem:F-averages} with $v=F(x')$ the first factor on the right is at most $(Cr^2s\int_{B_s}W)^{1/2}$. This is the first term of the bound. The other two are the Cauchy--Schwarz inequality for $\mathcal K$ and for $Z/\abs x$, and on each ball.
\end{proof}

\subsection{The force on the held electron}\label{sec:F-virial}

The derivative of the frequency contains $x\cdot g$, and we need a lower bound for it.

\begin{lemma}\label{lem:F-virial}
Let $\omega\ge0$ be a bounded radial function that is nonincreasing in $\abs x$ and vanishes outside $B_{r_\star}$. Then for large $l$
\[
\int\omega\,(h+x\cdot g)\,dx\ge-C\int\omega\,\nu\,dx .
\]
\end{lemma}

\begin{proof}
\step{An average with weights.} We average the bound \eqref{eq:F-away} over points at distances between $r_c$ and $3r_c$ from $x$, with weights chosen so that $U(x)+x\cdot\nabla U(x)$ appears. Let $\eta$ be a smooth radial probability density supported in $r_c\le\abs y\le3r_c$, with $\eta(y)=\tilde\eta(\abs y)$, and let
\[
\Theta(y)=\int_{\abs y}^\infty\frac{3\tilde\eta(t)}t\,dt,\qquad\nabla\Theta(y)=-3\eta(y)\frac{y}{\abs y^2} .
\]
Then $\Theta$ is a radial probability density too, and it is constant on $B_{r_c}$. For $\abs x<r_\star$ the weight
\[
p_x(y)=\eta(y)\Bigl(1+\frac{3x\cdot y}{\abs y^2}\Bigr)
\]
is nonnegative, because $3\abs x/\abs y\le\frac12$ on the support of $\eta$, and its integral is one. Integrating by parts, we get for every function $f$
\begin{equation}\label{eq:F-weights}
\int p_x(y)f(x+y)\,dy=(\eta*f)(x)+x\cdot\nabla(\Theta*f)(x) .
\end{equation}

For a radial probability density $\theta$ let $K_\theta(u)=\int\theta(y)\bigl(\abs u^{-1}-\abs y^{-1}\bigr)_+dy$. This is the potential of a unit point charge less that of the charge density $\theta$. By Lemma~\ref{lem:average}, for $\theta=\eta$ and $\theta=\Theta$,
\[
\theta*U(x)=U(x)-\sum_iK_\theta(x-y_i)+ZK_\theta(x)-C_\theta ,
\]
where $C_\theta\ge0$ does not depend on $x$. We insert this into \eqref{eq:F-weights} with $f=U$. The sum of the two terms from the nucleus at $c$ is not positive: since $\abs x<r_c$, we have $K_\eta(x)=\abs x^{-1}-\int\eta\abs y^{-1}$ and $x\cdot\nabla K_\Theta(x)=-\abs x^{-1}+\abs x^2\int\eta\abs y^{-3}$, so the poles cancel. What is left is
\[
Z\bigl(K_\eta(x)+x\cdot\nabla K_\Theta(x)\bigr)=-Z\int\eta(y)\Bigl(\frac1{\abs y}-\frac{\abs x^2}{\abs y^3}\Bigr)dy\le0 .
\]
The points $x+y$ satisfy the condition in \eqref{eq:F-away}. Averaging \eqref{eq:F-away} with the weight $p_x$, we get, for every form vector $v$ with $\ip v{\abs{\nabla U(x)}v}<\infty$,
\begin{equation}\label{eq:F-smeared}
\mathfrak h_x[v]+\ip v{x\cdot\nabla U(x)\,v}\ge\Bigl\langle v,\sum_ik(x,y_i)\,v\Bigr\rangle-D\ip v{\mathcal Kv},\qquad k(x,y)=K_\eta(x-y)+x\cdot\nabla K_\Theta(x-y) .
\end{equation}
Let $u=x-y$. For $\abs u<r_c$ the same two formulas give $k(x,y)=\abs u^{-1}-x\cdot u\,\abs u^{-3}$ up to a bounded term. For larger $\abs u$ the function $K_\eta$ is nonnegative and $x\cdot\nabla K_\Theta(u)$ is bounded, and both vanish if $\abs u\ge3r_c$. Hence \eqref{eq:F-smeared} with $v=F(x)$ gives, for almost every $\abs x<r_\star$,
\[
h(x)+x\cdot g(x)\ge\mathcal P(x)-C\nu(x),\qquad\mathcal P(x)=\Bigl\langle F(x),\sum_{i:\,\abs{x-y_i}<r_c}\Bigl[\frac1{\abs{x-y_i}}-\frac{x\cdot(x-y_i)}{\abs{x-y_i}^3}\Bigr]F(x)\Bigr\rangle .
\]

\step{Exchange of the two electrons.} It remains to show that $\int\omega\mathcal P\ge0$. This integral is the integral of
\[
\omega(x)\Bigl[\frac1{\abs{x-y}}-\frac{x\cdot(x-y)}{\abs{x-y}^3}\Bigr],\qquad\abs{x-y}<r_c ,
\]
against the density of pairs of electrons, which is symmetric in $x$ and $y$. So we may replace the function by half its sum with the function in which $x$ and $y$ are exchanged. We have
\[
\bigl(\omega(x)x-\omega(y)y\bigr)\cdot(x-y)=\tfrac12\bigl(\omega(x)+\omega(y)\bigr)\abs{x-y}^2+\tfrac12\bigl(\omega(x)-\omega(y)\bigr)\bigl(\abs x^2-\abs y^2\bigr),
\]
and the last term is not positive, because $\omega$ is nonincreasing. Hence the symmetrized function is at least $\frac14(\omega(x)+\omega(y))/\abs{x-y}\ge0$.
\end{proof}

\subsection{The frequency is bounded}\label{sec:F-frequency}

Let $k_r(x)=e^{-\abs x^2/2r^2}$. As in \eqref{eq:frequency}, let
\[
M(r)=\int k_r\,\rho\,dx,\qquad\mathcal N(r)=\frac r2\,\frac d{dr}\log\frac{M(r)}{r^3} ,
\]
with integrals over $\R^3$. Since $M$ is nondecreasing, $\mathcal N\ge-\frac32$. The density is bounded, so $M(r)\le B_0r^3$ with a constant $B_0$.

\begin{lemma}\label{lem:F-identities}
Let $\mathcal E(r)=\int\norm{\nabla(k_r^{1/2}F)}^2dx$. Then
\begin{gather}
\int k_r\bigl(\norm{\nabla F}^2+2h\bigr)=\frac{M\mathcal N}{r^2},\qquad\mathcal E=\frac M{r^2}\Bigl(\frac{\mathcal N}2+\frac34\Bigr)-2\int k_rh , \label{eq:F-gauss}\\
\mathcal N'(r)\ge\frac{2r}M\int k_r\,(2h+x\cdot g)\,dx . \label{eq:F-derivative}
\end{gather}
\end{lemma}

\begin{proof}
Let $\mu_p=\int\abs x^pk_r\rho$. Then $rM'=\mu_2/r^2$ and $\mathcal N=\mu_2/(2r^2M)-\frac32$. By \eqref{eq:F-energy}, $\norm{\nabla F}^2+2h=\frac12\Delta\rho$, and $\Delta k_r=(\abs x^2/r^4-3/r^2)k_r$ gives the first identity. In the same way
\begin{equation}\label{eq:F-radial}
\int k_r\Re\ip F{x\cdot\nabla F}=\tfrac12\int k_r\,x\cdot\nabla\rho=M\mathcal N .
\end{equation}
Expanding the square in $\mathcal E$ and using the first identity and \eqref{eq:F-radial}, we get the second identity.

For the derivative we have $r\mu_2'=\mu_4/r^2$, and so
\[
r\mathcal N'+2\mathcal N^2=\frac92-\frac{4\mu_2}{r^2M}+\frac{\mu_4}{2r^4M}=\frac{r^2}{2M}\int\Bigl(\frac{\abs x^2}{r^2}-1\Bigr)k_r\,\Delta\rho\,dx ,
\]
where the last step moves the Laplacian to the Gaussian. On the other hand, if we integrate the force balance \eqref{eq:F-force} against the vector field $k_rx$ and add $\int2k_rh=\int k_r(\frac12\Delta\rho-\norm{\nabla F}^2)$, then the terms with $\norm{\nabla F}^2$ cancel, and
\[
\int k_r(2h+x\cdot g)\,dx=\frac14\int\Bigl(\frac{\abs x^2}{r^2}-1\Bigr)k_r\,\Delta\rho\,dx-\frac1{r^2}\int k_r\norm{x\cdot\nabla F}^2dx .
\]
The two displays combine to
\[
r\mathcal N'=\frac2{M^2}\Bigl(M\int k_r\norm{x\cdot\nabla F}^2-(M\mathcal N)^2\Bigr)+\frac{2r^2}M\int k_r(2h+x\cdot g) .
\]
By \eqref{eq:F-radial} and the Cauchy--Schwarz inequality the first term is nonnegative.
\end{proof}

Let $J(r)=\int k_r\rho/\abs x$ and $K(r)=\int_{B_{r_\star}}k_r\nu$. These are the two terms that could spoil the lower bound for $\mathcal N'$: the attraction of the nucleus at $c$, and the count of the electrons near $c$. Let $\chi$ be a smooth radial cutoff, nonincreasing in $\abs x$, equal to one on $B_{r_\star/2}$ and to zero outside $B_{r_\star}$.

\begin{lemma}\label{lem:F-lower}
For large $l$ and $0<r\le1$, with $\varepsilon_r=Ce^{-r_c^2/(576r^2)}$,
\begin{equation}\label{eq:F-lower}
\mathcal N'(r)\ge\frac{2r}M\Bigl[\int\chi k_rW-ZJ-CK-\varepsilon_r\Bigr],\qquad\int k_rh\ge-ZJ-DK-\varepsilon_r .
\end{equation}
Moreover
\begin{gather}
\int k_r\frac\rho{\abs x^2}\le4\mathcal E,\qquad\frac{rJ}M\le C\Bigl(\mathcal N+\frac32\Bigr)^{1/2}+Cr+Cr\Bigl(\frac{K+\varepsilon_r}M\Bigr)^{1/2} , \label{eq:F-pole}\\
K\le C\Bigl(1+\log\frac{B_0}M\Bigr)^{8/5}M . \label{eq:F-count}
\end{gather}
\end{lemma}

\begin{proof}
\step{Near the center.} The function $\chi k_r$ satisfies the conditions of Lemma~\ref{lem:F-virial}. If we write $2h+x\cdot g=h+(h+x\cdot g)$ and $h=W-Z\rho/\abs x-D\nu$, then
\[
\int\chi k_r(2h+x\cdot g)\ge\int\chi k_rW-ZJ-CK,\qquad\int\chi k_rh\ge-ZJ-DK .
\]

\step{Far from the center.} By \eqref{eq:F-energy} and \eqref{eq:F-force} the functions $h$ and $g$ are derivatives of $\rho$ and of the products $S_{ik}$. When we move these derivatives to the weight, the integrals of $h$ and $x\cdot g$ against $(1-\chi)k_r$ become integrals of $\rho$, $\norm{\nabla F}^2$, and $S_{ik}$ against functions that vanish for $\abs x<r_\star/2$ and are bounded by a polynomial in $\abs x$ and $1/r$ times $k_r$. For $r\le1$ and $\abs x\ge r_\star/2$ such a product is at most $Ce^{-r_\star^2/(16r^2)}e^{-\abs x^2/8}$, and $r_\star^2/16=r_c^2/576$. The integrals of $\rho$ and $\norm{\nabla F}^2$ over a cell are bounded by Proposition~\ref{prop:ground-estimates}(4). Thus the part far from the center is at most $\varepsilon_r$. With \eqref{eq:F-derivative} this proves \eqref{eq:F-lower}.

\step{The pole.} Hardy's inequality for $k_r^{1/2}F$ gives the first part of \eqref{eq:F-pole}, and then $J^2\le4M\mathcal E$. By \eqref{eq:F-gauss} and \eqref{eq:F-lower}, $\mathcal E\le M(\mathcal N+\frac32)/(2r^2)+2ZJ+2DK+2\varepsilon_r$. Hence $X=rJ/M$ satisfies
\[
X^2\le2\bigl(\mathcal N+\tfrac32\bigr)+8Zr\,X+\frac{8r^2}M(DK+\varepsilon_r),
\]
and we solve for $X$.

\step{The count.} Let $p\ge0$. Where at most $p$ of the other electrons lie in $B(c,8r_c)$, we have $\mathcal K\le(1+p)^2$. The rest contributes at most $\state{(1+N)^3\,\one_{\{N>p\}}}$ to $K$, where $N$ is the number of all electrons in $B(c,8r_c)$. By Proposition~\ref{prop:ground-estimates}(1) this is at most $Ce^{-c_0p^{5/4}}$ with a constant $c_0>0$. Hence $K\le(1+p)^2M+Ce^{-c_0p^{5/4}}$. We choose $p$ so that the last term equals $M/B_0$, that is, $p^{5/4}=c_0^{-1}\log(CB_0/M)$.
\end{proof}

\begin{proposition}[The frequency is bounded]\label{prop:F-frequency}
Consider ground states of pieces of sizes $l_j\to\infty$ with
\begin{equation}\label{eq:F-mass}
\int_{B(c,r_c/24)}\rho_j\ge m_0>0\qquad\text{for all }j .
\end{equation}
There are $r_1>0$, $j_0$, $N_*$, and $C$, and for each $b\ge1$ a constant $C_b$, such that for $j\ge j_0$ and $0<t\le r_1$, with $bt\le r_\star/2$ where $b$ occurs,
\begin{enumerate}
\item $\mathcal N_j(t)\le N_*$, $\ M_j(t)\ge C^{-1}t^{3+2N_*}$, and $M_j(2t)\le CM_j(t)$;
\item $\displaystyle\mathcal N_j'(t)\ge\frac t{C_bM_j(t)}\int_{B_{bt}}W_j-C$;
\item $\displaystyle\int_{B_{bt}}\nu_j\le C_b\,(1+\abs{\log t})^{8/5}M_j(t)$;
\item $\displaystyle t\int k_t\frac{\rho_j}{\abs x}\le CM_j(t)$ and $\displaystyle t^2\int k_t\frac{\rho_j}{\abs x^2}\le CM_j(t)$;
\item $\displaystyle\int_{B_{b_0t}}\rho_j\ge\tfrac12M_j(t)$ for a fixed $b_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{A differential inequality.} The condition \eqref{eq:F-mass} gives a first lower bound for $M_j$, which is very weak at small radii:
\begin{equation}\label{eq:F-first}
M_j(r)\ge m_0e^{-r_c^2/(1152r^2)} .
\end{equation}
It is enough to make $\varepsilon_r/M_j(r)$ bounded for $r\le1$. We leave out the term with $W_j\ge0$ in \eqref{eq:F-lower} and use \eqref{eq:F-pole}. Then
\[
\mathcal N_j'(r)\ge-C\bigl(\mathcal N_j+\tfrac32\bigr)^{1/2}-Cr\Bigl(1+\frac{K_j}{M_j}\Bigr)\qquad(0<r\le1).
\]
We use the variable $\lambda=\log(1/r)\ge0$ and the functions $Y(\lambda)=\log(B_0r^3/M_j(r))\ge0$ and $\zeta=2\mathcal N_j+3\ge0$. Then $Y'=\zeta-3$ and $\zeta'=-2r\mathcal N_j'(r)$. Since $\log(B_0/M_j)=Y+3\lambda$, the bound \eqref{eq:F-count} gives
\[
\zeta'\le Ce^{-\lambda}(1+\zeta)+Ce^{-2\lambda}(1+\lambda+Y)^{8/5} .
\]
At $\lambda=0$ both $Y$ and $\zeta$ are bounded, because the density is bounded and $M_j(1)$ is bounded below. The factor $e^{-\lambda}$ is integrable, so Gronwall's inequality gives
\begin{equation}\label{eq:F-bootstrap}
\zeta(\lambda)\le C+C\int_0^\lambda e^{-2\lambda'}\bigl(1+\lambda'+Y(\lambda')\bigr)^{8/5}d\lambda',\qquad Y(\lambda)\le C+\int_0^\lambda\zeta .
\end{equation}

\step{The bound improves itself.} By \eqref{eq:F-first}, $Y\le Ce^{2\lambda}$. If $Y\le Ce^{a\lambda}$, then \eqref{eq:F-bootstrap} gives $Y\le C(1+\lambda+e^{a'\lambda})$ with $a'=\frac85a-2$, as long as $a'\ne0$. We start with $a=2$, and get $a'=\frac65$. We insert $a=\frac65$, and get $a'=-\frac2{25}<0$. In this second round the integral in \eqref{eq:F-bootstrap} converges, so $\zeta$ is bounded and $Y\le C(1+\lambda)$. Hence $\mathcal N_j\le N_*$ on $(0,1]$. The exponent $5/4$ in \eqref{eq:crowding} is used here. If the counts had only an exponential tail, then $8/5$ would be $2$, and $a=2$ would give $a'=2$ again.

\step{The other statements.} Let $r_1=\min(\frac12,\frac12r_\star)$. The other bounds in (1) follow from $r\,\frac d{dr}\log M_j=3+2\mathcal N_j$. Hence $\log(B_0/M_j(t))\le C(1+\abs{\log t})$, and \eqref{eq:F-count} gives (3), because $k_t\ge e^{-b^2/2}$ on $B_{bt}$. In particular $tK_j/M_j$ is bounded. By \eqref{eq:F-pole} we get the first part of (4), then $\mathcal E\le CM_j/t^2$ from \eqref{eq:F-gauss} and \eqref{eq:F-lower}, and then the second part. With these bounds the last three terms in \eqref{eq:F-lower} are at least $-C$ after multiplication with $2t/M_j$. Since $\chi k_t\ge e^{-b^2/2}$ on $B_{bt}$, this is (2). For (5) we have
\[
\int_{\abs x>bt}k_t\rho_j\le e^{-b^2/4}M_j(\sqrt2\,t)\le Ce^{-b^2/4}M_j(t),
\]
which is at most $\frac12M_j(t)$ if $b$ is large.
\end{proof}

\subsection{The frequency at the zero}\label{sec:F-limit}

We return to the vanishing sequence. The limit density $n$ has a zero at $c$, but it cannot vanish on a ball.

\begin{lemma}\label{lem:F-balls}
Every ball $B$ in $\R^3$ satisfies $\int_Bn>0$. In particular \eqref{eq:F-mass} holds at $c$, after finitely many pieces are left out.
\end{lemma}

\begin{proof}
Let $\Omega$ be the space without the nuclei, and let $A$ be the set of points $p\in\Omega$ such that $n$ has a positive integral over every ball about $p$. Then $A$ is closed in $\Omega$, and it is not empty because $\int_Qn=q>0$. We show that it is open. Let $p\in A$, let $a$ be one eighth of the distance from $p$ to the nearest nucleus, and let $\abs{c'-p}<a/48$. Then $B(c',4a)$ contains no nucleus, and the ball $B(c',a/24)$ contains $B(p,a/48)$. Since $\rho_j\to n$ uniformly, the condition \eqref{eq:F-mass} holds at the center $c'$ with $r_{c'}=a$, for large $j$. By Proposition~\ref{prop:F-frequency}(1) and (5), with $Z=0$, we have $\int_{B(c',b_0t)}\rho_j\ge ct^{3+2N_*}$ for small $t$ and large $j$. This holds for $n$ too, so $c'\in A$. The set $\Omega$ is connected, so $A=\Omega$. Every ball meets $\Omega$, which proves the lemma.
\end{proof}

So Proposition~\ref{prop:F-frequency} holds at $c$. We increase $C$ so that $\mathcal N_j(r)+Cr$ is nondecreasing, by item (2) and $W_j\ge0$. Let $M(r)$ and $\mathcal N(r)$ be the Gaussian mass and the frequency of $n$ at $c$. Since the densities converge uniformly, $M_j\to M$ and $\mathcal N_j\to\mathcal N$, uniformly for $r$ in compact subsets of $(0,r_1]$. Hence $\mathcal N(r)+Cr$ is nondecreasing, and the limit
\[
\mathcal N(0)=\lim_{r\to0}\mathcal N(r)
\]
exists. It is at most $N_*$. It is not negative, because otherwise $M(r)/r^3$ would be unbounded as $r\to0$, and $n$ is bounded. For $d\ge0$ let
\[
A_{d,j}(r)=\frac{M_j(r)}{r^{3+2d}},\qquad A_d(r)=\frac{M(r)}{r^{3+2d}} .
\]
Integrating $\mathcal N(t)\ge\mathcal N(0)-Ct$, we get
\begin{equation}\label{eq:F-decay}
A_d(r)\le C\Bigl(\frac rs\Bigr)^{2(\mathcal N(0)-d)}A_d(s)\qquad(0<r\le s\le r_1) .
\end{equation}

The energy $W$ is small near the zero. For a fixed $b\ge1$ and $t\le r_1/(8b)$ let
\[
e_j(t)=\frac{t^2}{M_j(t)}\int_{B_{bt}}W_j .
\]
Integrating Proposition~\ref{prop:F-frequency}(2) from $t$ to $2t$, we get $e_j(t)\le C_b\bigl(\mathcal N_j(2t)-\mathcal N_j(t)+t\bigr)$. Thus $e_j$ is bounded, and because $\mathcal N$ has a limit at zero,
\begin{equation}\label{eq:F-small}
\lim_{s\to0}\limsup_{j\to\infty}e_j(s)=0 .
\end{equation}

\subsection{Finitely many tests find a low degree}\label{sec:F-tests}

Let $p$ be the integer part of $\mathcal N(0)$. The next lemma finds a part of $F$ of some degree $d\le p$ at a small fixed radius. At the end we shall see that $d=\mathcal N(0)$.

\begin{lemma}\label{lem:F-tests}
There are finitely many functions
\[
\phi(\xi)=\mu(\abs\xi)\,Y_{d,a}(\xi/\abs\xi),\qquad0\le d\le p ,
\]
with smooth $\mu\ge0$, $\mu\not\equiv0$, supported in $[a_0,b]$ with $0<a_0<b$, and there is $c_1>0$ with the following property. For each of them let
\begin{equation}\label{eq:F-u}
u_j(t)=t^{-d}\int\phi(\xi)\,F_j(t\xi)\,d\xi .
\end{equation}
Then $\norm{u_j(t)}\le C\,A_{d,j}(t)^{1/2}$ for all $t$. For every small $s$ and every $j\ge j(s)$ at least one of them satisfies $\norm{u_j(s)}\ge c_1A_{d,j}(s)^{1/2}$.
\end{lemma}

\begin{proof}
Let $d\gamma=e^{-\abs\xi^2/2}d\xi$, and scale $F_j$ to $\Phi(\xi)=(s^3/M_j(s))^{1/2}F_j(s\xi)$, which has norm one in $L^2(\gamma)$. By \eqref{eq:F-gauss} and \eqref{eq:F-lower} and Proposition~\ref{prop:F-frequency},
\[
\int\norm{\nabla\Phi}^2d\gamma=\mathcal N_j(s)-\frac{2s^2}{M_j(s)}\int k_sh_j\le\mathcal N_j(s)+Cs .
\]
For small $s$ and $j\ge j(s)$ the right side is at most $\frac12(\mathcal N(0)+p+1)$, which is less than $p+1$. The operator $-\Delta+\xi\cdot\nabla$ in $L^2(\gamma)$ has the eigenvalues $0,1,2,\ldots$, and the polynomials of degree at most $p$ span the eigenspaces of the first $p+1$ of them. The projection $\Pi$ onto these polynomials therefore satisfies
\[
(p+1)\,\norm{(1-\Pi)\Phi}^2\le\int\norm{\nabla\Phi}^2d\gamma,\qquad\text{and therefore}\qquad\norm{\Pi\Phi}^2\ge\frac{p+1-\mathcal N(0)}{2(p+1)}>0 .
\]
The polynomials $\abs\xi^{2i+d}\,Y_{d,a}(\xi/\abs\xi)$ with $2i+d\le p$ are a basis of the range of $\Pi$. Since they are finitely many, the integral of $\Phi$ against one of them, with respect to $\gamma$, has at least a fixed norm. We multiply each of them with a smooth cutoff $\psi(\abs\xi)$ with values in $[0,1]$ that vanishes near zero and near infinity. If it is equal to one on a large enough shell, then each integral changes by less than half of this norm, by the Cauchy--Schwarz inequality. The tests are the functions $\phi=\psi\,e^{-\abs\xi^2/2}\abs\xi^{2i+d}\,Y_{d,a}$. The integral of $\phi$ against $\Phi$ is $A_{d,j}(s)^{-1/2}u_j(s)$, which gives the lower bound. The upper bound is the Cauchy--Schwarz inequality.
\end{proof}

\subsection{From the fixed radius to the zero}\label{sec:F-transport}

\begin{lemma}\label{lem:F-transport}
For every $\varepsilon>0$ there is $s_\varepsilon>0$ such that for every test of Lemma~\ref{lem:F-tests} and all $0<r\le s\le s_\varepsilon$
\begin{equation}\label{eq:F-transport}
\limsup_{j\to\infty}\,\bigabs{\ip{u_j(s)}{u_j(r)-u_j(s)}}\le\varepsilon\,A_d(s) .
\end{equation}
\end{lemma}

The bound does not depend on the inner radius $r$, so we can let $r$ tend to zero while $s$ stays fixed.

\begin{proof}
We first express the derivative of $u_j$ through the equation for $F$. Let
\[
\Upsilon(\xi)=\abs\xi^d\,Y_{d,a}(\xi/\abs\xi)\int_{\abs\xi}^\infty t^{1-d}\mu(t)\,dt .
\]
This function is smooth, it is supported in $B_b$, and $\Delta\Upsilon=-\dv(\xi\phi)-d\,\phi$. If we differentiate \eqref{eq:F-u}, integrate by parts, and use \eqref{eq:held}, then
\begin{equation}\label{eq:F-flow}
t\,\frac{du_j}{dt}=t^{-d}\int\Delta\Upsilon(\xi)\,F_j(t\xi)\,d\xi=2t^{-1-d}\int\Upsilon(x/t)\,(H_{c+x}-E_0)F_j(x)\,dx .
\end{equation}
Also $u_j(s)=s^{-3-d}\int\phi(x/s)F_j(x)\,dx$. For $t\le s\le r_1/(16b)$ we apply Lemma~\ref{lem:F-pairing} with the radii $bt$ and $bs$. We express the integrals through $M_j=r^{3+2d}A_{d,j}$ and $e_j$, and use Proposition~\ref{prop:F-frequency}(3) for the count and (4) for the pole. Then
\[
\Bigabs{\Bigl\langle u_j(s),t\,\frac{du_j}{dt}(t)\Bigr\rangle}\le C\bigl(A_{d,j}(s)A_{d,j}(t)\bigr)^{1/2}\Bigl[\Bigl(\frac ts\Bigr)^{1/2}\bigl(e_j(s)e_j(t)\bigr)^{1/2}+t^2(1+\abs{\log t})^{8/5}+Zt\Bigr].
\]
Here $e_j(t)$ is bounded, and the last two terms are at most $Ct$. We integrate over $dt/t$ from $r$ to $s$ and let $j\to\infty$. On this interval $A_{d,j}\to A_d$ uniformly, and $A_d(t)\le CA_d(s)$ by \eqref{eq:F-decay}, because $d\le p\le\mathcal N(0)$. Since $\int_0^s(t/s)^{1/2}\,dt/t=2$, the left side of \eqref{eq:F-transport} is at most
\[
C\,A_d(s)\Bigl[\bigl(\limsup_{j\to\infty}e_j(s)\bigr)^{1/2}+s\Bigr] ,
\]
and by \eqref{eq:F-small} the bracket tends to zero as $s\to0$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:surviving}}\label{sec:F-proof}

The next lemma connects the vectors $u_j(r)$ with the coefficients $z^\sigma_{d,a}$, which contain a cutoff.

\begin{lemma}\label{lem:F-cutoff}
For every test and every fixed small $s$ there is $C_s$ such that $\norm{(1-b_\delta)u_j(s)}^2\le C_s\delta^{3/2}$ for all $\delta>0$ and all large $j$. For every test and every width $\sigma>0$,
\begin{equation}\label{eq:F-average}
\bignorm{b_\sigma u_j(r)-I\,z^\sigma_{d,a}}\le C_\sigma r,\qquad I=\int\mu(t)\,t^{d+2}\,dt>0 ,
\end{equation}
for all small $r$ and all large $j$. This holds for every degree $d$ and every radial function $\mu$ with the properties in Lemma~\ref{lem:F-tests}.
\end{lemma}

\begin{proof}
By the Cauchy--Schwarz inequality the first norm squared is at most $C_s$ times the expected number of electrons in $B(c,bs)$ that have another electron in $B(c,2\delta)$. With $N=N_{B(c,bs)}$ and $N'=N_{B(c,2\delta)}$ this is at most $\state{N\,\one_{\{N'\ge1\}}}\le\state{N^2}^{1/2}\state{N'}^{1/2}$. The moments of $N$ are bounded, and $\state{N'}\le C\delta^3$ because the density is bounded.

For the second statement we write $b_\sigma u_j(r)$ in polar coordinates as $r^{-d}\int\mu(t)\,t^2\,b_\sigma f_{d,a}(rt)\,dt$ and insert \eqref{eq:F-trace}. The error in \eqref{eq:F-trace} contributes at most $Cr^{3/2}$, and the factor $e^{-\kappa_drt}$ differs from one by at most $Cr$.
\end{proof}

\step{The choice of the test.} Let $c_1$ be the constant of Lemma~\ref{lem:F-tests}. We apply Lemma~\ref{lem:F-transport} with $\varepsilon=\frac14c_1^2$ and fix a small $s\le s_\varepsilon$. One of the tests satisfies the lower bound of Lemma~\ref{lem:F-tests} at this $s$ for infinitely many $j$. We pass to this subsequence, and fix the test, its degree $d$, and its index $a$. By Lemma~\ref{lem:F-balls}, $A_d(s)>0$. Since $\norm{u_j(s)}^2\ge c_1^2A_{d,j}(s)$, we have for every $0<r\le s$
\begin{equation}\label{eq:F-correlation}
\liminf_{j\to\infty}\,\Re\ip{u_j(s)}{u_j(r)}\ge\tfrac34c_1^2A_d(s) .
\end{equation}

\step{The coefficient survives.} We insert the cutoff. By Lemma~\ref{lem:F-tests} and \eqref{eq:F-decay} the norms of $u_j(s)$ and $u_j(r)$ are at most $CA_d(s)^{1/2}$ for large $j$. Therefore, by Lemma~\ref{lem:F-cutoff} we can fix $\delta>0$, independently of $r$, such that $\abs{\ip{(1-b_\delta)u_j(s)}{u_j(r)}}\le\frac14c_1^2A_d(s)$ for large $j$. With \eqref{eq:F-correlation} this gives
\[
\liminf_{j\to\infty}\norm{b_\delta u_j(r)}\ge c\,A_d(s)^{1/2}\qquad(0<r\le s),
\]
with $c>0$ independent of $r$. By \eqref{eq:F-average} with $\sigma=\delta$, $I\,\liminf_j\norm{z^\delta_{d,a}}\ge c\,A_d(s)^{1/2}-Cr$. We let $r$ tend to zero. So $\norm{z^\delta_{d,a}}$ stays above a fixed number $\kappa_*>0$ for large $j$.

\step{The lower degrees vanish.} Let $d'$ be a degree with $A_{d'}(r)\to0$ as $r\to0$, and let $\sigma>0$. We take any function $\mu$ as in Lemma~\ref{lem:F-tests}, with the degree $d'$. The Cauchy--Schwarz inequality and \eqref{eq:F-average} give $I\norm{z^\sigma_{d',a'}}\le CA_{d',j}(r)^{1/2}+C_\sigma r$. Letting $j\to\infty$ and then $r\to0$, we see that $\norm{z^\sigma_{d',a'}}\to0$ along the whole sequence. By \eqref{eq:F-decay} this applies to every $d'<\mathcal N(0)$. It also applies to $d'=0$, because $A_0(r)=\int e^{-\abs\xi^2/2}\,n(c+r\xi)\,d\xi$ tends to $(2\pi)^{3/2}n(c)=0$.

The coefficients of the chosen degree $d$ do not tend to zero. Hence $d\ge1$ and $d\ge\mathcal N(0)$. On the other hand $d\le p\le\mathcal N(0)$. Therefore $d=\mathcal N(0)$, and the frequency at the zero is a positive integer. With $m=d$ this proves Proposition~\ref{prop:surviving}. \qed

%% file: appendix-g.tex
\section{The state left behind avoids the other nuclei}
\label{app:avoid}

This appendix proves the claim of Section~\ref{sec:groundfloor} that the state $z$, which a zero of the density at $c$ leaves behind, has no electrons at any other nucleus in the limit of large pieces. As before we hold one more electron, now near a nucleus $R\ne c$, and we keep the remaining electrons away from $R$ by a cutoff. Appendix~\ref{app:contact} removes this cutoff.

Let $z_j$ be the coefficients of Proposition~\ref{prop:surviving}, with their degree $m\ge1$ and width $\delta$. If one of the electrons of $z_j$ is held at a point $x$, then the remaining $N-2$ electrons are in the state $z_j(x)=\sqrt{N-1}\,z_j(x,\cdot)$, a vector of the space $\Hil_2$. So $\norm{z_j(x)}^2$ is the density of the electrons of $z_j$ at $x$. For a nucleus $R\ne c$ let $J_\gamma$ be the cutoff that vanishes if one of the remaining electrons is closer than $\gamma$ to $c$ or to $R$, and that is one if none is closer than $2\gamma$. The radius $r_0>0$ is fixed in Section~\ref{sec:G-setting}.

\begin{proposition}\label{prop:no-contact}
For every nucleus $R\ne c$ and every width $0<\gamma\le r_0/2$,
\[
\norm{J_\gamma z_j(R)}\to0\qquad(j\to\infty).
\]
\end{proposition}

\subsection*{Outline of the proof}

We hold two electrons, at $c+x$ and at $R+y$, and let $F(x,y)$ be the state of the others. Its part of degree $m$ in $x$, divided by $\abs x^m$, has a value $V_m(y)$ at $x=0$, and $V_m(0)$ is essentially $z(R)$. The parts of lower degree have values at $x=0$ that tend to zero.

Suppose that $z(R)$ does not tend to zero. We choose a fixed state $\Xi$ of the remaining electrons which sees this, and take the scalar product of $\Xi$ with $F(x,y)$. This turns the equation for $F$ into equations for finitely many functions of $x$ and $y$, with one Coulomb pole at $x=0$ and one at $y=0$. In these equations we let the pieces grow.

The equation for the part of degree $m-1$ has a source that contains $V_m$. The repulsion of the two held electrons has a term of first order in $x$, and this term lowers the degree by one. Its coefficient is a force, and the force changes with $y$ in first order. The attraction of the nucleus at $R$ gives $V_m$ a cusp in $\abs y$. The source therefore contains $\abs x^2$ times a function whose Laplacian in $y$ is a multiple of $y_i/\abs y$ near $y=0$. Solving the equation with this source, we keep only the part of the solution that is odd in $y$. At $x=0$ it contains the term $y_i\abs y^5$, and yet the part of degree $m-1$ vanishes at $x=0$ in the limit. A comparison of the two at small distances shows that $y_i\abs y^5$ would have to be a polynomial of degree six. It is not, because it is odd.

\subsection{Two held electrons}\label{sec:G-setting}

\step{The radius $r_0$.} Let $r_c$ be as in Appendix~\ref{app:zero}, and let $d_{\min}$ be the smallest distance between two nuclei of the crystal. We fix $0<r_0\le1$ with $2r_0\le\min(r_c,\delta)$ and $4r_0\le d_{\min}$. Let $\chi_R$ be a smooth cutoff that is one on $B(R,r_0)$ and vanishes outside $B(R,2r_0)$. By Theorem~\ref{thm:near-nuclei},
\begin{equation}\label{eq:G-regular}
\norm{\chi_Rz_j}_{H^{7/4}(Q_l;\Hil_2)}\le C ,
\end{equation}
with a constant that does not depend on $j$ or on $R$. Since $\frac74>\frac32$, Sobolev's inequality shows that $z_j$ is continuous near $R$, so the value $z_j(R)$ is defined.

\step{The two-electron function.} From here on the nucleus $R\ne c$, with charge $\zeta>0$, and the width $\gamma\le r_0/2$ are fixed. We hold one electron at $c+x$ and one at $R+y$, and let $r=\abs x$, $s=\abs y$, and $T=(r^2+s^2)^{1/2}$. The state of the others is
\begin{equation}\label{eq:G-two}
F(x,y)=F(c+x)(R+y)\in\Hil_2 ,
\end{equation}
which is $\sqrt{N(N-1)}$ times the wavefunction. We use Appendix~\ref{app:regularity} for the two centers $c$ and $R$, for the degrees $d\le m$, and with a working width that is much smaller than $\gamma$,
\[
\sigma=\gamma/64 .
\]
The list of cutoffs of that appendix starts with the width $2\sigma$, and we choose $d_0=m$ and $I_0=1$ in it. For a degree $d$ and an index $a$ let
\[
u_{d,a}(X,y)=r^{-d}\int_{S^2}Y_{d,a}(\omega)\,F(r\omega,y)\,d\omega,\qquad U_{d,a}=e^{\kappa_dr+\zeta s}u_{d,a},\qquad\kappa_d=\frac Z{d+1} ,
\]
as radial functions of $X\in\R^{n_d}$ with $\abs X=r$ and $n_d=2d+3$. By Theorems~\ref{thm:lifted} and~\ref{thm:lifted-trace} these functions, with the cutoff $J_\sigma$, are regular up to $X=0$ and $y=0$, on a ball that does not depend on $j$. Their values at $X=0$ are
\[
V_{d,a}(y)=e^{-\zeta s}\bigl(J_\sigma U_{d,a}\bigr)(0,y) .
\]

We collect what we use. Let $\mathcal Q$ be the space of vectors in $\Hil_2$ with finite kinetic energy that vanish if an electron is too close to $c$ or $R$, with the energy forms $q_y\ge1$ of Proposition~\ref{prop:exterior-form}, for held electrons at $c$ and $R+y$. Let $q=q_0$ and $\norm v_{\mathcal Q}^2=q[v]$. The weights $\mathfrak S$ and $\mathfrak M$ of Lemma~\ref{lem:weights} control the number of electrons and their electric field near $c$ and $R$. With bounds that do not depend on $j$,
\begin{gather}
J_\sigma U_{d,a}\in H^{d+4}_XH^2_y(\Hil_2)\cap H^{d+3}_X\bigl(H^3_y(\Hil_2)\cap H^2_y(\mathcal Q)\bigr)\qquad(d\le m), \label{eq:G-mixed}\\
\norm{V_{d,a}}_{H^2_y(\mathcal Q)}+\norm{e^{\zeta s}V_{d,a}}_{H^3_y(\Hil_2)}+\norm{\mathfrak SV_{d,a}(0)}+\norm{\mathfrak MV_{d,a}(0)}\le C . \label{eq:G-values}
\end{gather}
The part of $J_\sigma F(x,\cdot)$ of degrees larger than $m$ in $x$ is at most $Cr^{m+1}$ in $H^2_y(\Hil_2)$. Let
\[
L_y=-\tfrac12\Delta_y-\frac\zeta s .
\]
For every $\Theta\in\mathcal Q$ with $J_\sigma\Theta=\Theta$ the equation \eqref{eq:E-axis} at $X=0$ reads
\begin{equation}\label{eq:G-axis}
L_y\ip\Theta{V_{d,a}}+q_y[\Theta,V_{d,a}]=\ip\Theta{G_{d,a}},\qquad\norm{G_{d,a}}_{H^2_y(\Hil_2)}\le C .
\end{equation}

\step{The order of the limits.} All widths, balls, and tests below are fixed, or bounded, independently of $j$. We first let $j\to\infty$ along subsequences. The functions that we compare at small distances $T\to0$ are the limits. The width $\gamma$ stays fixed throughout this appendix.

\subsection{The contact is a value of the two-electron function}\label{sec:G-value}

\begin{lemma}\label{lem:G-value}
There is a ball $\abs y<t_0$ on which the following holds.
\begin{enumerate}
\item If $\norm{J_\gamma z_j(R)}$ does not tend to zero, then $\norm{J_\gamma V_{m,a}(0)}$ does not tend to zero, where $a$ is the index of $z_j$.
\item If $d<m$, then $V_{d,a}(y)\to0$ in $\Hil_2$ as $j\to\infty$, uniformly in $y$, and $\int\norm{J_{4\sigma}V_{d,a}(y)}_{\mathcal Q}^2\,dy\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that holding a second electron does not increase the norm, although the vector $f(R+y)$ contains the factor $\sqrt{N-1}$. If $f\in\Hil$ and $t_0\le\sigma$, then
\begin{equation}\label{eq:G-select}
\int_{\abs y<t_0}\norm{J_\sigma f(R+y)}^2dy\le\norm f^2 .
\end{equation}
By antisymmetry the left side is the integral of $\abs f^2$ times the number of electrons in $B(R,t_0)$ for which no other electron is closer than $\sigma$ to $R$, up to factors $J_\sigma^2\le1$. There is at most one such electron.

The coefficient $z'=z^{\sigma/2}_{d,a}$ with the smaller width $\sigma/2$ is the limit of $b_{\sigma/2}$ times the part of $F$ of degree $d$, divided by $\abs x^d$ and multiplied by $e^{\kappa_dr}$. We hold a second electron at $R+y$ before we take this limit. The cutoff $b_{\sigma/2}$ does not see this electron, which is far from $c$, and it is one where $J_\sigma\ne0$. So by \eqref{eq:G-two} we get $e^{-\zeta s}J_\sigma U_{d,a}(X,y)$. By \eqref{eq:G-select} and Theorem~\ref{thm:trace} the limit $X\to0$ exists in $L^2(\{\abs y<t_0\};\Hil_2)$ on one side, and by \eqref{eq:G-mixed} it exists on the other. Therefore
\begin{equation}\label{eq:G-identify}
V_{d,a}(y)=J_\sigma z^{\sigma/2}_{d,a}(R+y)\qquad\text{for almost every }\abs y<t_0 .
\end{equation}

(1) We have $z_j=b_\delta z^{\sigma/2}_{m,a}$, because $\sigma\le\delta$. When one electron is held at $R+y$, the cutoff $b_\delta$ is a factor with values in $[0,1]$. Since $J_\gamma J_\sigma=J_\gamma$, \eqref{eq:G-identify} gives $\norm{J_\gamma z_j(R+y)}\le\norm{J_\gamma V_{m,a}(y)}$ for almost every $y$. Both sides are continuous by \eqref{eq:G-regular} and \eqref{eq:G-values}, so $\norm{J_\gamma z_j(R)}\le\norm{J_\gamma V_{m,a}(0)}$.

(2) By \eqref{eq:G-identify}, \eqref{eq:G-select}, and Proposition~\ref{prop:surviving}, $V_{d,a}\to0$ in $L^2_y(\Hil_2)$. It is bounded in $H^2_y(\Hil_2)$, so it tends to zero uniformly on a smaller ball. For the energy we use \eqref{eq:G-axis} at almost every $y$ with $\Theta=J_{4\sigma}^2V_{d,a}(y)$. When we move one factor $J_{4\sigma}$ to the other side of the form, the error contains only the gradient of the cutoff, which is bounded, and
\[
q_y\bigl[J_{4\sigma}V_{d,a}\bigr]\le\norm{V_{d,a}}\bigl(\norm{G_{d,a}}+\norm{L_yV_{d,a}}\bigr)+C\norm{V_{d,a}}^2 .
\]
The function $L_yV_{d,a}$ is bounded in $L^2_y$ by Hardy's inequality, and $q_y$ is comparable with $q$. Integrated over $y$, the right side tends to zero.
\end{proof}

\subsection{A state that sees the contact}\label{sec:G-test}

Suppose that Proposition~\ref{prop:no-contact} fails for $R$ and $\gamma$. By Lemma~\ref{lem:G-value}(1) there is a subsequence on which the vectors $V_m(0)=(V_{m,a}(0))_a$ satisfy $\norm{J_\gamma V_m(0)}\ge\kappa>0$ with a fixed $\kappa$. The equation that we shall use does not contain $V_m$ itself. It contains the gradient of the harmonic polynomial with these coefficients, multiplied by a matrix, and we first show that nothing is lost in this step.

For coefficients $V=(V_a)$ in $\Hil_2$ let $P(x;V)=\sum_aV_a\abs x^mY_{m,a}(x/\abs x)$. Its derivatives are homogeneous harmonic polynomials of degree
\[
k=m-1 ,
\]
and we write $p_{i,b}(V)$, with $i\le3$ and $b\le2k+1$, for the coefficients of $\partial_iP(\,\cdot\,;V)$ in the basis $\abs x^kY_{k,b}$. Let $\mathcal G_l$ be the matrix of second derivatives of $G_l$ at $c-R$, and let
\begin{equation}\label{eq:G-w}
w_{b,i}=\sum_{i'}(\mathcal G_l)_{ii'}\,p_{i',b}(V_m(0))\in\Hil_2 .
\end{equation}
If all $p_{i,b}(V)$ vanish, then $V=0$, by Euler's formula $x\cdot\nabla P=mP$ and $m\ge1$. Since $V\mapsto(p_{i,b}(V))$ is a fixed matrix of numbers, $\norm V\le C\sum\norm{p_{i,b}(V)}$. As $l\to\infty$, the function $G_l$ converges near $c-R$ to $1/\abs\cdot$ with all derivatives, because $G_l(u)=l^{-1}G_1(u/l)$. Hence $\mathcal G_l$ converges to
\[
\mathcal G=D^2\abs{\,\cdot\,}^{-1}(c-R) ,
\]
which has the eigenvalues $2\abs{c-R}^{-3}$ and $-\abs{c-R}^{-3}$, the last one twice, and is invertible. The cutoffs commute with these matrices. Hence there are $\varepsilon>0$ and indices $b$ and $i$ such that, on a subsequence, the vector $w=w_{b,i}$ satisfies
\begin{equation}\label{eq:G-lower}
\norm{J_\gamma w}^2\ge4\varepsilon .
\end{equation}

From here on $b$, $i$, and this subsequence are fixed. A \emph{test} is a vector $\Theta\in\mathcal Q$ that vanishes if one of the electrons is closer than $8\sigma$ to $c$ or $R$. Let $A\ge1$ be the self-adjoint operator of the form $q$, and let
\[
\Psi=(\mathfrak S^2+\mathfrak M^2)^{1/4} .
\]
By Lemma~\ref{lem:weights}, $\abs{\nabla\Psi}\le C$, uniformly in the number of electrons.

\begin{proposition}\label{prop:G-test}
There are a number $K$ and, for each $j$ of the subsequence, a test $\Xi$ in the domain of $A$ such that $A\Xi$ is a test too, both vanish where $\Psi>K$, both are bounded in $\mathcal Q$ independently of $j$, and
\[
\Re\ip\Xi w\ge2\varepsilon .
\]
\end{proposition}

\begin{proof}
\step{The vector to start with.} Let $\chi$ be a smooth function on $[0,\infty)$ with values in $[0,1]$, equal to one on $[0,1]$ and to zero on $[2,\infty)$. By \eqref{eq:G-values} the vector $w$ is bounded in $\mathcal Q$, and $\norm{\Psi^2w}\le C$. Let $v=\chi(\Psi/K_1)J_\gamma w$ with $K_1\ge1$. Since $J_\gamma^2\le J_\gamma$,
\[
\Re\ip vw\ge\norm{J_\gamma w}^2-\int_{\{\Psi>K_1\}}\abs w^2\ge4\varepsilon-K_1^{-4}\norm{\Psi^2w}^2 ,
\]
and we fix $K_1$ so large that this is at least $3\varepsilon$. Multiplication with a bounded Lipschitz function is bounded in $\mathcal Q$ by Proposition~\ref{prop:exterior-form}, so $\norm v_{\mathcal Q}\le C$.

\step{The idea.} The vector $v$ need not be in the domain of $A$, and we have to smooth it. The resolvent of $A$ does this, but it spreads $v$ over all configurations. A solution of the wave equation $\ddot u=-Au$ spreads with bounded speed only, so its averages over a short time are smooth and stay where we want them. We use the wave equation in discrete time, where every step is a resolvent, and let the time step tend to zero. No other function of $A$ is needed.

\step{The room.} All electrons are at distance at least $\gamma=64\sigma$ from $c$ and $R$ where $v\ne0$, and $\Psi\le2K_1$ there. Let $K=4K_1$, and let $\mathcal O$ be the set of configurations in which some electron is closer than $8\sigma$ to $c$ or $R$, or $\Psi>K$. The function $\phi=b_0\bigl(1-J_{8\sigma}\,\chi(\Psi/2K_1)\bigr)$ vanishes where $v\ne0$, and equals $b_0$ on $\mathcal O$. We fix $b_0>0$ such that $\abs{\nabla\phi}\le1$. Let $0<\tau\le1$ be so small that $\tau\norm v_{\mathcal Q}\norm w\le\varepsilon$ and $b_0/\tau\ge1+\log6$, for all $j$.

\step{The wave equation in discrete time.} We fix a piece. For an integer $M\ge1$ let $h=\tau/2M$, let $u_{-1}=u_0=v$, and
\[
u_k=(1+h^2A)^{-1}(2u_{k-1}-u_{k-2})\qquad(1\le k\le2M),
\]
that is, $u_k-2u_{k-1}+u_{k-2}=-h^2Au_k$. We take the scalar product of this equation with $2(u_k-u_{k-1})$, and the real part gives
\[
h^{-2}\norm{u_k-u_{k-1}}^2+q[u_k]\le h^{-2}\norm{u_{k-1}-u_{k-2}}^2+q[u_{k-1}] .
\]
Hence $\norm{u_k}_{\mathcal Q}\le\norm v_{\mathcal Q}$ and $\norm{u_k-v}\le kh\norm v_{\mathcal Q}$. Let $\Xi_M=M^{-2}\sum_{i,i'=1}^Mu_{i+i'}$. The second differences telescope, and
\[
A\Xi_M=-\frac{u_{2M}-2u_M+u_0}{M^2h^2} .
\]
Since $Mh=\tau/2$, the norms of $\Xi_M$ and $A\Xi_M$ in $\mathcal Q$ are at most $\norm v_{\mathcal Q}$ and $16\tau^{-2}\norm v_{\mathcal Q}$, and $\norm{\Xi_M-v}\le\tau\norm v_{\mathcal Q}$.

\step{The speed is bounded.} Let $u=(1+h^2A)^{-1}f$ and $\mathcal W=e^{\phi/h}$. We test the equation for $u$ with $\mathcal W^2u$. Since $\abs{\nabla\mathcal W}\le\mathcal W/h$, and since the kinetic part of $q$ is $\frac12\norm{\nabla\,\cdot\,}^2$,
\[
\Re q[\mathcal W^2u,u]=q[\mathcal Wu]-\tfrac12\norm{\abs{\nabla\mathcal W}u}^2\ge q[\mathcal Wu]-\tfrac1{2h^2}\norm{\mathcal Wu}^2 .
\]
Hence $\frac12\norm{\mathcal Wu}\le\norm{\mathcal Wf}$. By induction, $\norm{\mathcal Wu_k}\le6^k\norm v$ for all $k$, because $\mathcal Wv=v$. On $\mathcal O$ we have $\mathcal W=e^{2Mb_0/\tau}$, so $\norm{\one_{\mathcal O}u_k}\le6^{2M}e^{-2Mb_0/\tau}\norm v\le e^{-2M}\norm v$ for $k\le2M$. The parts of $\Xi_M$ and $A\Xi_M$ on $\mathcal O$ tend to zero as $M\to\infty$.

\step{The limit.} On a subsequence $\Xi_M$ and $A\Xi_M$ converge weakly in $\mathcal Q$ as $M\to\infty$. If $\Xi$ is the limit of $\Xi_M$, then the limit of $A\Xi_M$ is $A\Xi$, since $q[\Xi_M,\,\cdot\,]=\ip{A\Xi_M}{\,\cdot\,}$ on $\mathcal Q$. Both limits vanish on $\mathcal O$, and the bounds in $\mathcal Q$ persist. Finally $\Re\ip\Xi w\ge\Re\ip vw-\tau\norm v_{\mathcal Q}\norm w\ge2\varepsilon$.
\end{proof}

\subsection{An equation with two Coulomb poles}\label{sec:G-poles}

The scalar products of a test with the functions $u_{d,a}$ are functions of $X\in\R^n$ and $y\in\R^3$, with $n=n_d\ge3$, which depend on $X$ only through $r=\abs X$. Let
\[
\mathcal L=L_X+L_y,\qquad L_X=-\tfrac12\Delta_X-\frac Zr .
\]
We shall know these functions at $X=0$, and we ask how they behave at small distances $T$. The following proposition answers this. As we enlarge a solution around the origin, the poles and the source disappear, and what is left is a harmonic polynomial. A harmonic polynomial that is radial in $X$ is determined by its values at $X=0$.

\begin{proposition}\label{prop:G-axis}
Let $\nu\ge2$ be an integer. Let $f$ be a continuous function on a ball about the origin of $\R^n\times\R^3$ that is radial in $X$, and suppose that $\mathcal Lf$ is a locally integrable function with
\begin{equation}\label{eq:G-source}
\abs{\mathcal Lf}\le o(T^{\nu-2})+CT^\nu\Bigl(\frac1r+\frac1s\Bigr)\qquad(T\to0).
\end{equation}
Suppose that the limit $f_0(y)=\lim_{t\downarrow0}t^{-\nu}f(0,ty)$ exists for every $y$. Then $f_0$ is a homogeneous polynomial of degree $\nu$ or zero. If $f_0=0$, then $f=o(T^\nu)$.
\end{proposition}

\begin{proof}
\step{Limits of enlarged functions are polynomials.} Let $t_i\to0$ and $c_i\ge t_i^\nu$ be such that the functions $f_i(X,y)=f(t_iX,t_iy)/c_i$ satisfy, with a constant $C$ independent of $\Omega$,
\begin{equation}\label{eq:G-growth}
\sup_{T\le\Omega}\abs{f_i}\le C\Omega^\nu\qquad\text{for every }\Omega\ge1\text{ and all }i\ge i(\Omega).
\end{equation}
We claim that a subsequence converges locally uniformly to a harmonic polynomial of degree at most $\nu$ that is radial in $X$. The function $g=\frac1r+\frac1s$ satisfies $\abs{\Delta f_i}\le\varepsilon_i(1+g)$ on the ball $T\le2\Omega$, with $\varepsilon_i\to0$. Indeed, the first term in \eqref{eq:G-source} contributes $t_i^2\,o(t_i^{\nu-2})/c_i$, and the second term and the two poles of $\mathcal L$ contribute $Ct_ig$. The integral of $g$ over a ball of radius $a$ in $\R^{n+3}$ is at most $Ca^{n+2}$, wherever its center is. Thus the Newtonian potential of $\Delta f_i$ on the ball $T\le2\Omega$ is at most $C\varepsilon_i$ at every point. The function $f_i$ differs from this potential by a bounded harmonic function. Hence a subsequence converges uniformly on $T\le\Omega$, and the limit is harmonic. We do this for $\Omega=1,2,3,\ldots$, and get a harmonic function $H$ on $\R^{n+3}$ with $\abs H\le C(1+T)^\nu$. By Liouville's theorem it is a polynomial of degree at most $\nu$, and it is radial in $X$.

We write $H=\sum_ir^{2i}H_i(y)$. Since $H$ is harmonic, $2(i+1)(2i+n)H_{i+1}=-\Delta_yH_i$. So $H$ is determined by $H_0(y)=H(0,y)$, and it vanishes if $H_0=0$.

\step{The function is of order $T^\nu$.} Let $\bar f(t)=\max_{T\le t}\abs f$, and suppose that $\bar f(t)/t^\nu$ is not bounded. For small $\alpha>0$ we choose the point $t$ at which this ratio has its maximum over $[\alpha,t_0]$. As $\alpha\to0$ these points give a sequence $t_i\to0$ with $\bar f(t_i)/t_i^\nu\to\infty$ and $\bar f(\Omega t_i)\le\Omega^\nu\bar f(t_i)$ for $1\le\Omega\le t_0/t_i$. Hence \eqref{eq:G-growth} holds with $c_i=\bar f(t_i)$. The limit $H$ satisfies $\max_{T\le1}\abs H=1$. But $H(0,y)=\lim t_i^\nu f_0(y)/\bar f(t_i)=0$, so $H=0$, which is a contradiction.

\step{Conclusion.} Hence \eqref{eq:G-growth} holds with $c_i=t_i^\nu$ for every sequence $t_i\to0$. A subsequence converges to a polynomial $H$ with $H(0,y)=f_0(y)$. So $f_0$ is a polynomial, and it is homogeneous of degree $\nu$ by its definition. If $f_0=0$, then $H=0$ for every sequence, that is, $f=o(T^\nu)$.
\end{proof}

\subsection{The equations in the limit}\label{sec:G-limit}

We now let $j\to\infty$. We need finitely many tests. The potential of the electron held near $c$, without the pole of its own nucleus, is $P_c$, and that of the electron near $R$ is $P_R$. They depend on the positions of the remaining electrons. The numbers
\[
\partial^\alpha P_c(c)\quad(1\le\abs\alpha\le m+2),\qquad\partial^\alpha P_R(R)\quad(1\le\abs\alpha\le2)
\]
are functions of these positions. By Lemma~\ref{lem:weights} they are bounded, with their gradients, where all electrons are farther than $4\sigma$ from $c$ and $R$ and $\Psi\le2K$. Multiplying them with $J_{4\sigma}\,\chi(\Psi/K)$, we get bounded Lipschitz functions, uniformly in $j$. We call these functions, and the constant one, the \emph{multipliers} $\mu$. On tests that vanish where $\Psi>K$ they agree with the numbers above. Let
\[
\mathcal T=\{\Xi,\ A\Xi,\ \mu\,\Xi\},\qquad\mathcal T'=\{\mu\,\Theta:\Theta\in\mathcal T\} ,
\]
where $\mu$ runs over all multipliers. These are finitely many tests, bounded in $\mathcal Q$.

We say that a function $f$ of $X$ and $y$ is $O_y(r^p)$ if $\abs{f(X,y)}\le Cr^p$ and $\abs{f(X,y)-f(X,y')}\le Cr^p\abs{y-y'}^{1/2}$ on a fixed ball, and similarly for $o_y(r^p)$. If the norm of $f(X,\cdot)$ in $H^2$ is at most $Cr^p$, then $f$ is $O_y(r^p)$ by Morrey's inequality. We write $f^-(X,y)=\frac12(f(X,y)-f(X,-y))$ for the odd part of a function in $y$. The odd part of a function that is $O_y(r^p)$ is at most $Cr^ps^{1/2}$.

\begin{lemma}\label{lem:G-limits}
On a subsequence, and on a fixed ball about the origin, the functions $\ip\Theta{u_{d,a}}$ with $\Theta\in\mathcal T'$ and $q[\Theta,u_{d,a}]$ with $\Theta\in\mathcal T$ converge uniformly, for all $d\le m$ and all $a$. We write $u_\Theta$ and $\lambda_\Theta$ for the limits, with the degree $d$ and the index as further subscripts where they are needed. If $d<m$, then
\begin{equation}\label{eq:G-low}
u_{d,\Theta}=O_y(r^2),\qquad\lambda_{d,\Theta}=o_y(r^{3/2}),
\end{equation}
and in particular both vanish at $X=0$. For $d=m$,
\begin{equation}\label{eq:G-top}
u_{m,\Theta}(X,y)=e^{-\kappa_mr}\lim_{j\to\infty}\ip\Theta{V_m(y)}+O_y(r^2) .
\end{equation}
\end{lemma}

\begin{proof}
A test satisfies $J_\sigma\Theta=\Theta$, so we may insert the cutoff $J_\sigma$ in front of $U_{d,a}$. By \eqref{eq:G-mixed} the functions $\ip\Theta{U_{d,a}}$ and $q[\Theta,U_{d,a}]$ are bounded in $H^{d+4}_XH^2_y$ and in $H^{d+3}_XH^2_y$. Since $d+3>n_d/2$, they are equicontinuous, and a subsequence converges uniformly and weakly in these spaces. The factor $e^{-\kappa_dr-\zeta s}$ is Lipschitz. The limits are even in $X$ and have $\frac{n_d}2+\frac52$ and $\frac{n_d}2+\frac32$ derivatives. By Lemma~\ref{lem:even} they differ from their values at $X=0$ by $O_y(r^2)$ and by $o_y(r^{3/2})$. For $d<m$ the values at $X=0$ are zero, by Lemma~\ref{lem:G-value}(2). For the form this uses that $q[\Theta,V_{d,a}]=q[\Theta,J_{4\sigma}V_{d,a}]$ for a test $\Theta$.
\end{proof}

For $\Theta\in\mathcal T'$ let $\pi_\Theta(y)\in\C^3$ be the vector with the components
\[
\pi_{\Theta,i'}(y)=\lim_{j\to\infty}\ip\Theta{p_{i',b}(V_m(y))} ,
\]
with the index $b$ fixed in \eqref{eq:G-lower}. By \eqref{eq:G-values} it is a continuous function. The limit of the force between the two held electrons is $\mathbf E(y)=\nabla\abs{\,\cdot\,}^{-1}(c-R-y)$, up to its sign. For $\Theta\in\mathcal T$ let
\begin{equation}\label{eq:G-D}
D_\Theta(y)=\mathbf E(y)\cdot\pi_\Theta(y)+\sum_{i'}\pi_{\mu_{i'}\Theta,\,i'}(y),\qquad\mu_{i'}=\partial_{i'}P_c(c) .
\end{equation}

\begin{lemma}\label{lem:G-equation}
Let $d\le k=m-1$ and $\Theta\in\mathcal T$, and let the index be $b$ if $d=k$. In the sense of distributions on a ball about the origin, the limits satisfy
\begin{equation}\label{eq:G-equation}
\mathcal Lu_{d,\Theta}=-\lambda_{d,\Theta}+\sum_{e\le d}\sum_\mu c_{e,\mu}(y)\,u_{e,\mu\Theta}-\one_{\{d=k\}}\frac{r^2e^{-\kappa_mr}}{2m+1}\,D_\Theta(y)+R_\Theta
\end{equation}
with smooth functions $c_{e,\mu}(y)$ and an error $R_\Theta=O(T^4)$ whose odd part in $y$ is $o(T^4)$. The sum contains a sum over the indices of the harmonics of degree $e$.
\end{lemma}

\begin{proof}
For fixed $j$ the equation \eqref{eq:E-ungauged} for the scalar product with $\Theta$ is
\begin{equation}\label{eq:G-tested}
\mathcal L\ip\Theta{u_{d,a}}=-q[\Theta,u_{d,a}]+C_*\ip\Theta{u_{d,a}}-\ip{W_y\Theta}{u_{d,a}}-r^{-d}\int_{S^2}Y_{d,a}(\omega)\,\ip\Theta{B(r\omega,y)F(r\omega,y)}\,d\omega .
\end{equation}
Here $W_y$ and $B(x,y)$ are the changes of the potential energy when the electron near $R$ moves from $R$ to $R+y$, and when then the electron near $c$ moves from $c$ to $c+x$:
\begin{align*}
W_y&=P_R(R+y)-P_R(R)+G_l(c-R-y)-G_l(c-R),\\
B(x,y)&=P_c(c+x)-P_c(c)+G_l(c+x-R-y)-G_l(c-R-y) .
\end{align*}
By Proposition~\ref{prop:tested} the equation \eqref{eq:G-tested} holds in the sense of distributions, also across $X=0$ and $y=0$. The poles of $\mathcal L$ are locally integrable and the functions converge uniformly, so the left side converges in this sense too. The derivatives of $G_l$ near $c-R$ converge uniformly. We expand $W_y$ and $B$, and pass to the limit term by term. The errors that we collect in $R_\Theta$ are $O_y(r^4)$ or at most $Cr^2s^3$. Both have the two properties claimed.

\step{The electron near $R$.} We expand $P_R(R+y)$ to second order in $y$. On the support of $\Theta$ the coefficients are multipliers, and the remainder is at most $Cs^3$. Therefore $\ip{W_y\Theta}{u_{d,a}}$ is a sum of terms $c(y)\ip{\mu\Theta}{u_{d,a}}$ and an error of at most $Cs^3\norm{J_\sigma u_{d,a}(X,y)}\le Cs^3(\norm{V_{d,a}(y)}+r^2)$. Since $d<m$, this error is at most $Cr^2s^3$ in the limit.

\step{The electron near $c$.} We expand $B$ in powers of $x$ up to the order $m+2$. The coefficients are multipliers plus smooth functions of $y$. We also split $F$ into its parts of degree $e\le m$ in $x$, which are $r^e\sum_{a'}Y_{e,a'}u_{e,a'}$, and the rest. A monomial of degree $i$ in $x$ times a harmonic of degree $e$ contains the degree $d$ only if $i\ge\abs{d-e}$ and $i+e-d$ is even. Its contribution to the last term of \eqref{eq:G-tested} is $r^{i+e-d}$ times $u_{e,a'}$, with coefficients as above.
\begin{itemize}
\item If $i+e-d=0$, then $e<d$, because $i\ge1$. These are terms of the sum in \eqref{eq:G-equation}.
\item If $i+e-d=2$ and $e<m$, then the contribution is $O_y(r^4)$ in the limit, by \eqref{eq:G-low}.
\item If $i+e-d=2$ and $e=m$, then $i=d-m+2\ge m-d$. So $d=m-1$ and $i=1$. This is the source that we are looking for, and we compute it below.
\item If $i+e-d\ge4$, then the contribution is $O_y(r^4)$.
\item The remainder of the expansion of $B$ is $O(r^{m+3})$, and its contribution is $O_y(r^4)$, because $d\le m-1$.
\item The part of $F$ of degrees larger than $m$ is $O_y(r^{m+1})$. It reaches the degree $d$ only through powers $i\ge m+1-d$, so its contribution is $O_y(r^{2(m+1-d)})$, and this is $O_y(r^4)$ too.
\end{itemize}
The coefficients that depend on the electrons do not depend on $y$, and all functions of $y$ that multiply them are smooth. Hence the bounds hold as bounds $O_y$, and they persist in the limit.

\step{The source.} The term of first order in $B$ is $x\cdot\bigl(\nabla P_c(c)+\nabla G_l(c-R-y)\bigr)$, and $\nabla G_l(c-R-y)$ converges to $\mathbf E(y)$. If $P$ is a homogeneous harmonic polynomial of degree $m$ and $E$ is a vector, then $(E\cdot x)P-\frac{r^2}{2m+1}E\cdot\nabla P$ is harmonic, as we see from the Laplacians of both terms. Hence the part of degree $m-1$ of $(E\cdot x)P$ on the sphere is $\frac{r^2}{2m+1}E\cdot\nabla P$. We apply this to $P(x;u_m)$ with \eqref{eq:G-top}. The error in \eqref{eq:G-top} contributes $O_y(r^4)$, and the rest is the term with $D_\Theta$.
\end{proof}

\step{The limits are small.} We claim that for $d\le k$ and $\Theta\in\mathcal T$, with the index $b$ if $d=k$,
\begin{equation}\label{eq:G-small}
u_{d,\Theta}=o(T^3),\qquad u_{d,\Theta}^-=o(T^4) .
\end{equation}
By \eqref{eq:G-low}, and because $D_\Theta$ is bounded, the right side of \eqref{eq:G-equation} is $O(T^{3/2})$. The function $u_{d,\Theta}$ vanishes at $X=0$. Proposition~\ref{prop:G-axis} with $\nu=3$ therefore gives the first part. The operator $\mathcal L$ commutes with taking odd parts. The odd part of $\lambda_{d,\Theta}$ is at most $s^{1/2}o(r^{3/2})$, the odd parts of the terms in the sum are $O(r^2s^{1/2})$, and the odd part of $D_\Theta$ tends to zero as $y\to0$, because $D_\Theta$ is continuous. Therefore the right side has an odd part $o(T^2)$, and Proposition~\ref{prop:G-axis} with $\nu=4$ gives the second part.

\step{The equation for the odd part.} Now let $d=k$ and $\Theta=\Xi$, and let $f$ and $D$ be the odd parts of $u_{k,\Xi}$ and $D_\Xi$. We use \eqref{eq:G-small} for the other tests in $\mathcal T$. Since $q[\Xi,\,\cdot\,]=\ip{A\Xi}{\,\cdot\,}$, we have $\lambda_{k,\Xi}=u_{k,A\Xi}$, and its odd part is $o(T^4)$. The odd part of $c(y)u_{e,\mu\Xi}$ is $O(1)\,o(T^4)+O(s)\,o(T^3)$. Thus only the term with $D_\Xi$ is left:
\begin{equation}\label{eq:G-odd}
\mathcal Lf=-\frac{r^2e^{-\kappa_mr}}{2m+1}\,D(y)+o(T^4),\qquad f(0,y)=0 .
\end{equation}

\subsection{The cusp leads to a contradiction}\label{sec:G-cusp}

We compute the function $D$ near $y=0$. The attraction of the nucleus at $R$ enters here. Let $\pi=\pi_\Xi$ and
\[
\varpi=\mathcal G\,\pi(0)\in\C^3 .
\]
By \eqref{eq:G-w} the component $\varpi_i$ is the limit of $\ip\Xi w$. Hence $\Re\varpi_i\ge2\varepsilon$ by Proposition~\ref{prop:G-test}. This rests on \eqref{eq:G-lower}, and so on the fact that the matrix $\mathcal G$ is invertible.

\begin{lemma}\label{lem:G-cusp}
The function $D$ is continuous near $y=0$ with $D(0)=0$, and as $y\to0$
\begin{equation}\label{eq:G-cusp}
L_yD=-\zeta\,\frac{\varpi\cdot y}s+o(1) .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Theta$ be $\Xi$ or one of the tests $\mu_{i'}\Xi$. By \eqref{eq:G-values} the function $e^{\zeta s}\pi_\Theta$ is bounded in $H^3_y$, so it is continuously differentiable. The function $L_y\pi_\Theta$ is continuous. Indeed, by \eqref{eq:G-axis} for $d=m$ it is the limit of $\ip\Theta{G_{m,a}}-q_y[\Theta,V_{m,a}]$, up to the numerical matrix in the definition of $p_{i',b}$. This is bounded in $H^2_y$, because $V_{m,a}$ is bounded in $H^2_y(\mathcal Q)$ and the form $q_y$ has bounded derivatives in $y$.

It follows that $D_\Xi$ is continuous near $y=0$, and so is its odd part $D$, which vanishes at $y=0$. The field $\mathbf E$ is harmonic there. In
\[
L_y(\mathbf E\cdot\pi)=\mathbf E\cdot L_y\pi-\sum_{i'}\partial_{i'}\mathbf E\cdot\partial_{i'}\pi ,
\]
the first term is continuous, and so is $L_y$ of the other terms of $D_\Xi$. The odd part of a continuous function is $o(1)$. The last sum contains the derivative of the cusp,
\[
\partial_{i'}\pi(y)=\partial_{i'}\bigl(e^{\zeta s}\pi\bigr)(0)-\zeta\,\pi(0)\,\frac{y_{i'}}s+o(1) .
\]
The first term on the right is constant. The derivative $\partial_{i'}\mathbf E(0)$ is the $i'$th column of $-\mathcal G$. Hence the odd part of the last sum, with its sign, is $-\zeta\,(\mathcal G\pi(0))\cdot y/s+o(1)$.
\end{proof}

We now solve \eqref{eq:G-odd} up to errors that Proposition~\ref{prop:G-axis} allows for $\nu=6$. The dimension of $X$ is $n=n_k=2m+1$. For a power of $r$ and for a linear function of $y$ times a power of $s$,
\begin{equation}\label{eq:G-powers}
\Delta_Xr^i=i(i+n-2)\,r^{i-2},\qquad\Delta_y\bigl[(\varpi\cdot y)s^i\bigr]=i(i+3)\,(\varpi\cdot y)s^{i-2} .
\end{equation}

\step{The first correction.} The function
\[
\mathcal F(r)=\alpha r^4+\alpha'r^5,\qquad\alpha=\frac1{2n(n+2)},\qquad\alpha'=-\frac{2(\kappa_m/n+Z\alpha)}{5(n+3)},
\]
satisfies $L_X\mathcal F=-\frac1nr^2e^{-\kappa_mr}+O(r^4)$. Since $D(0)=0$, \eqref{eq:G-odd} and \eqref{eq:G-cusp} give
\[
\mathcal L(f-\mathcal FD)=-\mathcal F\,L_yD+o(T^4)=\zeta\alpha\,r^4\,\frac{\varpi\cdot y}s+o(T^4) .
\]

\step{The second correction.} The function
\[
f_*=\zeta\,(\varpi\cdot y)\Bigl(-\frac\alpha2\,r^4s+\frac1{18n}\,r^2s^3-\frac1{360}\,s^5\Bigr)
\]
solves $-\frac12\Delta f_*=\zeta\alpha\,r^4(\varpi\cdot y)/s$ exactly. By \eqref{eq:G-powers} the first term gives this source and a multiple of $r^2s$, which the second term cancels because $2n(n+2)\alpha=1$. The second term leaves a multiple of $s^3$, which the third term cancels. All these functions are homogeneous of degree six, so the two poles of $\mathcal L$ applied to $f_*$ give at most $CT^6(\frac1r+\frac1s)$.

\step{The contradiction.} The function $g=f-\mathcal FD-f_*$ is continuous and radial in $X$, and
\[
\abs{\mathcal Lg}\le o(T^4)+CT^6\Bigl(\frac1r+\frac1s\Bigr),\qquad g(0,y)=-f_*(0,y)=\frac\zeta{360}\,(\varpi\cdot y)\,\abs y^5 .
\]
The values at $X=0$ are homogeneous of degree six. By Proposition~\ref{prop:G-axis} with $\nu=6$ they are a homogeneous polynomial of degree six, or zero. On the line $y=te_i$ through the nucleus in the direction of the $i$th axis they are
\[
\frac{\zeta\,\varpi_i}{360}\,t\,\abs t^5 ,
\]
and $\varpi_i\ne0$. This function changes its sign at $t=0$, and a multiple of $t^6$ does not. The assumption that $\norm{J_\gamma z_j(R)}$ does not tend to zero is therefore false, and Proposition~\ref{prop:no-contact} is proved. \qed

%% file: appendix-h.tex
\section{The state left behind must have electrons at the nuclei}
\label{app:contact}

This appendix completes the proof of Theorem~\ref{thm:groundfloor}. Suppose the density vanishes at $c$. Proposition~\ref{prop:surviving} then gives sizes $l_j\to\infty$, ground states of these pieces, a degree $m\ge1$, and coefficients $z_j$ of degree $m$, formed with a fixed cutoff $b_\delta$, with $\norm{z_j}\ge\kappa_*>0$ for all $j$. The normalized states $w_j=z_j/\norm{z_j}$ have no electrons within $\delta$ of $c$, so $\rho_{w_j}(c)=0$. By Proposition~\ref{prop:no-contact} their density at every other nucleus tends to zero, when it is measured with a cutoff. Here we show that they must have electrons at the nuclei.

\begin{proposition}\label{prop:contact}
There are constants $c_*>0$ and $D_0$ such that for every $D\ge D_0$ and all large $j$
\begin{equation}\label{eq:H-contact}
\sum_{R\in\bar B(c,3D)}Z_R\,\rho_{w_j}(R)\ge c_*D^3 .
\end{equation}
\end{proposition}

We use the following facts about $z=z_j$. All of them hold with constants that do not depend on $j$. The state $z$ is bounded and has almost the lowest energy, $\norm{(H_c-E_0)z}\le C$ (Theorem~\ref{thm:residual}). The moments of the number of its electrons in balls of fixed radius are bounded, and so is their kinetic energy, even when it is weighted with that number (Propositions~\ref{prop:trace-counts} and~\ref{prop:trace-energies}). Near every nucleus $R\ne c$ the function $x\mapsto z(x)$ has $7/4$ derivatives in $L^2$ (Theorem~\ref{thm:near-nuclei}), so it is continuous there and $z(R)$ is well defined. Finally, no state with a hole about $c$ has an energy far below that of the ground state (Lemma~\ref{lem:fill}).

\subsection{The cutoff at the nucleus can be removed}

\begin{lemma}\label{lem:remove-cutoff}
There is $C$ such that for every $j$, every nucleus $R\ne c$, and every $0<\gamma\le r_0/2$
\[
\norm{z_j(R)}^2\le\norm{J_\gamma z_j(R)}^2+C\gamma^{1/7} .
\]
\end{lemma}

\begin{proof}
Let $\chi$ be a smooth cutoff that is one on $B(R,r_0)$ and supported in $B(R,2r_0)$, and let $u(x)=\chi(x)\,(1-J_\gamma)z(x)$. We bound $u(R)$. The cutoff $J_\gamma$ acts only on the remaining electrons and has values in $[0,1]$, so $u$ is bounded in $H^{7/4}$ by Theorem~\ref{thm:near-nuclei}. We claim that its norm in $L^2$ is at most $C\gamma$. Since $z$ has no electrons within $2r_0\le\delta$ of $c$, the function $1-J_\gamma$ is at most the number of the remaining electrons in $B(R,2\gamma)$. The probability density $\abs z^2$ is symmetric, so we may exchange the electron held at $x$ with one of these. This gives
\[
\norm u_2^2\le\int_{B(R,2\gamma)}\norm{(N')^{1/2}z(x)}^2\,dx ,
\]
where $N'$ is the number of the remaining electrons in $B(R,2r_0)$. Inserting $1\le4\gamma^2\abs{x-R}^{-2}$ and using Hardy's inequality, we bound the right side by $C\gamma^2$ times the integral of $\norm{(N')^{1/2}\nabla z}^2+\norm{(N')^{1/2}z}^2$ over $B(R,2r_0)$, which is bounded by Theorem~\ref{thm:near-nuclei}. This proves the claim. In three dimensions $\norm u_\infty\le C\norm u_2^{1/7}\norm u_{H^{7/4}}^{6/7}$, also for functions with values in a Hilbert space. Hence $\norm{u(R)}\le C\gamma^{1/7}$, and $\norm{z(R)}\le\norm{J_\gamma z(R)}+C\gamma^{1/7}$. All these norms are bounded, and we square both sides.
\end{proof}

\subsection*{Outline of the proof of Proposition~\ref{prop:contact}}

We omit $j$ and write $w=z/\norm z$. The proof compares energies. We move the electrons of $w$ by a map of space that preserves volumes and does not move the points near $c$. Because the new state has the same hole, its energy cannot be much lower. The kinetic energy and the repulsion of the electrons can grow only a little, in proportion to the strain of the map. Consequently, the attraction to the nuclei cannot grow by much more than that.

The maps are rotations of balls of radius $D^{4/5}$, with an angle that falls to zero at the surface of the ball. We average over the centers and the axes of the balls. On average, an electron at $x$ moves in a uniformly random direction, by a small distance that depends on its place in the ball. For each distance Newton's theorem gives the change of the attraction: it grows by the same amount everywhere, except within a small distance of a nucleus. The electrons neutralize the nuclei on the scale $D$, so there are of the order of $D^3$ electrons in the region, and without electrons close to the nuclei the attraction would grow in proportion to $D^3$. This is more than the strain allows.

One preparation is needed. The repulsion is controlled by the energy of the electric field, and for $w$ this energy is bounded in probability but perhaps not on average. We therefore first cut off the configurations with a large field.

\subsection{A state with bounded field energy}

\step{Notation.} Let $D\ge1$, and take $l$ so large that $B(c,8D)$ is embedded in $Q_l$. Let
\[
U=V-G_l(\cdot-c),\qquad \lambda=\frac{N-1}{\abs{Q_l}} .
\]
$U$ is the attraction of the nuclei less the repulsion of the electron held at $c$, and $\lambda$ is the mean density of the other electrons. We write $Y=(y_1,\dots,y_{N-1})$ for their positions and $\state{\cdot}_u$ for the expectation in a normalized state $u$ of these electrons. If $u$ has a hole about $c$, then
\begin{equation}\label{eq:H-energy}
\ip u{(H_c-E_0)u}=\mathcal T[u]+\Bigstate{\sum_{i<k}G_l(y_i-y_k)}_u-\int\rho_uU-E_0,\qquad\mathcal T[u]=\frac12\sum_i\int\abs{\nabla_iu}^2 .
\end{equation}

We smear every electron with the radial density $\eta$ of radius $r_\eta\le r_0/2$. Let $P_Y$ be the potential of the smeared electrons on a neutralizing background,
\begin{equation}\label{eq:H-poisson}
-\Delta P_Y=4\pi\Bigl(\sum_i\eta(\cdot-y_i)-\lambda\Bigr),\qquad\int_{Q_l}P_Y=0 .
\end{equation}
By \eqref{eq:smear} with $\xi=\eta*\eta$, the repulsion of the electrons is
\begin{equation}\label{eq:H-pair}
\sum_{i<k}G_l(y_i-y_k)=\frac1{8\pi}\int_{Q_l}\abs{\nabla P_Y}^2+\sum_{i<k}g(y_i-y_k)+\text{const},
\end{equation}
with a constant that does not depend on $Y$. Here $g=\abs{\cdot}^{-1}-\abs{\cdot}^{-1}*\eta*\eta\ge0$ is the short part of the Coulomb potential. By Newton's theorem it vanishes at distances $r\ge2r_\eta$, and
\begin{equation}\label{eq:H-short}
\frac1r\le g(r)+C,\qquad\abs{g'(r)}\le\frac1{r^2} .
\end{equation}
We collect what the rotations will cost in one function of the configuration. With $B=B(c,2D)$ and $B^+=B(c,2D+r_\eta)$ let
\[
A_D(Y)=\int_B\abs{\nabla P_Y}^2+\int_{B^+}N_{B(x,5r_\eta)}^2\,dx+\sum_{\substack{i<k\\ y_i\in B\text{ or }y_k\in B}}g(y_i-y_k) .
\]

\begin{lemma}\label{lem:H-trial}
There is an exponent $\alpha>0$ with the following property. For every $D\ge1$ and all large $j$ there is a normalized state $v$ of the $N-1$ electrons with a hole of radius $\delta$ about $c$ such that
\begin{equation}\label{eq:H-trial}
\ip v{(H_c-E_0)v}\le C,\qquad\sum_i\int_{\{y_i\in B\}}\abs{\nabla_iv}^2+\state{A_D}_v\le CD^3 ,
\end{equation}
$\rho_v\le2\rho_w$, and for every nucleus $R\ne c$ and almost every $\abs h\le r_0$
\begin{equation}\label{eq:H-density}
\rho_v(R+h)\le2\rho_w(R)+C\abs h^{\alpha}\le C .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Phi_D(Y)$ be the integral over $B^+$ of the squared smeared field of all charges: the electrons at $Y$, the electron held at $c$, and the nuclei. In the ground state the expected energy of this field, with the held electron at its actual position, is at most $C$ on every ball of fixed radius, by Proposition~\ref{prop:ground-estimates}. Hence it is at most $CD^3$ on $B^+$. When one smeared charge is moved, the field changes by at most a constant in $L^2$, because the field of one smeared charge has bounded energy. So \eqref{eq:trace-event}, together with Markov's inequality, gives for all large $K$ and small $a$
\[
\norm{\one_{\{\Phi_D>KD^3\}}z}^2\le Ca^3+Ca^{-(2m+3)}K^{-1} .
\]
We choose $a$ small and then $K$ large, both independent of $D$ and $j$, and make the right side at most $\kappa_*^2/2$. Then $\Phi_D\le KD^3$ holds in the state $w$ with probability at least one half.

Let $\theta$ be a smooth decreasing function that is one on $[0,1]$ and zero on $[2,\infty)$. We put
\[
b=\theta\Bigl(\frac{\Phi_D}{KD^3}\Bigr),\qquad v=\frac{bw}{\norm{bw}},\qquad\norm{bw}^2\ge\tfrac12 .
\]
The hole and the antisymmetry are those of $w$, and $\rho_v\le2\rho_w$. The cutoff costs little energy. The field at $x$ of a smeared electron at $y_i$ changes with $y_i$ at most at the rate $C(1+\abs{x-y_i})^{-3}$. Where the derivative of $\theta$ does not vanish, $\Phi_D\le2KD^3$. So by the Cauchy--Schwarz inequality
\[
\abs{\nabla_ib}^2\le\frac C{D^3}\int_{B^+}\frac{dx}{(1+\abs{x-y_i})^6},\qquad\text{hence}\qquad\sum_i\int\abs{\nabla_ib}^2\abs w^2\le C ,
\]
because the expected number of electrons of $w$ is bounded on balls of fixed radius. With the localization formula and Theorem~\ref{thm:residual} we get
\[
\ip{bw}{(H_c-E_0)bw}=\Re\ip{b^2w}{(H_c-E_0)w}+\frac12\sum_i\int\abs{\nabla_ib}^2\abs w^2\le C .
\]

We turn to the second bound in \eqref{eq:H-trial}. Where $b\ne0$, we have $\Phi_D\le2KD^3$. The smeared field of the nuclei is bounded, and the field of the electron at $c$ has bounded energy, so $\int_B\abs{\nabla P_Y}^2\le CD^3$. For the other terms we use $\abs v^2\le2\abs w^2$ and the bound on $\nabla b$ and cover the regions by $CD^3$ balls of fixed radius. The kinetic energy and the squares of the counts are then bounded by Propositions~\ref{prop:trace-energies} and~\ref{prop:trace-counts}. For the pairs, Hardy's inequality bounds the integral of $g(y_i-y_k)\abs z^2$ over $y_i$ by the integral of $\abs{\nabla_iz}^2+\abs z^2$ over the ball of radius $3r_\eta$ about $y_k$. The sum over the electrons $k$ in a ball of fixed radius therefore gives a kinetic energy weighted with the number of electrons, and this is what Proposition~\ref{prop:trace-energies} bounds.

Finally, near $R$ the function $w(x)$ is bounded in $H^{7/4}$ by Theorem~\ref{thm:near-nuclei} and $\norm z\ge\kappa_*$. Hence it is bounded and H\"older continuous, and with $\rho_v\le2\rho_w$ this gives \eqref{eq:H-density}.
\end{proof}

\subsection{Rotations and the energy they cost}

Let $\psi$ be a smooth function with values in $[0,1]$, not identically zero, supported in $\frac12<\abs x<1$, and let $\psi_D(a)=\psi((a-c)/D)$. Let $f$ be a smooth function with values in $[0,1]$, equal to one near $0$ and zero on $[\frac12,\infty)$. Fix $0<t\le\min(r_\eta,r_0/4)$, which will be the size of the displacements, and let
\[
r_D=D^{4/5} .
\]
For a point $\zeta$ of the unit ball let $\mathrm{tw}(\zeta)$ be the point that we get if we rotate $\zeta$ about the third axis through the angle $(t/r_D)f(\abs\zeta)$. For a center $a$ with $\psi_D(a)>0$ and a rotation $\Omega\in SO(3)$ let
\[
\phi(a+r_D\Omega\zeta)=a+r_D\Omega\,\mathrm{tw}(\zeta)\quad(\abs\zeta<1),\qquad\phi(x)=x\quad\text{otherwise}.
\]
The map $\phi$ turns every sphere about $a$ rigidly, through an angle that depends only on its radius. It is therefore smooth and preserves volumes. It moves no point by more than $t$, and
\begin{equation}\label{eq:H-strain}
\abs{D\phi^{\pm1}-1}\le C\epsilon,\qquad\epsilon=t/r_D .
\end{equation}
For large $D$ we have $r_D\le D/4$, so $\phi$ moves only points with $\frac14D<\abs{x-c}<\frac54D$. In particular, it does not touch the hole about $c$. We apply $\phi$ to all electrons: let $v_\phi(y_1,y_2,\dots)=v(\phi^{-1}y_1,\phi^{-1}y_2,\dots)$. This is a normalized antisymmetric state with the same hole as $v$, and its density is $\rho_v\circ\phi^{-1}$.

By Lemma~\ref{lem:fill} the energy of $v_\phi$ in \eqref{eq:H-energy} is at least $-C$, and that of $v$ is at most $C$. Therefore the attraction grows by at most $C$ plus the growth of the kinetic energy and of the repulsion:
\begin{equation}\label{eq:H-compare}
\int\rho_v(x)\bigl(U(\phi x)-U(x)\bigr)\,dx\le C+\bigl(\mathcal T[v_\phi]-\mathcal T[v]\bigr)+\Bigstate{\sum_{i<k}\bigl(G_l(\phi y_i-\phi y_k)-G_l(y_i-y_k)\bigr)}_v .
\end{equation}
The kinetic energy grows by at most $C\epsilon D^3$, by the chain rule, \eqref{eq:H-strain}, and \eqref{eq:H-trial}. We claim that for every configuration
\begin{equation}\label{eq:H-repulsion}
\sum_{i<k}\bigl(G_l(\phi y_i-\phi y_k)-G_l(y_i-y_k)\bigr)\le C\epsilon\,A_D(Y) .
\end{equation}
With \eqref{eq:H-trial} the repulsion then grows by at most $C\epsilon D^3$ as well, and \eqref{eq:H-compare} becomes
\begin{equation}\label{eq:H-one-rotation}
\int\rho_v(x)\bigl(U(\phi x)-U(x)\bigr)\,dx\le C\Bigl(1+\frac{tD^3}{r_D}\Bigr) .
\end{equation}

\begin{proof}[Proof of \eqref{eq:H-repulsion}]
We use \eqref{eq:H-pair}. In the sum of the short parts only pairs at a distance $r<4r_\eta$ matter of which at least one member is moved. The distance changes by at most $C\epsilon r$, so by \eqref{eq:H-short} the term changes by at most $C\epsilon/r\le C\epsilon(1+g(r))$. The number of such pairs is at most a constant times the integral of $N_{B(x,5r_\eta)}^2$ in $A_D$. So the short parts obey the claim.

For the field we compare the potential $P'=P_{\phi Y}$ of the moved electrons with $P_Y$. If the electrons were not smeared, then the charge would simply be carried along by $\phi$. The smearing leaves an error: for every smooth function $\varphi$ on $Q_l$, a change of variables in \eqref{eq:H-poisson} gives
\begin{equation}\label{eq:H-transport}
\int\nabla P'\cdot\nabla\varphi=\int\nabla P_Y\cdot\nabla(\varphi\circ\phi)+4\pi\sum_i\int\varphi\,h_i,\qquad h_i(x)=\eta(x-\phi y_i)-\eta(\phi^{-1}x-y_i) .
\end{equation}
The background drops out, because $\phi$ keeps volumes. Each $h_i$ has integral zero and is supported in the ball $B_i=B(\phi y_i,2r_\eta)$. By \eqref{eq:H-strain} the two arguments of $\eta$ differ by at most $C\epsilon$, so $\abs{h_i}\le C\epsilon$. Also $h_i=0$ unless $y_i$ is within a distance $2r_\eta$ of a point that $\phi$ moves. Subtracting from $\varphi$ its mean over $B_i$ and using Poincar\'e's inequality in $L^1$, we get
\[
4\pi\Bigabs{\sum_i\int\varphi\,h_i}\le C\epsilon\sum_{i:\,h_i\ne0}\int_{B_i}\abs{\nabla\varphi}\le C\epsilon\int_BN_{B(x,3r_\eta)}\abs{\nabla\varphi}\,dx\le C\epsilon\,\nu^{1/2}\,\norm{\nabla\varphi}_{L^2(B)} ,
\]
where $\nu$ is the integral of $N_{B(x,5r_\eta)}^2$ over $B^+$, the second term of $A_D$.
We put $\varphi=P'$ in \eqref{eq:H-transport}. Outside $B$ the map is the identity, and inside $B$ it changes the norm of the gradient by at most a factor $1+C\epsilon$. The Cauchy--Schwarz inequality, first in the two regions and then for the two terms, gives
\[
\int_{Q_l}\abs{\nabla P'}^2\le\int_{Q_l\setminus B}\abs{\nabla P_Y}^2+\Bigl((1+C\epsilon)\norm{\nabla P_Y}_{L^2(B)}+C\epsilon\,\nu^{1/2}\Bigr)^2 .
\]
Hence the energy of the field grows by at most $C\epsilon\,(\int_B\abs{\nabla P_Y}^2+\nu)$, which is at most $C\epsilon A_D(Y)$.
\end{proof}

\subsection{The average over the rotations}

We multiply \eqref{eq:H-one-rotation} by $r_D^{-3}\psi_D(a)$ and integrate over the centers $a$ and over the rotations $\Omega$ with the normalized invariant measure of $SO(3)$. The weight has the total mass $(D/r_D)^3\int\psi$. Since $r_D=D^{4/5}$, the right side is at most
\begin{equation}\label{eq:H-strain-error}
C\Bigl(\frac D{r_D}\Bigr)^3\Bigl(1+\frac{tD^3}{r_D}\Bigr)\le CD^{14/5} .
\end{equation}
On the left we fix $x$ and $\Omega$ and write $a=x-r_D\Omega\zeta$. The point $x$ then moves by exactly $\Omega d_\zeta$, where $d_\zeta=r_D(\mathrm{tw}(\zeta)-\zeta)$, and the left side is
\begin{equation}\label{eq:H-average}
\int\rho_v(x)\int_{\abs\zeta<1}\int_{SO(3)}\psi_D(x-r_D\Omega\zeta)\bigl(U(x+\Omega d_\zeta)-U(x)\bigr)\,d\Omega\,d\zeta\,dx .
\end{equation}
If the weight did not depend on $\Omega$, then the integral over $\Omega$ would be an average over the sphere of radius $\abs{d_\zeta}$ about $x$. We therefore replace $\psi_D(x-r_D\Omega\zeta)$ by $\psi_D(x)$. The two differ by at most $Cr_D/D$, and only for $\frac14D<\abs{x-c}<\frac54D$. In this region, for every $\abs h\le t$,
\[
\int_{D/4<\abs{x-c}<5D/4}\rho_v(x)\,\abs{U(x+h)}\,dx\le CD^3 .
\]
Indeed, away from the nuclei $U$ is bounded there, and the expected number of electrons is at most $CD^3$ by \eqref{eq:H-trial}. Near each of the $CD^3$ nuclei $\rho_v$ is bounded by \eqref{eq:H-density}, and $1/\abs{x-R}$ is integrable. Hence the replacement changes \eqref{eq:H-average} by at most $C(r_D/D)D^3=CD^{14/5}$. With $r_D=D^{4/5}$ this error and \eqref{eq:H-strain-error} are of the same order.

Now the integral over $\Omega$ is the average over a sphere of radius $s=\abs{d_\zeta}\le t$. Between the nuclei
\[
\Delta U=4\pi\Bigl(\frac q{\abs Q}-\frac1{\abs{Q_l}}\Bigr)=4\pi\lambda ,
\]
and at a nucleus $R$ the function $U$ has the pole $Z_R/\abs{x-R}$. Close to $x$, then, $U$ is the sum of its poles, a quadratic function with this Laplacian, and a harmonic function. Newton's theorem and the mean-value property give, for $x$ in the support of $\psi_D$, formula~\eqref{eq:rotation} of the main text:
\begin{equation}\label{eq:H-newton}
\int_{SO(3)}\bigl(U(x+\Omega d_\zeta)-U(x)\bigr)\,d\Omega=\frac{2\pi}3\lambda s^2-\sum_{R\in\bar B(c,3D)}Z_R\,k_s(x-R),\qquad k_s(h)=\Bigl(\frac1{\abs h}-\frac1s\Bigr)_+ .
\end{equation}
We have $\int k_s=2\pi s^2/3$, and $k_s$ is supported in the ball of radius $s\le t$. Hence \eqref{eq:H-density} gives
\[
\int\psi_D(x)\rho_v(x)k_s(x-R)\,dx\le\frac{2\pi}3s^2\bigl(2\rho_w(R)+Ct^{\alpha}\bigr).
\]
We multiply \eqref{eq:H-newton} by $\psi_D(x)\rho_v(x)$ and integrate over $x$ and $\zeta$. The factor $2\pi s^2/3$ is common to all terms, and its integral over $\zeta$ lies between $ct^2$ and $Ct^2$, because a point $\zeta$ at a fixed distance from the axis and with $f(\abs\zeta)=1$ is moved by at least $ct$. Dividing by it, we get
\begin{equation}\label{eq:H-gain-loss}
\lambda\int\psi_D\rho_v\le2\sum_{R\in\bar B(c,3D)}Z_R\,\rho_w(R)+Ct^{\alpha}D^3+Ct^{-2}D^{14/5} .
\end{equation}
The left side is the gain, and the sum is the loss.

\subsection{Neutrality, and the end of the proof of Proposition~\ref{prop:contact}}

It remains to count the electrons in the region. The energy of the field is at most $CD^3$, and this forces the electrons to neutralize the background up to a surface term. We multiply \eqref{eq:H-poisson} by $\psi_D$, integrate, and take the expectation in $v$. Since $\norm{\nabla\psi_D}_2\le CD^{1/2}$, the left side is at most $CD^{1/2}(D^3)^{1/2}=CD^2$. In the sum over the electrons we may replace $\eta*\psi_D$ by $\psi_D$, at the cost of $C/D$ for each of at most $CD^3$ electrons. So
\[
\int\psi_D\rho_v\ge\lambda D^3\int\psi-CD^2 .
\]
We insert this into \eqref{eq:H-gain-loss}. Since $N\ge2$, we have $\lambda\ge\lambda_0=q/(2\abs Q)$, and therefore
\[
2\sum_{R\in\bar B(c,3D)}Z_R\,\rho_w(R)\ge\lambda_0^2D^3\int\psi-C\bigl(t^{\alpha}D^3+t^{-2}D^{14/5}+D^2\bigr).
\]
We choose $t$ so small that the first error is at most a quarter of the main term, and then $D_0$ so large that for $D\ge D_0$ the other two together are at most another quarter. This proves \eqref{eq:H-contact} with $c_*=\frac14\lambda_0^2\int\psi$. \qed

\subsection{Proof of Theorem~\ref{thm:groundfloor}}

Suppose the theorem fails at $c$. By Propositions~\ref{prop:reduction} and~\ref{prop:surviving} there are states $z_j$ as at the beginning of this appendix. Fix one $D\ge D_0$. For all large $j$ the finitely many nuclei in $\bar B(c,3D)$ are distinct points of $Q_{l_j}$. Consider one of them, $R\ne c$. For every fixed $0<\gamma\le r_0/2$, Lemma~\ref{lem:remove-cutoff} gives
\[
\kappa_*^2\,\rho_{w_j}(R)\le\norm{z_j(R)}^2\le\norm{J_\gamma z_j(R)}^2+C\gamma^{1/7} ,
\]
and the first term on the right tends to zero as $j\to\infty$ by Proposition~\ref{prop:no-contact}. Since $\gamma$ is arbitrary, $\rho_{w_j}(R)\to0$. If $c$ is a nucleus, then its term in \eqref{eq:H-contact} is zero because of the hole. Thus the finite sum in \eqref{eq:H-contact} tends to zero, but by Proposition~\ref{prop:contact} it is at least $c_*D^3$. This contradiction proves the theorem. \qed

%% file: references.bib
@article{HohenbergKohn1964,
  author = {Hohenberg, P. and Kohn, W.},
  title = {Inhomogeneous Electron Gas},
  journal = {Physical Review},
  volume = {136},
  number = {3B},
  pages = {B864--B871},
  year = {1964},
  doi = {10.1103/PhysRev.136.B864},
}

@article{KohnSham1965,
  author = {Kohn, W. and Sham, L. J.},
  title = {Self-Consistent Equations Including Exchange and Correlation Effects},
  journal = {Physical Review},
  volume = {140},
  number = {4A},
  pages = {A1133--A1138},
  year = {1965},
  doi = {10.1103/PhysRev.140.A1133},
}

@article{Kohn1983,
  author = {Kohn, W.},
  title = {$v$-Representability and Density Functional Theory},
  journal = {Physical Review Letters},
  volume = {51},
  number = {17},
  pages = {1596--1598},
  year = {1983},
  doi = {10.1103/PhysRevLett.51.1596},
}

@article{Levy1982,
  author = {Levy, Mel},
  title = {Electron densities in search of {Hamiltonians}},
  journal = {Physical Review A},
  volume = {26},
  number = {3},
  pages = {1200--1208},
  year = {1982},
  doi = {10.1103/PhysRevA.26.1200},
}

@article{Lieb1983,
  author = {Lieb, Elliott H.},
  title = {Density functionals for {Coulomb} systems},
  journal = {International Journal of Quantum Chemistry},
  volume = {24},
  number = {3},
  pages = {243--277},
  year = {1983},
  doi = {10.1002/qua.560240302},
}

@article{EnglischEnglisch1983,
  author = {Englisch, H. and Englisch, R.},
  title = {{Hohenberg}--{Kohn} theorem and non-{V}-representable densities},
  journal = {Physica A: Statistical Mechanics and its Applications},
  volume = {121},
  number = {1--2},
  pages = {253--268},
  year = {1983},
  doi = {10.1016/0378-4371(83)90254-6},
}

@article{ChayesChayesRuskai1985,
  author = {Chayes, J. T. and Chayes, L. and Ruskai, Mary Beth},
  title = {Density functional approach to quantum lattice systems},
  journal = {Journal of Statistical Physics},
  volume = {38},
  number = {3--4},
  pages = {497--518},
  year = {1985},
  doi = {10.1007/BF01010474},
}

@article{SutterEtAl2024,
  author = {Sutter, Sarina M. and Penz, Markus and Ruggenthaler, Michael and van Leeuwen, Robert and Giesbertz, Klaas J. H.},
  title = {Solution of the $v$-representability problem on a one-dimensional torus},
  journal = {Journal of Physics A: Mathematical and Theoretical},
  volume = {57},
  number = {47},
  pages = {475202},
  year = {2024},
  doi = {10.1088/1751-8121/ad8a2a},
  eprint = {2312.07225},
  archivePrefix = {arXiv},
}

@article{SutterEtAl2026,
  author = {Sutter, Sarina M. and Penz, Markus and Ruggenthaler, Michael and van Leeuwen, Robert and Giesbertz, Klaas J. H.},
  title = {$v$-representability on a one-dimensional torus at elevated temperatures},
  journal = {Journal of Physics A: Mathematical and Theoretical},
  volume = {59},
  number = {5},
  pages = {055201},
  year = {2026},
  doi = {10.1088/1751-8121/ae38a5},
  eprint = {2508.07784},
  archivePrefix = {arXiv},
}

@article{CarvalhoCorso2025,
  author = {{Carvalho Corso}, Thiago},
  title = {$v$-representability and {Hohenberg}--{Kohn} theorem for non-interacting {Schr{\"o}dinger} operators with distributional potentials in the one-dimensional torus},
  journal = {Journal of Physics A: Mathematical and Theoretical},
  volume = {58},
  number = {12},
  pages = {125203},
  year = {2025},
  doi = {10.1088/1751-8121/adc04c},
  eprint = {2501.13513},
  archivePrefix = {arXiv},
}

@article{CarvalhoCorso2026a,
  author = {{Carvalho Corso}, Thiago},
  title = {A rigorous formulation of density functional theory for spinless fermions in one dimension},
  journal = {Letters in Mathematical Physics},
  volume = {116},
  number = {2},
  pages = {27},
  year = {2026},
  doi = {10.1007/s11005-026-02051-1},
  eprint = {2504.05501},
  archivePrefix = {arXiv},
}

@article{Lammert2006,
  author = {Lammert, Paul E.},
  title = {Coarse-grained $V$ representability},
  journal = {The Journal of Chemical Physics},
  volume = {125},
  number = {7},
  pages = {074114},
  year = {2006},
  doi = {10.1063/1.2336211},
  eprint = {cond-mat/0702291},
  archivePrefix = {arXiv},
}

@article{Garrigue2022,
  author = {Garrigue, Louis},
  title = {Building {Kohn}--{Sham} Potentials for Ground and Excited States},
  journal = {Archive for Rational Mechanics and Analysis},
  volume = {245},
  number = {2},
  pages = {949--1003},
  year = {2022},
  doi = {10.1007/s00205-022-01804-1},
  eprint = {2101.01127},
  archivePrefix = {arXiv},
}

@misc{OpenAI2026,
  author = {{OpenAI}},
  title = {A {Coulomb} ground-state density without {Kohn}--{Sham} ensemble representation},
  howpublished = {Preprint},
  month = {25 September},
  year = {2026},
  url = {https://github.com/openai/math},
}

@misc{Haycraft2026,
  author = {Haycraft, Cody},
  title = {A {Kohn}--{Sham} {Hamiltonian} for the {OpenAI} three-electron density: a note on representability beyond {$L^{3/2}+L^\infty$}},
  howpublished = {SSRN preprint 7607180},
  year = {2026},
  doi = {10.2139/ssrn.7607180},
  url = {https://doi.org/10.2139/ssrn.7607180},
}

@misc{CancesEtAl2026,
  author = {Canc{\`e}s, {\'E}ric and Duez, Th{\'e}o and van Gog, Jari and Lauritsen, Asbj{\o}rn B{\ae}kgaard and Lewin, Mathieu and Oldenburg, Jakob and Toulouse, Julien},
  title = {Variational and geometric time-dependent density-functional theory of electronic systems},
  howpublished = {arXiv:2611.21431},
  year = {2026},
  eprint = {2611.21431},
  archivePrefix = {arXiv},
}

@misc{LauritsenLewinOldenburg2026,
  author = {Lauritsen, Asbj{\o}rn B{\ae}kgaard and Lewin, Mathieu and Oldenburg, Jakob},
  title = {The inverse problem of time-dependent density functional theory on the torus},
  howpublished = {arXiv:2609.08984},
  year = {2026},
  eprint = {2609.08984},
  archivePrefix = {arXiv},
}

@incollection{LewinLiebSeiringer2023,
  author = {Lewin, Mathieu and Lieb, Elliott H. and Seiringer, Robert},
  title = {Universal Functionals in Density Functional Theory},
  booktitle = {Density Functional Theory},
  editor = {Canc{\`e}s, {\'E}ric and Friesecke, Gero},
  pages = {115--182},
  publisher = {Springer},
  address = {Cham},
  year = {2023},
  doi = {10.1007/978-3-031-22340-2_3},
  eprint = {1912.10424},
  archivePrefix = {arXiv},
}

@article{DuboscqPinaud2021a,
  author = {Duboscq, Romain and Pinaud, Olivier},
  title = {A constrained optimization problem in quantum statistical physics},
  journal = {Journal of Functional Analysis},
  volume = {281},
  number = {9},
  pages = {109169},
  year = {2021},
  doi = {10.1016/j.jfa.2021.109169},
  eprint = {1904.00600},
  archivePrefix = {arXiv},
}

@incollection{DegondMehatsRinghofer2005b,
  author = {Degond, Pierre and M{\'e}hats, Florian and Ringhofer, Christian},
  title = {Quantum hydrodynamic models derived from the entropy principle},
  booktitle = {Nonlinear Partial Differential Equations and Related Analysis},
  series = {Contemporary Mathematics},
  volume = {371},
  pages = {107--131},
  publisher = {American Mathematical Society},
  address = {Providence, RI},
  year = {2005},
  doi = {10.1090/conm/371/06850},
}

@article{KocakKraislerSchild2023,
  author = {Koc{\'a}k, Jakub and Kraisler, Eli and Schild, Axel},
  title = {Geometric potential of the exact electron factorization: Meaning, significance, and application},
  journal = {Physical Review Research},
  volume = {5},
  number = {1},
  pages = {013016},
  year = {2023},
  doi = {10.1103/PhysRevResearch.5.013016},
  eprint = {2111.09620},
  archivePrefix = {arXiv},
}

@article{LevyOuYang1988,
  author = {Levy, Mel and Ou-Yang, Hui},
  title = {Exact properties of the {Pauli} potential for the square root of the electron density and the kinetic energy functional},
  journal = {Physical Review A},
  volume = {38},
  number = {2},
  pages = {625--629},
  year = {1988},
  doi = {10.1103/PhysRevA.38.625},
}

@article{March1986,
  author = {March, N. H.},
  title = {The local potential determining the square root of the ground-state electron density of atoms and molecules from the {Schr{\"o}dinger} equation},
  journal = {Physics Letters A},
  volume = {113},
  number = {9},
  pages = {476--478},
  year = {1986},
  doi = {10.1016/0375-9601(86)90123-4},
}

@article{RyabinkinKohutStaroverov2015,
  author = {Ryabinkin, Ilya G. and Kohut, Sviataslau V. and Staroverov, Viktor N.},
  title = {Reduction of Electronic Wave Functions to {Kohn}--{Sham} Effective Potentials},
  journal = {Physical Review Letters},
  volume = {115},
  number = {8},
  pages = {083001},
  year = {2015},
  doi = {10.1103/PhysRevLett.115.083001},
  eprint = {1507.04565},
  archivePrefix = {arXiv},
}

@article{LeraySchauder1934,
  author = {Leray, Jean and Schauder, Jules},
  title = {Topologie et {\'e}quations fonctionnelles},
  journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  volume = {51},
  pages = {45--78},
  year = {1934},
  doi = {10.24033/asens.836},
}

@article{Mermin1965,
  author = {Mermin, N. David},
  title = {Thermal Properties of the Inhomogeneous Electron Gas},
  journal = {Physical Review},
  volume = {137},
  number = {5A},
  pages = {A1441--A1443},
  year = {1965},
  doi = {10.1103/PhysRev.137.A1441},
}

@article{Eschrig2010,
  author = {Eschrig, Helmut},
  title = {${T}>0$ ensemble-state density functional theory via {Legendre} transform},
  journal = {Physical Review B},
  volume = {82},
  number = {20},
  pages = {205120},
  year = {2010},
  doi = {10.1103/PhysRevB.82.205120},
  eprint = {1002.4267},
  archivePrefix = {arXiv},
}

@article{Garrigue2019,
  author = {Garrigue, Louis},
  title = {{Hohenberg}--{Kohn} Theorems for Interactions, Spin and Temperature},
  journal = {Journal of Statistical Physics},
  volume = {177},
  number = {3},
  pages = {415--437},
  year = {2019},
  doi = {10.1007/s10955-019-02365-6},
  eprint = {1906.03191},
  archivePrefix = {arXiv},
}

@article{Garrigue2018,
  author = {Garrigue, Louis},
  title = {Unique Continuation for Many-Body {Schr{\"o}dinger} Operators and the {Hohenberg}--{Kohn} Theorem},
  journal = {Mathematical Physics, Analysis and Geometry},
  volume = {21},
  number = {3},
  pages = {27},
  year = {2018},
  doi = {10.1007/s11040-018-9287-z},
  eprint = {1804.07564},
  archivePrefix = {arXiv},
}

@article{Lammert2018,
  author = {Lammert, Paul E.},
  title = {In search of the {Hohenberg}--{Kohn} theorem},
  journal = {Journal of Mathematical Physics},
  volume = {59},
  number = {4},
  pages = {042110},
  year = {2018},
  doi = {10.1063/1.5034215},
  eprint = {1412.3876},
  archivePrefix = {arXiv},
}

@misc{CarvalhoCorso2026c,
  author = {{Carvalho Corso}, Thiago},
  title = {A maximal {Hohenberg}--{Kohn} theorem for non-interacting systems via potential theory},
  howpublished = {arXiv:2607.12852},
  year = {2026},
  eprint = {2607.12852},
  archivePrefix = {arXiv},
}

@article{Kato1957,
  author = {Kato, Tosio},
  title = {On the eigenfunctions of many-particle systems in quantum mechanics},
  journal = {Communications on Pure and Applied Mathematics},
  volume = {10},
  number = {2},
  pages = {151--177},
  year = {1957},
  doi = {10.1002/cpa.3160100201},
}

@article{Steiner1963,
  author = {Steiner, Erich},
  title = {Charge Densities in Atoms},
  journal = {The Journal of Chemical Physics},
  volume = {39},
  number = {9},
  pages = {2365--2366},
  year = {1963},
  doi = {10.1063/1.1701443},
}

@article{HoffmannOstenhofSorensen2001,
  author = {Hoffmann-Ostenhof, Maria and Hoffmann-Ostenhof, Thomas and S{\o}rensen, Thomas {\O}stergaard},
  title = {Electron Wavefunctions and Densities for Atoms},
  journal = {Annales Henri Poincar{\'e}},
  volume = {2},
  number = {1},
  pages = {77--100},
  year = {2001},
  doi = {10.1007/PL00001033},
}

@article{FournaisEtAl2007,
  author = {Fournais, S{\o}ren and Hoffmann-Ostenhof, Maria and Hoffmann-Ostenhof, Thomas and S{\o}rensen, Thomas {\O}stergaard},
  title = {Non-Isotropic Cusp Conditions and Regularity of the Electron Density of Molecules at the Nuclei},
  journal = {Annales Henri Poincar{\'e}},
  volume = {8},
  number = {4},
  pages = {731--748},
  year = {2007},
  doi = {10.1007/s00023-006-0320-1},
}

@article{FournaisSorensen2021,
  author = {Fournais, S{\o}ren and S{\o}rensen, Thomas {\O}stergaard},
  title = {Estimates on derivatives of {Coulombic} wave functions and their electron densities},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {775},
  pages = {1--38},
  year = {2021},
  doi = {10.1515/crelle-2020-0047},
  eprint = {1803.03495},
  archivePrefix = {arXiv},
}

@article{HolasMarch1995,
  author = {Holas, A. and March, N. H.},
  title = {Exact exchange-correlation potential and approximate exchange potential in terms of density matrices},
  journal = {Physical Review A},
  volume = {51},
  number = {3},
  pages = {2040--2048},
  year = {1995},
  doi = {10.1103/PhysRevA.51.2040},
}

@article{TchenkoueEtAl2019,
  author = {Tchenkoue, Mary-Leena M. and Penz, Markus and Theophilou, Iris and Ruggenthaler, Michael and Rubio, Angel},
  title = {Force balance approach for advanced approximations in density functional theories},
  journal = {The Journal of Chemical Physics},
  volume = {151},
  number = {15},
  pages = {154107},
  year = {2019},
  doi = {10.1063/1.5123608},
  eprint = {1908.02733},
  archivePrefix = {arXiv},
}

@article{Fefferman1985,
  author = {Fefferman, C.},
  title = {The thermodynamic limit for a crystal},
  journal = {Communications in Mathematical Physics},
  volume = {98},
  number = {3},
  pages = {289--311},
  year = {1985},
  doi = {10.1007/BF01205785},
}

@article{HainzlLewinSolovej2009b,
  author = {Hainzl, Christian and Lewin, Mathieu and Solovej, Jan Philip},
  title = {The thermodynamic limit of quantum {Coulomb} systems. {Part II}. {Applications}},
  journal = {Advances in Mathematics},
  volume = {221},
  number = {2},
  pages = {488--546},
  year = {2009},
  doi = {10.1016/j.aim.2008.12.011},
  eprint = {0806.1709},
  archivePrefix = {arXiv},
}

@article{CattoLeBrisLions2001,
  author = {Catto, Isabelle and {Le Bris}, Claude and Lions, Pierre-Louis},
  title = {On the thermodynamic limit for {Hartree}--{Fock} type models},
  journal = {Annales de l'Institut Henri Poincar{\'e} C, Analyse Non Lin{\'e}aire},
  volume = {18},
  number = {6},
  pages = {687--760},
  year = {2001},
  doi = {10.1016/S0294-1449(00)00059-7},
}

@incollection{Almgren1979,
  author = {Almgren, Jr., F. J.},
  title = {{Dirichlet's} problem for multiple valued functions and the regularity of mass minimizing integral currents},
  booktitle = {Minimal Submanifolds and Geodesics},
  editor = {Obata, M.},
  pages = {1--6},
  publisher = {North-Holland},
  address = {Amsterdam},
  year = {1979},
}

@article{GarofaloLin1986,
  author = {Garofalo, Nicola and Lin, Fang-Hua},
  title = {Monotonicity Properties of Variational Integrals, ${A}_p$ Weights and Unique Continuation},
  journal = {Indiana University Mathematics Journal},
  volume = {35},
  number = {2},
  pages = {245--268},
  year = {1986},
  doi = {10.1512/iumj.1986.35.35015},
}

@article{Poon1996,
  author = {Poon, Chi-Cheung},
  title = {Unique continuation for parabolic equations},
  journal = {Communications in Partial Differential Equations},
  volume = {21},
  number = {3--4},
  pages = {521--539},
  year = {1996},
  doi = {10.1080/03605309608821195},
}

@article{Simon1982,
  author = {Simon, Barry},
  title = {{Schr{\"o}dinger} semigroups},
  journal = {Bulletin of the American Mathematical Society (New Series)},
  volume = {7},
  number = {3},
  pages = {447--526},
  year = {1982},
  doi = {10.1090/S0273-0979-1982-15041-8},
}

@book{CyconEtAl1987,
  author = {Cycon, Hans L. and Froese, Richard G. and Kirsch, Werner and Simon, Barry},
  title = {{Schr{\"o}dinger} Operators, with Application to Quantum Mechanics and Global Geometry},
  series = {Texts and Monographs in Physics},
  publisher = {Springer},
  address = {Berlin},
  year = {1987},
  doi = {10.1007/978-3-540-77522-5},
}

@article{UmrigarGonze1994,
  author = {Umrigar, C. J. and Gonze, Xavier},
  title = {Accurate exchange-correlation potentials and total-energy components for the helium isoelectronic series},
  journal = {Physical Review A},
  volume = {50},
  number = {5},
  pages = {3827--3837},
  year = {1994},
  doi = {10.1103/PhysRevA.50.3827},
}

@misc{FilippiGonzeUmrigar1996,
  author = {Filippi, Claudia and Gonze, Xavier and Umrigar, C. J.},
  title = {Generalized gradient approximations to density functional theory: comparison with exact results},
  howpublished = {arXiv:cond-mat/9607046},
  year = {1996},
  eprint = {cond-mat/9607046},
  archivePrefix = {arXiv},
}

@article{Qian2007,
  author = {Qian, Zhixin},
  title = {Exchange and correlation near the nucleus in density functional theory},
  journal = {Physical Review B},
  volume = {75},
  number = {19},
  pages = {193104},
  year = {2007},
  doi = {10.1103/PhysRevB.75.193104},
  eprint = {cond-mat/0702328},
  archivePrefix = {arXiv},
}

@article{ShiWasserman2021,
  author = {Shi, Yuming and Wasserman, Adam},
  title = {Inverse {Kohn}--{Sham} Density Functional Theory: Progress and Challenges},
  journal = {The Journal of Physical Chemistry Letters},
  volume = {12},
  number = {22},
  pages = {5308--5318},
  year = {2021},
  doi = {10.1021/acs.jpclett.1c00752},
  eprint = {2103.04238},
  archivePrefix = {arXiv},
}

@misc{BakkestuenEtAl2026,
  author = {Bakkestuen, Vebj{\o}rn H. and Herbst, Michael F. and Falm{\aa}r, Vegard and Penz, Markus and Laestadius, Andre},
  title = {{Moreau}--{Yosida}-based {Kohn}--{Sham} Inversion for Periodic Systems},
  howpublished = {arXiv:2606.19471},
  year = {2026},
  eprint = {2606.19471},
  archivePrefix = {arXiv},
}

@incollection{DeMouraUllrich2021,
  author = {de Moura, Leonardo and Ullrich, Sebastian},
  title = {The {Lean} 4 Theorem Prover and Programming Language},
  booktitle = {Automated Deduction -- {CADE} 28},
  series = {Lecture Notes in Computer Science},
  volume = {12699},
  pages = {625--635},
  publisher = {Springer},
  address = {Cham},
  year = {2021},
  doi = {10.1007/978-3-030-79876-5_37},
}

@inproceedings{Mathlib2020,
  author = {{The mathlib Community}},
  title = {The {Lean} mathematical library},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
  pages = {367--381},
  publisher = {ACM},
  year = {2020},
  doi = {10.1145/3372885.3373824},
  eprint = {1910.09336},
  archivePrefix = {arXiv},
}

@misc{MarquesDAmicoPittalis2026,
  author = {Marques, Miguel A. L. and D'Amico, Irene and Pittalis, Stefano},
  title = {{AI}-assisted formal proofs for static and time-dependent density functional theory on lattices},
  howpublished = {arXiv:2611.32370},
  year = {2026},
  eprint = {2611.32370},
  archivePrefix = {arXiv},
}

@misc{Hu2026,
  author = {Hu, Keqin},
  title = {{FormalChem-PDE}: Machine-Checked Continuous {3D} Many-Body {Coulomb} {PDEs} and Density Functional Theory in {Lean} 4},
  year = {2026},
  url = {https://github.com/FormalChem/FormalChem-PDE},
  note = {Lean project, version 0.1.0-m4, December 13, 2026},
}

@misc{KSCrystals2026,
  author = {Amin, Victor},
  title = {Every Ideal Crystal Has a {Kohn}--{Sham} Potential},
  howpublished = {Paper, Lean proof, and figure scripts. Zenodo},
  year = {2026},
  doi = {10.5281/zenodo.25337238},
  url = {https://doi.org/10.5281/zenodo.25337238},
}
